\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[a4paper,textwidth=157mm,top=26mm,bottom=26mm,headheight=15pt,headsep=6mm,footskip=13mm]{geometry}
\usepackage{booktabs,array,enumitem,xcolor,fancyhdr,tikz}
\definecolor{ink}{HTML}{132F4D}
\definecolor{link}{HTML}{0E5167}
\usepackage[unicode,colorlinks,linkcolor=link,citecolor=link,urlcolor=link,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\ifdefined\pdfglyphtounicode
\begingroup
\def\mapsizes#1#2{%
  \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
  \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
\def\mapop#1#2{%
  \pdfglyphtounicode{#1display}{#2}\pdfglyphtounicode{#1text}{#2}}
\mapsizes{parenleft}{0028}
\mapsizes{parenright}{0029}
\mapsizes{bracketleft}{005B}
\mapsizes{bracketright}{005D}
\mapsizes{floorleft}{230A}
\mapsizes{floorright}{230B}
\mapsizes{ceilingleft}{2308}
\mapsizes{ceilingright}{2309}
\mapsizes{braceleft}{007B}
\mapsizes{braceright}{007D}
\mapsizes{angbracketleft}{27E8}
\mapsizes{angbracketright}{27E9}
\mapsizes{slash}{002F}
\mapsizes{radical}{221A}
\mapop{circlemultiply}{2A02}
\mapop{circleplus}{2A01}
\mapop{product}{220F}
\mapop{summation}{2211}
\mapop{integral}{222B}
\mapop{intersection}{22C2}
\mapop{union}{22C3}
\mapop{logicaland}{22C0}
\mapop{logicalor}{22C1}
\pdfglyphtounicode{vextendsingle}{007C}
\pdfglyphtounicode{vextenddouble}{2016}
\pdfglyphtounicode{hatwide}{005E}
\pdfglyphtounicode{hatwider}{005E}
\pdfglyphtounicode{hatwidest}{005E}
\pdfglyphtounicode{tildewide}{007E}
\pdfglyphtounicode{tildewider}{007E}
\pdfglyphtounicode{tildewidest}{007E}
\pdfglyphtounicode{bracelefttp}{23A7}
\pdfglyphtounicode{braceleftmid}{23A8}
\pdfglyphtounicode{braceleftbt}{23A9}
\pdfglyphtounicode{braceex}{23AA}
\pdfglyphtounicode{bracerighttp}{23AB}
\pdfglyphtounicode{bracerightmid}{23AC}
\pdfglyphtounicode{bracerightbt}{23AD}
\pdfglyphtounicode{parenlefttp}{239B}
\pdfglyphtounicode{parenleftbt}{239D}
\pdfglyphtounicode{parenrighttp}{239E}
\pdfglyphtounicode{parenrightbt}{23A0}
\endgroup
\fi
\hypersetup{pdftitle={Points, flags and analytic observations},pdfauthor={Axel Hu (sponsor)},pdfsubject={Self-affine image dimensions, inverse ranks and smoothness thresholds},
  bookmarksopen=true,bookmarksopenlevel=0}
\newcommand{\runningtitle}{Points, flags and analytic observations}
\newcounter{division}
\counterwithin{section}{division}
\counterwithin{equation}{division}
\counterwithin{table}{division}
\counterwithin{figure}{division}

\setlist{itemsep=2pt,topsep=4pt,parsep=1pt}
\fancypagestyle{main}{%
\fancyhf{}\fancyhead[L]{\small\sffamily\color{ink}\runningtitle}%
\fancyhead[R]{\small\sffamily\color{ink}\thepage}}
\allowdisplaybreaks[2]
\newtheorem{thm}{Theorem}[division]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newtheorem{ex}[thm]{Example}
\newtheorem{rem}[thm]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\arX}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\paperhead}[1]{%
  \thispagestyle{plain}
  \begingroup\centering
  {\LARGE\bfseries\color{ink}#1\par}
  \vskip 7pt
  {\normalsize Sponsored by \textbf{Axel Hu}\enspace\textperiodcentered\enspace
    31 December 2026\par}
  \vskip 3pt
  {\small\sffamily\color{ink}Research, writing and \href{https://github.com/AxelHu/lean-formalizations/tree/69941c2b3073abb735f6d154e2509cfedbd1ffe1/points-flags-observations}{Lean formalization} by OpenAI Codex\par}
  \endgroup\vskip 1.5mm}

\newcommand{\E}{\mathbb E}
\newcommand{\SL}{\mathrm{SL}}

\newcommand{\pr}{\mathbb P}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\lf}[1]{\lfloor #1\rfloor}

\newcommand{\base}{https://github.com/AxelHu/entropy-and-tensors}
\newcommand{\pinned}{718c7450b1c71325da75f55ed386fa8d35541c4d}

\newcommand{\eps}{\varepsilon}

\newcommand{\dist}{\operatorname{dist}}

\newcommand{\GL}{\mathrm{GL}}

\newcommand{\cf}[1]{\lceil #1\rceil}

\newcommand{\Cref}{\mathcal C}

\newcommand{\Pt}{\mathcal P}

\newcommand{\cM}{\mathcal M}

\newcommand{\unit}{\mathsf N}
\newcommand{\ve}{\mathbf e}

\newcommand{\mesh}{\mathcal A}

\newcommand{\trunc}[1]{[#1]_1}

\newcommand{\pre}{\mathcal B}

\newcommand{\PP}{\mathbb P}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\rank}{\operatorname{rank}}

\makeatletter
\renewcommand*\toclevel@part{0}
\renewcommand*\@pnumwidth{2.3em}
\renewcommand*\@tocrmarg{3.3em}
\renewcommand*\l@part[2]{%
  \addpenalty{-60}\addvspace{6pt plus 1pt}%
  \@dottedtocline{0}{0pt}{2.2em}{\sffamily\bfseries\color{ink}#1}{\bfseries #2}%
  \nobreak}
\renewcommand*\l@section[2]{%
  \@dottedtocline{1}{2.2em}{3em}{#1}{#2}}
\makeatother
\newcommand{\division}[3]{%
  \clearpage
  \renewcommand{\runningtitle}{#2}%
  \refstepcounter{division}\label{ch:#1}%
  \addcontentsline{toc}{part}{\protect\numberline{\thedivision}#3}%
  \noindent{\large\sffamily\bfseries\color{link}Chapter \thedivision}\par
  \vspace{4pt}
  {\raggedright\LARGE\bfseries\color{ink}#3\par}\nobreak
  \vspace{8pt}\noindent\ignorespaces}
\newcommand{\readingmap}{%
  \clearpage
  \renewcommand{\runningtitle}{Contents}%
  \pdfbookmark[0]{Contents}{contents}
  \begingroup\linespread{1.09}\normalsize\tableofcontents\endgroup}
\begin{document}

\renewcommand{\runningtitle}{Points, flags and analytic observations}
\paperhead{Points, flags and analytic observations}

\begin{abstract}
An affine random walk supplies two related objects, a limiting
point and a limiting flag. We compute the dimension of an
arbitrary real analytic image of the pair. The formula uses
two information rates and the ranks of specified families of
columns of the differential. It allows exact overlaps, repeated
charges and conditioning on a sequence of marks. We assume
Zariski density of the normalized linear words, a power moment,
contraction on average and no common fixed point.

Conversely, image dimensions measured on a single rational
system, with only the probabilities varying, recover every rank
in the formula. We determine the sharp uniform absolute error
for recovery, and a different sharp bound when only one rank
and its spectral gap are specified. We classify every optimal
gap by its reciprocal, an integer or a quadratic algebraic integer,
and determine its first dimension. The number of distinct gaps
has leading term $5d^2/8$ and a periodic correction at order
$\sqrt d$.

For smooth observations of the point alone we obtain a threshold
in terms of adjacent Lyapunov gaps and an integral test at the
endpoint. We construct systems for which, below the threshold,
one can prescribe the joint law of the lower and upper pointwise
dimensions of the image subject to explicit constraints.
\end{abstract}

\subsection*{How the two prices enter}
Let $j$ be the information in the point and flag together and
$b$ the information in the flag. A unit of image dimension in
a point direction costs its Lyapunov contraction rate. In a flag
direction it costs a difference of two rates. Both draw on $j$.
The flag directions together can spend at most $b$. Thus the
price of a flag unit of information is at least the price of a
point unit. In dual form the answer is
\[
 \inf_{0\le A\le B}
   \big\{ A(j-b)+Bb+
    \max_{\text{independent columns}}\sum (1-\text{charge})\big\}.
\]
Dependence here is linear dependence of the images of the moving
directions under the differential. Changing the two prices
changes which directions one should retain.

\subsection*{Three questions}

\noindent\textbf{What can a map see?}
In the three-dimensional example on page~\pageref{v:example}
both scalar outputs have dimension one. Together they have
dimension $68/35$. There are two ways to pay for each direction,
and they compete for one supply of information about the flag.
Theorem~\ref{v:allranks} gives the general answer. Its formula
and assumptions are on page~\pageref{v:statement}. For a table
in the plane see Theorem~\ref{r:main}.

\smallskip
\noindent\textbf{What can the dimensions tell us about the map?}
Theorem~\ref{iv:finiteprobe} on page~\pageref{iv:finiteprobe}
recovers the intrinsic ranks and gives the sharp error.
For example in dimension three the error must be strictly
less than $(3-\sqrt5)/4$. The obstruction already occurs
for two polynomial readings in one cell.
Proposition~\ref{iv:alone} identifies what is lost if the
earlier ranks are unavailable at a fixed spectrum.
For the complete list of thresholds with these ranks given,
see Theorem~\ref{sp:classification} on page~\pageref{sp:classification}.

\smallskip
\noindent\textbf{How much smoothness suffices?}
For point images start at page~\pageref{s:sec:main}.
Theorems~\ref{s:th:dimension} and~\ref{s:th:end} give the
regularity and the endpoint test. For a class of examples
Theorem~\ref{s:th:laws}, on page~\pageref{s:th:laws},
describes all possible laws, including those with unequal
lower and upper dimensions.

\medskip
\noindent{\small Chapters~1--10 use logarithms to base two unless otherwise indicated.
Chapters~11--13 use natural logarithms and their own assumptions
on a finite family of contractions. The stationary dimension
and configuration results used here are stated and proved in
the companion volume~\cite{A}.}

\readingmap

\division{result}{The two-price formula}{The dimension of a mixed observation}
A random affine product determines a point and an ordered
list of limiting directions. We observe a fixed analytic function
of both. Its differential can allow the motion of the point to be
replaced by a motion of the flag. Two prices suffice to decide
which directions contribute to the image dimension.

\section{The formula}\label{v:statement}
Let $(g_i,M_i)_{i\ge1}$ be independent copies of
a pair consisting of an invertible affine map
$g(x)=Ax+b_0$ of $\R^d$, $d\ge2$, and a mark in a
standard Borel space. Give all the marks
$\cM=\sigma(M_i:i\ge1)$ to the observer. Constant
marks give the ordinary stationary measure.
Assume that
\begin{itemize}
\item the determinant-one normalizations of the
positive-determinant words in the linear support
are Zariski dense in $\SL_d(\R)$,
\item the affine support has no common fixed point
and $\E(\|A\|+\|A^{-1}\|+|b_0|)^\tau<\infty$
for some $\tau>0$,
\item the largest Lyapunov exponent is negative.
\end{itemize}
Write $-c_1>\cdots>-c_d$ for the exponents, using
base two logarithms. They are distinct by the first
hypothesis. Write $X$ for $\lim_i g_1\cdots g_i(0)$
and $F$ for the limiting flag of leading left singular
spaces of $A_1\cdots A_i$. Use
\[
 j=I(g_1;X,F\mid\cM),\qquad b=I(g_1;F\mid\cM),
                         \qquad r=j-b .
\]
These are finite. Section~\ref{v:inputs} recalls their
computation by exact products from \cite{A}.
In particular no separation of distinct products
is required.

\subsection{A rank calculation}
Use the $d$ point positions $a$ and the flag positions
$\alpha=(h,k)$ in $\Phi=\{(h,k):1\le k<h\le d\}$,
of respective weights $c_a$ and $w_\alpha=c_h-c_k$.
We give the proof first under the following two
nonresonance assumptions, then remove them both.
\begin{enumerate}[label=(\roman*)]
\item\label{v:distinct} The combined list of weights
has no repetitions.
\item\label{v:singletie} Among the ratios $c_a/w_\alpha$
strictly greater than one there are no repetitions.
\end{enumerate}
These restrictions on the spectrum omit only a finite
union of proper polynomial zero sets in the open cone
$0<c_1<\cdots<c_d$. In (ii), distinct pairs cannot
give identical ratios as rational functions, by
unique factorization.

Fix a real analytic map $h$ on a connected open set
$\mathcal U$ of pairs $(P,F)$ of a point and a full
flag, with values in a Euclidean space. Assume that
the original law gives the set positive mass.
Represent the flag by the successive columns of an
invertible matrix $x$. Form the following columns
of the differential of $h$ at the pair.
\begin{itemize}
\item For a point position $a$, move the point by
$t x\ve_a$, keeping the flag fixed.
\item For a flag position $(h_0,k)$, replace $x$ by
$x(I+t E_{h_0 k})$, keeping the point fixed.
\end{itemize}
Here $\ve_a$ is a standard unit vector and the $E$'s
are matrix units. Take derivatives at $t=0$.

For prices $0\le A\le B$ charge $A c_a$ and $B w_\alpha$,
respectively. Sort the columns by increasing charge.
Take each column that increases rank until the charge
reaches one. We call the chosen columns pivots. The
ranks used are the maximum ranks on $\mathcal U$ of
each prefix of the ordered list. Within each type
respect the order of weights, even at zero price.
These ranks are intrinsic since a change of flag
basis rescales each column and adds a combination
of earlier columns of the same type. This follows
by upper triangular conjugation modulo the stabilizer
for the flag columns. Thus the ranks are simultaneously
attained on an open dense set. By the analytic
zero-set lemma of \cite[\S12.1]{A}, this set has full
relative measure. There are just finitely many
orders.

Write $\mathcal R(A,B)$ for the sum of one minus
the charge over the chosen columns. Equivalently
on the generic set, for any fixed flag basis,
\begin{equation}\label{v:sumrank}
 \mathcal R(A,B)=\max_{I,J}
        \left(\sum_{a\in I}(1-Ac_a)
                     +\sum_{\alpha\in J}(1-Bw_\alpha)\right),
\end{equation}
where the indicated point and flag columns together
are independent. Indeed the greedy choice maximizes
the number taken up to every charge threshold below
one. Integrate these counts over the threshold.
This also proves independence of the tie rule.

\begin{thm}\label{v:vector}
Under the above assumptions, for almost every sequence
of marks on which the restriction to $\mathcal U$
has positive mass, its image by $h$ is exact
dimensional of dimension
\begin{equation}\label{v:answer}
 \mathcal D=\inf_{0\le A\le B}\big\{
           A j+(B-A)b+\mathcal R(A,B)\big\}.
\end{equation}
The exceptional set of marks may depend on $h$.
\end{thm}

\noindent\textbf{General case.}
Theorem~\ref{v:allranks} below proves precisely
\eqref{v:answer} under the three probabilistic
hypotheses alone. Sections~\ref{v:resonance}--\ref{v:jointend}
handle coincident charges. We give the shorter
proof with (i)--(ii) separately to explain the
roles of the two prices.

One can equivalently assign fractions to the columns,
in the convex hull of the indicators of independent
sets. Maximize the sum of the fractions subject to
a total weighted sum at most $j$ and a weighted sum
on flag positions at most $b$. Indeed the multipliers
on these two constraints are $A,B-A$ and maximizing
the remaining linear expression gives \eqref{v:sumrank}.
This is finite dimensional linear programming duality.
The dual description avoids any choice of preferred
lift of the flag. Section~\ref{iv:onedual} gives a finite rule for evaluating
it. In the opposite direction, Theorem~\ref{iv:finiteprobe} shows
that accurate image dimensions on one fixed system of $d+2$
rational affine contractions recover all ranks entering this
formula. Only the probabilities change. The sharp uniform
absolute error is strictly less than $\delta_d/2$,
with $\delta_d$ as in \eqref{iv:delta}.

\subsection{Two competing pairs in dimension three}\label{v:example}
Use lower unitriangular coordinates $x$ of the flag
in a fixed orthonormal frame and set
$z=x_{21},\,u=x_{32}$. Consider
\begin{equation}\label{v:twoh}
        (P,F)\longmapsto
        \left(P_1+z,\ P_2-zP_1-P_1^2/2+u\right).
\end{equation}
Column $1$ for the point and position $(2,1)$ for
the flag both give $(1,-P_1)$. Column $2$ for the
point and position $(3,2)$ for the flag give $(0,1)$.
All other columns vanish. Thus there are two pairs
of alternatives, each allowing one unit of dimension.

Take $c=(4,7,12)$, $b=4$, $j=9$. The costs of the
point alternatives are $4,7$ and those of the flag
alternatives are $3,5$. Each of the two scalar readings
has dimension one. For the pair, pay one unit in
the first point direction, $4/5$ in the second
flag direction, and $1/7$ in the second point
direction. These payments spend both budgets. The
prices $A=1/7,B=1/5$ give a matching upper bound,
so the dimension is
\[
                         1+\frac45+\frac17=\frac{68}{35}.
\]
In fact both optimizers are unique. At these prices
the first point has surplus $3/7$, strictly above
both $2/5$ for its flag alternative and zero.
Equality therefore forces a full unit in the
first point direction, even though its unpriced
exponent is larger. Both multipliers $A,B-A$
are positive, so both budgets must bind, fixing
the remaining fractions. Conversely the second
pair uses both columns and leaves $2/35$ unused.
For any optimal prices both its surpluses must
therefore tie with zero, giving $7A=5B=1$.

Here is a realization. Start with an absolutely
continuous law for $A$ near
$\operatorname{diag}(2^{-4},2^{-7},2^{-12})$, with
support containing an open set, and independent
standard Gaussian translations. We detail how
to get the exact exponents below. At each step
draw a list of $16$ independent matrices of this
law and a list of $32$ independent translations,
independently of the matrices. Reveal the two lists
as the mark and choose one uniform index from each
independently. The unconditional law satisfies the
hypotheses, and flags in the chart have full mass.
At every finite length almost surely all different
matrix-index words give different projective products.
Indeed condition on everything except a matrix at a
time of disagreement. Its projective class has no
atoms. For equal matrix indices but distinct translation
words, condition in the same way on all except one
translation. Its coefficient is invertible in the
word using it. Countable union gives the assertion
at all lengths. The rates of distinct projective and
affine products, with their true weights given the
lists, are therefore $4$ and $9$. Neither cap in
Section~\ref{v:inputs} binds.

To prescribe the exponents, write
$A=\diag(2^{-q_h})+E$ where $q$ varies in a small
closed cube about $c$ and $E$ has a smooth density
supported in a sufficiently small ball about zero,
positive on a smaller ball. The vector of negative
Lyapunov exponents is a continuous function $C(q)$
uniformly close to $q$. Indeed in each exterior
power the leading coordinate dominates the others
by a uniform factor at $E=0$. In the chart where
this coordinate is one, the unit ball of the remaining
coordinates is mapped strictly inside itself with
Lipschitz constant below one. Both facts persist
uniformly by continuity on a compact set. The stationary
directions obtained by iterating from the past therefore
vary continuously with $q$, uniformly for a fixed noise
sequence. The expected log norm increase on these
unit directions gives the top exterior exponent,
by stationarity, ergodicity and simplicity with
transverse future axes. It converges uniformly to
$-\sum_{h\le k}q_h$ in exterior degree $k$ as the
noise bound tends to zero. Degree three uses the
determinant directly. Taking differences proves the
claim. Make the uniform error in sup norm smaller
than the radius of the cube. Brouwer's theorem for
$q\mapsto c+q-C(q)$ then gives $C(q)=c$.

\subsection{How to read the proofs}
For observations $(f(X),g(f(X),F))$ the rank problem
separates into two lists as in \cite[\S12.5]{A}. A
scalar formula, and the full classification in
dimension two, are proved directly in
Chapters~\ref{ch:plane}--\ref{ch:scalar} without
conditions (i)--(ii). The scope of
Theorem~\ref{v:vector} is different. For example
\eqref{v:twoh} need not include any reading of the point
alone. It has rank two on varying the flag alone.
One cannot freeze all of $P$ in its second coordinate
just from observing its first.

Our proof uses the configuration theorems of
\cite{A}, the method of removing dependent
columns of \cite[\S12.2]{A}, and the random length
estimate of Section~\ref{r:logwalk}. For vector outputs we
recover a sufficiently fine part of the flag
\emph{from the mixed reading} when its information
constraint is active. This allows the number of
letters used to approximate the point to differ
from the number used for the flag. At the change
between two pivot choices one degree of freedom
remains shared. We estimate that contribution
directly.

\division{plane}{The point and its line}{The point and its line in the plane}
The plane allows an explicit classification. We prove
it directly, both for the geometric applications in
Chapter~\ref{ch:contact} and for the probability estimates used
in higher dimension. Here $c,d$ denote the two positive contraction
rates, so the letter $d$ temporarily loses its role as a dimension.

\section{What the derivative sees}\label{r:principle}

\subsection{The law}
Let $(f_i,M_i)$ be independent and identically
distributed pairs. Here $f_i(x)=A_i x+b_i$ is an
invertible affine map of $\R^2$, and $M_i$ is an
arbitrary mark in a standard Borel space. One may
take constant marks. Assume that
\begin{itemize}
\item the positive-determinant linear words from
the support, normalized to determinant one, are
Zariski dense in $\SL_2(\R)$,
\item the affine support has no common fixed point,
the top Lyapunov exponent is negative, and for
some $\tau>0$ we have
$\E(\|A_1\|+\|A_1^{-1}\|+|b_1|)^\tau<\infty$.
\end{itemize}
Write $X=\lim f_1\cdots f_n(0)$, and let $F$ be
the limiting left singular line of $A_1\cdots A_n$
for the larger singular value. We study the law of
$(X,F)$ given $\cM=\sigma(M_i:i\ge1)$. In particular
this includes the ordinary joint law in the case
of constant marks. Let the Lyapunov exponents in
base two be $-c>-d$ and put
\[
 w=d-c,\quad b=I(f_1;F\mid\cM),\quad
 j=I(f_1;X,F\mid\cM),\quad r=j-b,\quad f=b/w .
\]
Here the letter $f$ without index denotes a number.
We have $c,w>0$, $0\le f\le1$, $0\le r\le c+d$.
These quantities can be computed without the limiting
law by the exact product theorems of \cite{A}.
For example, if the conditional letter entropy is
finite, form the rates of
\[
 H(f_1\cdots f_n\mid M_1,\ldots,M_n),\qquad
 H([A_1\cdots A_n]\mid M_1,\ldots,M_n),
\]
where brackets mean projective class, counting each
exact value with its total probability. Then $b$ is
the second rate capped at $w$ and $j$ is the first
rate capped at $c+d+b$. The two rates are limits
after division by $n$. For general laws one uses the
relative position tails in \cite[\S15.1]{A}.

\subsection{Dimension formulas}
We state the result for a fixed real analytic map $h$
from a connected open set of pairs $(P,L)$, a point
and a line through zero, to a Euclidean space. Restrict
the source to this open set. We assume it has positive
probability in the original law. All ranks below are
the generic ranks, equivalently the maximum ranks.
We use the following tangent spaces at $(P,L)$.
\begin{itemize}
\item $\Pt$ moves the point with the line fixed,
\item $A\subset\Pt$ moves the point along $L$,
\item $Z$ moves the line with the point fixed.
\end{itemize}
In slope coordinates $(x,y,z)$ the spaces $A,Z$ are
spanned by $\partial_x+z\partial_y,\partial_z$.
Write $A$ or $Z$ as visible if $dh$ has rank one
on that line. The two-plane $A+Z$ is the contact plane.
Use the notation $[u]_1=\min(1,\max(0,u))$ and
\begin{align*}
  D_X&=[j/c]_1+[(j-c)/d]_1,&
  D_L&=f+[r/d]_1,\\
  D_{AZ}&=
  \begin{cases}
    f+[r/c]_1,& w\le c,\\
    [j/c]_1+\min\{f,[(j-c)/w]_1\},&c<w,
  \end{cases}
  &
  D&=D_{AZ}+[(r-c)/d]_1 .
\end{align*}
These are the dimensions of the position, the affine
line $X+F$, the two coordinates consisting of a fixed
nonzero linear reading of the position and the direction,
and the full pair, respectively. Set
\begin{align}
   U&=\min(1,D_{AZ}),\qquad
   \theta=b+c(1-f),\notag\\
   T&=
     \begin{cases}
        U+[(j-\theta)/d]_1,& w<c,\\
        D_X,& w\ge c .
     \end{cases}                                      \label{r:contactformula}
\end{align}

\begin{thm}\label{r:main}
For almost every mark sequence for which the restriction
has positive mass, its image by $h$ is exact dimensional.
Its dimension is given by the following table. Each row
of a fixed rank is used after excluding earlier rows
of that rank.
\begin{center}
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}cll@{}}
\toprule
Rank & Differential condition & Dimension\\
\midrule
0 & any & $0$\\
1 & $\Pt$ invisible & $f$\\
  & $Z$ invisible & $\min(1,D_X)$\\
  & $A$ invisible & $\min(1,D_L)$\\
  & $A,Z$ visible & $U$\\
\midrule
2 & $Z$ invisible & $D_X$\\
  & $A$ invisible & $D_L$\\
  & $\operatorname{rank}dh|_{A+Z}=1$ & $T$\\
  & $\operatorname{rank}dh|_{\Pt}=1$ & $D_{AZ}$\\
  & remaining case & $\min(2,D)$\\
\midrule
3 & any & $D$\\
\bottomrule
\end{tabular}
\end{center}
The assertion is for each fixed map. Exceptional
environments may depend on the map.
\end{thm}

For instance, where $z$ is finite, $x+z$ gives $U$.
The pair $(x+z,y)$ has dimension $\min(2,D)$, whereas
\[
                   (z-x,\ y-zx+x^2/2)
\]
has dimension $T$. Its level curves are tangent to
$A+Z$, and one cannot read off either $x$ or $z$ from
the differential in this plane alone. Section~\ref{r:hein}
also gives the dimensions in the Kor\'anyi metric of
the source and its projections along fixed horizontal
directions in the first Heisenberg group.

Theorem~\ref{r:onescalar} gives the scalar formula
in arbitrary dimension. Sections~\ref{r:higher}--\ref{r:application}
can be read after Sections~\ref{r:probability}--\ref{r:scales}
and the summation argument of Section~\ref{r:scalar}.

\subsection{The configuration dimensions}
Here are the dimension inputs we use. The first two
columns of the table below specify the data already
known and the additional variable. Throughout, all
marks are known. The entries in the last column are
almost sure exact dimensions.
\[
\begin{array}{lll}
 \toprule
 \text{Given}&\text{Variable}&\text{Dimension}\\
 \midrule
 \text{none}& F &f\\
 \text{none}& X,\ \text{respectively }(X,F)&D_X,\ D\\
 \text{none}& X+F &D_L\\
 F & X & [r/c]_1+[(r-c)/d]_1\\
 F & X+F & [r/d]_1\\
 X+F & X &[(r-d)/c]_1\\
 \xi,F & x & [r/c]_1\\
 \xi,F,x & y &[(r-c)/d]_1\\
 \xi & x & [j/c]_1\\
 \xi,x & y &[(j-c)/d]_1\\
 \bottomrule
\end{array}
\]
Here $\xi$ is an independent stationary inverse
reference. Its first row is the stationary projective
row of the transpose walk, and $(x,y)$ are position
coordinates in its orthonormal frame. Also $X+F$ as
an affine line already records $F$. These are the
configuration formulas of \cite[\S\S11.1--11.2]{A}
and \cite[\S\S15.1--15.2,16.1]{A}, with weights $c,d,w$.
Indeed the columns are read in order $x,y$, the
direction has the separate cap $b$, and the second
column coordinate modulo the line is $y-zx$.
The latter has weight $d$ when the slope $z$ is given.
Adding $x$ after this quotient also has weight $c$.
For $x$ given $\xi$ and for $(x,z)$ given $\xi$ the
one-step informations are $\min(j,c)$ and $\min(j,c+b)$,
respectively. The affine line has one-step information
$\min(j,d+b)$. The distribution of $y$ given the exact
value of $x$ is used only with this reference.

By the analytic zero-set lemma of \cite[\S12.1]{A} for
the original law, all the ranks in our statement are
maximal on an open set of full relative measure. The
same applies to local minors of analytic maps and
to fixed nontrivial polynomial conditions. Disintegration
gives the assertion for almost every environment.
We may work with a countable collection of compact
subsets inside small charts in this open set, with
slightly larger chart neighbourhoods. Near each point
of rank $k$ one can take $k$ of the output coordinates
and the rest are smooth functions of these. Use grid
labels for the selected coordinates and a separate
outside symbol when outside the chosen neighbourhood.
By differentiation of measures the pointwise dimension
on a positive restriction agrees almost everywhere there
with that for the original image measure. The same
principle combines countably many such pieces.

In rank three the formula is now immediate. When $Z$
is invisible the map locally factors through $X$ and
we apply \cite[\S12.1]{A} or \cite[\S16.2]{A}. If $\Pt$
is invisible, it factors through the direction.
Invisibility of $A$ gives a local factorization through
the affine line by integrating along that line. For
rank two this gives $D_L$. In rank one if both $A$
and $Z$ were invisible their bracket would also be
invisible, forcing rank zero. These reductions leave
two scalar cases and three cases of rank two.

\paragraph{Outline.}
For a scalar observation we compare the angular and
positional displacements over a short interval of
resolutions. The derivative does not by itself rule out
cancellation. A fluctuation in the relative size of the
two terms turns this into an estimate for a projection
with a random coefficient. We prove the estimate on the
original probability space, although the dimension is
conditional on the marks. This same estimate applies
with a third, more precise coordinate held fixed.
It is needed for the rank two case with contact fibres.
For the other rank two maps the last visible variable
may be the rapidly contracting coordinate of the point.
There we apply the random coefficient estimate after
a separate count of its possible intervals.

\section{Reading an interval of scales}\label{r:probability}
All logarithms are to base two unless specified otherwise.
We use nested dyadic cubes in fixed finite-dimensional
charts. Depths may be rounded to integers. Throughout,
the initial reference and all marks are included in the
conditioning data, even when omitted in the notation.
Let $\mathcal D_i$ add the first $i$ maps to these data,
and write $p_i(Q)$ for the probability of the sampled
discrete label $Q$ given $\mathcal D_i$. Thus $p_0$ uses
no maps. For additional data $C$ use $p_i(Q\mid C)$.
A label of positive sampled probability is understood.
All comparisons below concern the actual sample.

\subsection{Three elementary comparisons}
For $k\ge i$ and $R$ determined by $Q,\mathcal D_i$,
\begin{equation}\label{r:mon}
 \E\left[\frac{p_i(Q)}{p_k(Q)}
                     \frac{p_k(R)}{p_i(R)}\right]\le1 .
\end{equation}
Indeed given $\mathcal D_k,R$, the integrand is the ratio
of the two conditional probabilities for $Q$ given $R$.
Sum on the support of the denominator. In particular
with $R$ constant the log probability can decrease by
at most a small error in the sense below. The same proof
gives
\begin{equation}\label{r:cond}
               \E\frac{p_i(Q\mid R)}{p_k(Q\mid R,C)}\le1
\end{equation}
for arbitrary extra data $R,C$. Finally fix any experiment
with a countable label and a retention event $E$. Then
\begin{equation}\label{r:delete}
           \E\left[\ind_E\frac{p_i(Q)}{p_i(Q,E)}\right]\le1 .
\end{equation}
Here $p_i(Q,E)$ is the conditional probability of the
sampled value together with $E$, without normalization
and with the ratio set to zero off $E$. Sum given
$\mathcal D_i$. Consequently on retained samples one can
bound the full mass of a cell from above by estimating
its retained mass.

We will make polynomially many comparisons at integer
parameter $n$. Markov's inequality and Borel--Cantelli
allow all these ratios to be bounded by $(n+2)^C$
almost surely for all sufficiently large $n$, for a
sufficiently large fixed $C$. In particular the logarithmic
error is $O(\log(n+2))$. The same rule applies to a count
of possible cells conditional on data. If at most $N$
can occur on retained samples, then except with probability
at most $2^{-l}$ the sampled cell on this event has
full conditional mass at least $2^{-l}/N$. The count
can be made separately for every value of the data and
does not require a uniform lower bound on the probability
of retention. These arguments permit choosing the intervals
afterwards, with both endpoints depending on the sample.

For ordinary dyadic labels a lower bound on surprise
gives the corresponding lower bound on pointwise dimension
when it holds at all large depths. Indeed the mass of the
neighbouring cells divided by the mass of the sampled
cell has bounded expectation by summing over the latter
cells. Balls of comparable radius meet only such neighbours.
For upper bounds one uses the ball containing the cell.

\subsection{Bounds in rectangles}
We describe precisely the dimension estimates used for
the independent tail after time $i$. The frame is the
current reference $\xi_i$, advanced by the transpose row
action. The tail marks are included in the conditioning.
This reference, the remaining pairs and the indicated tail
variables form a stationary ergodic process, by the
two-sided realization in \cite[\S5.1]{A}. In particular
the reference is independent of the remaining pairs.

Here is a general observation for a random probability
law on $Y=(Y_1,\ldots,Y_l)$ in Euclidean charts. Suppose
the conditional laws of $Y_i$ given the data of the law
and the previous variables have exact dimensions $d_i$,
respectively. For any $\delta>0$, on a set of samples of
arbitrarily high probability and with a deterministic
constant $C$, the full law $\mu$ satisfies
\begin{equation}\label{r:box}
     \mu\{|Y_i'-Y_i|\le r_i,\ 1\le i\le l\}
             \le C\prod_{i=1}^l r_i^{d_i-\delta},
                  \qquad 0<r_i\le1.
\end{equation}
We may replace negative exponents by zero, by using
a trivial conditional bound in those coordinates and
leaving those radii unrestricted. One may use any subset
of constraints provided the exponents continue to come
from the same full chain. We also use lower ball bounds
$C^{-1}r^{d+\delta}$ for any marginal of exact dimension
$d$ on the chosen set.

To prove \eqref{r:box}, first restrict the law to points
where all the conditional upper ball bounds with loss
$\delta/2$ hold with a common constant, using exact
dimension. The probability lost can be arbitrarily small.
This submeasure satisfies the desired product estimate
with loss $\delta/2$ at \emph{every} centre. Indeed, at
each conditioning value a ball hitting retained points
can be recentered at one of them at twice the radius.
Integrate from the last coordinate back to the first.
To transfer to the full law, for each tuple of dyadic
depths $a_i$ in the constrained coordinates use the ratio
of full mass on neighbouring boxes to restricted mass on
the sampled box. Its integral against the restriction
is bounded by the number of neighbours. Discard a further
arbitrarily small mass to bound all these ratios by
$C2^{(\delta/2)\sum_i a_i}$, using a geometric sum.
This proves \eqref{r:box} by also applying the estimate to
the restricted mass of the sampled box. Use finitely
many subsets for arbitrary omissions of constraints.
All choices are measurable using countable grids.

Conversely, for a law of exact dimension $a$ the points
with the given lower ball bounds can be covered by
$O_\delta(r^{-a-\delta})$ balls of radius $r$, by disjoint
packing. These statements apply with smooth changes of
charts having bounded derivatives and bounded inverse
derivatives on our compact sets. For instance, on slopes
we can impose the ball bounds intrinsically on the
projective circle. On the line through the point we can
use the intercept coordinate once the slope is fixed.

\section{Lengths and ratios}\label{r:scales}
The initial frame can be fixed at almost every independent
stationary reference. Write its first unit row as $e$ and
use the positively oriented frame. For a prefix of length
$i$ the first row at time $i$ is the normalization of
$eA_1\cdots A_i$, with the inherited sign. Complete it
again by positive orientation. In these two frames write
the affine product as
\begin{equation}\label{r:triangular}
          B_i+\begin{pmatrix}s_i&0\\
                        \lambda_i s_i&t_i\end{pmatrix}
                   \binom{x}{y},
  \qquad s_i>0,\qquad a_i=t_i/s_i .
\end{equation}
The tail slope is denoted by $z$. At the output we have
\begin{equation}\label{r:transport}
     Z_i=\lambda_i+a_i z,\qquad
     Y_i-Z_i(X_i-B_{i,1})=B_{i,2}+t_i(y-zx),
\end{equation}
where here $(X_i,Y_i)$ are the \emph{output} point
coordinates. In particular $B_i,\lambda_i$ converge to
the point and the output slope almost surely. Indeed use
the convergence of the series and the exponential decay
of $|a_i|$ together with the power tails of $z$.
We will use the notation
\[
 C_i=-\log s_i,\quad W_i=-\log|a_i|,\quad
 D_i=-\log|t_i|=C_i+W_i,\quad H_i=C_i-W_i .
\]
Their respective rates are $c,w,d,c-w$. A reversal
of both rows of the current frame leaves the slope
unchanged. All tail restrictions below can be chosen
symmetric under this sign choice.

\subsection{Changes of length and ties}\label{r:occupation}
We give the estimates needed for short intervals.
The log norm cocycle of the first row is the sum of
a constant, a bounded continuous coboundary and a
martingale difference. This is the centering in
\cite[\S\S5.3,7.1]{A}, using the transpose action.
The scalar determinant term is an ordinary sum.
Consequently all four log lengths have such decompositions,
with uniformly bounded conditional exponential moments
of the differences. In particular, for fixed $u>0$,
the probability of an error greater than $u m$ in the
increment over any segment of length $m$ is at most
$C_u e^{-c_u m}$, uniformly in the starting reference.
To see this, expand the conditional exponential of the
centred difference at zero. It is at most $1+C t^2$
at small parameter $t$ by the uniform moment. Iterate
and use both signs of $t$. We can thus use
\begin{equation}\label{r:rates}
     C_{i+m}-C_i=cm+o(m),\quad W_{i+m}-W_i=wm+o(m)
\end{equation}
almost surely uniformly for $i+m\le N$ and
$m\ge N^{1/6}$ as $N\to\infty$. This follows by a union
bound, taking countably many $u$.

\begin{lem}\label{r:ties}
Almost surely
$\#\{i\le N:|H_i|\le N^{1/4}\}=o(N)$.
\end{lem}
\begin{proof}
Only $c=w$ needs proof. Let $M_i$ be the martingale
part of $H_i$ with $M_0=0$. Its stationary mean
square increment is strictly positive. Otherwise $H_i$
is a bounded coboundary sum along almost every path,
hence also at positive determinant returns. This
contradicts the nontrivial character assertion of
\cite[\S7.1]{A}, since $H_i=-2\log s_i+\log|t_i|$.
The unused coefficient at index zero makes the sum
of the character coefficients zero.

For some fixed block length $l$ the conditional second
moment of $M_{i+l}-M_i$ is bounded below by a constant
$v>0$ at every starting row. Indeed the conditional
variance function of one increment is continuous by
dominated convergence. Its Ces\`aro averages under the
row transition converge uniformly to its stationary
mean by compactness and uniqueness of the stationary
law. Otherwise a weak limit of the averaged transition
laws would give a different invariant law, using the
Feller property. Add conditional variances. The
conditional fourth moments of these fixed block
increments are uniformly bounded.

For $R>0$ let $q(x)$ be $x$ clipped to $[-2R,2R]$
and use the potential
\[
             V(x)=\max_{|u|\le 2R}(2xu-u^2)
                          =2xq(x)-q(x)^2 .
\]
For every $x,y$ we have
\[
 V(x+y)-V(x)-2q(x)y
       \ge\ind_{\{|x|\le R\}}\big(y^2-y^4/R^2\big).
\]
Indeed the left side is nonnegative by testing $q(x)$
at $x+y$, and is exactly $y^2$ if both $|x|$ and
$|y|$ are at most $R$. Taking $x=M_i$ and
$y=M_{i+l}-M_i$ kills the linear term in conditional
mean. For all large $R$ this gives an expected gain
of at least $(v/2)\pr\{|M_i|\le R\}$. Sum over all
starts up to $N$. Only the last $l$ terms are needed
for an upper bound. Since $0\le V(x)\le4R|x|$ and
$\E M_i^2=O(i)$ by orthogonality, this gives
\[
          \E\#\{i\le N: |M_i|\le R\}\le C R\sqrt{N+1}.
\]
Take $N=16^k$ and $R=A\,2^k$ for a fixed $A$ large
enough to allow for the bounded coboundary. The
expected fractions are summable, hence the fractions
tend almost surely to zero. Enlarge both the horizon
and the radius to the next such pair for intermediate
values of $N$.
\end{proof}

\subsection{Freezing the two ends}
The estimates below are used under the original law of
the pairs. Fix a small $\zeta>0$. Use the first
$\lf{i/3}$ letters as the left end. In the subsequent
letters use a fixed number of successive positive
determinant return blocks such that their mean total
length differs from $(2/3-2\zeta)i$ by $O(1)$. Except
with exponentially small probability there remain
between $\zeta i$ and $3\zeta i+O(1)$ letters at the
right end. This follows from the exponential tail for
return lengths. We may sum over $O(i)$ possible totals,
and for each one use a fresh independent suffix of the
required length. In an upper estimate of a nonnegative
quantity we then drop the condition on the total return
length. Thus the middle products are still independent
return blocks. This procedure will not require any
estimate given the marks of that prefix.

We use the following approximations on fixed compact
charts. The left end determines $B_i,\lambda_i$ with
errors $O(2^{-\gamma i})$ and the right end determines
the final projective reference with the same accuracy,
for some $\gamma>0$. The exceptional events are summable
in $i$. For the left end, compare the point and slope
to their common limits by \eqref{r:transport}, \eqref{r:rates}
and the power tails of the point and slope in
\cite[\S\S5.1,7.1]{A}. For the right end use the leading
row direction of its linear product. The singular gap
is exponential, and the starting row of this suffix has
projection at least $2^{-u i}$ on the leading input
axis of the transpose product except with exponentially
small probability, for small fixed $u>0$. This follows
from the stationary hyperplane bound, first for each
possible suffix length with its deterministic starting
time. Its singular gap follows also from the row and
determinant deviations above, since the largest singular
value dominates the row norm. Use a union bound.
On the right end also impose the bound $2^{C\zeta i}$
on its condition number, by the exponential moment
and a union bound with a fixed sufficiently large $C$.

A change of input reference by $O(2^{-\gamma i})$ changes
bounded position coordinates by this order up to a
simultaneous sign. On bounded slope charts it changes
a slope \emph{difference} by a relative $O(2^{-\gamma i})$,
by differentiating the change of chart. This distinction
is useful when slopes must be compared in an interval
much shorter than the error in the reference.

\subsection{A small interval estimate}
The ratios used below involve either
\begin{equation}\label{r:ratios}
             \log(s_i/|a_i|)=3\log s_i-\log|\det A^{(i)}|,
             \qquad\text{or}\qquad \log s_i,
\end{equation}
where $A^{(i)}=A_1\cdots A_i$. When the two ends
are fixed as above, regard the right product as fixed
and the middle blocks as unrestricted. Thus the subscript
$i$ now refers to the composition of these pieces,
irrespective of the actual total length of the middle.

\begin{lem}\label{r:interval}
For sufficiently small fixed $\zeta$ there exist
$\beta>0,C<\infty$ such that either quantity in
\eqref{r:ratios} falls in a prescribed interval of length
$u\in[2^{-\beta i},1]$ with probability at most $C u$
under the independent middle blocks. The estimate is
uniform in the interval and in the two fixed ends
satisfying the condition number bound above.
\end{lem}
\begin{proof}
For the transposed normalized positive return walk
on $\SL_2(\R)$ write $\sigma(G,e)=\log\|G e\|$ for
a unit input. We use the spectral estimate of
\cite[\S8.4]{A}, proved there using Li's Fourier
theorem \cite[Theorem~1.7]{Li}. With an arbitrary
additive real mark $L$ on a return block it gives
\begin{align*}
 \left|\E e^{\mathrm i p(\sigma(G_N,e)+L^{(N)})}
                          \psi(G_N[e])\right|
 &\le C e^{-c_0 N}
       \big(\|\psi\|_\infty+|p|^{-\alpha}[\psi]_\alpha\big)
\end{align*}
for $|p|\ge C$ and $N\ge C\log |p|$. Here $G_N$ is
the product acting on the input, $L^{(N)}$ the sum of
the marks, and $[\cdot]_\alpha$ the H\"older seminorm
on projective space. The return law has the required
density and exponential moment by \cite[\S5.1]{A}.
Each expression in \eqref{r:ratios} has a nonzero fixed
coefficient on this log norm. The log determinant terms,
including the one from removing normalization, contribute
additive marks. The right product contributes a phase
depending on the final projective row. At frequency
$\omega$ its Lipschitz norm is at most
$C(1+|\omega|)2^{C'\zeta i}$, by the condition number
bound. Thus for $\zeta$ small, then $\beta$ small,
the characteristic function of the expression has
modulus at most $C2^{-c_1 i}$ for
$C'\le|\omega|\le 2^{2\beta i}$ with $c_1>2\beta$.
Dominate the interval by a translated rescaling of a
fixed nonnegative smooth compactly supported function.
Its Fourier transform is bounded by
$C u(1+u|\omega|)^{-4}$. Integrating below, in and above
the frequency range just given proves the lemma.
\end{proof}

\paragraph{Conventions for errors.}
We will choose a frequency interval length on the
logarithmic scale proportional to an integer $m$, where
\begin{equation}\label{r:bandsize}
                   i^{1/7}\le m\le \eps i .
\end{equation}
All fixed constants in exponents multiplying $m$ depend
only on the walk and fixed choices of scale ratios.
Take $\eps$ small enough that every application of
Lemma~\ref{r:interval} is within its range and the errors
from freezing are negligible even after division by
$2^{-C m}$ for those constants. In particular any
of the comparisons below at width $2^{-C m}$ can use
a factor $2$ of slack. Polynomial factors in $i$ are
harmless. For fixed $\eps$, other losses in estimates
of mass will be bounded by $2^{\eta m}$ with an
arbitrarily small prescribed $\eta>0$. We write
$\lesssim_{\!*}$ when allowing this loss, with a constant
depending on the fixed parameters. In a finite sequence
of estimates choose the loss at each step sufficiently
small. These errors are obtained from \eqref{r:rates},
from constant factors and from \eqref{r:box} at depths
at most $C_\eps m$, choosing its $\delta$ last.
Whenever applying a probability bound, first impose
the corresponding explicit tolerances. Almost sure
limits such as \eqref{r:rates} ensure that they eventually
hold on the true paths. No rate of convergence in the
dimension inputs is needed.

For example, suppose $|p|,|q|\le C$ are fixed after
fixing both ends and $L$ is either expression
\eqref{r:ratios} plus a fixed offset. On $|L|\le \eta m$,
the comparison
\begin{equation}\label{r:cross}
                  |p\pm 2^L q|\le 2^{\eta m}\delta_0
\end{equation}
has probability at most
$C 2^{C'\eta m}\min(1,\delta_0/R)$, where
$R=\max(|p|,|q|)>0$ and $\delta_0=2^{-C_0 m}$ for
a fixed $C_0>0$. Indeed if $R$ is much larger than
$2^{2\eta m}\delta_0$, the absolute derivative on a
possible hit is at least a constant times $2^{-\eta m}R$.
Apply Lemma~\ref{r:interval} with the upper bound for
the interval length. The other range follows trivially.
A bounded number of signs and intervals is allowed.
The same estimate holds on multiplying either input by
a fixed factor bounded above and away from zero.

\division{contact}{Cancellation and the contact plane}{Cancellation and the contact plane}
A scalar reading can involve two movements with comparable
sizes. For a two-component reading one must also test tangency to
a plane field. The last section uses the same calculation in the
metric of the Heisenberg group.

\section{Cancellation of two contributions}\label{r:projection}
We isolate the estimate that will be used for both
scalar maps and contact fibres. Return to the tail
at time $i$, in the current row frame, and put
$R_0=y-zx$. Use one of these chains of coordinates:
\[
\begin{array}{c|ccc|ccc}
 &\text{first}&\text{second}&\text{third}
         &\multicolumn{3}{c}{\text{conditional dimensions}}\\
\hline
1 & z & - & x   & f &0 &[r/c]_1\\
2 & z & - & R_0 & f &0 &[r/d]_1\\
3 & z & R_0& x  & f &[r/d]_1 &[(r-d)/c]_1
\end{array}
\]
Call the second coordinate $v$ if present, the last
one $u$, and the last two dimensions $g,e$ respectively.
Take a length $m$ as in \eqref{r:bandsize}. Use
$\delta_0=2^{-p m}$ and $\delta_1=2^{-q m}$ for fixed
positive $p,q$. Set $\rho=2^{-l}$ with
$0\le l\le C_\eps m$ an integer. It can be chosen from
the prefix, by considering all such $l$. For a second
tail write $\Delta$ for its value minus the first value.
Consider the comparisons
\begin{align}
 |\Delta z|&\le K\rho,\qquad
 |\Delta v|\le K\delta_1, \notag\\
 |\Delta z/\rho \ \pm\ 2^{L}\alpha\,\Delta u|
                      &\le K\delta_0,\qquad |L|\le\eta m ,
                                                       \label{r:localcomp}
\end{align}
omitting $v$ when absent. Here $1\le K\le C2^{\eta m}$,
$|\alpha|$ is bounded above and away from zero and fixed
by the two ends, and $L$ is one of \eqref{r:ratios} up
to translation by a fixed number given the ends and
the indices. Errors of size $O(2^{-\gamma i})$ in
$\alpha$ are immaterial. All coordinates are in fixed
bounded charts.

\begin{lem}\label{r:project}
Draw two tails independently given their common tail
marks. For the second require the estimates
\eqref{r:box} for the indicated chain at the sampled
point. For any prescribed sufficiently small exponent
loss, the probability of \eqref{r:localcomp} on the
good prefixes of Section~\ref{r:scales}, with these
restrictions, is bounded by
\begin{equation}\label{r:localbound}
       \lesssim_{\!*}\ \rho^f\delta_1^g
                                      \delta_0^{\min(1,f+e)} .
\end{equation}
The left side in this notation is the probability of
the event. The bound holds for each fixed $l$. The
prefix and its marks are averaged together. In fact
the first tail may be fixed after fixing the two ends
and the tail marks.
\end{lem}
\begin{proof}
Use the splitting of Section~\ref{r:scales} and freeze
the final frame by the right end. In the frozen frame
the slope difference has relative error $O(2^{-\gamma i})$,
and the other differences have absolute errors of this
order, allowing signs. Thus the same conditions hold
with slightly increased constants and a finite choice
of signs. The last condition still uses the actual
random value of $L$. A simultaneous reversal sends
$R_0$ to $-R_0$.

For clarity we specify a restriction independent of the
middle blocks on which to perform the integration.
For the frozen differences require the mass bound of
\eqref{r:box} at the second centre in the frozen coordinates
for the following rectangles, with constants enlarged.
At dyadic $R$ between $\delta_0$ and a fixed bound take
widths
\[
              C K \rho R,\quad C K\delta_1,\quad C K R
\]
in the three coordinates. Use the upper bound for $K$
rather than a random value. Work in slightly enlarged
bounded charts. These tests hold whenever the original
bounds hold and the frame approximation succeeds.
Indeed the first width needs only relative precision
and the other two widths exceed the absolute frame error.
For radii above a fixed constant omit the corresponding
constraint. Take the tests on the unnormalized restriction of the
law given the tail marks to a slightly enlarged fixed
bounded chart in the frozen coordinates. This includes
bounds on all position components, even the unused
one in the first row. Thus the rotation error on the
entire region being tested is uniform. The
two tails have this law independently of the middle
blocks, since the current frame only chooses coordinates.
This justifies dropping all further dependence of the
second restriction on the middle, even if the original
good set depended on the actual reference.

Separate into shells by the maximum of
$|\Delta z|/\rho$ and $|\Delta u|$ in the frozen frame.
Combine values of this maximum above one into one
outer shell, with mass estimated using the enlarged
widths for $R=1$. On that shell divide the two
arguments in \eqref{r:cross} by their maximum, retaining
the same upper tolerance. The maximum is fixed by the
two tails and the frozen frame. Thus that shell also
uses the probability estimate for $R=1$. For a shell
of size $R\le 1$, or the innermost ball at
$\delta_0$, the possible second mass is at most
\[
              \lesssim_{\!*}\ \rho^f \delta_1^g R^{f+e}.
\]
To apply the frozen tests, recenter at any eligible
second point in the box. At each fixed pair the middle
probability on the shell is at most
$\lesssim_{\!*}\min(1,\delta_0/R)$ by \eqref{r:cross}.
Use one on the innermost ball. Sum the geometric bounds,
allowing a factor $O(m+1)$ when $f+e=1$, and the
polynomial number of possible return lengths.
This proves \eqref{r:localbound}.
\end{proof}

\paragraph{Use for a conditional probability.}
Suppose that sharing a label at time $i$ with the true
tail, under the stated restrictions, forces
\eqref{r:localcomp}. Then on almost every path at all
sufficiently large eligible times the mass of that
label given $\mathcal D_i$ is bounded by the right
side of \eqref{r:localbound}, with arbitrarily small
additional exponent loss, when the true tail passes
the restrictions. Indeed at fixed prefix and all
marks the retained conditional mass of the sampled
label is exactly the probability of this match for
a second tail under the same marks. Its expectation
on the retained first samples is bounded by the lemma.
Use Markov with $2^{\eta m}$, then \eqref{r:delete}.
The errors are summable even with polynomially
many labels under consideration in the sense of
polynomially many choices of the labelling experiment,
since $m\ge i^{1/7}$. This argument does not condition
the radial estimate on an observed initial sequence
of marks.

\section{One scalar measurement}\label{r:scalar}
We now prove the two remaining rank one assertions.
Fix a scalar coordinate $h$ on a compact patch where
its angular differential is nonzero. If $A$ is
visible assume its derivative is bounded away from
zero as well, and set $v_*=c$. If $A$ is invisible,
write $h$ as a function of the slope and the intercept
of the affine line. Its intercept derivative is bounded
away from zero on the patch and we set $v_*=d$.
In each case assume $h$ really depends on the position.

\subsection{The local gain}
First take $w\le v_*$. Set $m=\lf{\eps i}$ with
$\eps$ small, $n_i=\lf{v_* i}$,
$l=\lf{(v_*-w)i}$, $\rho=2^{-l}$, and
$\delta_0=2^{-m}$. Let $Q_n$ be the depth-$n$ grid
reading. Call the slope grid of the tail at mesh
$\rho$ the additional label $J_i$. On the compact
truncations the variation of $h$ at fixed $J_i$ and
prefix is at most $2^{-n_i+o(i)}$. This follows from
\eqref{r:transport}, using the intercept there for
$v_*=d$. Thus the number of $Q_{n_i}$ cells per $J_i$
is $2^{o(i)}$. On a stationary set of tails of
arbitrarily high probability one needs at most
$\lesssim_{\!*}\rho^{-f}$ possible $J_i$, by the
lower ball estimates in Section~\ref{r:probability}.
These counts are conditional on the prefix and marks.

On sharing $J_i$ and $Q_{n_i+m}$ the two tails satisfy
the last comparison in \eqref{r:localcomp}, using row
1 or 2 respectively of its table. In detail, the
difference in $h$ equals
\begin{equation}\label{r:scalarlinear}
             h_Z a_i\,\Delta z+
                 h_P \tau_i\,\Delta u+o(2^{-n_i-2m}),
\end{equation}
where $(\tau_i,u)=(s_i,x)$ or $(t_i,R_0)$.
For the first case use coordinates at the prefix centre
$(B_i,\lambda_i)$, with $h_Z$ the slope derivative
and $h_P$ the point derivative on $(1,\lambda_i)$.
The $t_i$ term is negligible since $d>c$.
For the second, in coordinates $(Z,I)$ of slope
and intercept use $h_P=\partial_I h$ and
$h_Z=\partial_Z h-B_{i,1}\partial_I h$ at the
corresponding centre. The latter derivative is the
change of slope holding the point fixed. In both cases
the coefficient errors are exponentially small in
$i$, since the true and candidate arguments are
exponentially close to the centre. Taylor's formula
for differences, with \eqref{r:transport}, therefore
gives the stated error for sufficiently small $\eps$.
The coefficient ratio can be frozen at the left end
by Section~\ref{r:scales}. Divide by $h_Z a_i\rho$.
The log of the absolute multiplier $\tau_i/(a_i\rho)$
is one of \eqref{r:ratios} plus $l$, and is $o(i)$.
Thus Lemma~\ref{r:project} applies.

Write $E=\min(1,f+[r/v_*]_1)$. The mass estimate and
the preceding count give, at all sufficiently large
times with the fixed restrictions satisfied,
\begin{align}
 p_i(J_i,Q_{n_i+m}) &\lesssim_{\!*} \rho^f 2^{-m E},
   &p_i(J_i,Q_{n_i})&\gtrsim_{\!*}\rho^f .             \label{r:scalarpair}
\end{align}
Here $\gtrsim_{\!*}$ is the reverse comparison. Divide
and use \eqref{r:cond}. For any $a\le i$ the result is
\begin{equation}\label{r:gain}
     -\log p_a(Q_{n_i+m}\mid Q_{n_i})\ge m(E-\eta)
\end{equation}
for arbitrarily small fixed $\eta>0$ after making the
previous losses small. This includes $a=0$. One can
also include in the conditioning on the left any other
coarse reading if its number of possibilities alongside
$Q_{n_i}$ for a fixed prefix and $J_i$ on the retained
set is $2^{o(i)}$. Include it in the count and in the
two labels in \eqref{r:scalarpair}, and use \eqref{r:cond}
again. The same is true with a cost $2^{o(i)}$ in the
count for endpoint rounding.

For $w>v_*$ necessarily $v_*=c$. No additional label
is needed. Two matching fine readings require
$|\Delta x|\le 2^{-m+o(i)}$ by the same difference
estimate, since the angular term is exponentially
smaller than the first column term. Use the dimension
$[j/c]_1$ of $x$ given the reference and marks in
\eqref{r:box}, recentering at a retained tail.
Thus \eqref{r:gain} holds with $E=[j/c]_1$ by
\eqref{r:delete}, the count and \eqref{r:cond}.
The assertion about additional readings is unchanged
with $J_i$ omitted.

\subsection{Passage to dimension}
For each fixed choice of errors and compact output
patch, the estimates hold eventually at every time
whose tail and reference lie in a fixed stationary
set of probability arbitrarily close to one, on
almost every path in this patch. Indeed the tail
conditions are those of Section~\ref{r:probability}
with fixed constants, including bounds on the chart
and the position. The prefix and comparison errors
are summable or eventually controlled on the true
path. These good times have positive limiting
frequency by ergodicity, so successive good indices
have ratio tending to one.

We record how to add \eqref{r:gain}. In a large interval
of depths start at the first available $n_i$ and
use its band $[n_i,n_i+m]$, then the first available
$n_k$ at or after its end, and continue while the
band fits. For any fixed $0<u<v$, inside $[u N,v N]$
the gaps total $o(N)$ for fixed $\eps$. Indeed there
are boundedly many bands and the largest gap to the
next good time is $o(N)$ there. The unused end length
is $O(\eps N)+o(N)$. Nesting makes each omitted
surprise increment nonnegative. This proves for
$a=0$ a lower dimension of $E$ by taking $u$ small
and $v=1$, then sending the losses to zero. We can
also sum conditional increments for a common $a$
no larger than the first time used. Extra coarse
readings given throughout must satisfy the count
at each band used. The statements are simultaneous
for the polynomially many choices of integer endpoints
and conditioning times required below.

For $w\le c$ with $v_*=c$, the upper bound is
$\min(1,D)=E$. For $v_*=d$ use the affine line
and $\min(1,D_L)$. For $w>c$ with $v_*=c$ again
$\min(1,D)=[j/c]_1$. These are Lipschitz bounds on
small charts. This completes the scalar assertion.

\section{Independent images of the two directions}\label{r:transverse}
Suppose $h$ has rank two and $dh(A),dh(Z)$ are
independent. Choose two output coordinates preserving
these ranks on a neighbourhood of the patch.

\subsection{What can be predicted}
There is always a lower bound of $D_{AZ}$. We explain
the information argument from \cite[\S\S12.2--12.5]{A}
and \cite[\S16.2]{A} in this setting. For depth $n$, time
$i$ and a fixed small $\delta>0$ use the record
consisting of the following tail coordinates:
\[
   x\quad\text{if }ci<(1-\delta)n,\qquad
   z\quad\text{if }wi<(1-\delta)n .
\]
Given a prefix and a proposed output cell, search for a
bounded tail mapping to the chart within $O(2^{-n})$
of the cell. Use a countable dense search with open
bounds and a default on failure. On a retained true
tail this recovers the indicated record with error
tending to zero for $\delta n<i<C n$. In fact fix the
rapid column of the candidate at the true value. The
error this makes is $O(|t_i|)$. By independence of the
two differential images there is a uniform lower
Lipschitz bound in the variables $(s_i x,a_i z)$ at
fixed rapid column, since all output arguments tend
uniformly to the same point on bounded tail sets.
Hence
\[
            |s_i\Delta x|+|a_i\Delta z|
                                     \le C'(2^{-n}+|t_i|).
\]
Both active errors tend to zero after division by
their respective factors. This uses $d>\max(c,w)$
and works without a gap between $c$ and $w$.

For reference, the summation argument for such
predictions is as follows. Take each record type
separately. At the current reference and remaining
marks, let $I$ be its one-step mutual information,
averaged over these data. Choose a bounded log likelihood,
uniformly Lipschitz in the record, with mean at the
true record and next letter at least $I-\delta$, and
with mean likelihood one under the next-letter law
given its mark for each fixed record and base. Such
tests follow by the variational formula for relative
entropy, approximating by bounded Lipschitz functions
in the record and normalizing the exponential as in
\cite[\S12.3]{A}. Indeed approximate a bounded test under
both the joint law and the conditionally independent
law by finite sums of products with Lipschitz dependence
on the Euclidean record, using rectangles and regularity.
Normalization costs at most the logarithm of the total
exponential integral by Jensen. Use the likelihood one
on empty records.

For a specified grid cell multiply these likelihoods at
the guessed records. Given the reference and all marks,
the product has mean one, by successive conditioning.
Multiply the product at the true cell by its probability
under the same data. Its expectation is at most one by
summing over the cells, so the true surprise is bounded
below by the sum of log likelihoods up to $o(n)$ almost
surely. For each fixed test the contribution lost on
large tails can be made arbitrarily small compared to
$n$ by ergodicity and boundedness. On the others the
errors are $o(n)$ in sum. The ergodic theorem applies
on each of the finitely many intervals of constant
record type, using the true record. Frame signs can
always be chosen by a fixed measurable rule on the
reference. Thus the one-step informations for
$x,z,(x,z)$ are respectively $\min(j,c),b,\min(j,c+b)$.
Letting the losses tend to zero gives the lower bound
\[
 \int_0^\infty
      \min\{j,c\ind_{\{c u<1\}}+b\ind_{\{w u<1\}}\}\,du=D_{AZ}.
\]
If $j\le c+b$ then $D=D_{AZ}$, so this suffices.
If the point differential has rank one, even for
$j>c+b$ an upper bound is $1+f=D_{AZ}$. Indeed the
map factors locally through the slope and one smooth
point reading with the slope as a parameter, by the
constant rank theorem applied to $(h,z)$. Use the
slope covering estimate and one unrestricted coordinate.
This proves all but the case
\begin{equation}\label{r:remaining}
             j>c+b,\qquad \operatorname{rank}dh|_{\Pt}=2 .
\end{equation}

\subsection{When the rapid coordinate is also visible}
Under \eqref{r:remaining} put
\[
       g=(r-c)/d,\qquad D=1+f+g,\qquad
       D'=\min(2,1+f+g).
\]
The chain $z,x,y$ has dimensions $f,1,g$ in
\eqref{r:box}. Given the slope the position has exact
dimension $1+g$. Use depth $n_i=\lf{di}$ and
$m=\lf{\eps i}$ as in Section~\ref{r:scalar}, and set
\[
         \delta_0=2^{-m},\qquad
         \rho_x=2^{-\lf{wi}},\qquad
         \rho_z=2^{-\lf{ci}} .
\]
Use $J_i$ giving the cells of $x,z$ of widths
$\rho_x,\rho_z$ in the true frame. On our restrictions
there are at most $\lesssim_{\!*}\rho_x^{-1}\rho_z^{-f}$
choices and at most $2^{o(i)}$ coarse output cells for
each choice. We will prove on retained samples
\begin{equation}\label{r:rapid}
          p_i(J_i,Q_{n_i+m})\lesssim_{\!*}
                                  \rho_x\rho_z^f\delta_0^{D'}.
\end{equation}
As in \eqref{r:scalarpair}, the count supplies the
denominator at depth $n_i$. Division, \eqref{r:cond}
and addition of bands prove the lower bound $D'$.
The opposite bound follows from the dimension of the
pair and the rank.

Compare two tails giving the same fine and additional
labels. Use as a basis in the target the two independent
images of $(1,\lambda_i)$ and the slope vector under
the differential at $(B_i,\lambda_i)$. Decompose the
image of the second point coordinate in this basis as
$(\alpha,\beta)$. Crucially $|\beta|$ is bounded below
because the point differential has rank two. Taylor
expansion on differences, freezing these coefficients
as in \eqref{r:scalarlinear}, gives
\begin{equation}\label{r:twocomp}
 \left|\Delta x/\rho_x+\alpha\frac{t_i}{s_i\rho_x}\Delta y\right|,
 \qquad
 \left|\Delta z/\rho_z+\beta\frac{s_i}{\rho_z}\Delta y\right|
                       \ \le 2^{o(i)}\delta_0 .
\end{equation}
Indeed each displacement before applying $h$ is
$O(2^{-di+o(i)})$ and the centre error is exponentially
small. Both ratios have log modulus $o(i)$. We will
randomize only the second ratio, retaining the actual
first ratio when testing the narrow $x$ interval.

\subsection{Counting intervals in the rapid coordinate}
We prove \eqref{r:rapid}. As in Lemma~\ref{r:project} fix the
two ends, the tail marks, and the first tail. Use the
frozen final frame, allowing both signs. Write $z'$ for
the second slope in this frame. Group comparisons into
dyadic shells of size $R$ according to
\[
                 \max(|\Delta z|/\rho_z,|\Delta y|)
\]
in the frozen frame, including the inner ball of radius
$\delta_0$. The possible slope mass on a shell is
$\lesssim_{\!*}(\rho_z R)^f$ by the slope estimate,
using retained slopes. Fix this second slope, hence
the second geometric direction. Denote the law of the
second position given it and the tail marks by $\nu$.

Partition the possible frozen $y'$ coordinates into
intervals of length $\delta_0$. We claim there are at most
\begin{equation}\label{r:segmentcount}
             \lesssim_{\!*} (R/\delta_0)^g
\end{equation}
candidate intervals, with a choice independent of the
middle blocks. To see this, $x'$ has to be within
$C\delta_0$ of the first frozen $x$, since the true
difference is at most $\rho_x\ll\delta_0$ and the
orientation error is much less than $\delta_0$.
For the $\delta_0$-by-$\delta_0$ boxes here use the
lower ball bound for $\nu$ at second points, of order
$\gtrsim_{\!*}\delta_0^{1+g}$. Thus only intervals whose
fixed enlargements, with the indicated $x$ range
enlarged, carry this much mass need be included. The
total enlarged strip of width $C'\delta_0$ and height
$C'R$ must have $\nu$ mass
$\lesssim_{\!*}\delta_0 R^g$, by \eqref{r:box} for $x,y$
given the slope, recentering at a retained candidate.
Indeed a rotation of the strip by the frame error
increases the width by $o(\delta_0)$, and the estimate
was for full mass. If this latter test in the frozen
frame fails we can use an empty list. Otherwise bounded
overlap proves \eqref{r:segmentcount}. All tests can thus
be on fixed boxes under the full law $\nu$.

For each candidate interval the probability of satisfying
the \emph{second} comparison of \eqref{r:twocomp} somewhere
in it on this shell is $\lesssim_{\!*}\delta_0/R$.
Use its centre in place of $y'$ and the frozen slope
difference. The error in the slope difference is relative,
and the displacement of the interval centre costs at
most $2^{o(i)}\delta_0$. Use \eqref{r:cross} for $\log s_i$
and the bound on $\beta$. For bounded $R/\delta_0$ just
use one.

Now fix such a middle outcome. In the \emph{actual}
frame $y'$ is in an interval of length $O(\delta_0)$.
The first comparison of \eqref{r:twocomp} then puts $x'$
in an interval of length at most $2^{o(i)}\rho_x\delta_0$.
The centre may depend on the entire prefix. Use \eqref{r:box}
in this frame, at any retained candidate in this rectangle.
The mass is at most
$\lesssim_{\!*}\rho_x\delta_0^{1+g}$. This argument needs no
independence of the two multipliers in \eqref{r:twocomp},
and no approximation of $x'$ to precision $\rho_x\delta_0$
from the right end alone.

Multiplying the bounds for slope mass, candidate count,
middle probability and conditional position mass gives
\[
 \lesssim_{\!*}\
     (\rho_z R)^f (R/\delta_0)^g
        \frac{\delta_0}{R}\,\rho_x\delta_0^{1+g}
     =\rho_x\rho_z^f\delta_0^2 R^{f+g-1}.
\]
Summing in $R$ proves the required estimate in mean for
the retained match. Apply Markov and \eqref{r:delete}
as at the end of Section~\ref{r:projection}. This proves
\eqref{r:rapid} and completes the case \eqref{r:remaining}.

\section{Fibres tangent to the contact planes}\label{r:contact}
It remains to treat rank two when $A$ and $Z$ are
visible but $dh(A)=dh(Z)$. This is the case where
estimating the two outputs independently would be
particularly misleading.

\subsection{Two ways to cut a fibre}
Use $(P_1,P_2,Z)$ for the coordinates at the output
of \eqref{r:triangular}, before applying the observation.
The fibres of $h$ in a patch are smooth curves with
\begin{equation}\label{r:contacteq}
              \frac{dP_2}{dP_1}=Z,\qquad
              \frac{dZ}{dP_1}=\kappa(P_1,P_2,Z),
                  \qquad 0<c_0\le|\kappa|\le C_0 .
\end{equation}
Indeed the kernel is a line in $A+Z$ distinct from
either summand. Both $P_1$ and $Z$ can be used to
parametrize the curves. Work in charts small enough
that these statements hold on a neighbourhood with
bounded derivatives. The points where a fibre meets
a nearby section $P_1=\text{constant}$ or
$Z=\text{constant}$ are smooth functions of the two
output coordinates of $h$ and the section constant.
In particular using a depth-$n$ cell for $h$ instead
of its exact value costs $O(2^{-n})$ in these functions.

Write $(B,s,t,\lambda,a)$ for the prefix data at $i$.
Cut the fibre through the observed pair at $P_1=B_1$
and denote the other coordinates at the cut by
$(\widehat Z,\widehat Y)$. By \eqref{r:contacteq} on
bounded tails,
\begin{align}
  \widehat Z&=\lambda+a z+\alpha_i s x
                           +O(s^2+s|a|),\notag\\
  \widehat Y&=B_2+t(y-zx)+O(s^2),                         \label{r:sectionx}
\end{align}
where $\alpha_i=-\kappa(B_1,B_2,\lambda)$.
Indeed the change in the parameter is $-sx$ and
the first-order change in height is $-Zsx$. In the
first line one may use the value of $\kappa$ at
the prefix centre with the displayed error.

Alternatively cut at $Z=\lambda$ and denote the two
position coordinates there by $P^*$. Then
\begin{align}
 P^*_1-B_1&=s x+O(|a|),\notag\\
 P^*_2-B_2-\lambda(P^*_1-B_1)&=t y+O(|a|^2).
                                                         \label{r:sectionz}
\end{align}
The horizontal change is $O(|a|)$ and the derivative
of the second expression along the curve is $Z-\lambda$
in parameter $P_1$. The squared errors in the height
in \eqref{r:sectionx} and \eqref{r:sectionz} are essential
because $|t|=s|a|$.

\subsection{Information up to the rapid scale}
Fix a small $\gamma_0>0$ and for a target output depth
$n$ put
\[
                N=\lf{(1-\gamma_0)n/d},\qquad Q=Q_n .
\]
We will show on almost every retained path that
\begin{align}
 \liminf_{n\to\infty}\frac1N
       \log\frac{p_N(Q)}{p_0(Q)}&\ge q_*,
      & q_*&=\begin{cases}
          \min(j,d+\theta),&w<c,\\
          \min(j,c+d),&w\ge c .
      \end{cases}                                      \label{r:early}
\end{align}
Here and below the final statements on a chart concern
almost every path with output in the specified compact
patch. The proof uses a subdivision of the prefix
determined by the two lengths.

Fix a small constant $\sigma>0$. Use intervals
$[i,k]$ of length $m=k-i$ with both endpoints in
$[\sigma N,N]$, for which
\begin{equation}\label{r:choosem}
       |H_i|\ge N^{1/4},\qquad
                    \tau |H_i|\le m\le2\tau |H_i| .
\end{equation}
Take $\tau>0$ sufficiently small. Then \eqref{r:bandsize}
holds by \eqref{r:rates} and $i\ge\sigma N$. In
particular we require $1/(2\tau)>10(1+c+d+w)$.
For $H_i>0$ take $\rho=2^{-\lf{H_i}}$, comparable to
$s_i/|a_i|$, and for $H_i<0$ take $\rho=1$.
Use the two cuts \eqref{r:sectionx} and \eqref{r:sectionz},
respectively. For the first cut form a label $R$ by taking
the two displayed readings, measured from the specified
centre, in intervals of widths
\begin{equation}\label{r:cutwidth}
                      s_i 2^{-cm},\qquad |t_i|2^{-dm}.
\end{equation}
In \eqref{r:sectionx} take the differences from
$\lambda_i,B_{i,2}$. For \eqref{r:sectionz} use
only the first reading at the first width if $j<c$.
If $j\ge c$ take both readings, narrowing the first
width to $s_i 2^{-dm}$. Compute these labels using a fixed
representative of $Q$, with a default outside the chart
of the cut, so $R$ is determined by $Q,\mathcal D_i$.
Both widths are much larger than $2^{-n}$ because
$d k\le(1-\gamma_0)n$ and the errors in log length at
time $i$ are $o(n)$. The default is unnecessary on
our retained chart for large $i$. Apply \eqref{r:mon}
to this $R$.

\paragraph{If $H_i>0$.}
In \eqref{r:sectionx} the errors relative to $s_i,|t_i|$
are $O(s_i+|a_i|)$ and $O(s_i/|a_i|)$ respectively.
They are negligible at the two resolutions by
\eqref{r:choosem}, with $\tau$ small. Sharing $R$
therefore implies
\begin{align*}
   |\Delta z|&\le C\rho,&
   |\Delta(y-zx)|&\le C2^{-dm},&
   |\Delta z/\rho+\alpha_i(s_i/(a_i\rho))\Delta x|
                                                   &\le C 2^{-cm}.
\end{align*}
The first inequality uses boundedness of $x$. Use
the third row of the table in Section~\ref{r:projection},
with $g=[r/d]_1$, $e=[(r-d)/c]_1$, and freeze $\alpha_i$
at the left end. The first log ratio in \eqref{r:ratios}
with the integer offset $\lf{H_i}$ is bounded.
This gives, on retained samples at time $i$,
\begin{equation}\label{r:earlyone}
            p_i(R)\lesssim_{\!*}\rho^f\,
                        2^{-m(dg+c\min(1,e+f))}.
\end{equation}
The allowed integer offsets are at most $m/\tau$.

We give a lower bound for $p_k(R)$ by counting. At time
$k$, $H_k=H_i+(c-w)m+o(m)>0$. Put
$\rho'=2^{-\lf{H_k}}$. Use bounded inputs at $k$ and
a grid of mesh $\rho'$ on their slopes. The number of
such slope cells needed on the lower ball restrictions is
$\lesssim_{\!*}(\rho')^{-f}$. We claim that, at fixed
prefix through $k$, each such slope cell gives at
most $2^{o(m)}$ choices of $R$.

Indeed the horizontal and slope differences of two
output pairs from this cell are $O(s_k)$ and
$O(|a_k|\rho')=O(s_k)$. Their difference in height
after subtracting the first slope times the horizontal
difference is $O(|t_k|)$ by \eqref{r:transport} at $k$.
Hence in \eqref{r:sectionx} at $i$, the first cut
coordinate changes by $O(s_k)$, and the second by
\[
                    O\big(|t_k|+s_i s_k+s_i^2\big)
                                                    =O(|t_k|).
\]
Here one uses the actual slope in subtracting the
horizontal offset from $B_{i,1}$. Varying this slope
costs $O(s_i s_k)$ since the tail at $i$ is also
bounded. Both extra terms are absorbed by
\eqref{r:choosem} and \eqref{r:rates}, since
$s_i^2/|t_i|=2^{-H_i}$. In counting it is legitimate
to retain the bounds at both endpoints. The replacement
by a representative of $Q$ contributes $O(2^{-n})$.
The claim follows from \eqref{r:cutwidth} and
\eqref{r:rates}. The count gives
\begin{equation}\label{r:earlytwo}
              p_k(R)\gtrsim_{\!*}(\rho')^f
                         \gtrsim_{\!*}\rho^f\,2^{-m(c-w)f}.
\end{equation}
Combining the two bounds and \eqref{r:mon} gives an
increase of log probability per step at least
\[
        dg+c\min(1,e+f)-(c-w)f-\eta
                          =\min(j,d+\theta)-\eta .
\]
For $r\le d$ use $e=0$, $dg=r$. Otherwise $g=1$
and $ce=r-d$. This case $H_i>0$ occurs at large
times only when $w\le c$, and for equality $\theta=c$.

\paragraph{If $H_i<0$.}
In \eqref{r:sectionz} both errors relative to $s_i$
and $|t_i|$ are $O(|a_i|/s_i)$ and are negligible at
the two resolutions. If $j<c$, sharing the first reading alone
requires $|\Delta x|\le C2^{-cm}$. Use the dimension
$j/c$ given the reference and \eqref{r:delete} to get
$p_i(R)\lesssim_{\!*}2^{-jm}$. At time $k$ there
are only $2^{o(m)}$ possibilities, since the variation
is $O(s_k+|a_i|)$, with $|a_i|\ll s_k$ by
\eqref{r:choosem}.

If $j\ge c$ we have narrowed the first width. Thus
sharing $R$ requires
\[
            |\Delta x|+|\Delta y|\le C2^{-dm}.
\]
The ordinary ball bound for the point gives
$p_i(R)\lesssim_{\!*}2^{-dm D_X}$. At time $k$ the
first coordinate costs at most $2^{(d-c)m+o(m)}$
possibilities. For a fixed such cell the sheared
height costs only $2^{o(m)}$ more. In fact the true
first coordinates now differ by $O(s_i2^{-dm})$
since $|a_i|\ll s_i 2^{-dm}$ by \eqref{r:choosem}.
The second coordinates after subtracting $\lambda_i$
times the first differ by
\[
        O\big(|t_k|+|\lambda_k-\lambda_i|s_i 2^{-dm}\big)
                    =O\big(|t_k|+|t_i|2^{-dm}\big).
\]
Use \eqref{r:triangular} at $k$ and
$|\lambda_k-\lambda_i|=O(|a_i|)$ on bounded tails at
both endpoints, by comparison to the actual slope.
The section error $O(|a_i|^2)$ is also negligible.
This explains the narrower first width. With the
coarser one the change of shear could have cost
another exponential factor. We obtain
$p_k(R)\gtrsim_{\!*} 2^{-(d-c)m}$ and a log increase
per step of at least
\[
               dD_X-(d-c)-\eta=\min(j,c+d)-\eta .
\]
The same lower bound holds for $j<c$ by the first
reading argument. This case $H_i<0$ occurs eventually
only if $w\ge c$. Thus for both signs, including ties
in the rates, the claimed increase follows on intervals
with retained endpoints.

\subsection{Putting the intervals together}
For completeness, \eqref{r:mon}, \eqref{r:delete} and the
cell counts used above can be applied simultaneously
for every $n,i,k$ as in \eqref{r:choosem}. For fixed
$\sigma,\gamma_0$ only polynomially many choices occur
up to each $n$. Markov errors for \eqref{r:earlyone}
are summable by $m\ge\tau N^{1/4}$. The fixed constants
in the tail estimates can be taken large enough that
the upper density of times failing them is at most
an arbitrarily small $\delta_0'>0$, by ergodicity.
The losses in the exponents can be chosen arbitrarily
small with $\sigma,\tau$ fixed. In particular the
depths $|H_i|,|H_k|$ are $O_\tau(m)$ for the estimates
of slope mass. This is the reason for the lower
bound on $m$ in \eqref{r:choosem}.

Walk forward from $\cf{\sigma N}$, omitting starts
that fail the fixed restrictions or the condition on
$|H_i|$. From a possible start choose any allowed
endpoint $k$ satisfying the tail restrictions, and
continue from $k$. If the full range of endpoints
would go past $N$, leave the rest unused. This costs
$O(\tau N)+o(N)$ since $|H_i|=O(N)$ uniformly here.
If all endpoints in range fail, skip through the end
of that range. The skipped length is then at most
three times the number of failed endpoints there for
large $N$, and these ranges are disjoint. By
Lemma~\ref{r:ties} the total unused length, including
the initial piece, is at most
\[
                 \big(\sigma+C\tau+C\delta_0'\big)N+o(N).
\]
There are $O_\tau(N^{3/4})$ used intervals. Across
each gap, including initial and final gaps, apply
\eqref{r:mon} with the constant label. Thus the loss
on gaps is $o(N)$ even after summation. Add the
increases and send all losses to zero using countably
many choices. This proves \eqref{r:early}.

\subsection{What is left after the prefix}
Choose a scalar component of $h$ visible on both
$A,Z$, working locally as before. Apply the scalar
estimate \eqref{r:gain} with $a=N$ from depths just
above $cN$ through $n$. The first index $i$ used is
at least $N$. When $w<c$ the first $\lf{cN}$ bits
of resolution in this scalar also have conditional
surprise at least $(c-w)fN-o(N)$ given $\mathcal D_N$.
Indeed at a fixed prefix the coefficient of the tail
slope is comparable in modulus to $|a_N|$, whereas
the whole horizontal contribution on bounded tails
is $O(s_N)$. By the mean value theorem, a matching
coarse scalar reading forces slope difference at
most $2^{-(c-w)N+o(N)}$ on these restrictions. Use
the slope ball bound and \eqref{r:delete}.

In this last comparison the tail at $N$ need not
satisfy our fixed restrictions. One can use the first
good index $i\ge N$ instead. It is $N+o(N)$ by the
positive limiting frequency. The estimate at depth
$\lf{ci}$ given $\mathcal D_i$ transfers to the same
label given $\mathcal D_N$ by \eqref{r:cond} with
constant $R$. Then continue with \eqref{r:gain}. Hence
with $u_+=\max(u,0)$,
\begin{equation}\label{r:late}
      -\log p_N(Q_n)\ge
         (c-w)_+ fN+(n-cN)U-o(n).
\end{equation}
Here $Q_n$ denotes the two-coordinate label, which
includes the scalar one. The notation $o(n)$ in this
lower bound means the liminf after dividing the
difference by $n$ is nonnegative, by sending the band
length parameter and other losses to zero.
Combining \eqref{r:early} and \eqref{r:late} and letting
$\gamma_0\downarrow0$ gives
\begin{equation}\label{r:value}
       \underline{\dim}_{\rm loc}\ \ge\
            \frac{q_*+(c-w)_+ f+w U}{d}=T .
\end{equation}
For $w<c$ use $\theta=c-(c-w)f$ and split at
$j=\theta,d+\theta$. For $w\ge c$ use $U=[j/c]_1$
and split at $c,c+d$.

\subsection{Upper bound}
We recall the sampled density comparison from
\cite[\S12.4]{A}. If $L_i$ is any countable observation
of the output pair at deterministic scale depending
on $i$, then
\begin{equation}\label{r:density}
        -\log p_0(L_i)\le ij-\log p_i(L_i)+o(i)
                                     \quad\text{almost surely}.
\end{equation}
Indeed given the marks the law of the pair after
revealing the prefix has a density with respect to
its law before revealing the prefix, almost surely,
by finite information. The sampled log density is
a sum of shifted one-step log densities by invertible
transport, hence $ij+o(i)$ by ergodicity. The
negative part is integrable by the usual bound on
$u\log(1/u)$ below one. The ratio of the conditional
cell probability to the unconditional one divided
by this density has expectation at most one by
cancellation at points of positive density. This
proves \eqref{r:density}.

Use depth $\lf{di}$. When $w<c$ cover the slopes of
the retained tails at mesh $2^{-(c-w)i}$, requiring
at most $2^{(c-w)fi+o(i)}$ choices with the usual
arbitrarily small exponent losses. For each choice
\eqref{r:sectionx} has first coordinate range of length
$2^{-ci+o(i)}$ and second coordinate range at most
$2^{-di+o(i)}$, since $2c>d$. These two coordinates
determine the reading with bounded Lipschitz constant
by evaluation of $h$ at the cut. Thus it takes
$2^{wi+o(i)}$ further cells. When $w\ge c$ use
\eqref{r:sectionz} with no slope restriction. The two
ranges have the same bounds since $2w\ge d$. The
sampled counting estimate and \eqref{r:density} give
the upper bound
\[
                  \min\left(2,D,\frac{j+(c-w)_+ f+w}{d}\right)=T .
\]
Indeed for $w<c$, the last expression inside the minimum
is $1+(j-\theta)/d$, and $D=f+[r/c]_1+[(r-c)/d]_1$.
For $w\ge c$ use $d=c+w$ and the expression for $D$.
The estimates on retained tails suffice since the good
times have positive frequency with successive ratios
tending to one, and the labels are nested. This proves
Theorem~\ref{r:main}.

\section{Vertical projections in the Heisenberg group}\label{r:hein}
There is a geometric application in which the distinction
between the three kinds of contact fibres is intrinsic.
In a fixed orthonormal frame use coordinates $(x,z,y)$
for the position $(x,y)$ and slope $z$ and the product
\[
          (x,z,y)(x',z',y')=(x+x',z+z',y+y'+zx').
\]
The coordinate $u=y-xz/2$ gives the usual skew form
of the product, up to sign convention. Use the
Kor\'anyi metric, which on differences is comparable
to
\[
   \max\big\{|\Delta x|,|\Delta z|,
                     |\Delta y-z\Delta x|^{1/2}\big\}.
\]
Indeed the skew central difference differs in the last
expression before taking its square root by a term of
size $|\Delta x\Delta z|/2$. Let $\dim_K$ denote exact
dimension in this metric. Vertical projections take
a point to its factor in a vertical subgroup with a
horizontal factor on the right. Equivalently the
fibres are left translates of a horizontal subgroup.

For general Borel sets the dimension of vertical
projections for almost every direction has been studied
by F\"assler and Orponen \cite{FO} and Harris
\cite{H,HP}, among others. For instance \cite{HP}
gives a packing dimension conclusion in the range
between two and three. We consider a specific family
of laws and individual directions. The following
claims concern dimension of measures. They do not
assert positive area at full dimension.

\begin{thm}\label{r:vertical}
In the hypotheses of Theorem~\ref{r:main}, on the finite
slope chart the source law has exact dimension
\begin{equation}\label{r:source}
 D_K=
 \begin{cases}
   [j/c]_1+2[(j-c)/d]_1+[(j-c-d)/w]_1,& c\le w,\\
   f+2[r/d]_1+[(r-d)/c]_1,& w<c .
 \end{cases}
\end{equation}
For projection along $(1,k)$ in the horizontal
$(x,z)$-coordinates use $k=\infty$ for $(0,1)$.
For each fixed such projection let
\[
  P_k=\begin{cases}
       D_L,& k=0,\\
       D_X,& k=\infty,\\
       T,&0<|k|<\infty .
      \end{cases}
\]
The projected law has Euclidean and Kor\'anyi exact
dimensions
\[
                     P_k,\qquad P_k+\min(1,P_k),
\]
respectively. These conclusions hold almost surely
in the marks for each fixed choice of frame and
direction. With constant marks the formulas apply
to every such choice. In particular for $0<|k|<\infty$
one has $\dim_K(\text{projected law})\ge \min(3,D_K)$.
\end{thm}

\subsection{Dimension of the source}
Calculations can be made in an independent typical
reference frame, on bounded charts inside both slope
domains. Indeed the change is a smooth contact
diffeomorphism. On compact charts it preserves
comparability of the displayed metric.
To check this directly, a horizontal displacement,
meaning $\Delta y=z\Delta x$, is sent to a displacement
with central error $O((|\Delta x|+|\Delta z|)^2)$ by
Taylor expansion and preservation of the contact
plane. Add the original central error using bounded
derivatives, and argue in both directions.

At scale $2^{-n}$ use a countable partition by boxes
of side $2^{-n}$ in $x,z$ and side $2^{-2n}$ in the
coordinate $y-z_0 x$, where $z_0$ is the left endpoint
of the slope interval. These boxes have bounded
diameter in scale units. Each ball of fixed multiple
radius meets boundedly many boxes. Indeed the two
horizontal ranges meet boundedly many intervals,
and for each slope interval the sheared height varies
by $O(2^{-2n})$. This also bounds the number of neighbours
of a box. Thus the two comparisons with ball masses
in Section~\ref{r:probability} apply without nesting.

For the lower bound use the prediction argument in
Section~\ref{r:transverse}, with the three entries
$x,z$ and the central entry kept while
\[
      ci<(1-\delta)n,\qquad wi<(1-\delta)n,\qquad
                    di<2(1-\delta)n
\]
respectively. Two samples in the same box have
differences in the tail bounded by
\[
   C2^{-n}/s_i,\qquad C2^{-n}/|a_i|,\qquad
              C2^{-2n}/|t_i|
\]
in $x,z,\Delta y-z\Delta x$ respectively, by direct
substitution in \eqref{r:triangular}. Here the last entry
denotes a relative displacement. When it is required,
at least one horizontal coordinate is still required.
With $x$ known it determines $y$ to vanishing error on
bounded charts. With $z$ known it determines $y-zx$
to vanishing error. Thus at each time one can use a
countable search with open bounds in an enlarged
box to predict the indicated record.

When $c\le w$, the three successive records as time
increases are the full pair, the point, then $x$, with
one-step informations
$j,\min(j,c+d),\min(j,c)$. Their ending times per unit
depth, after letting $\delta\downarrow0$, are
$1/w,2/d,1/c$. When $w<c$ use the full pair, the
affine line, then the direction, with informations
$j,\min(j,b+d),b$ and ending times $1/c,2/d,1/w$.
The likelihood sums give exactly \eqref{r:source}.

For the upper bound use \eqref{r:density} at
$n=\lf{v i}$ for $v=c,d/2,w$, with bounded tails and
the slope restrictions from \eqref{r:box}.
For clarity write
\[
        a=s_i,\qquad l=|a_i|,\qquad u=2^{-n}.
\]
The possible images are covered by at most
\begin{equation}\label{r:boxes}
       \lesssim_{\!*}
        \max(1,a/u)\max(1,l/u)^f\max(1,al/u^2)
\end{equation}
boxes up to a constant change of radius, where here
the loss is $2^{\eta i}$. Indeed the first two
factors count horizontal intervals using the dimension
of the slope. Within them the range in $y-z_0x$ at
the output has length $O(al+l\min(a,u))=O(al)$.
Use the expression for the output height in
\eqref{r:triangular} and $|\lambda_i-Z_i|=O(l)$,
taking $z_0$ to be an actual slope in the interval.
Changing it to the endpoint adds $O(u^2)$ to the
variation.

For $c\le w$ we may replace $f$ by one and obtain
the minimum over $v=c,d/2,w$ of
\[
       \frac{j+(v-c)_++(v-w)_++(2v-d)_+}{v}.
\]
For $w<c$ retain $f$, using $v=c,d/2$ to obtain
the smaller of
\[
            f+2+(r-d)/c,\qquad f+2r/d .
\]
These bounds give \eqref{r:source}. To justify passing
to all scales, use the count estimate at the retained
times as in Section~\ref{r:contact} and monotonicity of
ball mass. This completes the source calculation.

\subsection{Dimension of the vertical projections}
In the fixed frame put $u=y-xz/2$. For $k$ finite the
two subgroup coordinates of the projection are
\begin{equation}\label{r:verticalcoords}
     U_k=\frac{z-kx}{\sqrt{1+k^2}},\qquad
     V_k=u-\frac{(z-kx)(x+kz)}{2(1+k^2)} .
\end{equation}
This follows by factoring the horizontal vector into
its perpendicular and parallel parts and using the
group product. At $k=0$ these coordinates are
$(z,y-zx)$, and at infinity we use $(x,y)$ up to sign.
For nonzero finite $k$, the kernel is spanned by
$\partial_x+z\partial_y+k\partial_z$. Also
\[
             \partial_z V_k=-\frac{x+kz}{1+k^2},\qquad
             (\partial_x+z\partial_y)V_k
                            =\frac{k(x+kz)}{1+k^2}.
\]
The exceptional plane has zero mass. Theorem~\ref{r:main}
gives $P_k$ for the pair and $\min(1,P_k)$ for $V_k$,
including the two axis cases.

On the vertical subgroup the metric is comparable to
the maximum of the horizontal displacement and the
square root of the central displacement. The desired
cell at depth $n$ therefore gives both coordinates at
depth $n$ and then $V_k$ to depth $2n$. The first
surprise divided by $n$ tends to $P_k$ by the Euclidean
result and the grid comparisons. For the upper bound on
the total one may use either the two-coordinate cell
at depth $2n$, or the one at $n$ and a further $n$
bits in the second coordinate. The latter count costs
at most $n+o(n)$ almost surely by the conditional
count estimate. The minimum of the two bounds is
$P_k+\min(1,P_k)$ per unit depth.

For the lower bound the scalar argument must remain
valid while giving the first coordinate at depth $n$.
For $0<|k|<\infty$, use \eqref{r:gain} for $V_k$
throughout $[n,2n]$ with $v_*=c$. At all these times
the variation of $U_k$ is at most $2^{-ci+o(i)}$
given the prefix, bounded tails and the slope label
when $w\le c$. Thus the extra reading costs $2^{o(i)}$
choices in each local comparison, as required in
Section~\ref{r:scalar}. For $k=0$ use $v_*=d$.
The two readings factor through the affine line, so
the same estimate with $d$ holds when the slope label
is given. In the case $k=\infty$ the two readings
depend only on the point. Use the last argument for
\eqref{r:gain} with $v_*=c$ and without an angular
term, valid now regardless of $w$. The derivative of
the fixed height reading on $A$ is nonzero almost
surely. The extra first coordinate again has range
$2^{-ci+o(i)}$. These bounds use local smooth changes
from the reference frame to the fixed frame. For the
line use slope and intercept in the two frames.
Consequently the additional surprise is at least
$n\min(1,P_k)-o(n)$, proving the metric dimension
claim by the grid comparisons.

For nonzero finite $k$ the inequality in the theorem
can also be checked directly. If $c\le w$ and $j\le c$,
the projection contributes $2j/c$. For $c\le j\le c+d$
it contributes $2+(j-c)/d$, and above that range it
gives three. If $w<c$, for $r\le c(1-f)$ the contribution
is $2(f+r/c)$. Between $c(1-f)$ and $c(1-f)+d$ it is
$2+(r-c(1-f))/d$. Compare to $f+2r/d$ up to $r=d$
and to $f+2+(r-d)/c$ after that. At the final endpoint
both quantities are three. This proves
Theorem~\ref{r:vertical}.

\begin{ex}\label{r:oneaxis}
One exceptional direction really can occur even with
a smooth translation law. Use constant marks and let
the linear part be $2^{-10}$ times one of
\[
        \begin{pmatrix}5&2\\2&1\end{pmatrix},\qquad
        \begin{pmatrix}1&2\\2&5\end{pmatrix},
\]
with equal probabilities. Take independent standard
Gaussian translations. The two unscaled matrices
generate a Zariski dense semigroup in $\SL_2$. Indeed
the closure of the powers of each contains its
diagonal torus in an eigenbasis by the Laurent
polynomial identity. Their traceless parts and the
commutator of those parts span $\mathfrak{sl}_2$.
Thus the closure has the full Lie algebra, giving
the assertion. The top exponent $\lambda$ of the
unscaled walk lies between $\log 3$ and $\log 6$,
using the minimum column sum on the positive cone
for the lower bound, and the common Euclidean
operator norm $3+2\sqrt2<6$ for the upper bound. Hence $1<w=2\lambda
<c=10-\lambda$. The two images of the nonnegative slope
interval are disjoint and the stationary slope is
supported there. Thus $b=1$ and $0<f<1$.
The non-atomic translation gives $r=c+d$ by
\cite[\S15.1]{A}. The source has dimension $3+f$ in
the group, the projection along $(1,0)$ has dimension
$2+f$, and every other vertical projection has dimension
three. In this example all the latter laws are even
absolutely continuous on the vertical subgroup. Given
the linear sequence, the point has a Gaussian density
and the projection as a function of that point has
rank two for each of those directions, by
\eqref{r:verticalcoords} or the formula at infinity.
\end{ex}

\division{scalar}{Scalar observations}{Scalar observations in higher dimensions}
Several flag coordinates can enter the same reading at one
exponential rate. We isolate a geometric estimate for cancellation
and a probabilistic estimate for the logarithms of the lengths.
The latter will be used again in the proof for vector observations.

\section{One real reading in any dimension}\label{r:higher}
We now allow several angular variables at the same
leading speed. There is no assumption about rational
relations between the Lyapunov exponents. We first
state the formula and explain the upper bound. The
rest of this chapter proves the lower bound.

\subsection{The formula}
In the rest of this chapter $d$ denotes the ambient
dimension. Use the hypotheses and notation of
Section~\ref{r:principle} with $\R^d,\SL_d(\R)$ in
place of $\R^2,\SL_2(\R)$ for $d\ge2$. Write
$-c_1>\cdots>-c_d$ for the exponents. Now $F$ is
the full limiting flag of leading left singular
spaces $L_i$. Use also $L_0=0$ and $L_d=\R^d$.
Keep
\[
 b=I(f_1;F\mid\cM),\quad j=I(f_1;X,F\mid\cM),\quad
 r=j-b,\qquad w_k=c_{k+1}-c_k\quad (1\le k<d).
\]
The caps on the two exact rates are now
$\sum_{1\le k<l\le d}(c_l-c_k)$ and
$b+\sum_{k=1}^d c_k$, respectively \cite[\S15.1]{A}.

Let $h$ be a fixed real valued analytic function on a
connected open set of pairs $(P,F)$ of positive mass.
Define two indices from its differential, again taking
generic ranks.
\begin{itemize}
\item Let $a$ be the least $i$ such that moving $P$
in $L_i$ with $F$ fixed is visible. Set $v=c_a$.
If there is no such $i$, set $v=\infty$.
\item Let $S$ consist of the cuts $k$ at which varying
$L_k$ alone is visible, with $P$ and all other planes
fixed. Put $w=\min_{k\in S}w_k$, using $\infty$ for
the empty set.
\end{itemize}

\begin{thm}\label{r:onescalar}
For almost every sequence of marks on which the
restriction is nonzero, the image is exact dimensional.
With $1/\infty=0$ the dimension is
\begin{equation}\label{r:realformula}
       \begin{cases}
           \min(1,j/v),& v<w,\\
           \min(1,b/w+r/v),& w\le v .
       \end{cases}
\end{equation}
In particular the number of cuts at the minimum
does not enter the answer.
\end{thm}

For example, in dimension three, in a lower triangular
flag chart one may add the two simple entries and the
height of $P$ modulo $L_2$. Use the last coordinate
on the quotient, subtracting the value of the graph
of $L_2$ over the first two coordinates. Here $v=c_3$
and $w=\min(w_1,w_2)$. Even when $w_1=w_2$, retaining
just one of the two angular contributions in a
linear approximation is in general unjustified.

\subsection{What can be discarded}
Put $F_S=(L_k)_{k\in S}$. The function locally factors
through $(P,F_S)$. To see this, in full flag coordinates
given by a lower unitriangular matrix $x$, write
$E_{lk}$ for the matrix units. Changes of $L_k$ alone
are generated by $x\mapsto x(I+t E_{k+1,k})$.
These fields at the cuts outside $S$ generate by
brackets the tangent directions of the fibres over
$F_S$, since they yield all lower positions within
each of the consecutive diagonal blocks. If $v=\infty$
this gives the flag-only case. Its dimension follows
from \cite[\S16.2]{A}, as the least weight of a visible
flag position is $w$. Indeed any position across a
cut has weight at least the cost of that cut.

Suppose $v<\infty$. If $a>1$, then $a-1\in S$.
Otherwise moving the point along column $a-1$ of
$x$ and changing $L_{a-1}$ alone both annihilate $h$.
Their bracket moves the point along column $a$,
a contradiction. In particular $v<w$ requires $a=1$.
We can discard the part of $P$ along $L_{a-1}$ and
use just
\[
                          (P+L_{a-1},F_S).
\]
These factorizations are local on sufficiently small
charts by the submersion theorem. In the point-only
case the result now follows from \cite[\S16.2]{A}.
In the rest of the proof $v,w$ are both finite.

Apply the configuration formula of \cite[\S15.2]{A}
to this last pair. In a triangular chart one uses
the positions across cuts of $S$ and the point
positions with indices at least $a$. This is admissible
since $a=1$ or $a-1\in S$. Pay in increasing order
of weight, up to total $j$, with a cap of $b$ on
the flag payments, and sum the fractions of the
individual weights paid. Capping the sum at one gives
\eqref{r:realformula}. Indeed if $v<w$ the first point
position suffices. When $w\le v$ and $b<w$ the first
flag payment uses up $b$ and the next possible payment
is for the first point position. When $b\ge w$ and
$w\le v$ the sum reaches at least one. Ties at the
same price can be ordered either way. This proves
the upper bound by local smoothness.

\section{Several contributions at one speed}\label{r:curve}
There are two issues with ties. Lebesgue measure
on the available parameters need not give the usual
linear sublevel estimate for every pair of points.
Also, the logarithmic parameters of a random word
may have discrete distributions. We first deal with
Lebesgue measure by estimating the amount of mass
in heavy intervals, in place of a pair estimate.

\subsection{Heavy intervals}
Fix an integer $q\ge1$ and distinct real numbers
$\lambda_1,\ldots,\lambda_q$. Put
\[
                       g_y(t)=\sum_{h=1}^q 2^{\lambda_h t} y_h .
\]
The following form of a restricted projection estimate
is useful because the measures can vary with the scale.

\begin{lem}\label{r:zahl}
Let $0<s<\alpha\le1$. There are $\gamma,\eta>0$ such
that for all small $\delta>0$ the following holds.
Let $\nu$ be a measure on a fixed bounded box in
$\R^q$ satisfying
\[
      \nu(B(y,R))\le\delta^{-\eta} R^\alpha
                \quad(\delta\le R\le C),
\]
where $C$ exceeds one and the diameter of the box.
For each $t\in[0,1]$ select at most $\delta^{-s}$
intervals of length at most $\delta$ with Borel
choices of endpoints and activity, and let $U_t$
be their union. Then
\begin{equation}\label{r:graphhit}
        \int_0^1\nu\{y:g_y(t)\in U_t\}\,dt\le\delta^\gamma .
\end{equation}
\end{lem}
\begin{proof}
For $q=1$ use the ball estimate directly. Let $q\ge2$,
$k=q-1$, $p=q/(q-1)$. We use Zahl's maximal estimate
\cite[Theorem~1.11 and Theorem~1.11$'$]{Za}. For bounded coefficients the
family is uniformly smooth and forbids $k$th order
tangency in the sense of \cite[Definition~1.9]{Za}.
The derivatives of orders $0,\ldots,k$ recover all
coefficients at every $t$ by a Vandermonde matrix
times an invertible diagonal matrix. The inverse is
uniformly bounded. In particular the $C^k$ distance
is comparable to the Euclidean distance in the box.

If $\nu$ has mass below $\delta^\eta$ we are done.
Otherwise draw $N=\lf{\delta^{-\alpha+4\eta}}$
independent points from its normalization. Given one
point, the expected number of other functions within
$4\cdot 2^l\delta$ in $C^k$ is at most
$C'\delta^{2\eta}2^{l\alpha}$ for each $l\ge0$.
This follows from the ball bound including the total
mass bound for large radii. Discard the point if this
count exceeds $2^l/4$ for any $l$. It suffices to
check $O(\log(1/\delta))$ indices since $N\le1/\delta$.
The conditional probability of retention is at least
$1/2$ for small $\delta$. The remaining functions are
distinct and any $C^k$ ball of radius $R\ge\delta$
contains at most $R/\delta$ of them. Indeed take
$2^l\delta\le R<2^{l+1}\delta$ and count from one
retained point, using integrality when $l=0$.

Let $V$ be the set obtained by enlarging each $U_t$
vertically by $\delta$. Its area is $O(\delta^{1-s})$.
For each realization, the sum of lengths of the
sets of times at which the retained functions meet
$U_t$ is at most
\[
  \delta^{-1}\int_V\sum_{\rm retained}\ind_{(g_y)_\delta}
  \ \le\ C'\delta^{-1-\eta}(\delta N)^{1/p}
                                    \delta^{(1-s)/q},
\]
by H\"older and the cited estimate for $\delta$-neighbourhoods
of graphs. To specify the range of radii, use
\cite[Definition~4.2 and Theorem~1.11$'$, (5.1)]{Za}
with both exponents there equal to one. The retained
functions satisfy the covering condition at all
$R\ge\delta$ by the count above, and full graph
neighbourhoods do so up to a fixed constant by
the uniform Lipschitz bound.
Take expectations and use the conditional
retention probability. Multiplication by
$2\nu(\R^q)/N$ bounds the left side of
\eqref{r:graphhit} by $O(\delta^{(\alpha-s-4\eta)/q-2\eta})$.
Choose $\eta$ small and then $\gamma$ small.
\end{proof}

\subsection{A version on logarithmic coordinates}\label{r:logtube}
Let $H$ be a real Euclidean space of positive dimension,
and $\ell_h$ distinct linear forms on it. Use one
additional scalar $L$. Write
\[
   G_{R,L}(y)=\sum_{h=1}^q
            A_h\,2^{\ell_h(R)+d_h L} y_h,\qquad R\in H,
\]
where the $d_h$ are fixed and the $|A_h|$ are bounded
above and away from zero. Let $\delta=2^{-m}$. Suppose
$\nu$ is supported in a fixed bounded box with
\begin{equation}\label{r:frost}
    \nu(B(y,u))\le 2^{\kappa m} u^\alpha
              \qquad (\delta\le u\le C)
\end{equation}
for fixed $0<\alpha\le1$. For $0<s<\alpha$ consider
the function
\begin{equation}\label{r:hitevent}
 T(R,L)=\nu\{y:\nu\{z:|G_{R,L}(z-y)|\le2^{\kappa m}\delta\}
                                         \ge\delta^s\}
\end{equation}
on $\|R\|+|L|\le\kappa m$, extended by zero elsewhere.
For all sufficiently small fixed $\kappa>0$ there is
$\gamma>0$ with
\begin{equation}\label{r:slice}
                \sup_L\int_H T(R,L)\,dR\le 2^{-\gamma m}
\end{equation}
for large $m$. This still holds with any fixed constant
multiple of the width in \eqref{r:hitevent}.

Indeed take a unit vector $u_0$ on which the $\ell_h$
are distinct and integrate along unit intervals
$R=R_0+t u_0$. Absorb
$A_h2^{\ell_h(R_0)+d_h L}$ into coordinate $h$ of
$y$ and divide all coordinates by the same factor
$2^{C_1\kappa m}$, large enough to keep the box fixed
and reduce the width to at most $\delta$. All inverse
stretch factors are at most $2^{C_2\kappa m}$.
Thus \eqref{r:frost} gives the hypothesis of
Lemma~\ref{r:zahl} with its prescribed loss, on taking
$\kappa$ small. A qualifying value of $g_y(t)$
must meet an interval of the $\delta$-grid carrying
mass at least $\delta^s/4$ or a neighbour of one.
The heavy grid intervals can be chosen in their
natural order by Borel mass tests. Use at most
$O(2^{\kappa m}\delta^{-s})$ intervals,
applying Lemma~\ref{r:zahl} at an exponent strictly
between $s$ and $\alpha$. The volume factor from the
remaining parameters and the number of unit intervals
cost only a polynomial in $m$. This proves \eqref{r:slice}.

\section{Logarithms of the diagonal entries}\label{r:logwalk}
Here we transfer \eqref{r:slice} to actual words. We
keep the scalar part of a product separate throughout.
It may even be a deterministic function of the
normalized linear step.

\subsection{A uniform twist on the full flag}
For $G\in\SL_d(\R)$ write $\sigma_k(G,\xi)$ for the
log norm of $\bigwedge^k G$ on a unit representative
of the $k$-space of the input flag $\xi$. In this
subsection the action is on column flags. Use sums of
projective distances on exterior powers. Suppose the
matrix--mark pairs are i.i.d. The matrix law is Zariski
dense with exponential moment as in \cite[\S8.4]{A}.
The real mark $B$ may depend on the matrix at the same step. Write $G_N$ for the product acting in
successive order and $B^{(N)}$ for the sum of marks.

\begin{lem}\label{r:vector}
There are $C,c,\theta>0$ such that for $p\in\R^{d-1}$
with $T=\|p\|_\infty\ge C$, $N\ge C\log T$, one has
uniformly in the mark kernel and in $\xi$
\begin{align*}
 &\left|\E\exp\!\left(\mathrm i\left[
     \sum_{k=1}^{d-1} p_k \sigma_k(G_N,\xi)+B^{(N)}
                   \right]\right)\psi(G_N\xi)\right|\\
 &\hspace{35mm}\le C e^{-cN}
       (\|\psi\|_\infty+T^{-\theta}[\psi]_\theta).
\end{align*}
\end{lem}
\begin{proof}
We detail the change from the standard and adjoint
cases of \cite[\S8.4]{A}. The contraction in mean
of a small power of distance holds on each exterior
power, hence on flags. The telescoping of phase
differences gives for the twisted operator $P$ the
bound
\[
 [P^n\psi]_\theta\le
   C T^\theta\|\psi\|_\infty+Ce^{-cn}[\psi]_\theta ,
\]
since the marks cancel. The untwisted operator
converges uniformly to stationary averaging with
error at most $Ce^{-cn}[\psi]_\theta$. As in that
proof it suffices, for $n=\cf{C_0\log T}$ and unit
norm on the right in the lemma, to bound the
stationary mean square of $P^n\psi$ by $O(T^{-c})$.
Indeed applying the untwisted estimate to $|P^n\psi|$
bounds the supremum after a further $O(\log T)$
steps. Another such block controls the seminorm
with the same type of saving. Iterate the resulting
norm bound.

Expand the square using two independent products.
Let $a_k,a'_k$ be unit vectors representing the leading
right $k$-spaces of these products. Put
$\tau=T^{-\rho}$ with $\rho>0$ small. For all $k$
we may take $|a_k\wedge a'_k|\ge\tau$ in the exterior
square of $\bigwedge^k\R^d$, outside an event of
probability $O(T^{-c})$. This follows from the
coupling of each axis to its stationary law and
the hyperplane bound in \cite[\S8.4]{A}. Also impose
exponentially large leading singular gaps on all
the exterior powers.

For an orthonormal frame $(e_i)$ of the integration
flag write
\[
 u_k=e_1\wedge\cdots\wedge e_k,\qquad
 u'_k=e_1\wedge\cdots\wedge e_{k-1}\wedge e_{k+1}.
\]
We will cut off small values of the two pairings with
$u_k$ and of
\[
 Q_k=\ip{a_k}{u_k}\ip{a'_k}{u'_k}
                 -\ip{a'_k}{u_k}\ip{a_k}{u'_k}.
\]
We claim a uniform power bound for the stationary
mass of $|Q_k|\le 2\tau^2$. In fact $u'_k$ is, up to
sign, $u_{k-1}$ wedged with the contraction of
$u_{k+1}$ by $u_k$, with the evident conventions
for degrees zero and $d$. Thus $Q_k$ is a fixed
multihomogeneous polynomial in the exterior vectors,
up to sign. Its norm on the span of the flag tensors
of \cite[\S8.5]{A} is at least $c|a_k\wedge a'_k|$.
For this, subtract the component of $a'_k$ along
$a_k$ and normalize. For any orthonormal pair of
functionals on the exterior power the resulting
polynomial is nonzero. Otherwise the ratio of the
functionals would have zero derivative on every
elementary tangent to the Grassmannian where defined.
Indeed one can choose the last vector of the $k$-space
and the exterior unit direction arbitrarily in the
rotation above. These tangents span. Constancy on an
open set would give proportional functionals since the
simple vectors over that set span the exterior power,
by analytic continuation. Compactness now gives the
claim about norms, and the polynomial bound of
\cite[\S8.5]{A} proves the desired estimate.

Use smooth even cutoffs between $\tau^2$ and $2\tau^2$
on each of the three quantities at every $k$.
The loss is $O(T^{-c})$. On their support replace
the images in $\psi$ by the two leading left flags
and use, apart from a constant, the phase at
frequency $T$
\[
           \phi=\sum_k (p_k/T)
             \log\frac{|\ip{a_k}{u_k}|}{|\ip{a'_k}{u_k}|}.
\]
The errors in the integrand are $O(T^{-c})$ by the
gaps, for $C_0$ large. The phase and cutoff satisfy
\cite[Definition~4.1]{Li}. In detail the $k$th
simple rotation differentiates just term $k$, with
absolute derivative
\[
 \frac{|p_k|\, |Q_k|}
 {T(\ln 2)|\ip{a_k}{u_k}\ip{a'_k}{u_k}|}.
\]
It lies between $c\tau^2|p_k|/T$ and
$C\tau^{-C}|p_k|/T$. In a $\tau^{C'}$ neighbourhood
for large $C'$ its local Lipschitz bound is
$C\tau^{-C}|p_k|/T$, using coherent signs. Term
$k$ of the phase has the same type of Lipschitz
bound in distance on the $k$-space alone. These
bounds give the required comparisons even for very
small nonzero $p_k/T$, and at least one coefficient
has absolute value one. Truncate the logarithms
smoothly away from the neighbourhood. All losses
for the cutoffs and the four conditions are at most
$T^{\epsilon_0}$ for the required $\epsilon_0$ by
taking $\rho$ small. Now \cite[Theorem~1.7]{Li}
gives the power saving. The mark difference was
constant in this integral.
\end{proof}

\subsection{Keeping the determinant}
Fix a prefix length $i$ and the initial row flag.
In the initial and final orthonormal row frames the
linear product of the prefix is lower triangular,
with diagonal entries $\Lambda_h$. Set
\begin{align}
 D_h&=\log|\Lambda_h|+c_h i,\qquad
 L=d^{-1}\sum_h D_h,\qquad R_h=D_h-L .
                                                    \label{r:centredlogs}
\end{align}
Thus $R$ belongs to $H=\{R : \sum_h R_h=0\}$. Use
the two fixed ends and the free middle of
Section~\ref{r:scales}. When the middle length
restriction is dropped, form \eqref{r:centredlogs}
with the same deterministic centring. Assume the
condition number bound $2^{C\zeta i}$ on the right
end. For small fixed $\zeta$ and some $\beta,c>0$
one has
\begin{equation}\label{r:char}
 \left|\E_{\rm mid}\exp(\mathrm i(\ip pR+tL))\right|
                \le C2^{-ci},
       \quad C\le\|p\|\le 2^{\beta i},\quad t\in\R ,
\end{equation}
where $p\in H$. Indeed the partial sums of the
uncentred trace-free logs are the exterior log
norms on the transposed row flag for the normalized
action. Partial sums give a fixed isomorphism from
$H$ onto $\R^{d-1}$. Use Lemma~\ref{r:vector} on the
normalized transposed positive returns. The input
flag is determined by the left end. In the scalar
coordinate only the normalized log absolute determinant
is used, so its frequency gives an arbitrary additive
mark. The right end gives a final phase factor with
Lipschitz seminorm at most
$C'(1+\|p\|)2^{C''\zeta i}$, independently of $t$.
Taking $\zeta$ and then $\beta$ small proves
\eqref{r:char}.

\begin{lem}\label{r:lift}
In the setting of \eqref{r:hitevent}, suppose all
data defining $T$ are fixed given the ends, the
initial reference and any independent external data.
For $m=\lf{\eps i}$ with $\eps>0$ sufficiently small,
\[
                     \E_{\rm mid} T(R,L)\le C 2^{-\gamma' m}
\]
with $\gamma'>0$. One can decrease $\kappa$ in
\eqref{r:frost} and \eqref{r:hitevent} as needed.
\end{lem}
\begin{proof}
Let $T^+$ allow twice the width and the domain
$\|R\|+|L|\le\kappa m+1$. This still satisfies
\eqref{r:slice}, using a smaller initial $\kappa$.
Convolve $T^+$ in all $d$ variables with a positive
smooth unit mass bump supported in the ball of
radius $2^{-3m}$. The result $V$ dominates $T$.
Indeed on the domain in question the changes
in every comparison value on the bounded box
are $O(2^{C\kappa m}2^{-3m})$. We have
$\sup_L\int_H V(R,L)\,dR\le 2^{-\gamma m}$,
decreasing $\gamma$ if necessary.

Take a Schwartz kernel on $H$ whose Fourier transform
is one on the ball of radius $C$ from \eqref{r:char}
and supported in the ball of radius $2C$. Its
convolution with $V$ in $R$ alone is uniformly
$O(2^{-\gamma m})$ by the slice bound. For the
difference, use Fourier inversion jointly in $R,L$.
Its transform vanishes on $\|p\|\le C$ and for
any fixed $K$ has modulus at most
\[
             C_K (m+1)^d 2^{\kappa m}
               (1+2^{-3m}\|(p,t)\|)^{-K}.
\]
Use $K>2d+2$. The part above $\|p\|=2^{\beta i}$
is exponentially small by taking $\eps$ small.
For the rest \eqref{r:char} gives a bound
$C_K(m+1)^d 2^{(\kappa+3d)m-ci}$ on the expected
value. This proves the assertion without assuming
any density or decay in the determinant variable.
\end{proof}

\section{From the moving frame to the reading}\label{r:application}
We prove the lower bound of Theorem~\ref{r:onescalar}.
As in Section~\ref{r:principle}, work on compact subsets
of the generic open set, with all the needed nonzero
derivatives bounded away from zero. The initial row
reference is independent and stationary. Fix bounded
charts both there and at the tail. All approximations
of frames below are up to individual row signs.

\subsection{One short interval}
Write the linear product in the row frames as $K_i\Lambda$
where $\Lambda$ is diagonal with entries $\Lambda_h$
as in \eqref{r:centredlogs} and $K_i$ is lower unitriangular.
Write $B_i$ for the translation. Use $x$ for the full
tail flag matrix in the input frame and $Y$ for the tail
point in that frame. Then the full output flag matrix
and point are
\begin{equation}\label{r:highaction}
              x_o=K_i\Lambda x\Lambda^{-1},\qquad
              P_o=B_i+x_o\Lambda x^{-1}Y .
\end{equation}
The partial flag at the output is represented by
$K_i\Lambda x_S\Lambda^{-1}$, where $x_S$ is the
block lower unitriangular section with identity
diagonal blocks. This follows from the right block
diagonal equivalence in \cite[\S5.1]{A}. In the point
expression we can set entries before $a$ of $x^{-1}Y$
to zero, by the factorization in Section~\ref{r:higher}.
All points compared remain in the local chart for
large $i$, since even the discarded displacements
tend to zero.

We use the following almost sure approximations for
some $\gamma_0>0$ and all large $i$.
\begin{itemize}
\item $D_h=o(i)$, and $B_i,K_i$ are within
$O(2^{-\gamma_0 i})$ of their values at the left end.
\item The input row flag at time $i$ is within
$O(2^{-\gamma_0 i})$ of the reference given by the
leading right singular flag of the right end, for
every allowed right length.
\end{itemize}
For the first assertion, the partial sums of the log
diagonal entries are exterior log norms and have
the claimed rates. Compare $K_i$ with the limiting
flag via \eqref{r:highaction} using the polynomial
tails of the chart and the strict gaps. Use the
series convergence with the power bound on the
tail point for $B_i$. Repeat at the left end.
For the second assertion apply the suffix argument
of Section~\ref{r:scales} on all exterior powers.
The gap estimates for deterministic suffix lengths
follow also by subtracting the almost sure estimates
of log diagonal entries at the two endpoints.
Indeed a suffix in the corresponding frames is
$K_{i-l}^{-1}K_i$ multiplied on the left by
$\Lambda(i-l)^{-1}$ and on the right by $\Lambda(i)$,
where $\Lambda(t)$ denotes the diagonal at time $t$.
For clarity, the entry in row $h$ and column $k\le h$
of this product is
\[
    \Lambda_h(i-l)^{-1}
           (K_{i-l}^{-1}K_i)_{hk}\Lambda_k(i).
\]
By \eqref{r:highaction} on the actual tail at both
times, $K_{i-l}^{-1}K_i$ is the product of
$\Lambda(i-l)x(i-l)\Lambda(i-l)^{-1}$ and
$\Lambda(i)x(i)^{-1}\Lambda(i)^{-1}$, using $x(t)$
for the flag of the tail at $t$. Thus, on factoring
the suffix diagonal on the right, its remaining
matrix and inverse are of norm $2^{o(i)}$ uniformly
for $l\in[\zeta i,3\zeta i+O(1)]$. This proves
exponential singular gaps. The projection of the
initial exterior row of the suffix on its leading
input axis for the transposed action has a uniform
power bound near zero by independence and stationarity.
Sum the corresponding exponential exceptions over
the possible lengths. As in Section~\ref{r:scales},
the right condition number is at most $2^{C\zeta i}$
eventually.

Let $Q_n$ again denote the grid of the scalar reading.
First, if $v<w$, take $n=\lf{vi}$, $m=\lf{\eps i}$.
The only leading change in \eqref{r:highaction} is from
$Y_1$, since $a=1$ and the partial flag changes at
speed $w$. More explicitly, the term is $\Lambda_1Y_1$
times the first column of $K_i$, up to an exponentially
small relative scale error. All other point terms and
the partial flag terms are $O(2^{-vi-\gamma_1 i})$
for some $\gamma_1>0$ on the bounded charts. The
derivative along this column is bounded away from zero
at the centre $(B_i,K_i)$. Hence the number of $Q_n$
cells at fixed prefix is $2^{o(i)}$, and for small
$\eps$ a match at $Q_{n+m}$ forces
$|\Delta Y_1|\le 2^{-m+o(i)}$. This coordinate has
dimension $[j/c_1]_1$ given the input reference and
tail marks by \cite[\S15.2]{A}. The count and
\eqref{r:box}, \eqref{r:delete}, \eqref{r:cond} give
\eqref{r:gain} and the lower bound just as in
Section~\ref{r:scalar}.

\subsection{The leading variables for $w\le v$}
Fix
\[
   f_*=\min(1,b/w),\qquad e_*=\min(1,r/v),\qquad
   u_*=\begin{cases}w,& b\ge w,\\ v,& b<w.\end{cases}
\]
Use $n=\lf{u_*i}$, $m=\lf{\eps i}$, $\delta=2^{-m}$,
$\rho=2^{-(u_*-w)i}$. For the extra label $J_i$ use
a grid of mesh $\rho$ on the partial flag $F_S$ of the
tail, independent of the moving frames, for example
in the entries of orthogonal projections. Use one
label if $\rho=1$. Whenever $\rho<1$, the partial
flag law given the tail marks has exact dimension
$f_*$ by \cite[\S15.2]{A}. Impose its lower ball bounds
from Section~\ref{r:probability}. The number of labels
required is at most $\rho^{-f_*}2^{\eta m}$ on these
restrictions, for any prescribed small $\eta>0$,
choosing the loss in the ball bounds last.

For each $k\in S$ of weight $w$ use
$z_k=x_{k+1,k}=(x_S)_{k+1,k}$. If $u_*=v$ include
also $U=(x^{-1}Y)_a$. In a label use the vector
\begin{equation}\label{r:rescale}
                  y=\left((z_k-z_k^*)/\rho,\ U\right),
\end{equation}
where the first part runs over all these $k$ and
the last coordinate is omitted in the case indicated.
Here $z_k^*$ may be any fixed centre of the range
in the label. We need only differences. On bounded
charts $y$ ranges over a fixed bounded box since the
entries of $x_S$ depend smoothly on the partial flag.
All subsequent estimates use slightly enlarged bounded
charts. Measurable choices of centres are possible,
for instance by taking the infima over the law in
each nonempty restricted label up to null sets.

We claim that for some $\gamma_1>0$, for any two
tails in one label on these charts,
\begin{align}
 2^{u_*i}\Delta h
  &=\sum_{\substack{k\in S\\w_k=w}}
    A_k\,2^{R_{k+1}-R_k} \Delta y_k
     +\ind_{\{u_*=v\}} A_0\,2^{R_a+L}\Delta U
     +O(2^{-\gamma_1 i}).                         \label{r:expansion}
\end{align}
Here one may use for $A_k$ the derivative at the
left end centre, moving its flag matrix $K$ by
$K(I+tE_{k+1,k})$ with the point fixed, and for $A_0$
the point derivative on column $a$ of $K$, with
possible signs on all terms. They are bounded above
and away from zero in absolute value.

To prove this, use \eqref{r:highaction}. The partial
flag in the chart based at $K_i$ has entries of
$\Lambda x_S\Lambda^{-1}$ across the cuts. Differences
of each unscaled entry are $O(\rho)$. All weights are
at least $w$ and equality occurs only for the listed
simple entries. In the point formula the whole
$x_o$ can be replaced by $K_i$ after discarding
entries before $a$. The error is exponentially small
relative to $2^{-vi}$ even if the two lifts of the
partial flag differ substantially, since
$\Lambda x\Lambda^{-1}-I$ is exponentially small
on the full chart. The point entries after $a$
are negligible as well. Taylor's formula for
differences applies since the two arguments are
exponentially close to the same centre and their
difference is $O(2^{-u_*i+o(i)})$. Use the left end
approximation in the derivatives. This proves
\eqref{r:expansion} and shows that at fixed prefix
and label one needs at most $2^{o(i)}$ possible
$Q_n$ on the retained sets.

Finally the vector differences on the right of
\eqref{r:expansion} may be formed in the frozen input
frame, with an exponentially small error after
reducing $\gamma_1$. For $U$ the absolute error is
exponentially small. For $z_k$ the error in the
difference before dividing by $\rho$ is
$O(2^{-\gamma_0 i}\rho)$ by differentiating the
chart as a function of the partial flag and the
frame. Use this estimate for nearby partial flags
on enlarged charts, and the absolute estimate for
$\rho=1$. All changes of signs require only a
fixed finite list of alternatives.

\subsection{Small mass of the sampled interval}
Let $\alpha=\min(1,f_*+e_*)$. We can assume
$\alpha>0$. We need a uniform estimate for the law
of \eqref{r:rescale} in each label, even though we
only know dimensions on typical tails. Fix one of
the tied indices $k$. The single $z_k$ has exact
dimension $f_*$ given the actual reference and tail
marks by the simple position formula of \cite[\S15.2]{A}.
Given the whole tail flag as well, $U$ has dimension
$e_*$. Indeed after all the flag entries use just
the point position $(a,0)$ in that formula. Modulo
the other columns the coefficient at column $a$
is exactly $U$.

Apply the rectangle estimate of Section~\ref{r:probability}
in the order $z_k$, the whole flag, $U$, leaving
the middle variable unrestricted. One can equivalently
use just the conditional estimates at the first and
last steps in its proof. In the case of omitted $U$
use only $z_k$ and recall $f_*=1$. Thus for dyadic
$\delta\le u\le C$, on a stationary set of arbitrarily
high probability, the mass at widths $C'\rho u,C'u$
in $z_k,U$ at the actual sample is at most
\[
                       2^{\kappa m/2}\rho^{f_*}u^\alpha
\]
for all large $i$. Indeed the loss times
$\log(1/\rho)+2m$ can be made arbitrarily small
compared with $m$ for fixed $\eps$. This includes
the mass bound for a whole bounded label. All
probabilities here are before normalizing on that
label.

Fix $0<s<\alpha$. Take $\kappa$ small enough for
Lemma~\ref{r:lift} with these exponents. We explain
the choice of a single measure independent of the
middle, per label. Fix the ends, initial frame and
tail marks, and restrict the tail law to the label
and enlarged bounded charts for the frozen frame.
At each centre in the label test the mass of this
restriction in balls for the frozen vector
\eqref{r:rescale}, with dyadic radii from $\delta$
to a fixed large constant. Require the preceding
bound with loss $2^{\kappa m/2}$. All retained
actual tails pass these tests, by the comparison of
frames in one label, taking $C'$ large enough and
$\eps$ small. For this implication candidates in
the enlarged frozen charts are in fixed bounded
actual charts. Keep the passing points, push to
the frozen vector and multiply by $\rho^{-f_*}$.
This gives a measure $\nu$ satisfying \eqref{r:frost}
by recentering, allowing another fixed factor for
the change of radii. Enlarge the last test radius
to cover the whole box. Only labels meeting the
partial flag lower ball condition need be used,
a selection depending only on tail marks and the
fixed grid. For instance one can require positive
mass of that good set in the label, up to null sets.

The forms on $H$ in \eqref{r:expansion} are distinct.
Indeed the simple differences are distinct there,
and $R_a$ is different from any of them, as seen
by subtracting the mean from the coefficient vectors.
Thus Lemma~\ref{r:lift} applies, also when only one
entry is present. Impose the good prefix estimates
above including $\|R\|+|L|\le\kappa m$.
For the sampled label and fine reading consider the
event
\begin{equation}\label{r:massfailure}
    p_i(J_i,Q_{n+m},\text{retained})\ge
                                \rho^{f_*}\delta^s
\end{equation}
at a retained sample. Retention here imposes the
actual compact bounds and the actual ball conditions
just used, together with the output patch. A matching
retained competitor satisfies the comparison of
\eqref{r:hitevent} with the sampled vector by
\eqref{r:expansion}, taking $\eps$ sufficiently small.
Both vectors pass the frozen tests. Consequently
for any fixed good prefix the tail probability of
this event in the specified label is at most
$\rho^{f_*} T(R,L)$, summing over boundedly many
sign choices. The signs can be taken common to
all the competitors in the label since the frames
and prefix derivatives are the same.

Now average under the original law. The conditional
probability in \eqref{r:massfailure} uses the tail
kernel given its marks. It does not otherwise depend
on the prefix marks once the maps are given. Thus
we can integrate the unrestricted middle after the
end splitting of Section~\ref{r:scales}. Upper bound
the event on good prefixes as above before dropping
the restrictions on the middle. The labels cost
at most $\rho^{-f_*}2^{\eta m}$, with $\eta$ chosen
smaller than $\gamma'/2$ from Lemma~\ref{r:lift}.
We use the lower ball condition at this accuracy.
The $O(i)$ possible lengths cost a further polynomial.
The resulting bound $O(i 2^{-\gamma' m/2})$ is
summable.

By \eqref{r:delete} and the count for the coarse
reading, at all sufficiently large good times on
almost every path,
\[
 p_i(J_i,Q_{n+m})\le \rho^{f_*}2^{-sm+o(m)},\qquad
 p_i(J_i,Q_n)\ge \rho^{f_*}2^{-\eta m-o(m)} .
\]
We may make $\eta$ arbitrarily small. Use nesting,
divide, and apply \eqref{r:cond} to remove the extra
label and prefix. This gives the gain of
Section~\ref{r:scalar} at every exponent below $\alpha$.
The same positive frequency and summation argument
there proves the lower bound, taking countably many
choices of errors and compact patches. This completes
the proof of Theorem~\ref{r:onescalar}.

\division{eliminate}{Two scales}{Two scales for a vector observation}
Return to the notation of Chapter~\ref{ch:result}.
We first assume conditions (i) and (ii) in Section~\ref{v:statement}.
We shall identify how much of the flag beyond the point prefix
can be predicted from the observation. Both the upper bound and
the extra information in the lower bound depend on this step.

\section{Configurations and probability comparisons}\label{v:inputs}

\subsection{Dimension inputs}
For the affine or projective walk write $W_l$ for
its exact product after $l$ steps. Its rate is
\[
      I\left(W_1\,;\bigcap_l
            \big(\cM\vee\sigma(W_m:m\ge l)\big)
                              \,\middle|\,\cM\right).
\]
Denote the two rates by $h_{\rm a},h_{\rm f}$.
Under finite conditional letter entropy these are
the limits of $l^{-1}H(W_l\mid M_1,\ldots,M_l)$.
By \cite[\S15.1]{A},
\[
 b=\min(h_{\rm f},\textstyle\sum_{\alpha\in\Phi} w_\alpha),
 \qquad j=\min(h_{\rm a},b+\textstyle\sum_{a=1}^d c_a).
\]

We use the configuration coordinates of Ledrappier
and Lessa \cite{LL} in the convention of
\cite[\S\S5.1,7.1]{A}. Take an independent stationary
opposite flag $\xi_0$. Its orthonormal rows, in
order, give the successive subspaces of the
stationary row flag of the transpose walk. Use
the row flag after multiplication on the right by
$A_1\cdots A_i$ as reference $\xi_i$ at time $i$.
The process of current references and remaining
pairs is stationary ergodic. The forward tail flag
$F_i$ and tail point $Y_i$ are formed from the
pairs after time $i$. In the current row frame
the flag has a unique lower unitriangular matrix
$x_i$, almost surely. Use the same letter $Y_i$
for the point coordinates there. The full pair is
represented by the lower unitriangular matrix
\[
                  \begin{pmatrix}1&0\\ Y_i&x_i\end{pmatrix}
\]
in indices $0,1,\ldots,d$. Use sign conventions
locally, or sum over their finitely many possibilities.

Write $\unit$ for the lower unitriangular group on
the flag indices. A set $E$ of positions, in either
the linear or augmented triangle, is admissible if
its complement below the diagonal is transitive.
In other words, for each selected $(h,k)$ and
$k<u<h$, at least one of $(h,u),(u,k)$ is selected.
The subgroup $H_E$ consists of matrices vanishing
on $E$. Write $\pi_E(x)$ for the unique representative
of $xH_E$ with zeros off $E$ below the diagonal.
This factorization is polynomial by solving from
the shortest positions upwards. If $E\subseteq E'$
are admissible, $\pi_E\pi_{E'}=\pi_E$. We freely
identify a representative with its list of entries.

Put $C_I=\sum_{a\in I}c_a$ and $W_J=\sum_{\alpha\in J}w_\alpha$.
For $E$ consisting of point positions $I$ and flag
positions $J$, the information about the next
letter in the representative, given the reference
and marks, is
\begin{equation}\label{v:config}
                     s_E=\min(j,C_I+\min(b,W_J)).
\end{equation}
For flags alone it is $\min(b,W_J)$. Given a smaller
representative, add positions in order of increasing
weight, summing the increments in \eqref{v:config}
divided by the respective weights to get the exact
conditional dimension. These are \cite[\S15.2]{A}.
In particular, writing
\[
                              U_i=x_i^{-1}Y_i,
\]
given the full flag, adding any subset of point
positions records just the corresponding entries
of $U_i$, up to an invertible linear change depending
on $x_i$. Indeed the unrecorded translations are the
span of the remaining columns. In any order of
successive point positions, the dimension for
position $a$ given the preceding set $I$ and flag is
$\trunc{(r-C_I)/c_a}$, where $\trunc u=\min(1,\max(0,u))$.
The analogous formula for adding a single flag
position of weight $w$ to $J$ is $\trunc{(b-W_J)/w}$
when both sets are admissible.

\subsection{Uniformity conventions}\label{v:uniform}
Use depth $n$ dyadic cubes for $h$, and write $Q$ for
the sampled label. Work on compact subsets of small
open patches of the generic locus, with the needed
minors bounded away from zero and a bound on the
output chart. Use an outside label away from a
slightly larger patch. All constants can depend on
the fixed bounds. We may exhaust by countably many
such sets. Surprises are taken before restriction.
The standard differentiation and neighbouring cube
comparisons in Sections~\ref{r:principle}--\ref{r:probability} transfer the
conclusions to balls and to the image of the
restricted law.

All times below are integers between zero and a
fixed multiple of $n$. Errors denoted by $o(n)$
in log estimates can always be taken to mean at
most $\eta n$ in absolute value for any prescribed
$\eta>0$ after the macroscopic lengths are fixed.
Truncation and mass estimates are made to this
accuracy before $n$ tends to infinity. We indicate
explicitly when a loss proportional to a separately
chosen length is needed. The constants and limiting
choices may be taken in countable families.
We use compact restrictions on the tails with
arbitrarily small probability loss. The frequencies
of omitted indices in the indicated time range
are bounded by the ergodic theorem. Exact dimension
inputs are used on stationary sets with uniform
bounds at every radius, with arbitrarily small
losses in the exponents. For upper mass estimates
on rectangles in several coordinates use the
product of the powers for their successive conditional
dimensions, as in Section~\ref{r:probability}. One may leave
intermediate coordinates unconstrained. For counting
at a given resolution use lower ball bounds followed
by disjoint packing. No convergence rate in these
dimension estimates is assumed.

\subsection{Comparing the sampled probabilities}\label{v:prob}
Let $\pre_i$ contain all marks, the initial reference
and the first $i$ maps. Write $p_i$ for probability
given these data, evaluated at the sampled values of
any countable labels displayed. In particular $p_0$
uses the marks but no maps. We will use the following
rules simultaneously for polynomially many tests at
each $n$. For $i\le k$,
\begin{equation}\label{v:sample}
         \log\frac{p_k(V)}{p_i(V)}
         \ \ge\ \log\frac{p_k(D)}{p_i(D)}-O(\log(n+2))
\end{equation}
when $D$ is determined by $V,\pre_i$. The inequality
includes $D$ constant. Indeed, take the exponential
of the right side without the error minus the left
side, in base two. Its conditional mean given
$\pre_k,D$ is at most one by summing the ratio of
probabilities of $V$ given $D$. Apply Markov and
Borel--Cantelli. Also, on retained samples one can
upper bound $p_i(V)$ by a polynomial times
$p_i(V,\text{retained})$, by the expectation bound
for their ratio on this event. Conversely, a list
of $L$ possibilities given $\pre_i$ gives the
sampled lower bound $p_i(V)\ge 2^{-O(\log(n+2))}/L$
on samples in the list. This applies conditionally
on extra data also. These rules are proved in
Section~\ref{r:probability}.

In particular suppose a label $D$ has
$-\log p_i(D\mid Q)=o(n)$ and a test $S$ is
determined by $\pre_i,Q,D$. Then
\begin{equation}\label{v:indirect}
        \log\frac{p_k(Q)}{p_i(Q)}
              \ge \log\frac{p_k(D,S)}{p_i(D,S)}-o(n).
\end{equation}
Apply \eqref{v:sample} with $V=(Q,D)$ and the
coarser label $(D,S)$, then use $p_k(Q)\ge p_k(Q,D)$.

We also use a density estimate. Given $\pre_i$,
observing the letters through time $t\ge i$ changes
the law of $F_i$ by a density whose sampled logarithm
is
\begin{equation}\label{v:density}
                         (t-i)b+o(n).
\end{equation}
For $(Y_i,F_i)$ the corresponding number is
$(t-i)j+o(n)$. Indeed the one-step joint law has
a density relative to the conditional product
by finite information. The one-step sampled log
is integrable since its negative part is integrable
by the bound on $u\log(1/u)$ for $u\le1$.
The chain rule and invertible transport give a
sum of stationary translates, so the uniform
assertions follow by subtracting the two initial
sums in the ergodic theorem. For any label $V$
of the flag given $\pre_i$, this gives
\begin{equation}\label{v:densitylabel}
             -\log p_i(V)\le(t-i)b-\log p_t(V)+o(n).
\end{equation}
Indeed the ratio $p_t(V)/p_i(V)$ divided by the
sampled density has conditional expectation at
most one given $\pre_t$, by cancellation. The
joint version uses $j$ in place of $b$. This
argument only compares prior and posterior, with
no assertion that conditional distributions in
the two coordinates are independent.

\section{The two prices}\label{v:price}
Put
\begin{equation}\label{v:profile}
      H(A)=\min_{B\ge A}\{(B-A)b+\mathcal R(A,B)\}.
\end{equation}
The function is convex, nonincreasing, piecewise
linear and eventually zero. Indeed one can put
$B=A+S$ with $S\ge0$ and bound $S$ by a fixed
constant beyond which all flag charges exceed one.
Use \eqref{v:sumrank} and project the polyhedral
epigraph. In particular,
\begin{equation}\label{v:integral}
    \mathcal D=\inf_{A\ge0}(Aj+H(A))
              =\int_0^\infty\min(j,-H'(A))\,dA .
\end{equation}
To see the last identity, split at a minimizer.
Before that point $-H'\ge j$ and afterwards
$-H'\le j$, off the finitely many breaks.

For clarity we describe all pieces of this integral.
For a fixed $A>0$, start with $B=A$ and increase $B$.
On each open interval of strict order and no charge
one, let $I,J$ be the active pivots, meaning pivots
of charge less than one. The derivative of the
objective in \eqref{v:profile} with respect to $B$
is $b-W_J$. It is nondecreasing. Away from
finitely many $A$ all the events along this line
are simple. Indeed the event lines are
\[
        A=1/c_a,\quad B=1/w_\alpha,\quad
        B=A c_a/w_\alpha\quad(c_a>w_\alpha).
\]
The conditions on the spectrum ensure no two of
the same family coincide. We also omit $A$ with
a charge one at $B=A$. At a single crossing of
two columns, a change of pivot sets can only
interchange those columns. The two together
span the same space modulo all earlier columns
regardless of order, so subsequent choices agree.

\begin{prop}\label{v:cases}
Up to finitely many endpoints the range of $A$
splits into open intervals of the following types.
On each, set $G=-H'(A)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The pivots at $B=A$ have $W_J\le b$. Then
$G=C_I+W_J$.
\item At some $B>A$ in a strict order the active
flag weight is $b$, or the first drop to or below
$b$ is at a flag charge reaching one. In the latter
case use the pivots just before the drop. In both
cases $G=C_I+b$.
\item The drop across $b$ is an exchange at
$B=\lambda A$, where $\lambda=c_a/w_\alpha>1$
and the common charge is less than one. Denote
the common active pivots on the two sides by $I,J$.
The extra pivot on the left is $\alpha$ and that
on the right is $a$. Then
\begin{equation}\label{v:exchange}
  f=\frac{b-W_J}{w_\alpha}\in[0,1],\qquad
  G=b+C_I+c_a(1-f).
\end{equation}
\end{enumerate}
In (ii) use the indicated open interval for the lower bound.
At a drop take $B$ just to its left for this purpose and
evaluate the derivative at the minimizing threshold.
In (iii) take $B$ at the exchange. In both cases for
$A<B'<B$ away from breaks the active flag weight
is at least $b$.
\end{prop}
\begin{proof}
Take the first minimizer or a point on a flat
minimum. In (ii) at a drop the minimizing $B$
is constant, and the point set is unchanged on
crossing the threshold. On a flat minimum the
$B$ dependence cancels. In (iii) the derivative
along $B=\lambda A$ on using the point alternative
is $-b-C_I-c_a+\lambda(b-W_J)$. The other assertions
follow from monotonicity and the list of event lines.
\end{proof}

In (ii) we can subdivide intervals, away from
arbitrarily small neighbourhoods of the endpoints,
so as to use a fixed $B$ strictly in the specified
region. On every compact subinterval in use the
chosen strict inequalities have a uniform margin.
In (iii) this applies also to the inequalities
other than the single exchange. We will take an
actual prefix of length $i$ close to $An$, and
approximate the flag through time $t$ close to
$Bn$. In (ii) the choice just \emph{before} the
drop is for the lower bound only.

\section{A partition of the flag past the prefix}\label{v:past}
Let $\Lambda_i$ be the diagonal of the lower triangular
linear product in the initial and current frames,
and $T_i$ the translation. Write this product as
$K_i\Lambda_i$ with $K_i\in\unit$. In the initial
frame the output flag matrix is $K_i\Lambda_i x_i
\Lambda_i^{-1}$. All diagonals and frames can be
chosen consistently, keeping signs in the diagonal.
We use the almost sure estimates, for $i\le C_0 n$,
\[
    \log|\Lambda_{i,a}|=-c_a i+o(n),\qquad
    \|x_i^{\pm1}\|+|Y_i|\le 2^{o(n)} .
\]
These follow from the exterior log norms of the
rows and the power tails in \cite[\S\S5.1,7.1]{A}.
The diagonal between two times is obtained by
division. In estimates with $i\ge\epsilon_0 n$,
$\epsilon_0>0$ fixed, $K_i,T_i$ approach the actual
flag matrix and point with exponentially small error
by the transport identities.

\subsection{Boxes intrinsic up to bounded changes}
For $s=t-i\ge0$ put
\[
    \Delta_s=\diag(2^{-s c_a})_{a=1}^d,\qquad
    \delta_s z=\Delta_s z\Delta_s^{-1}.
\]
We need boxes on $F_i$ in which entries of the
relative lower unitriangular matrix have widths
$2^{-s w_\alpha}$. Choose a finite cover by compact
flag charts in fixed orthogonal frames with bounded
coordinates and open enlargements. Use the first
applicable chart. In it write the matrix uniquely
as
\begin{equation}\label{v:tile}
                  x=(\delta_s m)\delta_s z,\qquad
             m\in\unit(\Z),\quad 0\le z_\alpha<1 .
\end{equation}
This follows by solving for the integer and fractional
parts in $\delta_s^{-1}x=mz$, in increasing order of
index difference. Write $D=D(i,t)$ for the chart
and $m$, and $F_*$ for the flag at the anchor
$\delta_s m$. Thus $D$ is a label of the tail flag
alone. We use this construction when $s$ is at
least a fixed positive multiple of $n$.

Here is the effect of a change of frame. Suppose
the anchor and neighbour are represented by $x_*$
and $x_*\delta_s z$ in the first frame, and the
anchor by $\tilde x_*$ in the second. Multiplication
on the left by the change of basis takes $x_*$
to $\tilde x_* U$ for an upper triangular $U$.
The new relative coordinate is
\[
             \tilde z=\operatorname{low}
                      ((\Delta_s^{-1} U\Delta_s)z),
\]
where $\operatorname{low}$ takes the lower unitriangular
factor with an upper factor on the right. The upper
matrix inside tends exponentially to its diagonal.
Thus on compact overlaps all the changes of relative
coordinates, their inverses and their first derivatives
in $z$ and the frames are uniformly bounded. This
follows also by the rational formulas for Gaussian
elimination, whose denominators are uniformly away
from zero there. In particular an exponentially small
frame error gives an exponentially small error in
the normalized coordinates. The use of the \emph{same}
physical anchor is essential.

The bounds on the relative coordinates alone still
cost at most $2^{o(n)}$ if all input bounds, including
the inverse diagonal bounds in the factorization, are
$2^{o(n)}$. In this case the exponentially small upper
entries times any fixed polynomial in the bounds still
tend to zero. The comparison also works with a point
of the box in place of its anchor, by multiplication
and inversion in $\unit$.
If one actual flag has subexponentially bounded
coordinates in both charts, the change at that flag
has the required upper matrix bounds by direct
multiplication, in both directions.

\subsection{Transport to an intermediate time}\label{v:transport}
In the current frame write
\[
                   x_i=x_*\delta_s z
\]
using the physical anchor of $D$. For any other
tail flag in the label, write $x'_i=x_*\delta_s z'$.
Let $i\le l\le t$ and pull it back from $i$ to $l$
using the actual letters. With
$\Lambda_{il}=\Lambda_i^{-1}\Lambda_l$,
\begin{equation}\label{v:relative}
 x_l^{-1}x'_l=
    \Lambda_{il}^{-1}\Delta_s\,z^{-1}z'\,
                 \Delta_s^{-1}\Lambda_{il}.
\end{equation}
This follows by cancellation of the left factor in
the triangular action. In particular for
$t-l\ge\epsilon_0 n$ the pulled back flags are
exponentially close, uniformly in the label on
the typical bounds. At $l=t$ the diagonal factors
on each side have norms and inverse norms $2^{o(n)}$.

Given $\pre_t$, the number of possible $D$ on
the typical bounds is $2^{o(n)}$. Indeed for any
two such tails in one fixed chart, before partitioning,
$x_t^{-1}x'_t$ is subexponentially bounded. Undo
\eqref{v:relative} in the sense that the normalized
relative difference at $i$ is subexponentially
bounded, whether or not the labels agree. Pass
to the fixed chart as above. The integer matrices
in \eqref{v:tile} then differ by a right multiplier
of subexponential size. There are only
$2^{o(n)}$ such integer matrices.
By the sampled counting rule and \eqref{v:densitylabel},
\begin{equation}\label{v:basecost}
   -\log p_t(D)=o(n),\qquad
   -\log p_k(D)\le(t-k)b+o(n)\quad(i\le k\le t).
\end{equation}
For the second bound $D$ is a label of $F_k$ given
$\pre_k$, since we can transport back to $i$. All
such assertions are simultaneous for the polynomial
number of integer times. To use a subexponential
bound in a count one first imposes a deterministic
bound $2^{\eta n}$ and finally lets $\eta$ decrease
to zero.

\section{Elimination at two rates}\label{v:remove}
We give the local calculation needed for both
bounds. It applies whenever $i/n$ and $(t-i)/n$
are bounded below by a fixed positive constant.
Use the setting of Section~\ref{v:past}, or any
anchor in the input frame about which the normalized
angular variables are bounded. Put
\[
   L=\Lambda_i,\quad D_t^*=L\Delta_{t-i},\quad
   x_0^*=K_i L x_* L^{-1}.
\]
Here $x_0^*$ denotes the output anchor. In this
section $x$ denotes the output flag matrix.
Write the output pair as
\begin{equation}\label{v:model}
     P=T_i+x_0^* L u,\qquad
     x=x_0^* D_t^* z(D_t^*)^{-1}.
\end{equation}
The point is allowed to range over the whole
prefix box. For an actual pair one has
\[
    x_i=x_*\delta_{t-i}z,\qquad
    u=x_*^{-1}Y_i=(\delta_{t-i}z)U_i .
\]
Thus $u-U_i$ is exponentially small on bounded inputs.
Write $d_a=L_a$ and $d_{hk}=(D_t^*)_h/(D_t^*)_k$
for the signed scales.

Order all positions by the nominal charges $ic_a/n$
and $tw_\alpha/n$, including those of charge at
least one. Suppose these charges are separated by
fixed gaps from one and one another, with a possible
single exception of the exchange in
Proposition~\ref{v:cases}(iii). There take the point
first, treating the two charges as equal, with
$t=\lambda i+O(1)$. We use also the calculation
without a tie when the charges vary over compact
ranges of strict inequalities.

\subsection{Which coordinates can be recovered?}
Use all pivots, regardless of charge, for the moment.
Write $V_a$ and $V_{hk}$ for the output vector fields
moving the point by $x\ve_a$ and the flag by $xE_{hk}$,
respectively. At any dependent column $\beta$ use
a smooth field in the kernel of the observation,
\begin{equation}\label{v:kernel}
          V_\beta+\sum_{\ell\ {\rm earlier\ pivot}}
                         q_{\beta\ell}(P,x)V_\ell .
\end{equation}
The coefficients and their first derivatives are
bounded on the chosen chart neighbourhoods by
the generic prefix ranks. At an exchange the
coefficient $q_{\alpha a}$ is bounded away from
zero because reversing the two columns reverses
the pivot.

For every initial segment the selected flag positions
are admissible within $\Phi$. To check this use the
bracket proof in \cite[\S12.2]{A}, with the following
observation about costs. A flag--flag bracket has
additive charge when nonzero. A point--point bracket
vanishes. A flag--point bracket gives a point field
of charge \emph{strictly less} than the sum since
$t>i$. In particular if two omitted flag positions
compose, bracket their kernel fields. Their flag
bracket occurs with coefficient one, and all other
terms have strictly smaller charge for strict orders,
including terms differentiating coefficients. Hence
the composite cannot be a flag pivot. At an exchange
apply the result on both sides by varying $t/i$
slightly. Thus if $J$ consists of the common selected
flag positions through a cutoff after the exchange,
both $J$ and $J\cup\{\alpha\}$ are admissible.

Use $I,J$ for the full pivot sets, leaving out the
point $a$ at an exchange and leaving out $\alpha$
there as well. Put
\[
 Z_J(z)=\pi_J(z),\qquad
 Z_\alpha(z)=(\pi_{J\cup\{\alpha\}}(z))_\alpha,\qquad
 \beta_*=\frac{d_\alpha}{d_a}
                     q_{\alpha a}(T_i,x_0^*)
\]
with the last two quantities used only at an exchange.
In that case $|\beta_*|+|\beta_*|^{-1}\le2^{o(n)}$.
The following observation will allow us to use either
the full sets or just the active ones.
For $v\in H_J$ the entry $v_\alpha$ is additive
under multiplication, since $J\cup\{\alpha\}$ is
admissible. Also
\begin{equation}\label{v:character}
            Z_\alpha(zv)=Z_\alpha(z)+v_\alpha .
\end{equation}
Indeed write $z=\pi_J(z)h$ with $h\in H_J$.
Then $Z_\alpha(z)=h_\alpha$. The two sections
agree at all positions of smaller index difference
by the recursive factorization, so passage from
$\pi_J(z)$ to $\pi_{J\cup\{\alpha\}}(z)$ adds
exactly this entry at $\alpha$. This proves
\eqref{v:character}.

\begin{lem}\label{v:recover}
On bounded input and compact generic output charts,
two pairs in \eqref{v:model} that agree to $O(2^{-n})$
in the observation agree to $O(2^{-\gamma n})$ for
some $\gamma>0$ in
\begin{equation}\label{v:records}
        (u_I,Z_J(z)), \qquad
        u_a-\beta_* Z_\alpha(z)
                    \quad\text{at an exchange}.
\end{equation}
Here $I,J$ are just the active common pivots, or all
active pivots in the strict case. The first record
is used in either case.
In a strict order the possible observations on these
input charts can be covered by
$2^{n\mathcal R(i/n,t/n)+o(n)}$ cubes of depth $n$.
\end{lem}
\begin{proof}
Pull back $d_\beta$ times \eqref{v:kernel}. A single
scaled flag field becomes $z E_{hk}$ with the point
variable fixed, and a scaled point field becomes
\[
                 (\delta_{t-i}z)\ve_a
\]
in the point variable, with $z$ fixed. Thus the
resulting fields for omitted positions have, up
to exponentially small $C^1$ errors, the following
simple forms.
\begin{itemize}
\item For omitted points they are translations by
$\ve_j$.
\item For omitted flags other than an exchange they
are $z E_{hk}$.
\item At an exchange the field for $\alpha=(h,k)$ is
$z E_{hk}$ together with translation by
$\beta_*\ve_a$.
\end{itemize}
Indeed all earlier ratios $d_\beta/d_\ell$ in the
kernel expression are exponentially small apart
from the one displayed in $\beta_*$. The base
arguments of $q$ and their derivatives in the
input coordinates differ exponentially little from
those of the constant centre. The same estimates
hold on sets of size $2^{o(n)}$ with a reduced
positive exponent, by \eqref{v:model}. Bounds for
derivatives of the coefficients here use smoothness
on a fixed neighbourhood of the output.

Use one flow for each omitted position in any fixed
order. With the simple fields one can set all
nonpivot entries to zero. For flags, the parameters
are found by unit triangular substitution to obtain
the section of the full flag pivot set. For points
one cancels precisely the omitted coordinates.
At an exchange the parameter of the $\alpha$ flow
is $-Z_\alpha(z)$ by \eqref{v:character}. The retained
point coordinate at $a$ is thus exactly the last
record in \eqref{v:records}, using the full sets.
The parameters remain bounded on bounded inputs.

We include details about stability since $\beta_*$
need not be bounded. On bounded time intervals the
simple flows and all needed derivatives on the
ranges in use have size $2^{o(n)}$ by their explicit
polynomial expressions. Each simple field has
bounded spatial derivative independent of $\beta_*$
as the large term is constant in space. For each
flow compare the integral equations and the
variational equations in the initial point and
time parameter. Gronwall's inequality gives an
exponentially small $C^1$ error. One may first stop
on leaving a unit neighbourhood of the simple
trajectories and then use this estimate to preclude
exit. A fixed number of compositions preserves an
exponential bound. The derivative of the omitted
entries in the simple composition at the solution
is unit triangular up to permutations with uniformly
bounded inverse. Indeed $\beta_*$ occurs only in
a retained coordinate. The actual composition
therefore sets the omitted entries \emph{exactly}
to zero with exponentially small parameter changes,
by the contraction argument with the inverse
derivative as in \cite[\S12.2]{A}. These actual flows
preserve the reading.

On this pivot slice the coordinates at the output,
relative to the centre, are exactly the remaining
entries multiplied by $d_\ell$. The derivative of
the observation on the slice at the centre is
injective with a uniformly bounded left inverse.
For any two such outputs sufficiently close to the
centre, subtracting this fixed derivative in the
difference estimate gives a uniform lower Lipschitz
bound. Thus matching to $O(2^{-n})$ gives differences
$O(2^{-n}/|d_\ell|)$ at each retained input entry.
For active pivots this is exponentially small. We
can discard later flag entries by applying the
smaller section, since the factorization is
polynomial. At $\alpha$ it gives the same entry
as for the full sets, since only entries of smaller
weight can affect that entry. This proves
\eqref{v:records}. In a strict order the image of the
pivot slice is covered by at most
\[
             2^{o(n)}\prod_{\ell\ {\rm pivot}}
                             \max(1,2^n|d_\ell|)
\]
cubes, by the upper Lipschitz bound. This proves
the covering assertion.
\end{proof}

\subsection{The upper bound in Theorem~\ref{v:vector}}
Fix $0<A<B$ with strict inequalities among the
charges and with no charge one. Use $i/n,t/n$
tending to $A,B$, requiring bounded tail inputs at
$i$. The latter holds along indices $i=An+o(n)$
for every large $n$ by the positive limiting
frequency of the bounded data. We can use any
such $i$ since the probability comparisons are
simultaneous. For a fixed prefix and label $D$ of
Section~\ref{v:past} the normalized coordinates used
in Lemma~\ref{v:recover} are uniformly bounded on
the retained data. Thus on the sample,
\[
  -\log p_i(Q)
     \le -\log p_i(D)+n\mathcal R(A,B)+o(n)
     \le (t-i)b+n\mathcal R(A,B)+o(n).
\]
Use the conditional count given $D$ and
\eqref{v:basecost}. The joint version of
\eqref{v:densitylabel} gives
$-\log p_0(Q)\le ij-\log p_i(Q)+o(n)$.
Approximate the infimum by a countable dense set
of prices as above. This proves the upper bound.

\subsection{Equal prefix lengths}
For the lower bound we need a counterpart of
Lemma~\ref{v:recover} when $t=i$. At the original
charges $ic_a/n,iw_\alpha/n$, off thresholds,
the active point and flag pivots \emph{together}
form an admissible set in the augmented group.
In fact the bracket of a flag field with a point
field now also has additive charge when nonzero.
The proof for two omitted positions in
Section~\ref{v:remove} applies to any composition,
including one ending in column zero.

Given the prefix, an observation to $O(2^{-n})$
determines this active representative at time $i$
to $o(1)$ on bounded inputs, uniformly with positive
margins in the charges and $i/n$ bounded below.
This is the augmented form of \cite[\S12.2]{A}.
Indeed take relative augmented matrices about the
true pair. The output for relative input $v$ is
the output matrix right multiplied by
$\tilde L v\tilde L^{-1}$, $\tilde L=\diag(1,\Lambda_i)$.
The scaled kernel fields in these relative coordinates
are $vE_\ell$ plus exponentially small errors.
Eliminate the omitted entries by the same triangular
substitution and flow comparison as above. The section
of the relative input in the active positions must
therefore approach the identity. Multiplication
on the left by the bounded true input descends to
the coset, proving the assertion. Unlike at unequal
prefix lengths it is important here to use the
augmented group also for the point entries.

\section{Recovering the flag partition from an image}\label{v:predict}

\subsection{Likelihood tests}
For each admissible record $E$ use a positive function
$L_E(\xi,z,g,M)$ with bounded logarithm, uniformly
Lipschitz in the record variable $z$ in log scale.
Its mean over a fresh map $g$ given its mark $M$
is one for every input reference and record.
Evaluated on the stationary reference, true record
and next pair, its mean logarithm can be made at
least $s_E-\eta$ for any given $\eta>0$. This is
the relative entropy test of \cite[\S12.3]{A} with
the marks as in \cite[\S16.2]{A}. In detail, compare
the joint law with the law replacing the next map
by an independent draw from the next mark, carrying
along the marks in the data. One can let $L_E$
depend also on the remaining marks. Take a bounded
test in the variational formula for relative entropy,
approximating it in both laws by a bounded Lipschitz
function in compatible product metrics. Exponentiate
in base two and divide by the conditional integral
over the fresh draw. Jensen's inequality gives
the mean log assertion. The test is evaluated
with the appropriate shifted marks at each time.

For a fixed output cell $q$, beginning at time $i$,
one may predict records at times $l\ge i$ using
$\pre_l$ and $q$ and multiply the tests on the
next letters. Any product $M(q)$ to time $k$ so
formed has conditional mean one given $\pre_i$.
Consequently
\begin{equation}\label{v:trial}
    \log\frac{p_k(Q)}{p_i(Q)}\ge \log M(Q)-O(\log(n+2))
\end{equation}
simultaneously in the times used below. Indeed
the expectation of $M(Q)p_i(Q)/p_k(Q)$ is at most
one by summing over cells given $\pre_k$ and then
conditioning on $\pre_i$. Here the tests need only
be accurate at the actual cell. Summing mean log
gains over intervals of true records uses the
ergodic theorem, with uniform $o(n)$ errors by
subtraction of initial sums. After fixing the tests,
the compact input bounds can be made large enough
that times outside cost at most an arbitrarily
small multiple of $n$ by boundedness.

For example, on an interval of times $i$ of type
(i) in Proposition~\ref{v:cases}, with fixed pivots
and a margin from thresholds, use the augmented
prediction of Section~\ref{v:remove}. For each fixed
cell try bounded inputs giving an output near that
cell and in the patch, using a countable dense
set with strict enlarged bounds, with defaults on
failure. This is measurable, and on the true bounded
data the error in the record tends to zero. Thus
for an interval $[i,k)$ in this region,
\begin{equation}\label{v:first}
        \log\frac{p_k(Q)}{p_i(Q)}
              \ge(k-i)\min(j,C_I+W_J)-o(n)
\end{equation}
by \eqref{v:config} since $W_J\le b$. The error has
the convention of Section~\ref{v:uniform}.

\subsection{A simultaneous list bound}\label{v:list}
Fix $i,t$ from type (ii) or (iii), with the positive
margins specified in Proposition~\ref{v:cases}. In
particular $s=t-i$ is a positive fraction of $n$.
Let $D$ be as in \eqref{v:tile} for the actual tail
flag. We claim that on the retained samples
\begin{equation}\label{v:cheap}
         -\log p_i(D)=s b+o(n),\qquad
         -\log p_i(D\mid Q)=o(n).
\end{equation}
We impose fixed large bounds on $Y_i,x_i$ and
the compact output conditions. Other restrictions
introduced below hold almost surely for all large
$n$, simultaneously in the times being considered.

For a possible output cell $q$, call a label compatible
if some flag of that label, with matrix $x_i$ bounded
in the current row frame at $i$, and some bounded point at
time $i$ give an output on the patch within a fixed
multiple of $2^{-n}$ of $q$. We may enlarge this
relation measurably. For example use the finitely
many closed chart domains without the priority
rule on overlaps, closed unit boxes in \eqref{v:tile},
a fixed closed bound on both current input coordinates and a compact
enlargement of the output patch. Existence in
these compact sets is Borel, by taking the minimum
of a continuous error over compact coordinates,
with the parameters of the prefix fixed. The
sampled label is compatible with $Q$ when the
bounds hold.

The important assertion is that there is an event
$\mathcal G_{i,t}$, eventually true on almost every
path simultaneously for these times, such that
\begin{equation}\label{v:compat}
 \sum_{D'\ {\rm compatible\ with}\ q}
     p_i(D',\mathcal G_{i,t})\le 2^{-s b+o(n)}
                              \quad\text{for every }q .
\end{equation}
Here an individual term is the probability of
the corresponding value and the event, without
normalization. The event is chosen independently of
$q$. We prove the assertion before deriving
\eqref{v:cheap}.

\subsection{Proof of the list bound}
Run tests from $i$ to $t$ on the flag only.
At time $l$ charge the point positions $ic_a/n$
and the flag positions $l w_\alpha/n$. Skip
small fixed relative neighbourhoods of $i,t$
and of every crossing or threshold in this range.
These have total length at most an arbitrarily
small multiple of $n$, since the slopes and the
number of lines are fixed. On each remaining
interval the strict order is fixed with positive
margins. The active flag pivots $J_l$ have
$W_{J_l}\ge b$ by Proposition~\ref{v:cases}. They are
admissible by Section~\ref{v:remove}. Their one-step
information, without any point, is therefore $b$.

For a prescribed cell $q$ we predict the record
$\pi_{J_l}(x_l)$, knowing the letters up to $l$.
Search for a bounded point at time $i$ and a
bounded flag matrix at time $l$ which, transported
by their respective prefixes, give a pair in the
patch with reading near $q$. Require also a bound
on the flag transported to time $i$. Allow strict
enlargements of all bounds and use a countable
dense search. This construction makes no requirement
that the point itself pass through the additional
$l-i$ letters.

To see that the prediction is accurate on every
compatible label, let the actual angular sample be
in such a label, on the almost sure rate bounds
of Section~\ref{v:past}. Pull a compatible candidate
flag back to $l$. By \eqref{v:relative} this gives
a matrix exponentially close to the actual $x_l$.
Thus when $x_l$ is within the fixed truncation bound
the search succeeds. To compare its solution with
the compatible candidate, write the triangular
linear product from $i$ to $l$ as
$K_{il}\Lambda_{il}$. Use \eqref{v:model} with
$x_*=K_{il}$, $\Delta_{t-i}$ replaced by $\Lambda_{il}$
and $D_t^*$ by $\Lambda_l$. The variable $z$ is
precisely the flag matrix at $l$.
The proof of Lemma~\ref{v:recover} is unchanged since
the diagonal ratios of $\Lambda_{il}$ have the
stated exponential bounds and all charges are
strictly separated. The bounds required on
$K_{il}^{\pm1}$ follow from the bounded candidate
flag matrices at $i,l$ by triangular transport.
Both output pairs are near the same centre.
Hence the record from the search differs by $o(1)$
from the compatible candidate's at $l$, and thus
from the actual record. The true point of this
angular sample need have no relation to $q$.

Choose $\mathcal G_{i,t}$ by the rate and chart
comparison bounds just used, the small number of
times $x_l$ exceeds its bound, and the ergodic
lower estimates for sums of the true log tests
for every possible interval. More precisely, fix
the desired error in units of $n$, then omit
sufficiently short neighbourhoods, choose tests
to that accuracy and sufficiently large chart
bounds, and impose sufficiently small fixed rate
tolerances. The uniform almost sure assertions
above hold for all large $n$. This event is
independent of the choice of $q$ in the sense
that the same set works for every cell.
On this event and any compatible label,
$\log M(q)\ge s b-o(n)$ by boundedness and the
stationary log estimates. Since each fixed trial
has conditional mean one, \eqref{v:compat} follows.
There are only countably many cells. No union
bound over the cells is needed.

The sampled compatibility and the probability
comparison on $\mathcal G_{i,t}$ give
$p_i(D)\le 2^{-s b+o(n)}$. Conversely
\eqref{v:basecost} and the same comparison give
$p_i(D,\mathcal G_{i,t})\ge2^{-s b-o(n)}$.
Thus among compatible labels it suffices to list
those of at least this mass with the chosen
deterministic tolerance. There are only $2^{o(n)}$
of them by \eqref{v:compat}, for each fixed $q$.
The conditional count given the actual $Q$
proves \eqref{v:cheap}. Notice the order of the
argument. The test on a compatible label used
the entire angular sample, not any posterior
independence given the mixed image.

\division{share}{A shared direction}{A direction paid for in two ways}
We measure the information from a short block of steps.
The difficult case is the exchange of two dependent columns,
one from each list. A logarithmic length estimate prevents an
uncontrolled cancellation at the exchange.

\section{The information from a short block}\label{v:block}
Continue with a time $i$ in type (ii) or (iii).
Take $k=i+m$, with
\[
                       \epsilon n\le m\le 2\epsilon n .
\]
Here $\epsilon>0$ is small compared with the
margins fixed so far. In particular $t-k$ is
still a fixed positive fraction of $n$. The aim is
\begin{equation}\label{v:blockgain}
             \log\frac{p_k(Q)}{p_i(Q)}
                        \ge m\min(j,G)-o(n).
\end{equation}
For each fixed $\epsilon$ the loss can be taken
arbitrarily small in units of $m$. The tests use
fixed bounded charts and uniform dimension estimates
at the endpoints, as specified below. Once chart
bounds are chosen, enlargement to obtain smaller
probability losses changes constants but does not
require a decrease of $\epsilon$. The exponential
margins in the estimates depend on the charges,
the spectrum and the walk.

\subsection{Point entries after the partition}
Let $I$ be the active point set in type (ii) or the
common active point set in type (iii). By
\eqref{v:records}, $Q,D$ and $\pre_i$ determine
$U_{i,a'}$, $a'\in I$, to exponentially small error.
Here and below use the first input found by an
enlarged dense search as in Section~\ref{v:predict}.
Search in bounded $(u,z)$ in the chart of the
specified anchor. This gives proxies determined
by the indicated data, including when the sample
is on a boundary. Use a default on failure.
We read these proxies at widths
\begin{equation}\label{v:pointwidth}
                          2^{-m c_{a'}},\quad a'\in I .
\end{equation}
Write $S_0$ for this list of grid indices. Take
$\epsilon$ sufficiently small that the approximation
errors are negligible at all the widths in use.
Agreement of grid indices therefore implies the
corresponding true bounds with a fixed factor.
Conversely covering the true values to these
widths suffices to count possibilities for the
proxies up to a fixed factor.

At fixed $\pre_k,D$ there are at most $2^{o(n)}$
possibilities for $S_0$ on the retained data. Indeed
the translation $T_{ik}$ and diagonal $\Lambda_{ik}$
of the product from $i$ to $k$ give exactly
\begin{equation}\label{v:udifference}
         U_i=x_i^{-1}T_{ik}+\Lambda_{ik}U_k .
\end{equation}
The translation is bounded on the actual retained
data up to subexponential factors by boundedness of
both tail points and contraction of this product.
The dependence of the first term on the flag in
one label $D$ is exponentially smaller than
\eqref{v:pointwidth} by the choice of $\epsilon$.
Use the rates on the second term. Hence
\begin{equation}\label{v:pklower}
               -\log p_k(D,S_0)\le(s-m)b+o(n)
\end{equation}
by \eqref{v:basecost} and conditional counting.

In the other direction, given the whole $F_i$,
the point widths \eqref{v:pointwidth} cost
$m\min(r,C_I)$ in log probability, up to the
prescribed losses, by the conditional rectangle
bounds of Section~\ref{v:inputs}. This is an upper
bound on mass on the retained points. For any
centre one can recenter at a retained point at
twice the widths, separately for each $F_i$,
using the conditional bound there. Integrating
over flags of label $D$, applying \eqref{v:cheap}
and then removing the restriction in the sampled
estimate gives
\begin{equation}\label{v:piupper}
               -\log p_i(D,S_0)
                    \ge s b+m\min(r,C_I)-o(n).
\end{equation}
The typical bound on $p_i(D)$ is only needed for
the sampled label. Combining \eqref{v:indirect},
\eqref{v:pklower} and \eqref{v:piupper} proves
\eqref{v:blockgain} in type (ii), and also in type
(iii) if $r\le C_I$. The remaining case uses
additional records.

\subsection{Angular bounds at an exchange}\label{v:angular}
Assume type (iii) with $r>C_I$, and use
\[
 e=\trunc{(r-C_I)/c_a},\qquad f=(b-W_J)/w_\alpha,
       \qquad \delta=2^{-m c_a},\quad \rho=2^{-m\chi}
\]
where $\chi>\max_a c_a$ is fixed. Here $Z=Z_J(z)$
and $V=Z_\alpha(z)$ use the normalized coordinates
in Section~\ref{v:remove} for the anchor of $D$.
At time $t$ the flag variable $\pi_J(x_t)$
has full dimension $|J|$ and given it the extra
$\alpha$ coordinate of $\pi_{J\cup\{\alpha\}}(x_t)$
has dimension $f$. Indeed both sets are admissible
and $W_J\le b\le W_J+w_\alpha$, so this follows
from \eqref{v:config}.

There is a precaution with this conditioning order.
The dimension of $\pi_{J\cup\{\alpha\}}(x_t)$ may
be \emph{larger} than $|J|+f$ if $\alpha$ is cheaper
than some position in $J$. Thus an isotropic count
using the latter number would in general be invalid.
We choose $\chi$ sufficiently large, in particular
$\chi>\lambda\max_{\beta\in\Phi}w_\beta$. We will
use a further interval of letters of length about
$\lambda m$ in the upper count.

\begin{lem}\label{v:angularlemma}
On the retained samples one has both of the
following estimates.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $\delta\le u\le1$, in the law given
$\pre_i$, the mass in label $D$ within $C\rho$
in $Z$ and $Cu$ in $V$ of the sampled values
is at most
\begin{equation}\label{v:angupper}
                       2^{-s b+o(n)}\rho^{|J|}u^f .
\end{equation}
Here $C$ is any fixed constant. We can impose fixed
enlarged chart bounds on the candidates.
\item If $L^*$ specifies $D$ and these coordinates
$Z,V$ in grids of widths $\rho,\delta$, then
\begin{equation}\label{v:anglower}
       -\log p_k(L^*)\le(s-m)b
                  +m(\chi |J|+c_a f)+o(n).
\end{equation}
\end{enumerate}
\end{lem}

\begin{proof}
For (i) first take dyadic $u$, enlarging the
range by a constant factor at the ends. Read
$D$ and the grids of $Z,V$ to widths $\rho,u$,
respectively. Use \eqref{v:sample} from $i$ to $t$
with this record and coarser label $D$. By
\eqref{v:basecost} and \eqref{v:cheap} the sampled
probability given $\pre_i$ is at most
$2^{-s b+o(n)}$ times its probability given
$\pre_t$. We can use neighbouring cells on the
left. Indeed the ratio of their total mass to
the sampled mass has bounded expectation, for
fixed $C$, by summing over cells in one label.
Use polynomially many choices of parameters.
When necessary include a default for samples
outside the required enlarged charts.

At fixed prefix through $t$ and fixed $D$ the
normalized coordinate has the form
\begin{equation}\label{v:continued}
       z=Z_0\,D_0 x_t D_0^{-1},\qquad
                D_0=\Delta_s^{-1}\Lambda_{it},
\end{equation}
by triangular transport. The left multiplier
$Z_0$ is known and has norm and inverse norm
$2^{o(n)}$ on the sampled labels, by the same
formula at the true sample. The diagonal and its
inverse have the same bounds. On either quotient
the induced map and its inverse have polynomial
form, with Lipschitz bounds $2^{o(n)}$ on all
input ranges in use. We can restrict $x_t$ to
a fixed large bound at typical endpoints when
estimating the sampled probability given $\pre_t$,
by the deletion rule. Hence agreement in $Z,V$
at the indicated widths gives agreement in the
two corresponding variables of $x_t$ at widths
$2^{o(n)}\rho,2^{o(n)}u$, since $\rho\le u$.
Use the rectangle bound at time $t$, with $J$
first. This proves \eqref{v:angupper}. The bounds
at the sample concern only the angular law given
$\pre_i$ once transferred, so can be required by
mass tests at the angular centre itself.

For (ii) put $p=t+\lf{\lambda m}$.
Use \eqref{v:densitylabel} from $k$ to $p$ since
$L^*$ is a flag label given $\pre_k$. This costs
\[
                  (p-k)b=(s-m)b+\lambda m b+O(1).
\]
Given $\pre_p$ the number of possible $D$ costs
only $2^{o(n)}$ on the same bounds as in
Section~\ref{v:transport}, since the flag at time
$t$ still has subexponential size. For each such
label \eqref{v:continued} holds with $p$ in place
of $t$ and $D_0=\Delta_s^{-1}\Lambda_{ip}$.
Its diagonal ratios on $\beta\in\Phi$ now have
moduli
\[
                     d'_\beta=2^{-\lambda m w_\beta+o(n)} .
\]
The left multiplier and inverse are still of
subexponential size, by evaluation at one allowed
input, since diagonal conjugation is contracting.

On the $J$ quotient, first apply the diagonal
conjugation to $\pi_J(x_p)$, then the left
multiplier. Before the latter change of coordinates
the entries lie in a box with widths at most
$2^{o(n)}d'_\beta$. After the change, with Lipschitz
bound $2^{o(n)}$, the number of $\rho$-cells
therefore costs at most
\[
      2^{o(n)}\prod_{\beta\in J}\frac{d'_\beta}{\rho}
           =2^{m(\chi |J|-\lambda W_J)+o(n)} .
\]
The choice of $\chi$ ensures that all these ratios
are large. For each such cell the possible $V$
lie in $2^{o(n)}$ cells of width $\delta$. Indeed
undo just the left multiplication on the $J$
quotient, at cost $2^{o(n)}$ in precision. Within
the larger quotient the remaining entry before
left multiplication ranges in an interval of
length $2^{o(n)}d'_\alpha=2^{o(n)}\delta$. The
$J$ entries and this one entry determine the
larger section by a polynomial map. To see this,
use the factorization in \eqref{v:character} and
multiply a $J$ representative by $I+uE_\alpha$
before taking the larger section, with $u$ the
extra entry. Reapply the left multiplication.
This proves the cell count. Adding the density cost
and using $\lambda(b-W_J)=c_a f$ proves
\eqref{v:anglower}.
\end{proof}

\section{Estimating the shared coordinate}\label{v:share}
We keep the notation of Section~\ref{v:angular}.
In addition to $S_0$, use the proxies of
Lemma~\ref{v:recover} for $Z$ at width $\rho$ and
\[
                         U_{i,a}-\beta_* V
                                  \quad\text{at width }\delta .
\]
Let $S$ include the three readings. All are determined
by $\pre_i,Q,D$. We claim
\begin{align}
 -\log p_i(D,S)&\ge s b+m\{C_I+\chi |J|
                            +c_a\min(1,e+f)\}-o(n), \label{v:start}\\
 -\log p_k(D,S)&\le(s-m)b+m\{\chi |J|+c_a f\}+o(n).
                                                        \label{v:finish}
\end{align}
The second assertion follows from \eqref{v:anglower}.
Indeed, given $\pre_k,L^*$, on the retained data
there are only $2^{o(n)}$ possibilities. Use
\eqref{v:udifference} for $S_0$ and for the extra
point coordinate $a$, also at its natural width
$\delta$. The multiplier $\beta_*$ is known given
the prefix and $D$ and has size at most $2^{o(n)}$.
The proxies change the count by at most fixed factors.
Use the sampled conditional count and then drop
$L^*$ from the joint probability, keeping $D$.

\subsection{A random ratio}
For \eqref{v:start} we estimate collisions of two
tails after the same first $i$ letters. Both tails
are independent draws from the same conditional
law given the marks after $i$. We use probability
averaged over the pairs before $i$, including
their marks. Since the remaining tail law given
$\pre_i$ depends only on the tail marks, the
second draw indeed calculates the conditional
mass in \eqref{v:start}.

The absolute value of the multiplier in
Section~\ref{v:remove} is
\begin{equation}\label{v:logs}
 |\beta_*|= |q_{\alpha a}(T_i,x_0^*)|\,2^L,\qquad
 L=\log|\Lambda_{i,h}/\Lambda_{i,k_0}|-
             \log|\Lambda_{i,a}|-s w_\alpha
\end{equation}
for $\alpha=(h,k_0)$. We have $L=o(n)$ because
$t=\lambda i+O(1)$. Use the end splitting of
Section~\ref{r:scales}. Fix the first $\lf{i/3}$ letters
and use a predetermined number of independent
successive positive determinant return blocks
in the middle, leaving a right end of length
between $\zeta i$ and $3\zeta i+O(1)$ except with
exponentially small probability. One chooses the
number to have total mean middle length
$(2/3-2\zeta)i+O(1)$. For each possible remaining
length use an independent right end. In an upper
estimate on events, first obtain the necessary
conditions on the actual path and then drop the
condition on the middle length. This costs at most
a factor $O(n)$ from summing lengths.

For these fixed ends and the independent middle,
the following estimate is uniform in the interval
$H$, for some $\gamma>0$,
\begin{equation}\label{v:smallinterval}
             \pr_{\rm mid}(L\in H)\le C |H|,
                   \qquad 2^{-\gamma i}\le |H|\le1 .
\end{equation}
Use only right ends with condition number bounded
by $2^{C_0\zeta i}$ as in Section~\ref{r:logwalk}.
In fact, on the trace-free part of the diagonal
logarithms the coefficient of $L$ is
$\ve_h-\ve_{k_0}-\ve_a$ restricted to the sum-zero
space. This is nonzero since the entries are
integers summing to $-1$ in dimension at least two.
The scalar part of the log determinant is an
arbitrary additive mark. The characteristic
function estimate in Section~\ref{r:logwalk}, using the
full flag extension of the twist from
\cite[\S8.4]{A} based on Li \cite[Theorem~1.7]{Li},
therefore gives exponential decay in $i$ at
frequencies from a large constant to $2^{\gamma' i}$
for some $\gamma'>0$. Majorize the interval by a
translated smooth bump at scale $|H|$ and integrate
below, inside and above that frequency range, as
in Section~\ref{r:scales}, taking $\gamma$ small. The
centring term in \eqref{v:logs} remains fixed.

The derivative coefficient in \eqref{v:logs} can be
frozen at the left end with exponentially small
error. Indeed $T_i,x_0^*$ and their counterparts
from the left end are exponentially close to the
output by Section~\ref{v:past}. Use the same initial
frame. Freeze $\xi_i$ by the leading right singular
flag of the right end. This gives exponentially
small error up to row signs, as in Section~\ref{r:application},
on an event holding eventually almost surely.
All such approximations are used as restrictions
before averaging. For the same physical $D$ we
thus have exponentially accurate approximations
to $Z,V$ by the coordinate comparison of
Section~\ref{v:past}. The $U_i$ coordinates have
the same accuracy on bounded charts. We may take
$\epsilon$ small enough that all these errors
are negligible at the narrowest widths, also
after multiplication by $2^{o(n)}$.

\subsection{The collision bound}
Keep the first tail fixed after fixing the ends,
the initial reference and the marks of the two
tails. On a match, in the frozen frame the second
tail has the same $D$ and satisfies
\begin{align}
  |\Delta U_{i,a'}|&\le C2^{-mc_{a'}}\quad(a'\in I),
                   & |\Delta Z|&\le C\rho,\notag\\
  |\Delta U_{i,a}\pm q\,2^L\Delta V|&\le C\delta ,
                   & |L|&\le\eta m .                 \label{v:collide}
\end{align}
Here $q$ is the frozen coefficient in absolute
value, bounded above and away from zero, and
$\eta>0$ is arbitrarily small. Impose all
rate tolerances before averaging. The finite
ambiguities of signs cost fixed factors.

We spell out the mass restriction used with the
second tail. For dyadic radii $\delta\le u\le1$,
up to constant enlargements of the range, require
at its frozen centre, in the same $D$, the mass
bound
\begin{equation}\label{v:shellmass}
    2^{-sb-m C_I+o(n)}\rho^{|J|} u^{e+f}
\end{equation}
for rectangles of the widths in the first line
of \eqref{v:collide} and widths $C'u$ in both
$U_{i,a},V$, with sufficiently large fixed factors.
The measure tested is the unnormalized tail law
given its marks on slightly enlarged bounded
charts in the frozen frame. The point restrictions
in this test are specified just below. In particular
the test must not depend on the middle.

Here are details justifying this last requirement.
In the actual frame impose at the second tail the
angular mass tests \eqref{v:angupper}, and also the
conditional point rectangle bounds given the full
flag from Section~\ref{v:inputs}. For the latter use
$U_{i,I}$ first and $U_{i,a}$ last, with respective
widths $C2^{-mc_{a'}}$ and $Cu$. These give an
upper mass bound $2^{-m C_I+o(n)}u^e$ since $r>C_I$.
The bounds here are for the full conditional point
law given the flag. As in Section~\ref{r:probability}, one obtains
them from bounds on a restriction by comparing
neighbouring full cells to the sampled restricted
cell, at each tuple of dyadic depths. The expected
ratio under the restriction is bounded by the number
of neighbours. The sum of the probability losses
is arbitrarily small with a large fixed constant
and any positive exponential slack in the sum of
the depths. This argument applies with the whole
flag in the conditioning data.
Transfer these \emph{point} tests to the frozen
frame, testing the conditional point law given
the full physical flag on enlarged fixed compact
charts. They still hold with enlarged losses, by
exponential accuracy in all the coordinates, also
for comparison points in the enlarged charts.
Let the restriction in \eqref{v:shellmass} include
passing these frozen point tests. They are tests
on points, with a fixed flag, and use only the
frozen frame, scales and tail marks.

In a frozen rectangle recenter the point conditions
at a passing point for each flag separately, at
twice the widths. Their conditional probability
is thus at most $2^{-m C_I+o(n)}u^e$. The angular
conditions on flags in this rectangle cost at
most \eqref{v:angupper} at the second centre, again
by the enlarged bounds and exponential accuracy
in the one label. Integration over flags gives
\eqref{v:shellmass}. This verifies that the retained
second samples satisfy the frozen mass tests.
The tests themselves are defined entirely in
the frozen variables. One can use a finite
sequence of increasing fixed chart and width
bounds, applying each estimate on the next
enlargement. At the outer radius take the entire
fixed bounded range for $U_{i,a},V$.

For fixed frozen tails put $u$ comparable to the
maximum of the last two differences, enlarged to
at least $\delta$. For $u$ larger than a constant
multiple of $2^{2\eta m}\delta$, a hit in the
second line of \eqref{v:collide} has derivative
in $L$ of magnitude at least $c2^{-\eta m}u$.
There is only one monotone interval for each
sign. Hence, by \eqref{v:smallinterval}, the
probability is at most
\[
                      C2^{O(\eta m)}\delta/u .
\]
We can enlarge the interval in this bound to
the allowed minimum length by taking $\epsilon$
small. For smaller $u$ use the trivial bound.
Integrate on dyadic shells in the second tail,
using \eqref{v:shellmass} recentered at a passing
point if the shell meets one. The part above
unit size is one outer shell. This yields
\[
    2^{-sb-m C_I+o(n)}\rho^{|J|}
                     \delta^{\min(1,e+f)}
\]
by summing the geometric bounds, absorbing
polynomials and the arbitrarily small losses.
The estimate is uniform in the frozen first tail.
No enumeration of the possible $D$ is necessary
since $D$ is fixed by this tail independently of
the middle.

Finally the estimate is for the mean probability
of a match with a retained second draw, on the
good data for the first draw. By Markov's inequality
with a further arbitrarily small exponential loss
and summation over times, it gives the sampled
upper bound on $p_i(D,S,\text{retained})$.
Use the deletion rule on the same retained first
samples. This proves \eqref{v:start}.
Equations \eqref{v:start}, \eqref{v:finish} and
\eqref{v:indirect} now give the gain per letter
\[
       b+C_I+c_a(\min(1,e+f)-f)
              =\min\{j,b+C_I+c_a(1-f)\}
\]
up to the prescribed error, proving \eqref{v:blockgain}.

\section{Putting the intervals together}\label{v:sum}
We finish the proof of Theorem~\ref{v:vector}.
Take a fixed interval $[0,A_0]$ beyond which
$H=0$. Delete small neighbourhoods of zero and
the finitely many breaks in Proposition~\ref{v:cases}.
Subdivide as there, keeping a finite number of
closed intervals with strict margins, at a total
loss of arbitrarily small length. On type (i)
intervals use \eqref{v:first}. We give the choices
of times and restrictions for the other intervals
explicitly.

On a type (ii) interval take $t/n$ near the
fixed strict value of $B$ from
Proposition~\ref{v:cases}. We need no dimension
estimate at $t$ in this case. On a type (iii)
interval take $t=\lf{\lambda i}$ at each chosen
start. Thus the charges at the exchange agree
up to $O(1/n)$. Use blocks with starts a little
over $\epsilon n$ apart. For instance mark points
in the interval spaced $3\epsilon n/2$ apart
in index units, moving each by at most
$\epsilon n/8$ to a retained time, with margins
at each end. Use consecutive selected times
as starts and ends. This leaves $O(\epsilon n)$
indices uncovered per interval, and gives the
bounds on $m$ of Section~\ref{v:block}.

To justify the choices, take $\epsilon$ small
after the finite subdivision and rate margins.
All estimates requiring a sufficiently small
$\epsilon$ in the proofs use exponential errors
from fixed rate gaps or the fixed end splitting,
and widths with exponents bounded by a fixed
constant times $m$. For this $\epsilon$, set
the desired error per block, then take sufficiently
accurate tests and sufficiently large fixed
input bounds. The eventual almost sure estimates
for densities, logarithmic rates, probability
comparisons, freezing, the compatible lists and
collisions hold simultaneously, or on the
indicated endpoint restrictions. The remaining
requirements on endpoint samples are the compact
chart and uniform ball estimates at $i,k$ and
at $t$ for \eqref{v:angupper}. These are stationary
tests with arbitrarily small failure probability.
For each fixed type (iii) interval the map
$i\mapsto\lf{\lambda i}$ is injective. Hence
by the ergodic theorem the number of excluded
$i$ is less than $\epsilon n/10$ for large $n$,
taking the probability sufficiently small in
terms of the entire time range. Apply this also
to the ordinary restrictions, with losses chosen
for their finite union. Thus the required endpoints
exist. All comparisons have been made before
this sample-dependent choice. There is no use
of pointwise convergence at an arbitrarily
prescribed moving tail.

Across gaps use \eqref{v:sample} with constant
coarser label, and at the last time use that
a cell probability is at most one. Summing
\eqref{v:first} and \eqref{v:blockgain} gives
\[
      \liminf_{n\to\infty}
       \frac{-\log p_0(Q)}{n}
           \ \ge\ \int_0^{A_0}\min(j,-H'(A))\,dA .
\]
Here for each fixed subdivision and $\epsilon$
we first send the log estimate losses to zero.
The integrand is bounded by $j$, so we can then
send $\epsilon$ and the deleted lengths to zero.
Equation~\eqref{v:integral} and the upper bound
prove the assertion on compact generic patches,
hence on the whole restriction. Disintegrating
over marks gives the almost sure conclusion.

\paragraph{Why another argument is needed.}
The area of difficulty with repeated charges is
visible in \eqref{v:records}. At a single exchange
we obtain a single mixed coordinate in addition
to the common records. At simultaneous exchanges
the random coefficients can depend on the same
diagonal logarithms. The scalar bound
\eqref{v:smallinterval} applied separately to each
one would not justify multiplication of the
probabilities. Instead we change the lengths of the blocks.

\division{ties}{Coincident charges}{Several exchanges at once}
When several directions have the same price, their
actual lengths need not coincide. We choose angular times using
these lengths and track the precision transferred between blocks.
This finishes the proof of the forward formula.

\section{Allowing repeated charges}\label{v:resonance}
We now prove the unrestricted form of the result.
The proof uses the local estimates above with
a different accounting of angular precision. In
particular the argument up to Section~\ref{v:sum}
uses only the earlier chapters and the stated companion
results if one only needs the nonresonant case.

\begin{thm}\label{v:allranks}
Theorem~\ref{v:vector} holds without either of
the additional conditions (i) and (ii) on the
spectrum. Use exactly the same optimization
\eqref{v:answer}.
\end{thm}

When forming ranks we allow every ordering inside
a weight tie. A change of flag basis adds only
strictly cheaper positions within its type at
positive prices, so these ranks are still intrinsic.
In the proof, however, only orders realized by
actual differences of logarithms will be used for
elimination.

\paragraph{Plan.}
At leading order there can now be several exchanges
at precisely the same ratio of prices. We separate
their actual times by using a much shorter block,
of length
\[
                             m=\lf{n^{1/5}}.
\]
Two candidate exchange times can involve the
lengths of two different products, which can
share a long initial segment. We prove an
occupation bound for the difference. Outside
a set of indices of density zero, the gap to
any other exchange is much larger than $m$.
The local calculation then uses only one
shared coordinate.

This raises a new problem. The angular partition
at the beginning of such a block can cost order
$n$ in log probability. A relative error tending
to zero in this number, multiplied by $n/m$
blocks, need not even be of order $n$.
We keep the partition through consecutive blocks.
A comparison of conditional probabilities lets
us use the actual future angular frame for each
local calculation, paying a total error $o(n)$.
At each change of partition we show that its
new precision was already present in the reading
together with the previous partition.

\subsection{Short increments and a concentration bound}
Put
\[
 P_a(l)=-\log|\Lambda_{l,a}|,\qquad
 W_\alpha(l)=P_h(l)-P_k(l),\quad\alpha=(h,k).
\]
We distinguish the time-dependent $W_\alpha(l)$
from the constant weight sum $W_J$ of a set.
For fixed $C_0$ sufficiently large, almost surely
for all $0\le l<l'\le C_0n$,
\begin{equation}\label{v:short}
 |P_a(l')-P_a(l)-c_a(l'-l)|
              =O(\sqrt{l'-l}\log(n+2)+\log^2(n+2)).
\end{equation}
Indeed each prefix sum over $a$ is an exterior log
norm on the row flag with a possible determinant
term. By the centering argument of
\cite[\S\S5.3,7.1]{A}, after removing the mean it is
a martingale sum plus a bounded continuous
coboundary. The differences have uniformly
bounded conditional exponential moments.
The conditional moment generating function
of a centred difference is at most $e^{C u^2}$
for $|u|$ small by Taylor expansion. Iterating
and taking $|u|$ the smaller of a small constant
and a constant times the desired deviation
divided by the length gives \eqref{v:short} by
a union bound and summation. In particular
the error on intervals of length $O(m)$ is
$o(m)$ uniformly. By the power tails the tail
charts and positions along this range have
polynomial bounds almost surely.

We need the following uniform estimate. Take a
fixed nonzero real linear functional $L$ on the
diagonal logs with $L(c)=0$. Starting with any
fixed row flag, for $N\ge1$, $R\ge1$ and $y\in\R$,
\begin{equation}\label{v:antic}
       \pr\{|L(P(N))-y|\le R\}
                 \le C(R^2/N)^\gamma
\end{equation}
for some $\gamma>0$. Here $P(N)$ denotes the
vector of logs.

\begin{proof}
The stationary variance of the centred martingale
difference is positive. Otherwise $L(P(N))$ is
a bounded continuous coboundary on stationary
paths, hence also at positive determinant returns.
As $L(c)=0$ and $\sum c_a>0$, the functional
is nonzero on the trace-free space. Thus the
high frequency estimate of Section~\ref{r:logwalk}
applies to this combination of exterior log norms
on the normalized transpose returns with the
remaining log determinant term as a mark.
At a fixed sufficiently high frequency, multiply
the exponential by the terminal phase cancelling
the coboundary. Its conditional mean given the
starting flag has modulus one for almost every
starting flag and all return counts. Approximate
that continuous terminal phase uniformly within
$1/4$ by a Lipschitz function. The exponential
bound of the cited lemma as the return count
tends to infinity is a contradiction. This
argument works for real coefficients, which are
needed here.

As in Section~\ref{r:scales}, the conditional variance
of one martingale difference is continuous in
the starting flag. Its Ces\`aro averages under
the row transition converge uniformly to the
positive stationary mean, by compactness,
the Feller property and uniqueness. Thus for
some fixed block size, the martingale increments
over blocks of that size have conditional variance
in $[v,V]$ for some $v>0$ and uniformly bounded
fourth moment, for every starting flag.

Here is a direct proof of the required small-ball
estimate. It is useful to allow the centre to
depend on the past. Write $D$ for a block increment.
For fixed $L_0$ large enough we have, conditionally,
\[
 \E D=0,\qquad \E D^2\le V,\qquad
 \E\min(D^2,L_0^2)\ge a=v/2.
\]
Indeed the discarded second moment is at most
$\E D^4/L_0^2$. The calculation also applies
to unbounded jumps subject just to these three
conditions. See \cite[Theorem 1]{GPZ} for a
power bound when the jumps are bounded by the
target radius.

Use $H_s(x)=s/(s+x^2)$, with
$s\ge\max(1,64V,32L_0^2)$. Putting $t=x+y$ gives
the identity
\[
 (s+x^2)^2(H_s(t)-H_s(x)-H_s'(x)y)
           = y^2(x^2-Q),\qquad Q=\frac{(s-xt)^2}{s+t^2}.
\]
Completing a square gives
$(x^2+Q)(s+2t^2)\ge s^2$. Therefore
\[
 y^2(x^2+Q)\ge \frac{s^2\min(y^2,L_0^2)}{s+4x^2+4L_0^2}
     \ge (s/2-3x^2/8)\min(y^2,L_0^2).
\]
For the first inequality use $2t^2\le 4x^2+4y^2$
and multiply out. For the second use
$(s/2-3x^2/8)(9s/8+4x^2)\le s^2$ when the first
factor is positive. With the current offset $x$
known, bounding $3x^2\min(D^2,L_0^2)/8$ by
$3x^2D^2/8$ gives
\begin{align*}
 \E H_s(x+D)
 &\le H_s(x)+\frac{19V x^2/8-as/2}{(s+x^2)^2}\\
 &\le \left(1-\frac{a}{2(s+3V)}\right)H_{s+3V}(x)\\
 &\le \left(\frac{s+3V}{s+6V}\right)^{a/(6V)}H_{s+3V}(x).
\end{align*}
For the middle step clear denominators and use
$(5V/8-a/2)(s+x^2)\ge 57V^2/8$.
The last step uses $\log_e(1+u)\le u$.
Start at the terminal end with $s$ at least the
squared radius and just large enough for the
conditions above. The function is at least
$1/2$ on the target. The factors telescope, and
after $k$ blocks the bound is
$2((s+3V)/(s+3V(k+1)))^{a/(6V)}$.
A leftover piece at the beginning can be
conditioned upon. Enlarging the radius by a fixed
constant for the bounded coboundary proves
\eqref{v:antic}.
\end{proof}

\subsection{Resolving simultaneous crossings}\label{v:resolve}
We work with $i/n$ in a compact interval of
positive numbers. The following exceptions have
size $o(n)$ almost surely.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The equality of two distinct nominal weights
can leave their actual logs at $i$ within
$C n^{1/3}$ of each other. We exclude such $i$.
This applies also to two flag weights at
$\lf{\lambda i}$ for any of the finitely many
fixed ratios $\lambda\ge1$ in use.
\item Fix $\lambda\ge1$. For each pair satisfying
$c_a=\lambda w_\alpha$ form
\begin{equation}\label{v:offset}
        h_{a,\alpha}(i)=
             \frac{P_a(i)-W_\alpha(\lf{\lambda i})}{w_\alpha}.
\end{equation}
Exclude $i$ for which two distinct such offsets
are within $C n^{1/3}$. If $\lambda=1$ exclude also
offsets this close to zero.
\end{enumerate}
Here $C$ may be any fixed constant. In (a) the
difference is a nonzero linear functional of zero
drift, so \eqref{v:antic} applies. For (b) with
$\lambda>1$ condition on the first $i$ steps and
the initial reference, without conditioning on
future marks. The remaining difference up to
$\lf{\lambda i}$ uses a nonzero difference of
normalized roots, of drift zero. Indeed the roots
must be distinct since the $c_a$ are distinct.
Use \eqref{v:antic} with the offset from the
conditioning. At $\lambda=1$ the functionals for
the individual offsets have coefficient vectors
\[
                   (\ve_a+\ve_k-\ve_h)/c_a.
\]
They are nonzero and distinct. Their coordinate
sums first distinguish the point index, then the
root is determined. Use \eqref{v:antic} directly.
In all cases the mean excluded fraction decays
by a power of $n$. Markov's inequality and summation
over dyadic $n$ suffice, enlarging the interval
of indices and radii by fixed factors to cover
intermediate $n$.

It is convenient to replace $P_j$ by continuous
piecewise linear functions $\bar P_j$ with slopes
$c_j+o(1)$ uniformly, at cost $o(m)$ in sup norm
on the range. Interpolate at multiples of
$\lf{n^{1/10}}$ using \eqref{v:short}, extending
the range slightly at the end. Define
$\bar W_\alpha$ by differences. In a window
$|t-\lambda i|\le C\sqrt n\log(n+2)$ we have
\begin{equation}\label{v:localprice}
 \bar W_\alpha(t)=W_\alpha(\lf{\lambda i})
        +w_\alpha(t-\lambda i)+o(n^{1/3})
\end{equation}
by \eqref{v:short}. Thus all crossings
$\bar W_\alpha(t)=\bar P_a(i)$ belonging to
one nominal ratio occur at offsets
$h_{a,\alpha}(i)+o(n^{1/3})$. The window contains
them all for some $C$, by the uniform estimates
and the positive slopes. Outside the exceptional
indices they are separated by more than a fixed
multiple of $n^{1/3}$. Equal nominal flag weights
are separated throughout this window as well.
All these assertions are unchanged if the
associated integer times are moved by bounded
amounts. At a chosen crossing use the sharper
fact that the \emph{actual} charge difference
in log units is $o(m)$, by the uniform interpolation
error and rounding. We used \eqref{v:localprice}
only to separate it from the other crossings.

\section{Choosing actual angular times}\label{v:choose}
Use the same convex function \eqref{v:profile}
and break the $A$ axis into finitely many open
pieces as before. Coincident event lines are now
kept as one line. Stay on compact subintervals
away from endpoints. Between lines one may have
groups of flag positions of the same weight. Their
total pivot weight is independent of their internal
order by the rank jump of the group.

The following two kinds of subintervals suffice,
up to discarded lengths as small as desired.
\begin{itemize}
\item A flat minimum allows a strict choice $B>A$
inside it, avoiding all point--flag and threshold
events. If the first drop across $b$ is at a
flag threshold $B_0=1/w$, use instead a strict
choice just to the left. Use these rules also
when reaching exactly $b$. By subdividing, we
can take $B$ constant on the subinterval, with
positive margins at all nonpersistent inequalities.
Here $W_J\ge b$ and $G=b+C_I$ as in type (ii).
Call this a constant piece.
\item Otherwise the minimizing line is $B=\lambda A$
with $\lambda\ge1$. For $\lambda>1$ the active
flag weight drops strictly across $b$ there.
For $\lambda=1$ it is strictly below $b$
immediately to the right. These include the
case with no crossing at all at $B=A$.
Call this a moving piece.
\end{itemize}
The descriptions follow by following the slope
$b-W_J$ exactly as in Proposition~\ref{v:cases}.
On a moving piece the value of $G$ can be
computed with \emph{any} pivot choice obtained
by breaking ties on that line, respecting the
strict nominal comparisons. For the active sets
$I',J'$ it is
\begin{equation}\label{v:independentrank}
           G=(1-\lambda)b+C_{I'}+\lambda W_{J'} .
\end{equation}
Indeed all positions tied on the line have the
same derivative of their charge along it, so
this sum does not change. We avoid the isolated
points with a threshold on the moving line.

On a constant piece use one integer $T$ close
to $Bn$ at which all actual flag charges of
equal nominal weight are separated by more than
$n^{1/3}$. One can take $T=Bn+o(n)$ by
Section~\ref{v:resolve}. The actual point set and
the total flag weight are the prescribed ones.

\subsection{The moving choice}
On a moving piece let the point charges in log
units be $\bar P_a(i)$ and the flag charges be
$\bar W_\alpha(t)$, with cutoff $n$. For each
real $i$ choose the first $t\ge i$ at which the
weight sum of the active flag pivots is at most
$b$, using the order just to the right in $t$.
Here the weight sum uses the original $w_\alpha$,
not the charges. We need only consider the window
in \eqref{v:localprice} about $\lambda i$, including
the lower boundary $i$ when $\lambda=1$.
By the strict weight inequalities on the two
sides, or just to the right when $\lambda=1$,
the choice exists in this window. For integer
$i$ denote its value rounded to a nearest integer
by $\tau_i$, always at least $i$.

For $i<k$ in the piece,
\begin{equation}\label{v:liptime}
              \tau_k-\tau_i=\lambda(k-i)+o(1)(k-i)+O(1)
\end{equation}
uniformly. Here is a justification that also
handles collisions in the ordering at exceptional
indices. A flag moving earlier past a point can
only increase the total active flag weight or
leave it unchanged. If the two pivots compete,
the earlier of the two is chosen. All following
rank jumps are unchanged by the swap. A swap of
two flags of the same nominal weight has no effect
on the sum. There are no other flag swaps near
the moving line. These rules apply to simultaneous
reorderings by successive adjacent swaps, using
only pairs whose relative order changes.

In particular for fixed $i$ the weight sum is
nonincreasing in $t$ near the line. Along
$t=t_0+(\lambda+\delta_n)(i-i_0)$ all competing
flag charges increase faster than their paired
point charges, for some $\delta_n\downarrow0$,
by the uniform slopes. Along the corresponding
line of slope $\lambda-\delta_n$ they all
increase more slowly. Use a fixed small
neighbourhood in price units of the whole
compact line segment, where competing pairs
can only have the nominal ratio $\lambda$ and
there are no threshold events. The two comparison
lines from a chosen time stay in this neighbourhood.
Consequently the first crossing at $k$ is squeezed
between their values, by starting just above and
just below the crossing at $i$. The lower comparison
when the choice at $i$ is the endpoint $i$ follows
instead from $\tau_k\ge k$, since then $\lambda=1$.
If a lower comparison line has already left the
region $t\ge i$, the endpoint bound suffices there
too. This proves \eqref{v:liptime} after rounding.

Outside the exceptional indices of
Section~\ref{v:resolve}, either $\tau_i=i$ and the actual
active flag weight at the natural order is at most
$b$, or $\tau_i-i\gg n^{1/3}$ and there is a single
exchange of the type \eqref{v:exchange}. Indeed the
order can only change across $b$ at a flag--point
crossing. At this crossing the two adjacent charges
agree up to $o(m)$ and every other gap is
$\gg n^{1/3}$. The point and flag are both active.
We can put either one first. With the common
sets $I,J$ we have
$W_J\le b\le W_J+w_\alpha$. Formula
\eqref{v:independentrank} gives \eqref{v:exchange}.
In the endpoint case the same formula gives
$G=C_I+W_J$. Thus we may use the actual orders
even if the identities of the pivots vary from
one short block to the next.

\section{Precision shared by consecutive blocks}\label{v:shared}
We give the probability argument in detail.
Throughout this part a short block has length
$m$ unless otherwise stated, and integer endpoints
are at most $C_0n$. An $o(m)$ estimate on a block
allows arbitrarily small fixed multiples of $m$
on retained samples, with the choices described
in Section~\ref{v:jointend}. Estimates in a sum
will be stated as such.

\subsection{Using the actual diagonals}
Form a label $\mesh_t$ on the original flag in
the initial reference chart by \eqref{v:tile},
using for the diagonal the entries
$2^{-\lf{P_a(t)}}$ instead of the nominal ones.
Use a default on the null exceptional set of
nontransverse flags. For $i<t$ use also
$D_i(t)$ on the physical tail flag at $i$ as
in Section~\ref{v:past}, with exponents
$\lf{P_a(t)}-\lf{P_a(i)}$. When using this
second label we will have $t-i\gg n^{1/3}$.
The choice of rounded exponents is made by
the following convention.

In every probability comparison first specify
the integer times and each rounded exponent
vector as deterministic indices. For each such
choice the label is formed using just the
specified diagonal, not information about the
future of the walk. There are polynomially many
index tuples, since all entries have size $O(n)$
on the rate bounds and only a fixed number of
vectors are used at once. Apply the simultaneous
estimates to this family, then evaluate them on
the path at the actual times and vectors. We
never assign probability to an entire random
sequence of choices. Each occurrence of a given
time on a path uses the same absolute label
and the same deterministic index in its
probability calculation. This permits telescoping.

Write $I_l(U\mid V)=-\log p_l(U\mid V)$ for
sampled surprise, omitting $V$ if empty.
The elementary comparisons in Section~\ref{v:prob}
give also
\begin{equation}\label{v:more}
 I_l(U\mid V)\ge I_p(U\mid V,Z)-O(\log(n+2))
                             \qquad(l\le p)
\end{equation}
for arbitrary extra data $Z$. The ratio of
the corresponding probabilities in this order
has expectation at most one by conditioning
on $\pre_p,V,Z$.

Here are geometric consequences of the rounded
diagonals, valid simultaneously on the almost
sure polynomial chart bounds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $I_t(\mesh_t)=o(m)$. For $u\ge t$,
$I_l(\mesh_t\mid\mesh_u)=o(m)$ for every $l$.
Also $I_l(\mesh_u\mid\mesh_t)\le C(u-t)+o(m)$
uniformly.
\item For $l\ge i$ the labels $\mesh_t,D_i(t)$
determine each other given $\pre_l$ up to
$2^{o(m)}$ possible values on the retained data.
In particular one can replace one by the other in
sampled surprises or conditioning, at cost $o(m)$.
\end{enumerate}
For the first assertion, the diagonal ratios between
the actual and rounded matrices are bounded in both
directions. The normalized relative difference of
two possible outputs given $\pre_t$ is therefore
polynomially bounded by their time $t$ coordinates.
For the second and third assertions in (i) use
\eqref{v:short}. The log ratios of the two widths in
the expanding direction are at most $C(u-t)+o(m)$,
and in the reverse direction at most $o(m)$, by
the positive nominal rates and the uniform increment
bound. Counting integer matrices as in
Section~\ref{v:transport} gives the claims. For (ii)
the relative difference conjugates exactly by
$\Lambda_i$ from input to output, so normalized
coordinates at the two ends differ in relative
matrices by diagonal conjugation with bounded
factors. The frame change inside the input uses
Section~\ref{v:past}. Its upper entries are
exponentially damped in $t-i$ and all chart bounds
here are polynomial. The same integer counts
apply. Use the sampled count and \eqref{v:more}
to pass to arbitrary additional conditioning.

\subsection{Coarse costs and fine increments}\label{v:inc}
For times bounded below by a positive multiple
of $n$,
\begin{equation}\label{v:wholeangle}
                        I_0(\mesh_t)=bt+o(n).
\end{equation}
The upper bound follows from (i) and
\eqref{v:densitylabel}. For the lower bound
predict the whole flag record from the label
at all steps before $t$ except the last $o(n)$,
using the likelihood test in Section~\ref{v:predict}.
More explicitly, with a prefix through $l$ known,
pull back the centre of the label to $l$. The
relative error on the true sample has entries
bounded by a polynomial times the actual diagonal
ratios from $l$ to $t$, by \eqref{v:relative} and
rounding. These are exponentially small in
$t-l$ for $t-l\ge n^{1/10}$ by \eqref{v:short}.
This gives a predictable record for each fixed
label and the true log scores up to negligible
loss, using uniform Lipschitz continuity.
Apply \eqref{v:trial} with the label in place of
$Q$, then use $p_t\le1$ for sampled cell masses.

The same proof gives, for $u-t\asymp m$,
\begin{equation}\label{v:fineangle}
 I_t(\mesh_u\mid\mesh_t)\ \ge\
            \sum_{l=t}^{u-1} L_l^{\rm f}-o(m),
\end{equation}
where $L_l^{\rm f}$ are the actual bounded
\emph{log} scores of one full flag test, with mean
at least $b-\eta$. Use (i) to add the conditioning.
Similarly for $k=i+m$ and $t-k$ larger than
$n^{1/4}$,
\begin{equation}\label{v:stepangle}
   \log\frac{p_k(\mesh_t)}{p_i(\mesh_t)}
                 \ge\sum_{l=i}^{k-1}L_l^{\rm f}-o(m).
\end{equation}
The log errors here are uniform since $n^{1/10}=o(m)$.
No short-interval ergodic theorem with a prescribed
speed is needed.

\subsection{A summable comparison}\label{v:transfer}
Use a grid $i_j=i_0+jm$ in a moving piece and
write $t_j=\tau_{i_j}$. By \eqref{v:liptime},
$t_{j+1}-t_j=(\lambda+o(1))m$. Fix a large integer
$L_0$, independent of $n$. Put $t=t_j$,
$u=t_{j+L_0}$. Omit the last $L_0$ starts.
Define
\[
 E_j=\big[I_0(\mesh_u\mid\mesh_t)-
                     I_t(\mesh_u\mid\mesh_t)\big]_+ ,
              \qquad [x]_+=\max(0,x).
\]
Then
\begin{equation}\label{v:totalerr}
                           \sum_j E_j=o(n).
\end{equation}
Indeed the untruncated difference is bounded
below by $-O(\log(n+2))$ by \eqref{v:more}.
By (i) the first term is at most
$I_0(\mesh_u)-I_0(\mesh_t)+o(m)$.
Sum separately on residue classes modulo $L_0$.
The latter differences telescope. Use
\eqref{v:wholeangle} at the two ends of each
chain. The second terms are bounded below
by \eqref{v:fineangle}, whose sums use the
ordinary ergodic theorem over the same chains.
This gives a limsup for $n^{-1}\sum E_j$ at
most $C L_0\eta$, with $\eta$ arbitrarily small.
The argument is uniform in the grid offset since
the almost sure initial-sum limits have uniform
$o(n)$ errors throughout the chosen time range.

Suppose $l\le t$ and a label $V$ satisfies
\begin{equation}\label{v:finecovers}
                     I_l(V\mid\mesh_t,\mesh_u)=o(m).
\end{equation}
Then
\begin{equation}\label{v:transferformula}
    I_t(V\mid\mesh_t)-o(m)\le I_l(V\mid\mesh_t)
                 \le I_t(V\mid\mesh_t)+E_j+o(m).
\end{equation}
Here is a quantitative form which explains why
one needs accuracy only at the ends of the chains.
Condition throughout on $\mesh_t$ and put $U=\mesh_u$.
Let $h_0$ bound the loss in each use of \eqref{v:more}.
Writing $\Delta_j=I_0(U)-I_t(U)$ with this conditioning,
we have
\[
 \begin{split}
 -h_0\le I_l(V)-I_t(V)
  &=I_l(U)-I_t(U)+I_l(V\mid U)-I_t(V\mid U)\\
  &\qquad +I_t(U\mid V)-I_l(U\mid V)\\
  &\le \Delta_j+ I_l(V\mid U)+2h_0 .
 \end{split}
\]
This proves \eqref{v:transferformula}. Since
$\Delta_j\ge-h_0$, the absolute difference is
at most $\Delta_j+I_l(V\mid U)+3h_0$, and
$E_j\le\Delta_j+h_0$. Restore the conditioning
in the notation. Set
\[
 H_j=I_0(\mesh_{t_j}),\qquad
 S_j=\sum_{a<t_j}L_a^{\rm f}.
\]
For $K$ successive starts suppose the errors in
the upper comparison with $H_{j+L_0}-H_j$, the
lower comparison with $S_{j+L_0}-S_j$ and the
list bound \eqref{v:finecovers} are each at most
$e$. If $|H_j-S_j|\le B_0$ at the first and last
$L_0$ indices of the extended grid, then
\[
 \sum_{j<K}\left(
  |I_l(V\mid\mesh_t)-I_t(V\mid\mesh_t)|+E_j\right)
       \le 4L_0 B_0+K(5e+4h_0).
\]
Indeed $\Delta_j\le(H-S)_{j+L_0}-(H-S)_j+2e$.
The local records and $l$ may vary with $j$.

For use below take $i=i_j$, $k=i+m$, $t=t_j$
and $t'=t_{j+1}$, in the case $t-i\gg n^{1/3}$.
At $l=k$ one can take $V$ to consist of
$\mesh_{t'}$ and grids of $Z,V$ from
Section~\ref{v:angular} at widths $\rho,\delta$,
respectively. Here and below the notation for
the extra scalar entry $V$ is local to those
records. Use $D_i(t)$ with the actual rounded
relative diagonal in their definition.
To check \eqref{v:finecovers}, given $\mesh_t$
list $D_i(t)$ by (ii). In one such label the
normalized flag coordinate differences given
$\mesh_u$ are bounded by
\[
        2^{-(u-t)w_{\min}+o(m)},\qquad
                    w_{\min}=\min_{\beta\in\Phi}w_\beta .
\]
This follows by the actual diagonal transport
from time $i$ to the output, the two roundings,
and \eqref{v:short}. The normalized variables
are bounded or of polynomial size, so this
estimate applies to their polynomial sections.
Choose $L_0$ with $L_0w_{\min}>\chi+1$ for all
the finitely many choices of $\chi$. Part (i)
takes care of $\mesh_{t'}$. This proves
\eqref{v:finecovers} by counting. Equivalently
one may use $D_i(t)$ in place of $\mesh_t$ in
\eqref{v:transferformula}, by (ii) and the chain
rule. The gain is that the potentially long
interval from $k$ to $t$ costs only $E_j+o(m)$,
with \eqref{v:totalerr} controlling the total of
the $E_j$.

\section{Local gains with the actual lengths}\label{v:local}
We verify the changes to the proof of
Sections~\ref{v:remove}--\ref{v:share}. All the
estimates in this section are used away from
the exceptional indices of Section~\ref{v:resolve}
and with the endpoint restrictions specified in
Section~\ref{v:jointend}.

\subsection{Geometry and the two long comparisons}
For a strict order use the log charges
$P_a(i),W_\alpha(t)$ and cutoff $n$. At $t=i$
they are additive on compositions. At
$t-i\gg n^{1/3}$, the charge of a nonzero mixed
bracket is strictly smaller than the sum, by
\eqref{v:short}. The two orders at an exchange
can both be realized for the pivot argument
by moving the interpolated flag time slightly
to either side of the crossing. All other
gaps there are $\gg n^{1/3}$. These facts prove
the same admissibility assertions. In
\eqref{v:model} use the actual rounded relative
diagonal of $D_i(t)$ in place of $\Delta_{t-i}$.
Thus the flag log scales are $W_\alpha(t)+O(1)$.
The point fields approach translations with
errors exponentially small in $t-i$.
Ratios of separated scales are now at most
$2^{-c n^{1/3}}$ for some fixed $c>0$. At an
exchange $|\beta_*|+|\beta_*|^{-1}\le2^{o(m)}$.
Consequently all errors in the proof of
Lemma~\ref{v:recover} are smaller than $2^{-C m}$
for every fixed $C$, for sufficiently large $n$.
Indeed the extra factors from the simple flows
and their compositions are at most $2^{o(m)}$,
and we use bounded inputs. The same estimates
hold for equal times with the actual strict
augmented order.

For the upper bound take generic $0<A<B$ as in
Section~\ref{v:remove}, avoiding all threshold and
point--flag crossings but allowing permanent ties
among the flags. Choose $i=An+o(n)$ with bounded
inputs and $t=Bn+o(n)$ with all same-weight
flag gaps larger than $n^{1/3}$. By
Section~\ref{v:resolve} the choices exist for
all large $n$. The covering estimate has the
same exponent $\mathcal R(A,B)$ since the total
rank jump in each tied group is unchanged and
all charges agree with the nominal ones to $o(n)$
in log units. By (i), (ii) of Section~\ref{v:shared}
and \eqref{v:densitylabel} the label $D_i(t)$
still costs at most $(t-i)b+o(n)$ given $\pre_i$.
Thus the upper bound is unchanged.

We will use the following initial comparison once
per subinterval, at the first selected index $i$
with $t=\tau_i$ or the constant choice of time:
\begin{equation}\label{v:initial}
                          I_i(\mesh_t\mid Q)=o(n).
\end{equation}
If $t-i=o(n)$ this follows from (i) and the
density estimate. Otherwise we verify the
compatibility proof of Section~\ref{v:list} on
the long scale. Use the actual rounded relative
diagonal and all choices of its polynomially
many indices. At intermediate times $l$ separated
by a fixed small fraction of $n$ from the ends
and from the nominal crossings, the active flag
weight is at least $b$. Persistent ties among
flags are resolved by their actual ordering.
Omit $l$ where a pair of equal-weight flags
has gap at most $n^{1/3}$. These have density
zero by Section~\ref{v:resolve}. At all other
times the same search works, with errors tending
to zero, since the pullback of any compatible
flag to time $l$ is still exponentially close
by \eqref{v:relative}. Use the actual order, which
is available given the prefix through $l$.
A skip rule using actual gaps is predictable
as well.

For the log averages with this changing order,
the selected record is piecewise constant with
$o(n)$ changes on these intervals, if skipped
times are counted separately. Indeed outside
the small gaps the order of equal-weight flags
cannot change in one step by \eqref{v:short}.
An ergodic average of a bounded stationary score
minus its mean, selected from finitely many
scores in this way, is $o(1)$ after division of
the sum by $n$. To see this, replace each
centred score by its forward average over $h$
positions at total cost at most a constant
times $h$ times the number of changes and
endpoints. For fixed $h$, bound the remaining
absolute sum by the sum over all scores of
the absolute values of those averages. Use
ergodicity and then let $h$ increase, using
bounded convergence. This estimate is uniform
in the selectors with the indicated bound on
changes. It applies also when small macroscopic
neighbourhoods are omitted, keeping a bounded
number of extra endpoints.
This proves the long compatibility estimate
\eqref{v:compat} with the same arbitrary losses.
The lower mass in \eqref{v:basecost} follows as
for the upper bound just given. Hence
\eqref{v:initial} follows by (ii).

\subsection{Log gain on a fixed label}
Write $i=i_j,\ k=i+m,\ t=t_j$ on a moving piece.
On a constant piece use the same grid of starts
with $t=T$ throughout. We show
\begin{equation}\label{v:shortgain}
 \log\frac{p_k(Q,\mesh_t)}{p_i(Q,\mesh_t)}
       \ge m\min(j,G)-E_j-o(m),
\end{equation}
with $E_j=0$ on constant pieces.
At a good natural endpoint $t=i$ use the augmented
prediction on $[i,k)$. The actual order and
threshold pattern persist there by the gaps and
\eqref{v:short}. This gives \eqref{v:first} to
accuracy $o(m)$ at starts where the stationary
log averages over this block are typical.
Since the label has $I_i(\mesh_i)=o(m)$, adding
it to $Q$ changes both log probabilities by
$o(m)$ by \eqref{v:more}. This proves \eqref{v:shortgain}
in this case.

Otherwise $t-i\gg n^{1/3}$. Put $D=D_i(t)$.
Let $S$ be one of the tests made from $Q,D,\pre_i$
in Sections~\ref{v:block}--\ref{v:share}. By
\eqref{v:sample}, (ii) of Section~\ref{v:shared}
and the chain rule,
\begin{align}
 \log\frac{p_k(Q,\mesh_t)}{p_i(Q,\mesh_t)}
   &\ge \log\frac{p_k(\mesh_t)}{p_i(\mesh_t)}
                 +I_i(S\mid D)-I_k(S\mid D)-o(m).
                                                     \label{v:addstep}
\end{align}
Indeed we may switch $\mesh_t$ to $D$ at both
ends and take $(D,S)$ as the coarser record.
By \eqref{v:stepangle} the first term is at least
$mb-o(m)$ at typical starts. With $S=S_0$ the
proofs of \eqref{v:pklower} and \eqref{v:piupper}
now give
\[
       I_i(S_0\mid D)\ge m\min(r,C_I)-o(m),\qquad
       I_k(S_0\mid D)=o(m).
\]
Here the mass estimate simply includes the
\emph{actual} factor $p_i(D)$ before division.
The estimate on the variation in
\eqref{v:udifference} uses $t-i\gg m$ and the
uniform short rates. This suffices for constant
pieces and for exchanges with $r\le C_I$.

Consider now an exchange, also allowing $r\le C_I$
for the later change of label. Put
$t'=t_{j+1}$, so $t'-t=\lambda m+o(m)$,
and use the same $Z,V,\rho,\delta$ as before.
Let $R$ denote the true grids of $Z,V$ of
widths $\rho,\delta$, without the label $D$.
Put $D^\sharp=\mesh_{t'}$. We have
\begin{align}
 I_t(R\mid D)&\ge m(\chi |J|+c_a f)-o(m),
                                                   \label{v:refinea}\\
 I_t(R,D^\sharp\mid D)&\le
                      m(\chi |J|+c_a f)+o(m).
                                                   \label{v:refineb}
\end{align}
For the first bound use \eqref{v:continued} directly
at $t$ and the rectangle estimate there. The
rounding gives bounded diagonal ratios and the
left multiplier costs at most polynomial factors.
Also $I_t(D)=o(m)$ by (i)--(ii).
For the second use the density comparison from
$t$ to $t'$ and the count at the end of
Section~\ref{v:angular}, now with
$d'_\beta=2^{-\lambda m w_\beta+o(m)}$
by \eqref{v:short}. Including $D^\sharp$ at
$t'$ costs $o(m)$ by (i). The log density over
this block is $b(t'-t)+o(m)$ at typical endpoints
by the stationary log density averages. Thus
the count and the density cost give precisely
\eqref{v:refineb}. Combining \eqref{v:transferformula}
with \eqref{v:refineb} gives
\begin{equation}\label{v:shiftbill}
 I_k(R,D^\sharp\mid D)
       \le m(\chi |J|+c_a f)+E_j+o(m).
\end{equation}
In particular the upper bound in \eqref{v:finish}
becomes
\[
             I_k(S\mid D)\le
                   m(\chi |J|+c_a f)+E_j+o(m)
\]
by the same count conditional on $D,R$.
All the labels used to apply \eqref{v:densitylabel}
are functions of the flag once the earlier prefix
and deterministic indices are given.

\subsection{The lower estimate and the next label}
For $r>C_I$, the collision bound of
Section~\ref{v:share} gives
\begin{equation}\label{v:condstart}
       I_i(S\mid D)\ge m\{C_I+\chi |J|
                         +c_a\min(1,e+f)\}-o(m).
\end{equation}
We detail the uniformity of this application.
At the sampled angular centre use (i) of
Lemma~\ref{v:angularlemma} with $2^{-sb}$ replaced
by $p_i(D)$ and $o(n)$ by $o(m)$. Indeed the
comparison there is exactly
\[
             I_i(R_u\mid D)\ge I_t(R_u\mid D)-O(\log(n+2))
\]
by \eqref{v:more}, where $R_u$ uses width $u$
for $V$, $\delta\le u\le1$. The right hand side
uses the same conditional rectangle proof as
\eqref{v:refinea}. Neighbouring cells are handled
within $D$. The point tests in \eqref{v:shellmass}
are unchanged.

In \eqref{v:logs}, $s w_\alpha$ is replaced by the
difference at $\alpha$ of the specified relative
integer exponents. Thus it is a deterministic
offset for each estimate. The actual log ratio
without its derivative factor is $o(m)$ by the
choice of the crossing and rounding. All fixed
chart and end errors after normalization are
negligible at widths $2^{-C m}$ by
$t-i\gg n^{1/3}$ and the comparison in
Section~\ref{v:past}. The coefficient
$q_{\alpha a}$ is chosen from only finitely many
smooth functions, one per order, so all the
frozen alternatives can be included. For a
given physical label and deterministic profile
the factor $p_i(D)$ is a probability under
the tail kernel given its marks. In particular
it is independent of the middle when the first
tail and remaining marks are fixed. Use
\eqref{v:shellmass} with $p_i(D)$ as the leading
factor and divide the matched mass by this
same number before Markov's inequality. It is
positive at almost every sampled label.
All error factors in the shell calculation are
then $2^{o(m)}$ in the stated tolerance convention.
The polynomial choices of clocks, profiles and
widths are absorbed by the summable error
probabilities $2^{-\eta m}$ for fixed $\eta>0$.
This proves \eqref{v:condstart}. Together with
\eqref{v:addstep} and \eqref{v:shiftbill} it gives
\eqref{v:shortgain} by the same identity as in
Section~\ref{v:share}.

We now show that for a good start in a moving piece
\begin{equation}\label{v:advance}
                I_k(\mesh_{t'}\mid Q,\mesh_t)\le E_j+o(m).
\end{equation}
At $t=i$ the gap information near the endpoint
implies $t'=k$ as well, since all the charges
change by $O(m)$ on the block, with the ordering
and the weight sum unchanged. Then use (i).
For a crossing, use \eqref{v:refinea} and
\eqref{v:more} to lower bound $I_k(R\mid D)$.
Subtract this lower bound from \eqref{v:shiftbill}
to obtain
\[
                 I_k(D^\sharp\mid R,D)\le E_j+o(m).
\]
It remains to read $R$ with the help of the block.
Given $Q,D,\pre_k$, \eqref{v:records} gives $Z$
and the shared coordinate
$U_{i,a}-\beta_* V$ to errors smaller than
all the required widths. By \eqref{v:udifference}
and the precision of $D$, $U_{i,a}$ is now
known to error $2^{-m c_a+o(m)}$ on the retained
data. Since $|\beta_*|^{-1}=2^{o(m)}$, this
determines $V$ to that same accuracy, so
$I_k(R\mid Q,D)=o(m)$ by counting. This argument
is independent of $r$ and uses the shared proxy
even if it was not needed for \eqref{v:shortgain}.
Apply the chain rule, \eqref{v:more} and the
equivalence in (ii). This proves \eqref{v:advance}.
It is the step that avoids charging the entire
past precision on each short block.

\section{Summation in the presence of ties}\label{v:jointend}
We specify the endpoint choices and complete the
proof. Keep the finitely many compact subintervals
chosen in Section~\ref{v:choose}, with discarded
length as small as desired. Fix an arbitrarily small
loss $\eta>0$ in fractions of indices and in
log estimates divided by $m$. Choose the score
tests, uniform chart bounds, rectangle losses
and rate tolerances to this accuracy. In particular
the scales in all the rectangle estimates of
Sections~\ref{v:local} and \ref{v:angular} after the
transfer to the endpoint have depths $O(m)$.
They do not require ball estimates with errors
measured against the much longer interval $t-i$.

The following choices ensure enough good starts.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For each bounded stationary log test and
the integrable log density of the flag, impose
the desired forward average bounds at all lengths
beyond a fixed large integer on a stationary set
of probability arbitrarily close to one. The
ergodic theorem permits this. For \eqref{v:first}
on natural blocks also impose such a bound for
the frequency of omitted chart inputs in the
block. There are finitely many tests including
all relevant pivot sets. Use the same high
probability convention for the fixed bounds on
the inputs and the ball tests.
\item In a moving piece use a grid of spacing
$m$ with a common shift in $\{0,\ldots,m-1\}$.
As $i$ runs over all integers of the piece, bad
starts from Section~\ref{v:resolve} number $o(n)$.
Failures of the stationary restrictions at $i$
or $i+m$ have arbitrarily small upper density.
The same holds for restrictions at $t=\tau_i$.
Indeed the unrounded choice in
Section~\ref{v:choose} increases at least at
rate $\lambda-o(1)$ by the comparison lines
there. Thus the rounded times have bounded
multiplicity, independently of the path. In
a constant piece the restrictions at $T$ are
not needed, except for the gap and rate estimates
already required in its choice. There is no
exchange term in that case. Averaging over grid
shifts now gives one with total length of bad
blocks at most $\eta n+o(n)$ per piece, by
choosing the failure probabilities sufficiently
small. If needed omit a bad initial run to
start at a good index for \eqref{v:initial}.
Omit also the final $L_0$ blocks and the end
roundings. The grid shift and these omissions
are allowed since all sampled estimates and
\eqref{v:totalerr} are simultaneous.
\item For a bad block in the remaining chain,
\eqref{v:sample} still bounds the log gain on
$(Q,\mesh_t)$ below by $-O(\log(n+2))$.
The cost of changing the label is at most
$O(m)$ by (i) of Section~\ref{v:shared},
\eqref{v:liptime} and \eqref{v:more}. Thus the
total error for bad blocks is at most
$O(\eta n)+o(n)$. The constant in this geometric
bound does not depend on the probability
truncations.
\end{enumerate}

In a moving piece, the log increase from
$p_i(Q,\mesh_t)$ to $p_k(Q,\mesh_{t'})$
is at least the increase in \eqref{v:shortgain}
minus $I_k(\mesh_{t'}\mid Q,\mesh_t)$, by the
chain rule. Sum using \eqref{v:advance} and
\eqref{v:totalerr}. On a constant piece there
is no change of label, so use \eqref{v:shortgain}
alone. At the beginning of each chain use
\eqref{v:initial} once, and drop the label at
the end for an upper bound on the logarithm
of the terminal probability. Thus the gain
on $Q$ alone over a piece of length $h$ in
price units is at least
\[
                   n h\min(j,G)-O(\eta n)-o(n)
\]
up to the end omissions already specified.
In gaps use \eqref{v:sample} on $Q$ with constant
coarser label. As in Section~\ref{v:sum}, send
the error parameters and then the measure of
the discarded price intervals to zero.
Equation~\eqref{v:integral} gives the desired
lower bound. Together with the upper bound
in Section~\ref{v:local} and the same passage to
restrictions, this proves Theorem~\ref{v:allranks}.

\addtocontents{toc}{\protect\newpage}
\division{inverse}{Recovering ranks}{Recovering ranks from dimensions}
We now vary the law and hold the unknown map fixed.
A change in a single rank can be realized by a polynomial map.
These examples determine what even infinitely many measurements
can miss. In the other direction, two elementary greedy arguments
give reconstruction with explicit tolerances.

\section{Which ranks can be recovered?}\label{v:inverse}

A dimension measurement in this chapter is one real number, the
ordinary dimension of the image of a stationary pair. We can choose
the system and its probabilities. The map $h$ is fixed and unknown.
All errors are absolute. Each reading may be corrupted separately,
even in response to past queries. We make no sampling assumption
and give no rate for estimating the dimension from finite data.

Use the columns in Section~\ref{v:statement}. Identify a flag
position $(h_0,k)$ with the interval $[k,h_0]$ and call
$J\subset\Phi$ an \emph{ideal} if it contains every nontrivial
subinterval with integral endpoints of any of its members. Write
\[
 E=E(i,J)=\{1,\ldots,i\}\sqcup J,\qquad
 N(E)=\text{maximum rank of the columns in }E,
 \qquad 0\le i\le d.
\]
Call these sets $E$ the \emph{cuts}. A change of basis for the
flag preserves the span belonging to each cut. As in
Section~\ref{v:statement}, all these maxima are attained together on
a dense open set. In a fixed coordinate cell all column subsets
also have simultaneous generic ranks, by analyticity of the minors.
Only the ranks of cuts enter \eqref{v:answer}.

Put $C_d=\binom{2d}{d}/(d+1)$ and
\begin{equation}\label{iv:delta}
 \delta_2=\tfrac12,\qquad
 \delta_d=\frac{d-\sqrt{d^2-4}}2\quad(d\ge3).
\end{equation}

\begin{thm}[Sharp uniform recovery]\label{iv:finiteprobe}
Fix $d\ge2$ and a nonempty connected open set $\mathcal U$
of point--flag pairs. For $0\le\eps<\delta_d/2$ one can choose
$d+2$ invertible affine strict contractions with rational
coefficients and a finite list of strictly positive rational
probability vectors on them such that the following holds.
For every real analytic map on $\mathcal U$ with Euclidean target,
the image dimensions for this list, known to within $\eps$,
determine the complete table $N$. The choice is independent of
the map and its target dimension. The system satisfies the three
hypotheses of Section~\ref{v:statement}, has no exact overlaps and
has all stationary pairs supported in $\mathcal U$.

With adaptive choice from the list at most $(d+1)C_d-1$ measurements
are needed. A fixed list of $O(d^6(d+1)C_d)$ measurements suffices
without adaptation. For $d\ge3$, even exact adaptive measurements
can require at least
\begin{equation}\label{iv:count}
                  \frac{C_d-2}{\binom d2-1}
\end{equation}
queries in the worst case.

The strict error bound is optimal. At equality, even knowing
measurements for all spectra and both information rates cannot
in general distinguish two rank tables. For the ranks $N(0,J)$
alone the sharp bound is $\eps<1/(2\lceil d/2\rceil)$.
For both obstructions one may take polynomial maps in the
same open point--flag cell.
\end{thm}

The lower bounds concern uniform guarantees over domains. We do
not require the polynomial examples to extend through the boundary
of the cell. All three lower bounds allow the full price formula,
including data from marked laws with the appropriate positive-mass
restrictions and their almost sure dimensions. For an individual
choice of $h$ the exceptional set of marks in
Theorem~\ref{v:allranks} can depend on $h$.

The distinction between a point prefix and an arbitrary set of point
columns is necessary. In the lower unitriangular coordinates used
below, the subsets with identifiable generic rank, even with all
exact data, are \emph{exactly} the cuts
(Corollary~\ref{iv:invisible}). Further, for a specified collection
of spectra, Theorem~\ref{iv:criterion} gives the sharp error for any
downward closed list of cuts. We first work directly with
\eqref{v:answer}. The spectral calculation is in
Chapter~\ref{ch:spectra}, and the passage to actual rational
systems is in Chapter~\ref{ch:experiments}.

\section{A single scale of prices}\label{iv:onedual}
Write $\mathcal D(r,b)$ for \eqref{v:answer} with $j=r+b$,
regarding it for now just as a function of two nonnegative
numbers. For $s\ge1$, order the columns by $c_a,s w_\alpha$
and keep the rank increases, without a cutoff. Denote the
resulting ordered list of costs by
$z_1(s),\ldots,z_m(s)$, where $m=N(E(d,\Phi))$.
Let $C_q(s)$ be the sum of the first $q$ costs,
interpolated linearly between integers $0\le q\le m$.
Then
\begin{equation}\label{iv:threshold}
 \mathcal D(r,b)\ge q
       \quad\Longleftrightarrow\quad
 r+s b\ge C_q(s)\quad\text{for all }s\ge1.
\end{equation}
Indeed on the ray $B=sA$ the expression in
\eqref{v:answer} is
\[
             A(r+s b)+\sum_{l=1}^m(1-Az_l(s))_+ .
\]
It is at least $q$ if $r+s b\ge C_q(s)$, by retaining the
first $q$ terms with the last one fractional if necessary,
and removing the positive parts on those terms. If the
budget falls short, use $A=1/z_{\lceil q\rceil}(s)$,
which also works at ties. Prices $A=0<B$ follow by
continuity. The case $q=0$ is immediate.
For the forward calculation one only needs $s=1$,
the ratios $c_a/w_\alpha>1$, and a comparison of slopes
at infinity. Between consecutive events $C_q$ is affine,
and it is continuous by the tie rule. This gives a finite
alternative to the two-price optimization.

The restriction $s\ge1$ matters. In the plane, if
$c_2-c_1\ge c_1$, a scalar map seeing the first point column
has dimension $\min(1,j/c_1)$ whether or not it also sees the
flag. The allowed spectra will matter as much as the budgets.

\section{The exact comparison at a fixed spectrum}\label{iv:comp}

Fix positive $c_1<\cdots<c_d$. Write $z=(r,b)$, and let $W(S)$
be the two sums of weights of the point and flag positions in $S$.
For $\lambda=(A,B)$ with $0\le A\le B$, let $q_e$ be the charge
of column $e$. Thus $\sum_{e\in S}q_e=\lambda\cdot W(S)$.
For any family $\mathcal I$ of subsets containing the empty set,
put
\[
 R_{\mathcal I}(\lambda)
       =\max_{S\in\mathcal I}(|S|-\lambda\cdot W(S)),\qquad
 D_{\mathcal I}(z)=\inf_{\lambda}
       \{\lambda\cdot z+R_{\mathcal I}(\lambda)\}.
\]
For the generically independent sets in a coordinate cell this is
the dimension function. We allow $r,b\ge0$ to vary freely as
numerical budgets. For the inverse problem all optimal tests below
can be taken in the rectangle
\[
       0\le r\le\textstyle\sum c_a,\qquad
       0\le b\le\textstyle\sum w_\alpha .
\]
This restriction is useful when passing to actual laws. We will not
clip arbitrary budgets to the rectangle. A surplus of $b$ can also
pay for point columns in the fractional formulation.

\begin{lem}\label{iv:compare}
For two such families, with no independence axioms required,
\begin{equation}\label{iv:distance}
 \sup_{z\ge0}\big(D_{\mathcal I}(z)-D_{\mathcal J}(z)\big)
     =\max_{S\in\mathcal I}
             \big\{|S|-D_{\mathcal J}(W(S))\big\}.
\end{equation}
The supremum is attained in the rectangle.
\end{lem}
\begin{proof}
The left side is at least the right side since
$D_{\mathcal I}(W(S))\ge|S|$. For the converse let the right
side be $t$. For every $S\in\mathcal I$ and every price,
\[
 |S|\le t+D_{\mathcal J}(W(S))
       \le t+\lambda\cdot W(S)+R_{\mathcal J}(\lambda).
\]
Maximizing and then taking infima at any budget proves the claim.
\end{proof}

For a nonempty subset $E$ let $g_c(E)$ be the largest
$\delta\in[0,1]$ such that some prices give
\begin{equation}\label{iv:margin}
             q_e\le1-\delta\quad(e\in E),\qquad
             q_e\ge1\quad(e\notin E),
\end{equation}
with value zero if infeasible. For the two types of weights write
$p,u$ for the respective maxima inside and $P,v$ for the respective
minima outside. Use zero for missing maxima and infinity for
missing minima. The least possible prices from the outside
conditions are $1/P$ and $\max(1/P,1/v)$. Thus
\begin{equation}\label{iv:local}
                  g_c(E)=[1-\max(p/P,u/P,u/v)]_+ .
\end{equation}
In particular a strictly positive gap forces $E$ to be a cut.

\begin{prop}[Deleting one basis]\label{iv:knock}
Let $k=|E|$. Let $\mathcal I$ consist of all subsets of size
at most $k$ and let $\mathcal J=\mathcal I\setminus\{E\}$.
The largest difference of the dimension functions is $g_c(E)$.
It occurs at $W(E)$.
\end{prop}
\begin{proof}
By Lemma~\ref{iv:compare}, only $E$ can give a positive
difference and $D_{\mathcal I}(W(E))=k$. For any price,
drop a most expensive element of $E$, or replace it by a
cheapest outside element if that costs less than one.
Writing $x$ for the maximum charge inside and $y$ for the
minimum outside (infinity if there is none), the resulting set gives
\[
              k-\lambda\cdot W(E)-R_{\mathcal J}(\lambda)
                            \le\min(1,y)-x.
\]
If positive, dividing prices by $\min(1,y)$ gives at least
this much gap in \eqref{iv:margin}. Conversely at prices with
a positive gap any member of $\mathcal J$ misses some element
of $E$ and gains nothing from elements outside. Hence
$D_{\mathcal J}(W(E))\le k-g_c(E)$. At gap zero use
$\mathcal J\subset\mathcal I$.
\end{proof}

\section{Two polynomial witnesses}\label{iv:polynomials}

Here we construct actual maps for Proposition~\ref{iv:knock}.
Put $n=d+\binom d2$. In one cell use the lower unitriangular
matrix
\[
             Y=\begin{pmatrix}1&0\\ P&x\end{pmatrix}
\]
of order $d+1$ with indices starting at zero. Its first column
contains the point, and the lower unitriangular $x$ represents
the flag. The moving directions are $YE_{hk}$ for $0\le k<h\le d$,
with $k=0$ giving the point directions. The strictly lower entries
of $Y$ give affine coordinates on the entire cell.

\begin{lem}\label{iv:pair}
For every nonempty subset $E$ of the $n$ positions, the two
families in Proposition~\ref{iv:knock} occur as the generically
independent sets of two polynomial maps to $\R^{|E|}$ in this
cell. One can take rational coefficients. The same examples work
on every nonempty open subset of the cell.
\end{lem}
\begin{proof}
Let $V$ be the sum of the matrix units in $E$. Pick one
position in $E$ with smallest row index and denote its entry
functional by $\varphi$. Then $\varphi(YV)=1$ everywhere since
the earlier rows of $V$ vanish. The flow $Y\exp(tV)$ increases
$\varphi$ by $t$, so
\[
                 \Pi(Y)=Y\exp(-\varphi(Y)V)
\]
is constant on the flow. This is polynomial by nilpotence.
Its differential kills $YV$ at every point and at the identity
is $H\mapsto H-\varphi(H)V$, with kernel exactly $\R V$.
Every subset of at most $|E|$ directions except $E$ is therefore
independent after this differential at the identity. The columns
of $E$ have one relation everywhere.

Postcompose with a linear map to $\R^{|E|}$ injective on
each of the finitely many spans just required at the identity.
For a fixed span this is a nonempty Zariski open condition on
the map. Their intersection contains a rational point. Use the
same argument without $\Pi$ for the uniform family. Every
required independent set has a nonzero polynomial minor, hence
is independent on a dense open set. Smaller subsets of $E$ also
show that $E$ loses precisely one rank.
\end{proof}

\begin{cor}\label{iv:invisible}
In this frame the rank of a non-cut cannot be inferred from the
entire dimension function, even with no error.
\end{cor}
\begin{proof}
Use the two witnesses and \eqref{iv:local}. For such an $E$ the
gap is zero at every spectrum. The only subset whose rank changes
is $E$.
\end{proof}

\section{One query per rank increment}\label{iv:query}

Unlike distinguishing the two extreme maps, recovery from an
unknown table requires a choice of budget based on earlier
increments. Here is a direct rule. Suppose the ranks on all
proper subcuts of $E$ are known and prices give gap
$\delta>0$. Order the elements of $E$ by increasing charge,
respecting increasing weight within each type even at zero price.
All prefixes are cuts. Let $x$ be last. In $E\setminus\{x\}$
take the set $T$ of rank increases in that order, and put
\[
                      k=|T|+1,\qquad z=W(T\cup\{x\}).
\]

\begin{lem}\label{iv:pivot}
At this one budget the answers satisfy
\[
 \begin{array}{c|c}
       N(E)=k     & D(z)=k\\
       N(E)=k-1   & D(z)\le k-\delta .
 \end{array}
\]
\end{lem}
\begin{proof}
For a prefix $L$ write $T_L$ for its greedy set. At any
$t$ at least the largest charge in $L$ it maximizes
$G_t(S)=\sum_{e\in S}(t-q_e)$ over independent $S\subset L$.
Indeed if $y$ is the last element, then
\[
           G_t(S)=G_{q_y}(S\setminus\{y\})+(t-q_y)|S|.
\]
The first term is maximized by induction and the second by rank,
both at $T_L$. The empty prefix initializes the induction. This
argument also handles all ties.

Use $t=1$ for $E$. Outside columns cannot improve the gain.
If $x$ raises rank the gain is $k-\lambda\cdot z$, giving an
upper bound $k$ at these prices, with the matching lower bound
from the independent set itself at every price. Otherwise the
gain is $k-1-\lambda\cdot W(T)$, giving the upper bound
$k-1+q_x$.
\end{proof}

\begin{thm}[Restricted experiments]\label{iv:criterion}
Take any family of positive strictly increasing spectra. Allow all
budgets in the rectangle above. Let $\mathcal L$ be a list of cuts
closed under passage to subcuts. For maps on the full cell,
recovery of the ranks on $\mathcal L$ with error at most $\eps$
is possible if and only if each nonempty $E\in\mathcal L$ has an
allowed spectrum with $g_c(E)>2\eps$. The necessity holds even
with arbitrary nonnegative budgets. The sufficiency holds on
every connected open domain in the formal dimension problem.
\end{thm}
\begin{proof}
In increasing order of cardinality use Lemma~\ref{iv:pivot} and
compare the reported value with $k-\delta/2$. The empty rank is
known. Prelisting every possible subset budget in the rule
gives a finite nonadaptive procedure. Conversely, if one cut
fails, the midpoint of the answers from Lemma~\ref{iv:pair}
at every experiment is compatible with both maps, by
Proposition~\ref{iv:knock}. No choice based on earlier answers
can distinguish them.
\end{proof}

\section{If only one rank is requested}\label{iv:single}

Can one omit the hypothesis on subcuts? For fixed spectra the
answer changes. One can read the slope of a difference of gains
across a gap, but its value at the start of the gap need not
vanish. The exact worst-case loss from this unknown intercept
is as follows.

\begin{prop}\label{iv:alone}
Fix a spectrum, and let a cut $E$ have gap $\delta=g_c(E)>0$.
With no earlier ranks, finitely many budgets suffice to recover
$N(E)$ under the bound
\begin{equation}\label{iv:solo}
                   2\eps<\frac{\delta}{2-\delta}.
\end{equation}
For every $0<\delta<1$ this guarantee in terms of $\delta$ alone
is sharp, already for two maps in dimension six that are linear
in the flag coordinates.
\end{prop}
\begin{proof}
Take prices $\lambda$ giving the gap, and for $1-\delta\le t\le1$
form the finite maximum
\begin{equation}\label{iv:envelope}
          H_t=\max_{S\subseteq E}\{tD(W(S))-\lambda\cdot W(S)\}.
\end{equation}
Let $T$ be the greedy set on $E$. We claim $H_t=G_t(T)$.
For $t>0$ evaluate the dual bound at $\lambda/t$.
After multiplication by $t$ the gains are $t-q_e$,
nonnegative on $E$ and nonpositive off it. The deletion argument
in Lemma~\ref{iv:pivot} gives the upper bound, and
$D(W(T))\ge |T|$ gives equality. Continuity includes $t=0$.

In particular
\[
                       H_1-H_{1-\delta}=\delta N(E).
\]
Compute the two maxima from the same answers at subset budgets
of $E$. Each error is at most $t\eps$, so rounding their difference
divided by $\delta$ gives $N(E)$ under \eqref{iv:solo}.

For sharpness put $b_*=1-\delta$, $a_*=2b_*^2/(1+b_*)$.
Take $d=6$, $c_1=1$ and successive gaps
\[
                         a_*,\ 1,\ b_*,\ 1,\ b_* .
\]
Take no point positions and the three simple roots of weight
strictly below one. Every longer interval crosses a unit gap.
Thus $E$ has gap exactly $\delta$ by \eqref{iv:local}.
Write $z_i=x_{i+1,i}$ in the unitriangular flag chart. Compare
\[
                          (z_3,z_5),\qquad (z_1,z_2).
\]
Each $z_i$ sees only its own simple root. The two ranks on $E$
are two and one. With flag budget $b$, neither answer depends
on $r$. They are the piecewise linear functions with successive
unit costs $(b_*,b_*)$ and $(a_*,1)$, constant after reaching
two. The second exceeds the first by at most $1-a_*/b_*$
at $b=a_*$, and the first exceeds the second by at most
$1+a_*-2b_*$ at $b=2b_*$. Both differences equal
$\delta/(2-\delta)$. Midpoints defeat every procedure at
equality in \eqref{iv:solo}.
\end{proof}

When $b_*\ge1/\sqrt 3$, dimension five suffices. Take successive
gaps $a_*,b_*,b_*,1$ and compare $(z_2,z_3)$ with $(z_1,z_4)$.
Here $a_*+b_*\ge1$ and $2b_*\ge1$, so again there are exactly
three positions of weight less than one. For smaller $b_*$
the unit gaps in the six-dimensional construction prevent the longer
intervals from reducing the margin.

The construction also shows the price of ignoring the earlier
ranks when the spectrum is fixed. For example, at gap $1/4$
the uniform guarantee for one cut ends at error $1/14$.
With its proper subcuts given it ends at $1/8$, by
Lemma~\ref{iv:pivot} and the witnesses of Lemma~\ref{iv:pair}.

\division{spectra}{The geometry of the optimal gaps}{The geometry of the optimal gaps}
The recovery question in Chapter~\ref{ch:inverse}
has become a finite problem about distances on a line.
A graph with discounted forward steps gives each optimal gap.
Its shortest paths identify the hardest cuts and give the exact
list of gaps in each dimension.

\section{A finite test for each cut}\label{sp:algorithm}

Let $g(E)=\sup_c g_c(E)$ over the strictly increasing positive
spectra. We give an exact algorithm for this number. It is
convenient to include the empty cut with value one. A nonempty
ideal is precisely a collection of intervals closed under taking
nontrivial subintervals. The first selected column in row $h$ is
denoted $\ell_h$, with $\ell_h=h$ for an empty row. Thus
$1\le\ell_h\le h$, the sequence is nondecreasing, and
$(h,k)\in J$ exactly for $\ell_h\le k<h$.

For a proposed gap $0\le\delta\le1$, take $B=1$ by absorbing it
in the spectrum and dividing $A$ by $B$. If a price $B=0$
works with a nonempty exterior, it contradicts the outside
condition. The full cut is immediate. Allow
$0\le c_1\le\cdots\le c_d$ for the moment. An arbitrarily small
tilt $c_h\mapsto c_h+h\eta$ with $\eta>0$ gives strictly increasing
positive exponents and loses at most $d\eta$ from the gap.
Outside charges only increase. Hence we can work at the closed
endpoints of the test.

On vertices $1,\ldots,d$, an arc $u\to v$ with cost $w$ imposes
$c_v-c_u\le w$. Use the following arcs.
\begin{center}
\begin{tabular}{@{}llc@{}}
\toprule
Condition & Arc & Cost\\
\midrule
$1\le k<d$ & $k+1\to k$ & $0$\\
$(h,k)\in J$ & $k\to h$ & $1-\delta$\\
$(h,k)\notin J,\ k<h$ & $h\to k$ & $-1$\\
$(k+1,k)\notin J$ & $k\to k+1$ & $1$\\
\bottomrule
\end{tabular}
\end{center}
Call the second row discounted. The last row is a normalization.
An unselected adjacent interval can be shortened to unit length
without affecting the flag conditions, since every interval
crossing it is unselected. We call such an adjacent pair a break.

\begin{prop}\label{sp:paths}
In all cases require absence of negative cycles. If $i=0$, $i=d$
or $i,i+1$ is a break, this suffices. In the remaining
\emph{mixed} case let $p$ be the shortest distances from $i$
and put $U=p_{i+1}$, $R=-p_1$. Require in addition
\begin{equation}\label{sp:test}
             U\ge\delta,\qquad (1-\delta)U\ge\delta R.
\end{equation}
Then $g(E(i,J))$ is the largest $\delta$ passing these tests.
\end{prop}
\begin{proof}
The graph is strongly connected. With no negative cycles the
distance from any source is an admissible potential. Conversely,
summing potential inequalities around a circuit gives nonnegative
cost. When $i=0,d$, translate the potential so that $c_1=1$ and
take $A=1,0$, respectively. At an interior break we can lengthen
the break as much as necessary for any $\delta<1$, taking
$A=1/c_{i+1}$ and $c_1\ge0$. This argument gives the supremum
even at $\delta=1$.

In the mixed case, the point constraints with $A\le1$ require
$c_{i+1}\ge1$ and $c_i\le(1-\delta)c_{i+1}$. Cap the lengths
of all breaks at one and call the modified potential $c'$,
with $c'_1=c_1$. The gap $c_{i+1}-c_i$ is unchanged. The path
inequalities give
\[
 c_{i+1}-c_i\le U,\qquad R\le c'_i-c'_1\le c_i.
\]
This proves \eqref{sp:test}. Conversely use
\[
               c_h=p_h+\max(R,1-U),\qquad A=1/c_{i+1}.
\]
The first exponent is nonnegative, and \eqref{sp:test} says
exactly that the larger of the two proposed shifts is allowed.
Finally the cycle and path conditions on the compact interval
$[0,1]$ are closed, as will also follow from the finite procedure
below.
\end{proof}

\paragraph{Implementation by integer paths.}
A path has cost $n-m\delta$ with $n$ integral and $m$ the number
of discounts. A negative circuit contains a negative simple
circuit. In the absence of these, shortest distances use at most
$d-1$ edges. For each source, endpoint, length up to $d$ and
discount count, retain just the smallest integer $n$.
Extending by one arc is an integer update. Test closed walks of
length at most $d$. For every pair of path costs $n-m\delta$ to
$i+1$ and $N-M\delta$ to $1$ from $i$ of length at most $d-1$,
use
\[
 n-(m+1)\delta\ge0,\qquad
 n+(N-n-m)\delta+(m-M)\delta^2\ge0 .
\]
Indeed \eqref{sp:test} uses the smallest costs to both endpoints.
This is a polynomial amount of work for one ideal, including
all point prefixes. The resulting feasible interval starts at
zero. While the cycle test holds,
$U$ is nonincreasing, $R$ nondecreasing, and \eqref{sp:test}
gets no easier as $\delta$ increases. When using every path pair
one can simply take the first loss of nonnegativity of each
polynomial, ignoring a double root with no sign change.

\section{Short cycles and the flag threshold}\label{sp:flag}

We need a strict reference model. At $\delta=0$ choose
$z_1=0$ and strictly increasing $z_h$ with adjacent gaps at
most one, selected lengths strictly less than one, and
unselected lengths at least one. For an empty row set
$z_h=z_{h-1}+1$. Otherwise choose $z_h$ strictly between
\[
       \max(z_{h-1},z_{\ell_h-1}+1)
       \quad\text{and}\quad z_{\ell_h}+1 ,
\]
omitting the second lower term if $\ell_h=1$.
Row monotonicity gives $z_{h-1}<z_{\ell_h}+1$,
also when $\ell_h=h-1$. This proves the claim. Every closed
walk with a discounted edge therefore has strictly positive
integer cost at zero, and one without such an edge has
nonnegative cost.

\begin{lem}\label{sp:pure}
There is no negative cycle at $\delta=1/\lceil d/2\rceil$.
The infimum of the gaps over nonempty pure flag cuts $E(0,J)$
is exactly $1/\lceil d/2\rceil$.
\end{lem}
\begin{proof}
Take a simple cycle with $m>0$ discounts. Its integer part $n$
is at least one. If $n\ge2$, use $m\le d-1$. If $n=1$ and
there are $f$ forward arcs including the unit caps, there are
$f-1$ arcs of cost $-1$. Thus $2m-1\le2f-1\le d$.
In either case $n\ge m/\lceil d/2\rceil$.

For the reverse inequality put $l=\lfloor(d-1)/2\rfloor$
and choose all intervals of length at most $l$, measured in
indices. For $k=1,\ldots,l$ compare the selected $[k,k+l]$
with the unselected $[k,k+l+1]$. Their lengths in the potential
differ by at least $\delta$. Summing gives
\[
          l\delta\le c_{2l+1}-c_{l+1}\le1-\delta .
\]
This proves the bound for $d\ge3$. For $d=2$ the single
nonempty ideal gives gap one.
\end{proof}

This argument only needs a count of edges. The classical minimal
representation of a semiorder gives finer information about the
flag problem. In our normalization, dividing by $\delta$ gives
unit separation between the two length thresholds, at
$1/\delta-1$ and $1/\delta$. See Pirlot \cite{Pirlot} and the
cycle and threshold results of Balof, Doignon and Fiorini
\cite[\S\S5--6]{BDF}. We next give a version in which a path
between two specified adjacent vertices matters as well.

\section{Why the reciprocal is an algebraic integer}\label{sp:algebra}

\begin{thm}\label{sp:monic}
For each cut the reciprocal $1/g(E)$ is an integer or a quadratic
algebraic integer. It satisfies a monic integer equation of degree
at most two with coefficients $O(d)$ apart from its leading one.
Thus there are $O(d^2)$ distinct gaps in dimension $d$.
\end{thm}
\begin{proof}
All gaps are positive. This follows for the flag problem from
Lemma~\ref{sp:pure}. In the mixed case, at zero discount every
path from $i$ to $i+1$ has strictly positive integer cost by
the strict reference model. The additional inequalities in
\eqref{sp:test} are then strict. Use continuity of the finitely
many path costs near zero.

Let $0<\delta=g(E)<1$. At this value take a feasible potential,
using shortest distances from $i$ in the mixed case. Merge
equal potential values for the following geometric argument.
Every positive difference of two values is either at most
$1-\delta$ or at least one. A tight arc of nonzero length makes
one of three steps in value,
\[
                 +(1-\delta),\qquad -1,\qquad +1.
\]
A step $+1$ crosses a break, with no values between its endpoints.
The only tight arcs crossing that break in reverse join the same
two values. A tight zero step contributes neither an integer nor
a discount.

For a tight walk omit the zero steps. Represent every remaining
step by a segment $(u,v)$ from its smaller to its larger value,
and give it sign $+1$ or $-1$ according to the direction of travel.
Its length is $1-\delta$ or one. Short segments all have sign $+1$.
If $u<u'$ then $v\le v'$, since $v>v'$ would give
$1-\delta<v'-u<1$. Thus the segments can be ordered so that
\emph{both} endpoint lists are nondecreasing. Retain multiplicities.

\paragraph{Clipping a signed sum.}
In this common order let $s_j$ be the sum of the first $j$ signs,
$s_0=0$. Its final value $n$ is the integer part of the cost of
the walk. For an integer $l$ with $1\le l\le n$, replace the
$j$-th sign by
\begin{equation}\label{sp:clip}
             \mathbf{1}_{s_j\ge l}-\mathbf{1}_{s_{j-1}\ge l}.
\end{equation}
This keeps the old sign or replaces it by zero. The new signs
sum to one. Their signed lengths therefore sum to $1-m_l\delta$
for some nonnegative integer $m_l$.

For a real $t$, the signed number of segments crossing $t$, using
$[u,v)$, is the prefix sum over $u\le t$ minus that over $v\le t$.
It is also the indicator of an upward passage from the initial to
the final value of the walk, with a negative sign for a downward
passage, by telescoping in travel order. For the new signs take
the difference of the two corresponding indicators in
\eqref{sp:clip}. In particular whenever the original crossing
count is zero, every new count is zero. Where it is one, at
most one level $l$ has a nonzero count. Integrating the count
in $t$ gives the signed sum of lengths, or equivalently one can
sum over the gaps of the finite list of values.

A zero-cost cycle containing a discount is tight and has
$n=m\delta>0$. Its clipped count at level one vanishes everywhere,
so $1=m_1\delta$. This gives an integer reciprocal at most $d$
using a simple cycle.

We may now suppose that every simple cycle containing a discount
has positive cost. The cycle test still holds after a small
increase in $\delta$, so we must be in the mixed case with
equality in one of \eqref{sp:test}. Choose simple shortest paths
$P,Q$ to $i+1,1$ from $i$. All their edges are tight.
The endpoints of $P$ have distinct consecutive values.
Its integer part $n$ is positive. Between those values all
prefix counts are constant, with total crossing count one.
If $n\ge2$, one of the levels $1,2$ has zero crossing count
there, hence everywhere. Again $1=m_l\delta$, giving an
integer reciprocal at most $d$. Otherwise $U=1-m\delta$,
where $m$ is the discount count of $P$.

If $U=\delta$, the reciprocal equals $m+1$. Otherwise write
$-R=N-M\delta$ for the cost of $Q$. Equality in the other test
becomes
\begin{equation}\label{sp:monicpoly}
          1-(1+m-N)\delta+(m-M)\delta^2=0.
\end{equation}
Division by $\delta^2$ gives the assertion, since the original
simple paths use at most $d-1$ edges. The coefficient bounds
also bound the number of possible roots.
\end{proof}

\section{Reading the two heights separately}\label{sp:grid}

For a fixed spectrum, Proposition~\ref{iv:alone} incurs a loss
when we do not know the other ranks. If the spectrum can be
chosen for the cut, this loss disappears in the following cases.

\begin{thm}\label{sp:uncrossed}
Let $E=E(i,J)$ be nonempty. Suppose that no selected flag interval
$[k,h]$ has $k\le i<h$. This includes all pure flag cuts.
For maps on the full cell, the rank $N(E)$ alone is recoverable
exactly when $2\eps<g(E)$. One spectrum, chosen in advance
for $E$ and $\eps$, and its subset budgets $W(S)$ for
$S\subseteq E$ suffice. Sufficiency holds on any of the connected
open domains of Section~\ref{v:inverse}.
\end{thm}
\begin{proof}
Necessity follows from Proposition~\ref{iv:knock} and
Lemma~\ref{iv:pair}, even if all proper subcut ranks are given.
Write $\delta=g(E)$. Then $1/\delta$ is an integer. Indeed
the point test is absent and the only possible obstruction below
one is a cycle, as in the proof of Theorem~\ref{sp:monic}.
Choose $0<v\le\delta$ with $2\eps+|E|v<\delta$.

Take shortest distances from vertex 1 at this closed optimum.
They are nonnegative multiples of $\delta$, since every arc
cost is a multiple of $\delta$. Tilt by $h\eta$ with
$0<d\eta\le v$ and write $p_h$ for the tilted values.
Choose $0<A\le1$ so small that $Ap_d\le v$, set $B=1$, and add
$1/A$ to $p_h$ for $h>i$ to form the spectrum. This step leaves
all selected flag differences unchanged. All exterior charges
are at least one. For each $e\in E$ there is a positive integer
$n_e$ with
\[
                  n_e\delta-v\le 1-q_e\le n_e\delta .
\]
For points take $n_e=1/\delta$. For flags use the untilted
difference and observe that the tilt increases it by at most $v$.

Take the same greedy set $T$ at $t=1$ and at $t=1-\delta+v$,
as in \eqref{iv:envelope}. With $N=N(E)=|T|$ and
$M=\sum_{e\in T}n_e$ we have
\[
 \begin{aligned}
   M\delta-Nv&\le H_1\le M\delta,\\
   (M-N)\delta&\le H_{1-\delta+v}\le (M-N)\delta+Nv .
 \end{aligned}
\]
Enlarge the two intervals by replacing $Nv$ with $|E|v$ and
extending at both ends by $\eps$. At each height these intervals
are disjoint for different integer labels. The two reported
maxima therefore determine $M$ and $M-N$ separately. Their
difference is the desired rank.
\end{proof}

\section{The least gaps in every dimension}\label{sp:tiers}

\begin{thm}\label{sp:first}
For $d\ge3$ put $\beta=1/(d-1)$. Exactly $\lfloor d/2\rfloor$
cuts have gap less than $\beta$. Their gaps in strictly increasing
order are the smaller roots $\alpha_m$ of
\begin{equation}\label{sp:tiersroots}
        1-d\alpha_m+m\alpha_m^2=0,\qquad
                 1\le m\le\lfloor d/2\rfloor .
\end{equation}
Each occurs once. The point prefix always has size $d-1$.
Number the last $2m$ vertices locally as $0,\ldots,2m-1$.
The ideal consists of all adjacent intervals on these vertices
and the successive length-two intervals between odd-numbered
vertices. When $d=2$ the least gap is $1/2$.
\end{thm}

\begin{proof}
First take $d\ge3$ and work at $\delta=\beta$.
The cycle test holds by Lemma~\ref{sp:pure}. It remains to
examine the mixed case. Take a simple shortest path $P$ from
$i$ to $i+1$. Write $f$ for its number of forward edges including
caps, $m$ for its discounts and $s$ for the number of zero-cost
backward edges. The integer part is at least one by the reference
model. If it were at least two the cost would be at least
$2-(d-1)\beta=1$, contradicting the direct discounted edge.
It is therefore one. There are $f-1$ negative edges. Consequently
\[
  2f-1+s\le d-1,\qquad
  1\le m\le f\le\lfloor d/2\rfloor,\qquad
  U=1-m\beta\ge\beta .
\]
Here $m>0$ follows from the direct edge, and the last inequality
uses $\lfloor d/2\rfloor\le d-2$.

On $P$ all distances from the source are at least $-(f-1)$.
There are $2f+s$ distinct vertices on the path. There are at
most $d-2f-s$ vertices to the left of its smallest index, and
each adjacent difference is at most one. Hence
\begin{equation}\label{sp:R}
              R\le d-f-1-s\le d-m-1.
\end{equation}
The second test in \eqref{sp:test} holds whenever
$R\le d-m-2+m\beta$, since then
\[
      (1-\beta)(1-m\beta)-\beta R
                         \ge 1-(d-1)\beta=0.
\]
Write $-R=N-M\beta$ using a simple shortest path to $1$.
If $M>m$ then $N\ge 2M-(d-1)$, whence
\[
 R\le d-1-(2-\beta)M\le d-m-2 .
\]
For $M\le m$ the test holds unless $-N\ge d-m-1$.
In view of \eqref{sp:R}, failure therefore forces
\[
          R=d-m-1,\qquad M=0,\qquad f=m,\qquad s=0 .
\]

Equality forces $P$ first to take all $m-1$ negative steps
and then all $m$ discounted steps, since otherwise its least
value is strictly greater than $-(m-1)$. The $d-2m$ other
vertices must all be to its left, separated from one another
and the path by unit gaps. Translate the least value to zero.
Writing $L=d-2m$, we obtain the sorted union
\begin{equation}\label{sp:witness}
         0,1,\ldots,L+m-1,\qquad
         L+j(1-\beta)\quad(1\le j\le m).
\end{equation}
As $m\beta<1$, the source and target are the last two
vertices. The values force precisely the ideal stated above.

Conversely replace $\beta$ in \eqref{sp:witness} by $\alpha_m$.
The quadratic is positive at zero and negative at $\beta$ since
$m<d-1$. The sorting is unchanged. For $1\le j\le m$, the
distances of an inserted value to the neighbouring integers
when present are $1-j\alpha_m$ and $j\alpha_m$, both at most
$1-\alpha_m$. The remaining cross distances are at least one.
The integer chain has step one and the inserted chain has
step $1-\alpha_m$ with nonadjacent lengths at least one.
This verifies all flag conditions. The last gap is $1-m\alpha_m$
and the penultimate value is $d-m-1$. The last value is at
least one. Taking $A=1/c_d$ gives equality in the inside point
condition by \eqref{sp:tiersroots}.

For any realization, the integer chain in this description
requires $c_{d-1}\ge d-m-1$. From its vertex at $L$ follow
$m$ selected intervals to the end, and subtract the lower
bound from the last $m-1$ steps of the integer chain. This gives
$c_d-c_{d-1}\le1-m\delta$. The point test implies
$1-d\delta+m\delta^2\ge0$. No larger gap up to $\beta$ is
possible, hence none at all by monotonicity. The smaller roots
increase strictly with $m$, as seen by evaluating the next
polynomial at the previous root.

In dimension two only $i=1$ with the single flag selected is
mixed. Its two inside charges sum to at least $A c_2\ge1$,
and $c_1=1/2,c_2=1$, $A=B=1$ attains gap $1/2$.
All remaining gaps are one by the path test.
\end{proof}

The least gap is $\delta_d$ in \eqref{iv:delta}. For instance,
in dimension six the three gaps below $1/5$ are
$3-2\sqrt 2$, $(3-\sqrt 7)/2$ and $1-\sqrt{2/3}$.
The last interval pattern has five adjacent intervals and the
two intervals joining successive odd vertices.

\begin{center}
\begin{tikzpicture}[x=1.28cm,y=0.8cm]
  \foreach \x/\lab in {0/0,1/1,2/2,3/3,4/4,5/5}{
    \fill[ink] (\x,0) circle (1.65pt);
    \node[below,text=ink] at (\x,-.06) {\small $\lab$};
  }
  \draw[thick,ink] (0,0)--(5,0);
  \draw[semithick,link] (1,.04) to[bend left=31] (3,.04);
  \draw[semithick,link] (3,.04) to[bend left=31] (5,.04);
  \foreach \x/\lab in {0/0,2/1,4/2}{
    \fill[ink] (\x,-2.4) circle (1.9pt);
    \node[below,text=ink] at (\x,-2.55) {\small $\lab$};
  }
  \draw[gray] (0,-2.4)--(5.1,-2.4);
  \foreach \j in {1,2,3}{
    \pgfmathsetmacro{\x}{2*\j*sqrt(2/3)}
    \fill[link] (\x,-2.4) circle (1.9pt);
    \node[above,text=link] at (\x,-2.26) {\small $\j u$};
  }
  \node[anchor=west,text=ink] at (5.55,0) {\small Selected intervals};
  \node[anchor=west,text=ink] at (5.55,-2.4) {\small Exponents at the optimum};
\end{tikzpicture}

\smallskip
\begin{minipage}{.88\linewidth}\small
\textbf{The third cut in dimension six.}
Above, $0$ to $5$ are local indices. Each unit edge and both
arcs are selected. Below, the six exponents in the closed problem
are interlaced, with $u=1-\alpha_3=\sqrt{2/3}$. The point prefix
stops at $2$. Its last charge is $2/(3u)=u$, exactly the cost
of the two longer selected intervals.
\end{minipage}
\end{center}

\section{All possible gaps and their first dimensions}\label{sp:all}

A calculation for one cut needs no enumeration of other cuts.
There is a converse enumeration problem. Given a dimension,
which gap values occur at all? We give an arithmetic test for
each candidate and construct a cut in the smallest possible
dimension. In this section $X$ denotes the reciprocal gap $1/g(E)$
and $b$ is an integer coefficient.

\begin{thm}\label{sp:classification}
In dimension $d\ge2$ the complete list of $X$ is the following,
with no repetitions.
\begin{enumerate}[label=(\roman*)]
\item The integers from $1$ to $d-1$, with the additional
value $2$ when $d=2$.
\item The larger roots of
\[
     X^2-bX+m=0,\qquad
     3\le b\le d,\quad 1\le m\le\min(b-2,\lfloor d/2\rfloor).
\]
\item The positive roots of
\[
     X^2-bX-h=0,\qquad b\ge3,\quad b+2h+1\le d,\quad
                        1\le h\le H_b,
\]
omitting $h=j(b+j)$ for positive integers $j$. The upper
bounds depend only on the parity and size of $b$,
\begin{equation}\label{sp:ceil}
      H_{2q+1}=3q^2-q-1,\qquad H_{2q+2}=3q^2
      \qquad(q\ge1).
\end{equation}
\end{enumerate}
All parameters $b,m,h$ in the list are integral. In particular
the first dimensions in (ii) and (iii) are respectively
$\max(b,2m)$ and $b+2h+1$.
\end{thm}

For instance $X^2-3X-1$ first occurs in dimension six.
The positive root of $X^2-3X-2$ never occurs, even in
arbitrarily high dimension. It is excluded by $H_3=1$.
For the rank of one nonempty cut with its proper subcut
ranks given, the sharp absolute errors are exactly $1/(2X)$,
as open endpoints. Indeed, apply Lemma~\ref{iv:pivot} at
any smaller error. At the endpoint the witnesses of
Lemma~\ref{iv:pair} agree on all proper subcuts, and their
midpoint is compatible with both sets of data. Here $X=1$
is realized by the full cut.

\paragraph{Two words at equality.}
For necessity the integer case is bounded by Theorem~\ref{sp:first},
since the largest reciprocal is strictly less than $d$ for $d\ge3$.
By Theorem~\ref{sp:monic} any remaining case is irrational.
Put $\delta=1/X$. Consider the paths $P,Q$ from the proof of that
theorem in the potential with source value zero.
Suppress zero steps. Remove all excursions across breaks and back.
Indeed the portions between two occurrences of the same value have
zero cost, hence zero discounts and zero integer part by irrationality.
A positive step across a break must be cancelled in this way,
since neither destination is above any break that lies above
the source. If a break below the source is crossed upward, the
earlier downward crossing is cancelled with it. Equivalently,
delete portions between repeated values until both value paths
are simple. The remaining steps are
\[
                +\ \text{of size }1-\delta,\qquad
                -\ \text{of size }-1 .
\]
Every vertex still has one of the original potential values.
The number of plus steps of $P$ is $m$, and there are $m-1$
minus steps. Write $M,L$ for the numbers of plus and minus
steps of $Q$. Then
\begin{align}
 U&=1-m\delta>\delta,\qquad R=L-M+M\delta,
                  & (1-\delta)U&=\delta R, \label{sp:twoends}\\
 X^2-bX+c&=0,
                  & c&=m-M,\qquad b=1+c+L. \label{sp:parameters}
\end{align}
In particular $X>m+1$ and $m\ge1$. The path $P$ uses $2m$
distinct potential values, each at least $-(m-1)$.
Each adjacent gap of the entire potential is at most one, so
$R\le d-m-1$ as in \eqref{sp:R}. Thus
$b=1+m+R-M\delta\le d$. When $c>0$ we have
$m+1<X<b$, so $1\le c\le m\le b-2$. This proves the required
bounds in (ii), with $c$ the positive constant term. The case
$c=0$ cannot occur.

\paragraph{How far a path can descend.}
If $c=-h<0$, the path $Q$ uses $1+L+M=b+2h+m$ distinct
values. The dimension bound follows. Write $k=\lfloor X\rfloor$.
We will prove the following capacity bound and show it is
equivalent to $h\le H_b$,
\begin{equation}\label{sp:packing}
   h+(b\bmod 2)\le\left\lfloor\frac{b-1}{2}\right\rfloor(k-1).
\end{equation}
Put $D=L-M=b-m-1$. Call the number of plus steps minus
the number of minus steps of a word its \emph{balance}.
A segment with balance $n$ and $j$ plus steps has displacement
$n-j\delta$.

Every window of $2k$ consecutive steps of $Q$ has balance
at most $-2$. Indeed zero balance would produce a distance
$k\delta$ strictly between $1-\delta$ and one. A positive
balance on a suffix of length at most $2k$ is impossible
because the path ends at its minimum. For balance one there
are at most $k$ plus steps. For balance $n\ge2$ there are at
most $k+n/2$, so the displacement would again be positive.
Starting at the last window of length $2k$ and sliding one
step at a time proves the assertion, since the even balance
changes by at most two. Partitioning any suffix into
full windows and a shorter suffix shows that its balance is at most
$-2q$ if there are $q$ full disjoint windows. In particular $D\ge0$.

If $D=2q-1$, fewer than $q$ full windows fit, giving
$M\le q(k-1)$. If $D=2q$, we claim $M\le q(k-1)+m$.
When present, the prefix of length $2m+1$ has negative
balance. Indeed, if positive, by the end of the first $2k$
steps, or the end of the path if shorter, the prefix balance
has to pass through one, possibly at step $2m+1$ itself.
The number $j$ of plus steps at that time satisfies
$m<j\le k$. The intermediate value $1-j\delta$ lies strictly
between zero and $U$, contradicting adjacency. Hence after
this prefix there cannot be room for $q$ full windows.
The total length is less than $2m+1+2qk$, which proves the claim.

Subtract $m$ from these two bounds and use $D=b-m-1$.
For odd $D$ this gives $h\le (b-m)(k-1)/2-m$, and for
even $D$ it gives $h\le(b-m-1)(k-1)/2$. In both cases
\eqref{sp:packing} follows by $m\ge1$ and parity. In particular
$b=2$ cannot occur.

\paragraph{Removing the floor.}
Let $q=\lfloor(b-1)/2\rfloor$ and $p=b\bmod 2$. We have
$k\ge b$ and $h=X(X-b)$. If $k\ge b+q$, then $h>qk$
and both bounds fail. If $k=b+q-1$, the right side of
\eqref{sp:packing} less $p$ is $q(b+q-2)-p=H_b$.
Finally, for $k\le b+q-2$,
\[
 h<(k+1)(k+1-b)\le q(k-1)-p\le H_b ,
\]
where the middle inequality follows from
$(k+1)(b+q-1-k)\ge k+1\ge2q+p$.
Thus the three cases give exactly \eqref{sp:ceil}.
The positive root is integral precisely for $X=b+j$,
$h=j(b+j)$. Among these, the bound $h\le H_b$ holds
exactly for $1\le j<q$.

\paragraph{Constructing the smallest examples.}
Start the two words at height zero, keep all distinct heights
they visit, and put them in increasing order. We arrange for
$P$ to end at the least positive height $U$ and $Q$ at the
minimum $-R$. Use the prefix ending at zero. Translate the
minimum to zero and select all intervals of length at most
$1-\delta$. We check that every other length is at least one.
In each construction $U+R\ge1$ and $(1-\delta)U=\delta R$,
so the prices $A=1/(U+R)$, $B=1$ give the desired margin.
The tilt in Section~\ref{sp:algorithm} applies as before.

Why is the gap optimal? At any larger proposed gap $t<1$,
each plus step still has cost at most $1-\delta$, and each
minus step is an unselected interval traversed backwards.
Adding along the two paths shows that the new displacement
to the next point is at most $U$, while the new height at
the end of the prefix is at least $R$. Thus $tR\le(1-t)U$
by the point constraints, impossible since $U>0$.
Extra dimensions are obtained by repeating the minimum.
The point boundary is taken between the same two distinct
heights. Both paths are still available, using the last
copy of zero if it is repeated.

The full cut gives $X=1$. For integral $b\ge2$ use $d=b+1$,
$P=+$ and $Q$ consisting of a plus followed by $b-1$ minus steps.
The heights are $0$ and $1-1/b-j$ for $0\le j\le b-1$.
The two pieces of the unit interval containing zero have lengths
$1/b$ and $1-1/b$. This checks the length condition. Dimension
two was handled in Theorem~\ref{sp:first}.

In case (ii) write $m$ for the constant term. Substitution at
$b-1$ and $b$ gives $b-1<X<b$, so $X>m+1$. Set
$L=b-m-1\ge1$ and $t=\min(L,m-1)$. Use
\[
              Q=(-)^L,\qquad
              P=(-)^t(+)^t(+-)^{m-1-t}+ .
\]
Here powers denote concatenation. There are
$2m+(L-t)=\max(b,2m)$ distinct heights. In fact the words
share the initial run of minus steps, and a height after $j$
plus steps is the integer balance less $j\delta$.
As $m\delta<1-\delta$, heights from the same balance differ
by at most $1-\delta$. At adjacent balances, a distance less
than one is at most $1-\delta$, and at balances two or more
apart it is at least one. The least height is $-L$ and
the least positive one is $1-m\delta$. Substitution in
\eqref{sp:twoends} checks the prices.

For case (iii) put $P=+$, $D=b-2$, $M=h+1$. The word $Q$
starts with $+-$, passing through $U=1-\delta$ and returning
to height $-\delta$. Insert $h$ further pairs $-+$ in groups
as follows. Each such pair lowers the height by $\delta$
and leaves the balance unchanged.
\begin{itemize}
\item If $D=2q$, take a minus step after the initial $+-$.
Use $q$ groups at balances $-1,-3,\ldots,-(2q-1)$.
Each group can take $k-1$ pairs.
\item If $D=2q-1$, use $q$ groups at balances
$0,-2,\ldots,-2(q-1)$. The initial $+-$ occupies one place
in the first group, so that group can take $k-2$ further
pairs and each other group $k-1$.
\end{itemize}
After the pairs in each group take one minus step to its
lower balance, and a further minus step if there is a next
group. Empty groups are allowed. The capacity is precisely
\eqref{sp:packing}. Thus $Q$ has $M$ plus steps and
$M+D$ minus steps. It visits $b+2h+1$ distinct heights,
since equality of two heights would give an integral relation
between one and $\delta$.

Within a group all heights, measured from its starting point,
have the form $n-j\delta$ with $n$ integral and $0\le j<k$.
This includes the initial $+-$ in the odd case. The same
distance check as in (ii) applies since $(k-1)\delta<1-\delta$.
A group ends at its minimum. The entire next group lies at
least one unit below that minimum. For even $D$ the initial
three heights $0,1-\delta,-\delta$ obey the distance condition
and the first group likewise starts a unit below $-\delta$.
The only positive height is $1-\delta$, and the minimum is
the last height $-D-M\delta$. The price conditions now follow
from $X^2-bX-h=0$. This completes the constructions.
Distinct irreducible monic quadratics cannot share a root.
The theorem follows.
\hfill$\square$

\section{Counting distinct errors}\label{sp:count}

A cut is described by a prefix and a path in a triangular array.
There are exponentially many choices. The number $T_d$ of distinct
optimal gaps, equivalently of the sharp errors just described,
is only quadratic in $d$. For $d=2,\ldots,12$ it is
\[
                    2,3,6,9,15,20,28,35,46,55,69 .
\]
There is an exact formula with $O(\sqrt d)$ terms. It also
explains a smaller periodic fluctuation in the count.

\begin{prop}\label{sp:exactcount}
Write $d=2r+e$ with $e\in\{0,1\}$. Let $C(n)=n(n-1)/2$
for $n\ge2$ and zero otherwise. Then
\begin{align*}
 T_d={}&\max(2,d-1)+\tfrac12 r(2d-r-3)
              +C(r-1)+C(r-2+e)-A_d-S_d,\\
 A_d={}&\sum_{q\ge1}\big[(r-3q^2)_+
                     +(r+e-2-3q^2-q)_+\big],\\
 S_d={}&\sum_{j\ge1}\left(\left\lfloor
           \frac{d-1-2j^2}{2j+1}\right\rfloor-2j-2\right)_+ .
\end{align*}
At the step from $d-1$ to $d$, the number of integer roots
to remove from the new negative-constant candidates is
\begin{equation}\label{sp:divisors}
 S_d-S_{d-1}=
   \#\{a>1:a\mid 2d-3,\quad 3a^2<2d-3\}\qquad(d\ge3).
\end{equation}
\end{prop}
\begin{proof}
The first term counts the integers. The second sums
$\min(b-2,r)$ for $3\le b\le d$. For $b=2q+1,2q+2$
with $q\ge1$, the dimension constraint on $h$ gives the
respective upper bounds $r-q-1,r-q-2+e$. Their positive
parts sum to the two triangular numbers. Subtracting the
excess over \eqref{sp:ceil} removes $A_d$ candidates.
For an integral root $X=b+j$, the bound $j<\lfloor(b-1)/2\rfloor$
is equivalent to $b\ge2j+3$. The dimension constraint is
$(2j+1)b+2j^2+1\le d$. This gives $S_d$.
At equality with $d$,
\[
            2d-3=(2j+1)(2b+2j-1).
\]
Both factors are odd, and the second exceeds three times the
first precisely for $b\ge2j+3$. Conversely such an ordered
factorization recovers $j$ and $b$ uniquely.
\end{proof}

\paragraph{The size of the fluctuation.}
In the rest of this section $\log$ denotes the natural logarithm.
Put $x=\sqrt{d/6}$, let $\gamma$ be Euler's constant and define
\[
 P(u)=\{u\}^2-\{u\}+\tfrac16,\qquad
 W(u)=\tfrac{29}{12}+3P(u)+3P(u-\tfrac16).
\]
Here $\{u\}$ is the fractional part of $u$.

\begin{thm}\label{sp:number}
With $e=d\bmod 2$,
\begin{align*}
 T_d={}&\frac58d^2-\frac13\sqrt{\frac23}\,d^{3/2}
                  -\frac14d\log d\\
       &+\left(\frac1{12}-\frac e4-\frac14\log(8/3)
                       -\frac{\gamma}{2}\right)d
           +xW(x)+O(d^{1/3}\log d).
\end{align*}
After subtracting the terms through order $d$ and dividing by
$x$, the set of limit points along either parity is
$[47/24,3]$.
\end{thm}
\begin{proof}
Before the two subtractions in Proposition~\ref{sp:exactcount},
the total is $5d^2/8-(7+e)d/4+O(1)$.
We first compute $A_d$. Replace the upper summation limits in
the two sums by $n=\lfloor x\rfloor$ and $l=\lfloor x-1/6\rfloor$,
respectively, and omit the positive parts. Each change costs
$O(1)$ because the positive zeros are within $O(1/x)$ of
the indicated real numbers and the slopes there are $O(x)$.
The resulting sums are
\begin{align*}
 (3x^2-e/2)n-n^3-\tfrac32n^2-\tfrac12n
    &=2x^3-\tfrac32x^2+x[-3P(x)-e/2]+O(1),\\
 (3x^2+e/2)l-l^3-2l^2-3l
    &=2x^3-2x^2+x[-3P(x-\tfrac16)-\tfrac{23}{12}+e/2]+O(1).
\end{align*}
In particular the order-$x$ terms from the parity of $d$ cancel.

Next put $m=2d-3$ and $f(u)=m/(4u+2)-3u-3/2$. Then
$S_d=\sum_{1\le j\le J}\lfloor f(j)\rfloor$, where $J$
is the last integer with $f(J)\ge0$. In particular $J=x+O(1)$.
We claim
\begin{equation}\label{sp:fractional}
    \sum_{1\le j\le J}(\{f(j)\}-1/2)=O(d^{1/3}\log d).
\end{equation}
The elementary bound $O(\sqrt d)$ suffices if only the terms
through order $d$ are wanted. For the sharper bound, discard
$j\le d^{1/3}$ and take dyadic blocks $L<j\le\min(2L,J)$.
On a block $f''\asymp d/L^3=\lambda$. For each positive
integer $a$, the van der Corput second derivative estimate
\cite[estimate II]{Elkies} gives
\[
 \left|\sum_j\exp(2\pi\mathrm i a f(j))\right|
          \ll L\sqrt{a\lambda}+(a\lambda)^{-1/2}.
\]
Integrate the discrepancy of the intervals $[0,t)$ in $t$.
The Erd\H os--Tur\'an inequality, for instance in
\cite[Proposition~4.4]{MWY}, bounds the contribution to
\eqref{sp:fractional} in absolute value by a constant times
\[
       L/H+L\sqrt{\lambda H}+\lambda^{-1/2}
\]
for any positive integer $H$. Taking $H\asymp L/d^{1/3}$
gives $O(d^{1/3})$ on each block, proving the claim.

Write $\mathcal H_n=\sum_{i=1}^n1/i$. We obtain
\begin{align*}
 S_d&=\tfrac m2(\mathcal H_{2J+1}-\tfrac12\mathcal H_J-1)
                -\tfrac32 J^2-\tfrac72 J+O(d^{1/3}\log d)\\
    &=\tfrac14d\log d+
        \left(\tfrac14\log(8/3)+\tfrac{\gamma}{2}-\tfrac54\right)d
             -\tfrac x2+O(d^{1/3}\log d).
\end{align*}
Indeed the harmonic expression in parentheses is
$\tfrac12\log J+\log 2+\gamma/2-1+1/(2J)+O(J^{-2})$.
Inserting $J=x+O(1)$, the first-order dependence on $J-x$
cancels between the logarithm and the quadratic term.
Subtraction gives the asserted expansion.

Finally $W$ is continuous and periodic. Its maximum is three
at $0,1/6$ modulo one and its minimum is $47/24$ at $7/12$
modulo one, by evaluating the two quadratics. For any
$u\in[0,1]$ take integers of the desired parity nearest to
$6(n+u)^2$. This realizes the limit $W(u)$.
\end{proof}

\division{experiments}{A common rational system}{A common rational system}
We count the necessary measurements and turn the numerical
experiments into ordinary image dimensions. A few rare letters
set the Lyapunov gaps. The more frequent letters control the
matrix and translation entropies.

\section{How many experiments are necessary?}\label{ex:num}

There are $C_d$ ideals. Indeed the nondecreasing sequence
$\ell_h-1$ is the height just before the $h$-th horizontal step
of a path from $(0,0)$ to $(d,d)$ staying weakly below the
diagonal, with the remaining vertical steps at the end. Reflection
at the first violation gives the count. There are therefore
$(d+1)C_d-1$ nonempty cuts. Lemma~\ref{iv:pivot} uses at most this
many experiments, choosing budgets from the answers already available.

For a lower bound let $D_0=\binom d2$, $d\ge3$. Among the
$C_d-2$ nonempty proper flag ideals some size $k$ occurs at
least $(C_d-2)/(D_0-1)$ times. Use one uniform rank-$k$ map
from Lemma~\ref{iv:pair} and for each of these ideals a map
missing just its basis. At a fixed spectrum an experiment can
detect at most one of the alternatives. Indeed, a positive
gap in Proposition~\ref{iv:knock} requires the ideal to consist
of the strictly cheapest $k$ flag positions, with no tie across
the boundary. Follow the branch of the adaptive procedure on
which every answer comes from the uniform map. Each untested
alternative is still consistent with every answer on this branch.
This proves \eqref{iv:count}, even if all budgets at one spectrum
are supplied in a single query. The argument is the dimension
version of the elementary adversary obtained by deleting one
basis from a uniform matroid. Here the alternatives are actual
maps and the queries are real-valued.

\section{A short fixed list}\label{ex:fixed}

We now give an explicit polynomial factor in the nonadaptive
bound. First assume $d\ge3$ and set $\beta=1/(d-1)$. For
nonexceptional cuts take the potentials of Proposition~\ref{sp:paths}
at $\beta$. At an interior break use distances from $i$ as well.
Here $U=1$ and $R\le d-2$ by the adjacent constraints, so
\eqref{sp:test} holds without lengthening the break.
For $i=0,d$ use the distances from $1$ with first value shifted
to one. All prices are at most one. The exponents lie in $[0,d]$
and are integer multiples of $\beta$. Indeed each distance
has this property of divisibility, adjacent gaps are at most one,
and the first shifted value is at most one.

We need subset sums only from within $E$. The point total is at
most $d^2$ and the selected flag weights are at most one each.
Consequently each coordinate of a possible budget takes at most
$d^3+1$ values. For an exceptional cut use \eqref{sp:witness}
at $\alpha_m$. Each selected weight is an integer plus an integer
multiple of $\alpha_m$, with coefficients bounded in absolute
value by $d$. Each coordinate thus takes at most $(2d^3+1)^2$
values. A bound for the entire list is
\begin{equation}\label{ex:list}
      (d+1)C_d(d^3+1)^2+
        \lfloor d/2\rfloor(2d^3+1)^4 .
\end{equation}
For $d=2$ one may use $c=(1/2,1)$ for the mixed cut and
the graph potentials at $1/2$ for the other cuts, with the
same rule at breaks. All weights are half-integral, $c_2\le2$,
and the first term alone suffices. For example, even using
all subsets of any cut in this dimension gives at most eight
pairs per cut.

\paragraph{Strict spectra without a larger grid.}
Tilt all exponents of each experiment by $h\eta$ at position $h$.
For a given pair of old sums add $d^2\eta$ to the point budget
and $d^3\eta$ to the flag budget, stopping each at the new total
weight of its type. The resulting pair dominates the tilted sums
of \emph{every} subset giving that old pair, with each excess
bounded by its padding. In the independent case of
Lemma~\ref{iv:pivot} this preserves the lower bound $k$.
In the other case, use the original prices. The order can change
at ties, so it is important to compare the maximum gains directly.
Each charge only increases, hence no gain increases. The budget
part of the dual bound increases by at most $(d^2+d^3)\eta$.
The independence family used here is that of the same unknown
map at a common generic frame. Equivalently one may compare the
rank formula on the intersection of the finitely many generic
sets. This proves a separation of at least
$\delta_d-(d^2+d^3)\eta$ between the two possible ranges.
All combinatorial choices in the adaptive rule can be made
using the untilted order.

For recovery of the flag ranks alone use Lemma~\ref{sp:pure}
with $i=0$ and $A=B=1$, first potential one. It gives the
same argument with gap $1/\lceil d/2\rceil$. The unknown map
can still depend on both the point and the flag.

\section{One rational system for the entire list}\label{ex:real}

\begin{lem}\label{ex:realization}
Given finitely many positive strictly increasing spectra and
budgets in their respective rectangles, and a nonempty open
set of pairs $\mathcal U$, all the corresponding dimension
functions on rank data can be approximated to arbitrary
absolute accuracy with the \emph{same} $d+2$ rational affine
contractions. Only their positive rational probabilities change.
The supports of the stationary pairs lie in $\mathcal U$.
The maps have no exact overlaps and satisfy the hypotheses
of Section~\ref{v:statement}.
\end{lem}
\begin{proof}
All logarithms in the construction are in base two. Simultaneous
positive scaling of the exponents and the budgets of one test
does not change its answers, by inverse scaling of prices.
Scale the tests separately so that they have the same first
exponent $c_*>0$, chosen small enough that each budget coordinate
is less than $1/4$. At a fixed positive strict spectrum the
answers are continuous in the exponents and budgets, uniformly
over the finitely many possible rank tables. Indeed both prices
can be cut at a common large bound exceeding the reciprocal of
every weight throughout a neighbourhood. This preserves their
order, keeps all affected charges at least one and never increases
the budget term. Minimize on the resulting compact triangle.

\paragraph{Diagonal models and entropy.}
Use $d+1$ matrix indices. At two base indices use the same
diagonal matrix with entries $2^{-c_h}$, first exponent $c_*$
and all successive gaps equal to a fixed $\xi>0$ smaller than
every desired gap. At the remaining $d-1$ indices take the same
model with one respective gap increased by $L$. For one test
with desired gaps $a_i$ assign masses
\[
                 \pi_{i+2}=(a_i-\xi)/L\quad(1\le i<d).
\]
The average log contractions now have the prescribed gaps and
first exponent. Split the remaining mass between the base indices
in proportions $\theta,1-\theta$, where $\theta\ge1/2$ and
$H_2(\theta)=b$, with $H_2$ the binary entropy.
As $L$ tends to infinity the entropy of the matrix index tends
to $b$. For large $L$, $\pi_1>1/4$. Only the first index has
two translations. Split its mass conditionally in proportions
$\omega,1-\omega$ with $\pi_1 H_2(\omega)=r$. Every other
matrix has a single translation. This gives $d+2$ affine maps
in all. Zero probabilities at this stage are harmless.

\paragraph{Choosing a common perturbation.}
Choose $L$ large first and keep it fixed. Perturb the matrices
in small neighbourhoods of their respective models and take
all translations sufficiently near zero. We retain positive
determinants and strict contraction. In each exterior degree
less than $d$ the ratios of all other diagonal entries to the
leading entry are uniformly below one for the finite model
list. For every sufficiently small ball about the first coordinate
axis in its projective chart, all sufficiently small perturbations
map the ball strictly inside itself. In particular all limiting
leading spaces lie in these balls. To see this, apply the product
to a basis inside the cone. At least one image has norm comparable
to the operator norm and thus approaches the leading left
singular line by simplicity. The determinant handles exterior
degree $d$. The log norm gains on the cones approach the logarithms
of the leading entries uniformly as the balls and perturbations
shrink, for this fixed $L$. Applying the same basis comparison
and the law of large numbers gives the desired approximation
of every exponent. No estimate uniform as $L\to\infty$ is
required. The stationary pair stays in an arbitrarily small
neighbourhood of the origin and the standard flag.

\paragraph{Arithmetic and density.}
Choose the perturbation so that the two product rates are exactly
the corresponding letter entropies.
Take two distinct large primes $p,q$ and rational entries
with denominators prime to both.
\begin{itemize}
\item Modulo $p$, prescribe $A_i=v_i\ve_1^{\mathsf T}$
with distinct $v_i$ of first entry one, $v_1=\ve_1$.
Modulo $q$, prescribe all matrices zero and distinct
residues for the two translations at index one.
\item Choose $A_1$ diagonal, with multiplicatively
independent diagonal entries. To do this prescribe valuation
one at a fresh prime for each entry and valuation zero there
for all the others. All congruences, including those
modulo the squares of the new primes, are compatible with
arbitrarily close real approximation. Indeed take a large
denominator congruent to one modulo their product and
choose the numerators in the indicated residue classes.
\item Choose $A_2$ so that for a fixed traceless diagonal
$D$ with distinct entries, $A_2 D A_2^{-1}$ has no zero
off the diagonal. Each nonvanishing condition is open
dense, as seen by an elementary shear. The same approximation
gives the required rational choice.
\end{itemize}
The normalized powers of $A_1$ are Zariski dense in
the determinant-one diagonal torus. Distinct characters
have distinct positive values on the generator, so this
follows by a Vandermonde determinant. The Zariski closure
of the normalized semigroup is a group. Indeed it is
closed under multiplication by separate continuity.
A polynomial vanishing on all positive powers of an
invertible matrix also vanishes on its inverse, by
the invertible recurrence on a finite sum of tensor
powers. This applies to every member of the closure.
Hence the closure contains both that torus and its
conjugate by $A_2$. Its Lie
algebra contains the traceless diagonal matrices and
$A_2 D A_2^{-1}$. Conjugating the latter by the torus
isolates every off-diagonal entry, again by distinct
characters. This gives the full Lie algebra, hence
Zariski density in $\SL_d(\R)$.

Every nonempty matrix product reduces modulo $p$ to the
matrix of its first letter. If two products are projectively
equal, the proportionality factor is a rational unit at
$p$, and comparison of the first entries gives the same
reduction. Thus the first matrix indices agree and cancel.
No nonempty product is scalar since the reduction is nonzero
of rank one. This proves projective freeness of the matrix-index words.
For equal
affine products the matrix words now agree. The first affine
map is determined by the first matrix index and, if needed,
the translation modulo $q$, since the matrix is zero there.
Cancel and repeat. Finally the two translations at the same
matrix exclude a common fixed point.

\paragraph{Probability vectors and final placement.}
Approximate each vector of affine probabilities by a strictly
positive rational one. For fixed $L$ the frequencies, weighted
log contractions and finite entropies vary continuously. By
projective and affine freeness the two entropy rates approach
the desired $b$ and $r+b$ to within the initial and final
approximation errors. The caps of Section~\ref{v:inputs} are
continuous and leave the target pair unchanged by the rectangle
conditions. Thus the resulting budgets and exponents give all
required accuracies.

Conjugate by a common rational affine change close to a Euclidean
motion taking the origin and the standard flag into $\mathcal U$.
The motion can be specified before the neighbourhoods are chosen.
Conjugacy preserves exponents, freeness and density, and the
perturbation of the motion can be made small enough to retain
strict contraction. This places the entire support as required.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{iv:finiteprobe}]
For the full table choose $\eta$ small enough that
$\delta_d-(d^2+d^3)\eta>2\eps$. Use
Lemma~\ref{ex:realization} with twice its accuracy allowance
smaller than the remaining slack. Compare each reading with
the midpoint of the separated bounds in Section~\ref{ex:fixed}.
The rank decision is forced even after both errors. Apply the
same argument to the flag-only cuts with their larger gap.
Theorems~\ref{iv:criterion} and~\ref{sp:first} and
Lemma~\ref{sp:pure} give the matching impossibility statements,
and Section~\ref{ex:num} gives the query lower bound.
\end{proof}

\begin{rem}[Exact scope of the verification]\label{ex:scope}
The Lean proofs for the inverse problems begin with the two-price infimum.
On the whole unitriangular cell they include simultaneous generic
rank, the analytic witnesses, the sharp full-table and flag
thresholds, the restricted criterion and the finite comparison
of dimension functions. They also give the two-maxima estimator
and the six-dimensional obstruction of Proposition~\ref{iv:alone}.
For the cuts of Theorem~\ref{sp:uncrossed} they prove exact
recovery without prior ranks by rounding the two heights separately.
For nonempty cuts with proper subcut ranks supplied they give
the strict noise threshold, all possible values in
Theorem~\ref{sp:classification} and the first dimensions.
The parity bounds \eqref{sp:ceil} and both directions of the
factor correspondence in \eqref{sp:divisors} are included.

The proof that each extremal value in Theorem~\ref{sp:first}
belongs to just one cut, the counting asymptotics, the
realization by rational systems and the random image theorem
are on paper. The inverse verification starts at
\eqref{v:answer}. Passing from a stationary law to that
formula is a separate part of the argument.
\end{rem}

\division{smooth}{Smooth observations of the point}{Smooth observations of the point}
We turn to a different source of information about the
differential. If an observation is sufficiently regular, the
oscillations of the random flag prevent a persistent loss of
rank on a set of positive mass. We state the hypotheses afresh.
Until the end of the volume $r$ denotes the target dimension
and logarithms are natural.

\section{A regularity threshold}\label{s:sec:main}

Start with a finite family of invertible affine contractions
$g(x)=Ax+b$ on $\R^d$, $d\ge2$, sampled independently with
positive probabilities. Assume that their linear semigroup is
Zariski dense in $\GL_d(\R)$ and that the maps have no common
fixed point. There is no separation condition.
Write $G_n=A_1\cdots A_n$ and
\[
 X=\lim_{n\to\infty}g_1\cdots g_n(0),\qquad
 \mu=\operatorname{law}(X),\qquad D=\dim_H\mu.
\]
The singular values $\sigma_i$ in decreasing order satisfy
$\log\sigma_i(G_n)=-c_i n+o(n)$ almost surely,
with $0<c_1<\cdots<c_d$. All logarithms are natural.
Put
\[
                 a_i=c_{i+1}-c_i\qquad(1\le i<d).
\]
The limiting left singular flag is denoted by
$L_1\subset\cdots\subset L_{d-1}$, where $\dim L_i=i$.
Exact dimensionality means existence of an almost surely
constant limit of $\log\mu(B(x,h))/\log h$ as $h\downarrow0$.
Here $\mu$ is exact dimensional and $D>0$.

For a positive real order $u$, write $u=m+\theta$ with
$m$ a nonnegative integer and $0<\theta\le1$.
By regularity of order $u$ we mean $m$ continuous derivatives
with locally $\theta$-H\"older derivatives of order $m$,
using the function itself when $m=0$. This convention
includes locally Lipschitz top derivatives at integer orders.

\begin{thm}\label{s:th:dimension}
Fix $1\le r<d$ and let $k$ be the closest integer to $r$
in $[\lfloor D\rfloor,\lceil D\rceil]$. Define
\begin{equation}\label{s:eq:gap}
 \begin{split}
 I_{r,k}&=\{i:1+(k-r)_+\le i\le d-1-(r-k)_+\},\\
 \alpha_{r,k}&=\max_{i\in I_{r,k}}a_i/c_1 .
 \end{split}
\end{equation}
If $k=d$ take $\alpha_{r,k}=0$. Let $f:U\to\R^r$ on
an open set have regularity of order $1+\alpha_{r,k}$
when $k<d$, and be $C^1$ when $k=d$. On the rank-$r$
locus of $f$, the image of every positive-mass restriction
of $\mu$ is exact dimensional of dimension $\min(r,D)$.
\end{thm}

For $r=d$ the local inverse theorem suffices.
In the plane with $D<2$ the order is $c_2/c_1$.
In dimension three, if the contractions have exponents
in the ratio $2:3:4$, order $3/2$ suffices for all
target dimensions. It would cost order two to use the
full spread of the spectrum in place of adjacent gaps.
When $D\le1$, only the first $d-r$ gaps enter.
When $D\ge d-1$ and $r=1$, at most the last gap enters.
The conclusions are for each fixed map, and do not
assert absolute continuity when the image has full dimension.

\subsection{The scale at the endpoint}

A profile is an eventually positive, nondecreasing $C^1$
function $\psi$ of a large real variable with
\[
             \psi(t)=O(\log t),\qquad t\psi'(t)=O(\psi(t)).
\]
We also allow $\psi=0$. Define $\mathcal C(u,\psi)$ as
above with the H\"older modulus replaced, for small $h$, by
\begin{equation}\label{s:eq:omega}
        \omega_{\theta,\psi}(h)=h^\theta\exp(\sqrt t\,\psi(t)),
                               \qquad t=\log(1/h).
\end{equation}
All estimates using a modulus allow a constant multiplier
on each compact set. This modulus increases with $h$ near
zero and $\omega_{\theta,\psi}(h)/h$ is nonincreasing.
In particular multiplying $h$ by a bounded factor greater
than one costs only a bounded factor.

For $1\le i<d$ introduce
\begin{align}
 Z_i(n)&=\log\frac{\sigma_{i+1}(G_n)}{\sigma_i(G_n)}
             -\frac{a_i}{c_1}\log\sigma_1(G_n),\notag\\
 s_i^2&=\lim_{n\to\infty}\frac{\Var Z_i(n)}{nc_1}\ \in(0,\infty).
                                                       \label{s:eq:s}
\end{align}
Positivity matters, including for walks with a random
determinant. We prove it in Section~\ref{s:sec:cocycle}.
For $s>0$ put
\begin{equation}\label{s:eq:I}
 \mathcal I_s(\psi)=
       \int^\infty (1+\psi(t))\exp\left(-\frac{\psi(t)^2}{2s^2}\right)
                                     \frac{\,\mathrm d t}{t}.
\end{equation}
For a nonempty index set $I\subseteq\{1,\ldots,d-1\}$ use
\[
 \alpha(I)=\max_{i\in I}a_i/c_1,\qquad
 s(I)=\min\{s_i:i\in I,\ a_i=c_1\alpha(I)\}.
\]

\begin{thm}\label{s:th:end}
Theorem~\ref{s:th:dimension} holds for
$f\in\mathcal C(1+\alpha(I),\psi)$ if $I=I_{r,k}$ is nonempty and
$\mathcal I_{s(I)}(\psi)=\infty$. For every $d\ge2$ there
is a single finite system as above, with $0<D<1$, having
the following converse simultaneously for all $1\le r<d$.
If $\mathcal I_{s(I_{r,1})}(\psi)<\infty$, then for every
$\eps>0$ some global submersion in
$\mathcal C(1+\alpha_{r,1},\psi)$ sends a set of
$\mu$-mass greater than $1-\eps$ to the origin.
\end{thm}

Thus for these examples even the distinction between
a very large atom and the expected dimension is decided
at the following scale. With $s=s(I)$ take
\begin{equation}\label{s:eq:loglog}
             \psi(t)=s\sqrt{2\log\log t+p\log\log\log t}.
\end{equation}
Divergence holds precisely for $p\le3$, by substitution
$u=\log t$. In particular every strictly smaller order
than the one in Theorem~\ref{s:th:dimension} allows collapse
in the examples. The same system works for the two sides
of the test. We make no general assertion of necessity
for arbitrary systems.

\subsection{Which dimensions can occur?}

A stronger converse is possible if we use the scales of
the projected fibres. Here is the outcome for scalar
observations. Fix any noninteger $0<D<d-1$ and
\emph{any} $\gamma>1$. We give a finite system of
dimension $D$ and a number $s>0$ for which the following
holds, with $t=\min(1,D)$. When $\mathcal I_s(\psi)$
diverges, every scalar submersion of class
$\mathcal C(\gamma,\psi)$ near the attractor has exact
dimensional image of dimension $t$. When the integral
converges, the joint law of the lower and upper local
dimensions in the image can be any probability on
\[
           \{(t,t)\}\ \cup\
            \{(l,u):0\le l\le u\le\min(1,D/\gamma)\}
\]
giving positive mass to $(t,t)$, and no other law.
In particular if $\gamma>D$ there is a gap between
the triangle and that point. For $D<1$ the gap is
present at every such $\gamma$.

Theorem~\ref{s:th:laws} gives all target dimensions
simultaneously on this same system. It also shows that
there can be several disjoint intervals of possible
dimensions. The construction uses tangent graphs on large
parts of the measure and a way to prescribe the two
pointwise dimensions by a perturbation flat on a compact
set. We prove the required statements on conditional
supports directly for these examples.

\subsection{An obstruction involving one gap}

The following local statement explains the choice of $I$.
Write $L_0=0$, $L_d=\R^d$. For a matrix field $B$ on $U$
write
\[
                  r_i=\rank(B(X)|_{L_i}).
\]
The number of rows is any fixed positive integer.
Call $i$ a pivot if $r_i=r_{i-1}+1$.

\begin{thm}\label{s:th:pivot}
Fix $1\le i<d$ and set $\alpha_i=a_i/c_1$. For
$B\in\mathcal C(\alpha_i,\psi)$ with
$\mathcal I_{s_i}(\psi)=\infty$, the event
\begin{equation}\label{s:eq:pivot}
   X\in U,\qquad i\text{ is not a pivot},\qquad
                    i+1\text{ is a pivot}
\end{equation}
has probability zero. This conclusion also holds for
a Borel law of invertible affine maps under the assumptions
of Section~\ref{s:sec:cocycle}.
\end{thm}

For example a field of $i$-planes of this regularity
cannot agree with $L_i$ at $X$ on a set of positive
probability. Apply the theorem to the orthogonal projections
onto their complements. This statement concerns a function
of the \emph{position}, even if the position determines
the whole random flag measurably. Section~\ref{s:sec:graphs}
proves sharpness for each individual plane on the same
systems as in Theorem~\ref{s:th:end}.

The index set in \eqref{s:eq:gap} solves a rank problem
for arbitrary $1\le k<d$. If $B$ has rank $r$ and
$r_k<\min(k,r)$, the first $k$ positions include
at least $1+(k-r)_+$ nonpivots, and some pivot occurs
after $k$. Take the last nonpivot up through $k$ and
let $i+1$ be the next pivot. Then $i\ge1+(k-r)_+$,
and $i\le d-1-(r-k)_+$ since if $k<r$ at least
$r-k+1$ pivots are still needed. Thus $i\in I_{r,k}$.
At maximal gaps Theorem~\ref{s:th:pivot} applies since
the integral is increasing in $s$. At all smaller gaps
the extra smoothness gives the required order with
profile zero. In particular for $B=df$ under
Theorem~\ref{s:th:end},
\[
                    \rank(df_X|_{L_k})=\min(k,r)
\]
almost surely on the rank-$r$ locus. Section~\ref{s:sec:image}
shows how to use this when $k$ is on either side of $r$.

\subsection{Background and organization}

For the exact dimension and the projections in the
stationary dual directions we use Feng \cite{Feng} and
Li, Pan and Zhang \cite[Theorems~1.3 and 2.2]{LPZ}.
We use their projected dimensions directly. The prediction
argument in Section~\ref{s:sec:image} converts these into
a lower bound for the nonlinear image, with no need
to identify an entropy rate of exact products.
For related geometric questions concerning differentiability
of fractal curves and regularity of prescribed
parametrizations, see Bandt and Kravchenko \cite{BK}
and B\'ar\'any, Kiss and Kolossv\'ary \cite{BKK}.
Here the regular field or graph is free to vary and
need only agree on a set of positive measure.

The integral in \eqref{s:eq:I} is the classical
Erd\H{o}s--Feller--Kolmogorov--Petrowsky test
(see e.g.\ \cite{SMT} for the fair coin version).
For strong approximations of matrix products see
Cuny, Dedecker and Jan \cite{CDJ}. We give the estimates
needed here, including a count at a deterministic family
of times in \emph{both} directions of the walk.
This yields a version of the test with arbitrary
measurable conditions at the terminal time.
Section~\ref{s:sec:zoom} proves the pivot obstruction by
a polynomial argument. Sections~\ref{s:sec:last} and~\ref{s:sec:criterion}
give a strengthening when a conditional support hypothesis
allows one to work at a faster contracting scale.
Sections~\ref{s:sec:laws}--\ref{s:sec:realize} give the
construction and classification just described.

\section{Fluctuations of real contrasts}\label{s:sec:cocycle}

For this section and the pivot argument we may take
any Borel law of invertible affine steps with Zariski
dense linear semigroup generated by the support,
no common fixed point, $c_1>0$ and
\begin{equation}\label{s:eq:moment}
        \E(\|A\|+\|A^{-1}\|+|b|)^\eta<\infty
                                    \quad\text{for some }\eta>0.
\end{equation}
Negative top exponent ensures almost sure convergence of
the affine series, since $|b_n|$ has subexponential
growth. We use a two-sided iid sequence, with shift $T$,
and the product order of Section~\ref{s:sec:main}.

\subsection{Flags and the affine support}

We specify the random matrix facts used below.
Zariski density implies a simple spectrum, and the limiting
left singular spaces give the unique stationary flag with
\begin{equation}\label{s:eq:equiv}
     L_i(\omega)=G_n L_i(T^n\omega) .
\end{equation}
There is a stationary row flag $\xi_0$ from the independent
past, updated to $\xi_n=\xi_0 G_n$ by row action. For
each proper exterior degree, if $v$ is a unit representative
of the corresponding space of either stationary flag, then
\begin{equation}\label{s:eq:power}
             \sup_{\|w\|=1}\PP\{|\ip{v}{w}|\le h\}
                               \le K h^\delta\qquad(0<h<1)
\end{equation}
for some $K,\delta>0$. We use the standard Zariski density
criteria and stationary flag theory as in \cite[\S1.1]{LL}
and the hyperplane estimate in \cite[Proposition~2.56]{Li}
on the exterior powers, which are irreducible and proximal.

Here are details concerning determinant signs.
Positive determinant words are still Zariski dense in
$\GL_d$. If there is a negative word, right multiplication
by one fixed such word takes all negative words to positive
ones. Two translates of a proper closed subset cannot cover
the irreducible variety $\GL_d$. The normalized positive words
are dense in $\SL_d$ in the Zariski topology by pulling
back to positive scalar multiples, or by taking commutators.
Indeed the Zariski closure of a matrix semigroup is a group
\cite[Remark~4.12]{BQ}, and scalar factors cancel in
commutators. The elementary shears are commutators and
generate $\SL_d$.

Use independent blocks ending at the first return to
positive determinant. The lengths have exponential tails.
The returned products have a positive power moment on
the norm and inverse norm even after normalization. To see
this, for length $l$ bound the contribution to the moment
of order $p$ of the product of the individual size bounds
by $\PP\{\text{length}=l\}^{1/2}(\E M^{2p})^{l/2}$
with $M=\|A\|+\|A^{-1}\|$. Sum for small enough $p$ and
use polynomial bounds for normalization. Every positive
support word splits at such returns, and reversal preserves
the block law, since the only sign patterns are a single
positive or two negatives enclosing positives. This
justifies use of the determinant-one results also for
transposed products. The ordinary and returned forward
flags agree by passage to the subsequence of returns.
Equivalently, convergence on that subsequence extends
to all times since the intervening products and their
inverses have subexponential size and all singular gaps
are exponential. The same applies to row flags.

\begin{lem}\label{s:lem:joint}
The support of $(X,L_1,\ldots,L_{d-1})$ is Zariski
dense in the product of affine space and the flag variety.
\end{lem}
\begin{proof}
Take the complex Zariski closure of the affine semigroup
in the affine group. It is a group, and its linear
projection is all of $\GL_d(\mathbb C)$, by the closed
image theorem for algebraic groups over an algebraically
closed field \cite[\S5, in particular Proposition~5.46]{Milne}.
The kernel is a translation group invariant under
$\GL_d(\mathbb C)$, hence trivial or all translations.
In the first case a lift of $2I$ commutes with every
element by injectivity. Its unique fixed point is fixed
by all elements, and taking real parts gives a common
real fixed point for our maps. Thus the closure is the
whole affine group. By stationarity and continuity the
real joint support contains the forward orbit of each
of its points under all support words. A polynomial
relation on it extends along the whole group, which is
transitive on point--flag pairs. One can use homogeneous
Pl\"ucker coordinates in this argument.
\end{proof}

\subsection{Centering}

Write $u=(u_1,\ldots,u_d)\in\R^d$ and put
\[
   Y_u(n)=\sum_j u_j(\log\sigma_j(G_n)+nc_j).
\]
We will use the same function of a product on any interval
of indices, centering by the length of that interval.

\begin{lem}\label{s:lem:mart}
There is a stationary sequence of martingale differences
$D_j$ with uniformly bounded conditional moments of every
finite order such that
\[
       \sup_n\left\|Y_u(n)-\sum_{j=1}^nD_j\right\|_{L^p}
                                  <\infty\qquad(1\le p<\infty).
\]
The same estimate holds for every interval, with the
same sequence. Consequently
\begin{equation}\label{s:eq:var}
 \|Y_u(n)\|_{L^p}=O_p(\sqrt n),\qquad
       \Var Y_u(n)=nv+O(\sqrt n),\qquad v=\E D_1^2 .
\end{equation}
\end{lem}
\begin{proof}
Use the row flag at the beginning of the interval.
For degree $j$ take the logarithm of the stretch on
its exterior line. The deficit from
$\log\|\bigwedge^j G_n\|$ is at most the negative
logarithm of the absolute pairing with a unit top
left singular vector in that power. This has uniformly
bounded moments of all orders by independence and
\eqref{s:eq:power}. For $j=d$ there is no error.

The line stretch is additive. We recall the centering
argument of Benoist and Quint \cite[Proposition~4.9]{BQ}.
For a projective row $z$ in the exterior representation,
with unit representatives understood, put
\[
          b(z)=\int\log|\ip{z}{w}|\,d\nu_j(w),
\]
where $\nu_j$ is the stationary column law in that
representation. The function is bounded and continuous
by \eqref{s:eq:power} and uniform truncation. Writing $A$
also for its exterior action, comparison of the two
ways of evaluating $zAw$ gives
\[
   \E_A\big(\log\|zA\|+b(zA)-b(z)\big)
                    =\E_{A,w}\log\|Aw\|.
\]
The expectation is constant. Subtract it and use the
past filtration. Conditional moment bounds follow from
\eqref{s:eq:moment}. The constant is the sum of the
first $j$ Lyapunov exponents by the singular value limit
and the bounded error just proved. For the determinant
subtract the ordinary mean. Taking linear combinations
of these identities proves the first assertion.
For even moments of order $2p$ the martingale sum has
moment $O_p(n^p)$, by induction expanding one step,
discarding the linear term in the increment and bounding
the others by the lower moments. Orthogonality and the
bounded $L^2$ error give the variance assertion.
\end{proof}

\subsection{A nondegeneracy argument with adjacent minors}

\begin{lem}\label{s:lem:positive}
If $u$ is nonconstant then $v>0$ in \eqref{s:eq:var}.
\end{lem}
\begin{proof}
Suppose the corrected increment vanishes. By continuity
it vanishes on the product of the supports of the row
flag and the step law. The row support is invariant
under each support update. For every word $G$ with
eigenvalues $\gamma_j$ of strictly decreasing absolute
values, the attracting row flag belongs to this support.
Indeed iterate a transverse flag from the support,
available by \eqref{s:eq:power}. Telescoping along this
periodic orbit gives
\begin{equation}\label{s:eq:period}
         \sum_j u_j\log|\gamma_j(G)|
                 =-|G|\sum_j u_j c_j ,
\end{equation}
where $|G|$ denotes word length.

Such a regular word exists. Take products with every
singular gap tending to infinity and converging singular
frames along a subsequence. Multiply on the right by
one fixed word making the limiting leading exterior
pairings nonzero, possible by Zariski density. In each
proper exterior power the normalized products then
converge to a rank-one matrix of nonzero trace.
They are proximal in all these powers for all sufficiently
large indices, as required.

Fix such a $G$ and take its real eigenbasis.
Write $\Delta_j(H)$ for the leading principal minor of
order $j$ in this basis, and $b_j=u_j-u_{j+1}$ with
$u_{d+1}=0$. For words $H$ with all these minors
nonzero, $G^{2n}H$ is eventually regular. The spectral
radius in each exterior power divided by that of $G^{2n}$
tends to $|\Delta_j(H)|$ by the same rank-one argument.
Subtracting the cost of $G^{2n}$ in \eqref{s:eq:period} gives
\[
              \sum_j b_j\log|\Delta_j(H)|=-|H|\sum_j u_jc_j .
\]
Apply this also to $HG^{2n}K$, where $K$ satisfies the
same minor conditions. Subtract the three separate
identities. For $j<d$ set $J_j=\{1,\ldots,j\}$,
$J'_j=J_j\setminus\{j\}\cup\{j+1\}$ and
$\rho_j=|\gamma_{j+1}/\gamma_j|$. By Cauchy--Binet the
$j$th remaining logarithm is
\[
        \rho_j^{2n}\left(
        \frac{\det H_{J_j,J'_j}\det K_{J'_j,J_j}}
                  {\Delta_j(H)\Delta_j(K)}+o(1)\right).
\]
Indeed $J'_j$ is the unique second largest product
of $j$ eigenvalue moduli. The leading terms also ensure
the required nonzero minors. The determinant term
cancels exactly. Divide by the largest $\rho_j^{2n}$
with $j<d$, $b_j\ne0$. This leaves a rational identity
on pairs of words, hence on the full minor-open set.
For any surviving $j$, take $H=I+E_{j,j+1}$ and
$K=I+E_{j+1,j}$. Its coefficient is one and all others
are zero, contradicting $b_j\ne0$.
\end{proof}

In particular \eqref{s:eq:s} holds. The contrast is
nonconstant and has zero drift. The argument does not
require the coefficients to be rational or the adjacent
moduli $\rho_j$ to be distinct.

\section{An integral test with measurable conditions}\label{s:sec:test}

Use a nonconstant $u$ and abbreviate $Y(n)=Y_u(n)$,
$v=\lim_n\Var Y(n)/n$. Let $C>0$ and put
\[
     s=\sqrt{v/C},\qquad H(t)=\sqrt t\,\psi(t).
\]
We need a small power margin on either side of the
classical boundary.

\begin{thm}\label{s:th:marked}
In the setting of Section~\ref{s:sec:cocycle} the following
hold almost surely.
\begin{enumerate}[label=(\roman*)]
\item If $\mathcal I_s(\psi)<\infty$, then eventually
$Y(n)<H(Cn)-n^{0.49}$.
\item If $\mathcal I_s(\psi)=\infty$, then for any fixed
measurable set $E$ of positive probability on the
two-sided iid space, infinitely many $n$ satisfy
\[
             Y(n)>H(Cn)+n^{0.49},\qquad T^n\omega\in E .
\]
\end{enumerate}
\end{thm}

The null set in (ii) can depend on $E$. The purpose of
the condition is to use information about a conditional
law that may have no continuity in its base.

\subsection{A block approximation}

We give an elementary approximation with more accuracy
than needed. For $Y(n)$ and a centred normal of variance
$nv$ the least mean absolute difference over couplings is
\begin{equation}\label{s:eq:wone}
                              O(n^{3/7}).
\end{equation}
Recall that on the line this cost equals the supremum
of the expectation differences of $1$-Lipschitz functions.
Indeed integrate the absolute difference of the two
distribution functions. The increasing quantile coupling
attains this cost by integration of interval indicators,
and a primitive of the sign of the difference, with
appropriate sign, attains it on the test function side.

Divide the product into $m=\lceil n^{3/7}\rceil$
consecutive blocks of lengths differing by at most one.
Replacing $Y(n)$ by the sum of the independent block
variables costs $O(m)$ in $L^1$, by subtracting the
same martingale sums in Lemma~\ref{s:lem:mart}. The means
cost another $O(m)$. Normalize the centred sum by $\sqrt n$.
The sum of third absolute moments of the normalized
summands and of their independent Gaussian replacements
of matching variances is $O(m^{-1/2})$. Smooth any
$1$-Lipschitz test at width $\lambda$ by a fixed smooth
probability kernel of compact support. The uniform cost
is $O(\lambda)$ and the third derivative is
$O(\lambda^{-2})$ by differencing against the value
at the centre. Replace one summand at a time and expand
to order two. The total error is
$O(\lambda+\lambda^{-2}m^{-1/2})=O(m^{-1/6})$
for $\lambda=m^{-1/6}$. Restoring scale costs
$O(\sqrt n\,m^{-1/6})$. By \eqref{s:eq:var} the variance
of the unnormalized sum differs from $nv$ by
$O(\sqrt{mn})$, so matching the final standard deviation
costs $O(\sqrt m)$ because $v>0$. This proves
\eqref{s:eq:wone}.

On an extension there is a standard Brownian motion $W$
such that
\begin{equation}\label{s:eq:asip}
                     Y(n)-\sqrt v W(n)=O(n^{0.48})
                               \quad\text{almost surely}.
\end{equation}
Indeed partition the indices in $(N,2N]$, $N$ dyadic,
into $\lceil N^{1/16}\rceil$ blocks of comparable length.
Use the preceding couplings independently on the blocks
to generate the Brownian increments, filling with independent
Brownian bridges. The initial unit interval can be filled
independently. The sum of the mean absolute coupling costs
on this range is
$O(N^{1/16+(15/16)(3/7)})=O(N^{13/28})$.
Also, replacing complete blocks by their martingale sums
costs $O(N^{1/16})$ in total mean. By Markov and
Borel--Cantelli these total costs are $O(N^{0.48})$
almost surely. The single errors between $Y(n)$ and
its martingale sum satisfy this bound simultaneously
by the uniform moments. Within each block all partial
martingale sums from the block start and all corresponding
Brownian increments at integer times have the same
bound almost surely. For example their $256$th moments
are $O((N^{15/32})^{256})$, and the union over the $N$
times is summable along dyadic $N$ after division by
$N^{256\cdot0.48}$. Summing the accumulated errors over
the preceding dyadic ranges proves \eqref{s:eq:asip}.
At a fixed time the same coupling satisfies
\[
               \E|Y(n)-\sqrt v W(n)|=O(n^{15/32}).
\]
Indeed the complete blocks cost $O(n^{13/28})$ in
total mean and the unfinished block costs $O(n^{15/32})$
by its second moment.

Both \eqref{s:eq:wone} and \eqref{s:eq:asip} apply to the
reverse sequence $Y(n)\circ T^{-n}$. Indeed transpose
the products ending at time zero to put them in
the forward product order for the reversed iid sequence.
The singular values are unchanged and the variance is
the same. The two Brownian couplings need not coexist.

\subsection{Gaussian sampling on logarithmic time}

Write $z(t)=\psi(Ct)/s$ and $z_m=z(e^m)$.
The process $V(t)=e^{-t/2}W(e^t)$ is stationary standard
Gaussian with correlations $e^{-|t-t'|/2}$. By the
derivative assumption, on $e^m\le t\le e^{m+1}$ the
difference $z(t)-z_m$ need not be small. We will only
use monotonicity on this interval. Integral convergence
in \eqref{s:eq:I} is equivalent to
\begin{equation}\label{s:eq:series}
              \sum_m (1+z_m)e^{-z_m^2/2}<\infty
\end{equation}
by an integral comparison, also when $z$ is bounded.

If \eqref{s:eq:series} converges, on $[m,m+1]$
divide time into $\lceil 1+z_m^2\rceil$ intervals
of equal length. On an interval starting at $t$ of
length $l$, the probability that $V$ exceeds
$w=z_m-O(e^{-0.01m})>0$ is at most
$2\PP\{N_0>w e^{-l/2}\}$ by Brownian reflection,
where $N_0$ is standard normal. Since $z_m=O(m+1)$,
summing over the intervals gives $O((1+z_m)e^{-z_m^2/2})$.
Thus \eqref{s:eq:asip} gives (i) of Theorem~\ref{s:th:marked}.

Suppose now that the series diverges. Sample at integers
\[
       n_{mj}=\left\lceil \exp(m+j/M_m)\right\rceil,\qquad
       0\le j<M_m,\qquad M_m=\lceil 1+z_{m+1}^2\rceil ,
\]
starting with $m$ sufficiently large to ensure distinct
times in their indicated half-open logarithmic blocks. Use a common threshold $z_{m+1}$ in this block.
Put $p_m=\PP\{N_0>z_{m+1}\}$ and
$R_b=\sum_{m\le b}M_m p_m$. Thus $R_b\to\infty$.
The count of events $V(\log n_{mj})>z_{m+1}$ through
block $b$, divided by $R_b$, tends to one almost surely
and in $L^1$.

Here are details of the count. For two samples $h$ slots
apart in a block, the correlation $\rho$ satisfies
$1-\rho\ge c h/M_m$. If both exceed $z=z_{m+1}$, their
normalized sum exceeds $z\sqrt{2/(1+\rho)}$. The ordinary
normal tail bounds give joint probability at most
$K p_m e^{-c'h}$, since $z^2/M_m$ is bounded below for
$z\ge1$ and there are boundedly many slots for $z<1$.
The block count thus has second moment $O(M_m p_m)$.
For blocks separated by $h\ge2$ units, the absolute
covariance of their counts is at most a constant times
$e^{-h/2}$ times the product of the square roots of
these second moments. Indeed the Gaussian process is
Markov, so we may condition the past and future counts
on the two intervening endpoints separately. For two
standard normal variables of correlation $\rho$, the
density with respect to the product law minus one has
$L^2$ norm $|\rho|/\sqrt{1-\rho^2}$ by the two-dimensional
Gaussian integral. Apply Cauchy--Schwarz with
$\rho=e^{-(h-1)/2}$. Adjacent blocks use Cauchy--Schwarz
directly. Summation gives variance $O(R_b)$. Take the
first $b$ for which $R_b$ crosses each integer square
and interpolate by monotonicity, noting $M_m p_m=O(1)$.
This proves the assertion.

\subsection{Changing the event at the endpoint}

At the sample $n=n_{mj}$ use the event
\[
       A_n=\{Y(n)>\sqrt{vn}\,z_{m+1}+2n^{0.49}\}.
\]
It implies the desired strict inequality in (ii).
The same normalized count limit holds for $A_n$,
and also for $T^n A_n$, the event on the $n$ letters
ending at zero. In fact \eqref{s:eq:asip} on either
sequence gives only finitely many discrepancies almost
surely from the corresponding normal count. The normal
probability within $O(n^{-0.01})$ of the threshold is
summable at these times, since $M_m=O((m+1)^2)$.
More directly, the expected number of discrepancies
is finite. At each sample the coupling estimate in mean
and Markov's inequality bound the discrepancy probability
by $O(n^{-0.01}+n^{15/32-0.49})$, a summable sequence.
Dividing the total error by $R_b$ gives convergence of
the difference in $L^1$. The count limits also hold if
we stop partway through the last block, normalizing with
the sum of the corresponding normal probabilities, since
a whole block adds only a bounded amount to the mean.

There is a simple way to finish without estimating
correlations with $E$. Let $B_N$ be the union of
$A_n\cap T^{-n}E$ over sample times $n\ge N$.
Writing $S_b^+$ and $S_b^-$ for the normalized forward
and reverse counts, we have
\[
              \int_E S_b^- \,\mathrm d\PP
              \le N/R_b+\int_{B_N}S_b^+ \,\mathrm d\PP .
\]
Let $b$ and then $N$ tend to infinity. With probability
at least $\PP(E)$ there are infinitely many tagged hits.
Consequently the event
\[
 \limsup_{\substack{n\to\infty\\T^n\omega\in E}}
     \left(Y(n)-H(Cn)-n^{0.49}\right)=+\infty
\]
has positive probability. Here the limsup uses \emph{all}
times. This event is forward invariant. Dropping the
first matrix changes the centred contrast by a bounded
amount depending on that matrix, by the singular value
inequalities, and the boundary is eventually nondecreasing.
Thus ergodicity gives probability one.
This proves Theorem~\ref{s:th:marked}.

\subsection{A stronger count for fixed endpoint tests}

One can also retain the normalization. For each fixed
measurable event $E$ the normalized count of the tagged
hits through block $b$ tends to $\PP(E)$ in $L^1$.
In particular for any fixed measurable event $B$,
\begin{equation}\label{s:eq:mix}
 \frac1{R_b}\sum_{m\le b,\,j}
       \PP(B\cap A_{n_{mj}}\cap T^{-n_{mj}} E)
                       \ \longrightarrow\ \PP(B)\PP(E).
\end{equation}
First take $E$ depending only on the letters at indices
$-l,\ldots,l$. For large $n$ remove the last $l+1$
letters in $A_n$ while keeping its original threshold.
Call the new test $A'_n$. The difference of contrasts
has uniformly bounded first moment by the singular
value inequalities. A window of width $n^{0.49}$,
\eqref{s:eq:wone} and Markov's inequality show that
$\sum_n\PP(A_n\triangle A'_n)<\infty$ on the grid.
The variables
\[
           \ind_{A'_n}(\ind_E\circ T^n-\PP(E))
\]
are centred and pairwise orthogonal for times more
than $2l$ apart, by conditioning just before the terminal
window of the later time. Their sum through block $b$
therefore has variance $O_l(1+R_b)$, by Cauchy--Schwarz
for the remaining pairs. This proves the assertion for
cylinders. For general $E$ approximate it in probability
by a cylinder $E'$. The $L^1$ error in the normalized
count is at most $\int_{E\triangle E'}S_b^-\,\mathrm d\PP$,
which tends to $\PP(E\triangle E')$.

\section{A minor with one exchanged column}\label{s:sec:zoom}

We prove Theorem~\ref{s:th:pivot} in a form that permits
conditioning. The unconditional proof uses $q=0$ throughout.

\subsection{The available directions at a tail}

Choose an orthonormal row frame $R(\xi)$ adapted to a
row flag, measurably. For $0\le q<d$ let $p_q$ retain
the first $q$ coordinates. We will use the following
condition when specified:
\begin{equation*}\tag{$\mathrm Z_q$}\label{s:eq:zq}
 \begin{gathered}
  \text{Given }\xi_0,\ p_q R(\xi_0)X,\text{ the remaining
  coordinates of }R(\xi_0)X\\
  \text{and the entire forward flag have joint support
  Zariski dense}\\
  \text{in }\R^{d-q}\times\{\text{full flags}\}
  \text{ for almost every base.}
 \end{gathered}
\end{equation*}
This is invariant under the choices of signs in the
row frame. For $q=0$ it follows from Lemma~\ref{s:lem:joint}
and independence of $\xi_0$.

\begin{lem}\label{s:lem:escape}
Assume \eqref{s:eq:zq}. Fix a degree bound.
There exist a set of row flags of positive probability
and constants $\delta>0$, $K<\infty$ with the following
property. For each such flag, a set of first $q$
coordinates of conditional mass at least $\delta$ and
norm at most $K$ has this property in the corresponding
conditional laws. Use $z$ for the last $d-q$ coordinates
and $T_*$ for the lower unitriangular matrix of the
forward flag in an arbitrary orthogonal frame $V$.
For every such $V$ and every polynomial $P$ of the
specified degree or less in $z$ and the strict lower
entries, the event
\begin{equation}\label{s:eq:escape}
       |z|+\|T_*\|\le K,\qquad
           |P(z,T_*)|\ge\delta\|P\|_{\rm coeff}
\end{equation}
has conditional probability at least $\delta$. The event
requires the triangular chart to be defined. The norm
is Euclidean in the monomial basis, including the constant.
\end{lem}
\begin{proof}
Fix a base with dense support. For every pair of a
frame and a unit polynomial there is a support point
in the open chart with nonzero value. Indeed the
strict lower entries are independent coordinates on
the open cell, rational in Pl\"ucker coordinates.
This nonvanishing persists on a neighbourhood of
the support point and of the pair. Compactness of
the frames and unit polynomials gives a finite subcover.
Take minima of the positive masses and lower bounds,
and a common bound on the coordinates. The constants
can be made uniform on a set of bases of positive
measure, then disintegrated over row flags. For
measurability, use countable bases of relatively compact
open sets in the parameter and sample spaces, with
the chart, norm and strict value conditions holding
on their closures. There are just countably many
finite certificates of this kind with rational bounds.
\end{proof}

For the remainder of this section put $C=c_{q+1}$
and, for the chosen $i$, define
\begin{align}
 \alpha&=a_i/C,\quad
     R_i(n)=\frac{\sigma_{i+1}(G_n)}{\sigma_i(G_n)},\notag\\
 Z_{i,q}(n)&=\log R_i(n)-\alpha\log\sigma_{q+1}(G_n),
 \qquad s_{i,q}^2=\lim_n\frac{\Var Z_{i,q}(n)}{nC}.
                                                     \label{s:eq:Ziq}
\end{align}
The contrast has zero drift and nonconstant coefficients.
Indeed it has a negative coefficient at $i$ and is
nonconstant also if $q+1=i+1$ since then $\alpha<1$.
Lemmas~\ref{s:lem:mart} and~\ref{s:lem:positive} apply.

\begin{thm}\label{s:th:fibre}
Under \eqref{s:eq:zq}, the pivot obstruction
\eqref{s:eq:pivot} holds with order $\alpha$ and scale
$s_{i,q}$ in place of $\alpha_i,s_i$.
\end{thm}

\subsection{Keeping the first coordinates fixed}

Use singular frames
$G_n=U_n\Sigma_n V_n^{\mathsf T}$, chosen measurably.
All the singular values and frames here belong to the
linear part of the prefix. The prefix translation
is denoted by $b_n'$. After the prefix write a possible
tail point as $x'=R(\xi_n)^{\mathsf T}(y,z)$, so
\[
                  X=b_n'+G_n x',\qquad y\in\R^q.
\]
At fixed $y$ the linear map from $z$ to $X$ has
norm at most
\begin{equation}\label{s:eq:fast}
             h_n=n^B\sigma_{q+1}(G_n)
\end{equation}
almost surely for all large $n$, with fixed $B$.
Indeed its image lies in the kernel of the first $q$
rows of $R(\xi_0)$. Orthogonal projection off the
first $q$ left singular axes has minimum stretch on
this kernel at least the absolute pairing of the
two unit $q$-vectors of the initial rows and the
first $q$ left axes. This follows by complementary
minors in an orthogonal matrix, since each singular
value of the projection is at most one. That pairing
exceeds $n^{-B}$ eventually by \eqref{s:eq:power},
independence and Borel--Cantelli. The projected map
has norm at most $\sigma_{q+1}(G_n)$. For $q=0$ take $B=0$.

For a field of order $\alpha=m+\theta$ with profile
$\psi$, write
\[
               \Omega_{\alpha,\psi}(h)=h^\alpha
                          \exp H(\log(1/h)).
\]
By Theorem~\ref{s:th:marked}(ii), if
$\mathcal I_{s_{i,q}}(\psi)=\infty$, almost surely there
are infinitely many times with $\xi_n$ in the good set
of Lemma~\ref{s:lem:escape} and
\begin{equation}\label{s:eq:slack}
                \Omega_{\alpha,\psi}(h_n)=o(R_i(n))
                       \quad\text{along these times}.
\end{equation}
Indeed $\log(1/h_n)=Cn+O(n^{0.6})$ almost surely by
the moment bounds in Lemma~\ref{s:lem:mart} and
Borel--Cantelli. The resulting difference between
$H(\log(1/h_n))$ and $H(Cn)$ is $O(n^{0.1}\log n)$
by the derivative assumption. This and $B\alpha\log n$
are absorbed by the margin $n^{0.49}$.
The good set is tested at $T^n\omega$ through its past.
The degree bound in the lemma is fixed below, independently
of $n$.

\subsection{Excluding a pivot after a missed position}

\begin{proof}[Proof of Theorem~\ref{s:th:fibre}]
Suppose the event in \eqref{s:eq:pivot} has positive
probability. Work on a positive-probability part with
$X$ in a fixed compact subset of $U$. Let $J_0$
be the pivot indices strictly before $i$, and put
\[
                  J=J_0\cup\{i\},\qquad
                  J'=J_0\cup\{i+1\},\qquad l=|J|.
\]
We may fix the pivot pattern. In any orthonormal frame
of the actual flag the images of the columns $J'$ under
$B(X)$ are independent. The determinant on some $l$ rows
is thus nonzero. Since the left singular frames converge
to the actual flag up to column signs, we may further
restrict to an event $A$ of positive probability with
a fixed choice of rows and
\begin{equation}\label{s:eq:nonzero}
          |\det(B(X)U_n)_{:,J'}|\ge b_*>0
                             \qquad(n\ge n_0).
\end{equation}
Here and below we keep just those rows of the matrix field.
The rank of the original field on $L_i$ is $l-1$, so
every $l$ images of vectors in $L_i$ are dependent.

Take a typical path in $A$. Given the entire past
through time $n$, the probability of $A$ tends to one
by martingale convergence. Take the times \eqref{s:eq:slack}
with the degree in the escape lemma at least $l(m+1)$.
Conditional on the prefix and past, the original tail
is fresh. Use the good first coordinates $y$ and
their conditional tail laws from Lemma~\ref{s:lem:escape}.
We show that at each such $y$, at least $\delta$
of the conditional mass fails $A$ for all large chosen
$n$. All comparisons below take place with the same
prefix.

If there is no continuation in $A$ at this $y$ with
$|z|\le K$, the assertion follows from the lemma.
Otherwise choose one such continuation with coordinate
$z_0$ and point $X_0$. Taylor expand $B$ at $X_0$
through degree $m$, using $X=b_n'+G_nR(\xi_n)^{\mathsf T}(y,z)$,
and denote the resulting matrix polynomial by $P(z)$.
For $|z|\le K$ the error is $O(\Omega_{\alpha,\psi}(h_n))$
by \eqref{s:eq:fast}, since the two points differ by
at most $2Kh_n$. The constants are uniform over the
compact data. In particular $P(z_0)=B(X_0)$.

Use the tail flag in the frame $V_n$, with lower
unitriangular representative $T_*$. Its output in the
left frame is represented by $\Sigma_n T_*\Sigma_n^{-1}$
by \eqref{s:eq:equiv}. For a continuation in $A$ the
minor with columns $J$ of
$B(X)U_n\Sigma_n T_*\Sigma_n^{-1}$ vanishes, since
these columns before application of the field lie in $L_i$.
Replacing the field by $P$ gives a polynomial
\begin{equation}\label{s:eq:minor}
 \mathcal P(z,T_*)=
  \sum_{|K'|=l}
     \frac{\sigma_{K'}}{\sigma_J}
      \det(P(z)U_n)_{:,K'}\,\det (T_*)_{K',J},
      \qquad \sigma_{K'}=\prod_{a\in K'}\sigma_a(G_n).
\end{equation}
On $A$ with the bounds in \eqref{s:eq:escape} its modulus
is $O(\Omega_{\alpha,\psi}(h_n))$. Indeed the conjugated
lower entries have only shrunk, so the determinant
is Lipschitz on the bounded range in question.

In \eqref{s:eq:minor} extract the coefficient of the single
variable $(T_*)_{i+1,i}$, with no other strict lower
variable. There is only one contribution. The other
columns must use their diagonal entries, so $K'=J'$.
This gives, up to sign,
\[
                   R_i(n)\det(P(z)U_n)_{:,J'} .
\]
Evaluating this coefficient polynomial at $z_0$ and
using \eqref{s:eq:nonzero} gives
$\|\mathcal P\|_{\rm coeff}\ge c R_i(n)$ with $c>0$
uniform, since $|z_0|\le K$. Equivalently, at $z_0$ subtract the values at $T_*=I$
and $T_*=I+E_{i+1,i}$. Multilinearity in one column
gives the displayed quantity at $z_0$ directly. One of
these two values has modulus at least $b_*R_i(n)/2$.
These evaluations take place in the polynomial ring
and do not require either test flag in the support.
The degree is at most $l(m+1)$. By \eqref{s:eq:escape} and \eqref{s:eq:slack}, at
least $\delta$ of the conditional mass must lie outside
$A$. This is a pointwise contradiction on each good
fibre if its conditional success probability exceeds
$1-\delta$. No measurable selection of $z_0$ is needed.

Integrating over the good first coordinates costs at
least $\delta^2$ in failure probability, contradicting
the martingale limit. The argument at $q=0$ proves
Theorem~\ref{s:th:pivot}.
\end{proof}

\begin{rem}\label{s:rem:jet}
The proof also works for a field specified only on
a measurable set. It suffices to have, at each point
of that set, a polynomial of degree at most $m$ with
error $O(\Omega_{\alpha,\psi}(h))$ on points of the set
at distance $h$ from it, with measurable coefficients
and local bounds. One first restricts to sets of uniform
bounds and radii. Only the values on $A$ are used in
the upper bound for \eqref{s:eq:minor}.
\end{rem}

\section{From transverse derivatives to image dimension}\label{s:sec:image}

Here we prove the dimension assertion for the finite
systems of Section~\ref{s:sec:main}. The next proposition
also applies to the laws of Section~\ref{s:sec:cocycle}
if the input dimension statements in its first paragraph
are assumed.

\begin{prop}\label{s:prop:predict}
Suppose $\mu$ is exact dimensional of dimension $D>0$
and, for almost every independent row flag $\xi_0$,
the first $j$ coordinates $B_j=p_jR(\xi_0)X$ have
exact dimensional law of dimension $\min(j,D)$,
$1\le j\le d$. For $1\le k\le\lceil D\rceil$ and
a $C^1$ map $f$ on an open set, the lower pointwise
dimension of its image measure is at least $\min(k,D)$
at $f(X)$ almost surely on the event
\[
                  X\in U,\qquad df_X|_{L_k}
                                  \text{ is injective}.
\]
The image here uses the restriction of $\mu$ to $U$.
\end{prop}

For finite systems the hypotheses follow from
\cite[Theorems~1.3 and 2.2]{LPZ} with the kernel of
the first $j$ rows as the projection direction,
including exact dimensionality as in \cite{Feng}.
In the case $j=d$ no projection is needed.
For positivity one can use \cite[Theorem~1.2]{LPZ}.
Zero one-step information about $X$ would mean that
each map preserves its law, forcing a common fixed
point by contraction.

\subsection{How much information is needed}

Write $\iota_j=I(g_1;B_j\mid\xi_0)$ in nats and $\iota_0=0$.
We only need the lower bounds
\begin{equation}\label{s:eq:info}
 \iota_j\ \ge\ b_j:=\sum_{a<j}c_a+
                c_j\big(\min(j,D)-j+1\big)
                  \qquad(1\le j\le k).
\end{equation}
Indeed given the prefix, $B_j$ is related to the
corresponding tail variable by an invertible affine
map depending on the prefix and reference. The matrix
$R(\xi_0)G_n R(\xi_n)^{\mathsf T}$ is lower triangular.
The tail after removing a fixed prefix is independent
and $\xi_n$ has its stationary marginal, so the chain
rule gives
\[
             I(g_1,\ldots,g_n;B_j\mid\xi_0)=n\iota_j.
\]

Use a cubic grid of side $e^{-nc_j}$ for $B_j$, with
a single overflow cell outside a large box of radius
$e^{o(n)}$ growing to infinity. The grid entropy given
$\xi_0$ is at least $nc_j\min(j,D)-o(n)$ by exact
dimensionality and Fatou's lemma applied to the
sampled negative log mass. Given the prefix as well,
the entropy is at most
\[
                       n\sum_{a<j}(c_j-c_a)+o(n).
\]
To see this, truncate the input tail point to a ball
of slowly increasing subexponential radius. Its image
is the projection of a translated ellipsoid with axes
$e^{-nc_a+o(n)}$ off a set of probability tending to
zero. Cover before projection by balls of grid size.
The truncation and failed singular value bounds cost
$o(n)$ using the single failure bit and the global
log count $O(n)$. Subtraction proves \eqref{s:eq:info}
by data processing, even for step laws of infinite
Shannon entropy.

\subsection{Predicting a tail from the observation}

Fix $0<\eps<1$ small, an integer depth $h$ and
$\eps h\le n\le C_0h$ with $C_0>1/c_1$. Set
\[
            j(n,h)=\#\{a\le k:nc_a<(1-\eps)h\}.
\]
From the initial row flag, the prefix and the
$e^{-h}$-cell of $f(X)$, we can predict the tail
coordinate $B_{j(n,h)}\circ T^n$ with error tending
to zero whenever the true tail point remains in a fixed
open ball, on almost every path in the event of
Proposition~\ref{s:prop:predict}. For each possible
cell choose the first point of a countable dense set
in that ball whose output is in $U$ and whose observation
is within a fixed multiple of the cell width of its
centre. The multiple exceeds twice the cell diameter
in grid units. Use a default value if none exists.
Continuity gives a choice in the case under discussion.

Here is the geometric estimate. Take $j=j(n,h)>0$.
For the bounded tail difference $v$ of the chosen
and true inputs, split $G_n v$ along the first $j$
left singular directions and their orthogonal complement.
The second part has norm $O(\sigma_{j+1})$, taken as
zero for $j=d$. The first has norm
$O(e^{-h}+\sigma_{j+1})$. Indeed the derivative at
$X$ is bounded below on the first $j$ left axes
for large $n$, since their span approaches $L_j$.
Use differentiability at $X$, absorbing the small
multiple of the first part and bounding the effect
of the second part. It follows that the projection
of $v$ on the first $j$ right axes has norm at most
\[
                 O((e^{-h}+\sigma_{j+1})/\sigma_j)=o(1)
\]
uniformly over the indicated times. The first $j$
rows of $\xi_n$ approach that right space. Indeed
the first $j$ rows of $\xi_0$ project invertibly onto
$L_j$ almost surely by \eqref{s:eq:power}, hence with
bounded inverse onto the first $j$ left axes for
large $n$. Applying $G_n$ leaves a graph of norm
$O(\sigma_{j+1}/\sigma_j)$ over the right space.
This proves the prediction claim. It uses the true
flag only to verify accuracy.

\subsection{Likelihood of the sampled cell}

For the step law $\lambda$ choose bounded log likelihoods
$\log M_j(\xi,z,g)$ uniformly Lipschitz in $z$ such that
\begin{equation}\label{s:eq:like}
 \int M_j(\xi,z,g)\,d\lambda(g)=1,\qquad
 \E\log M_j(\xi_0,B_j,g_1)\ge b_j-\eta ,
\end{equation}
with $M_0=1$ and $b_0=0$. Use a bounded Lipschitz
test $\phi$ in the variational formula for relative
entropy of the joint law against the product of the
$(\xi_0,B_j)$ marginal and $\lambda$. Divide $e^\phi$
by its integral over the step. Jensen's inequality
shows that this gives at least the variational score.
Bounded Lipschitz tests suffice by approximating bounded
tests in $L^1$ of the sum of the laws, preserving the
bound, on the separable metric product space.

For each fixed output cell $Q$ multiply
$M_{j(n,h)}(\xi_n,\widehat B_n(Q),g_{n+1})$ over
the indicated times, where $\widehat B_n$ is the
prediction. The product $M(Q)$ has mean one by
successive conditioning. Use a separate label outside
$U$ with product one. Write $Q_h$ for the actual label
and $p(Q)$ for its probability. Then
\[
           \E[p(Q_h)M(Q_h)]
              \le\sum_Q p(Q)\E M(Q)=1.
\]
Consequently $-\log p(Q_h)\ge \log M(Q_h)-o(h)$
almost surely by Markov and Borel--Cantelli.

Replace the predictions by the true tail variables.
The error divided by $h$ tends to zero on the indicated
event after letting the input ball grow through
a countable exhaustion. Indeed use the prediction
estimate inside and bounded logs outside, with the
frequency outside given by ergodicity. For each $j$
the logs at the true variables are stationary and
ergodic, and $j(n,h)$ is constant on at most $k+1$
consecutive intervals in all. Thus the ergodic theorem,
\eqref{s:eq:like} and then $\eps,\eta\downarrow0$ give
\[
 \liminf_h\frac{-\log p(Q_h)}h
 \ \ge\ \int_0^\infty b_{\#\{a\le k:tc_a<1\}}\,\mathrm d t
 \ =\ \sum_{j=1}^k\frac{b_j-b_{j-1}}{c_j}
 \ =\ \min(k,D).
\]
A neighbouring cell has mass above $e^{\delta h}$
times that of the sampled cell with probability at
most $O(e^{-\delta h})$, by summing over the bounded
neighbour relation. Comparison with balls now proves
Proposition~\ref{s:prop:predict}.

\begin{rem}\label{s:rem:input}
For this lower bound it suffices to assume the information
inequalities \eqref{s:eq:info} through $k$. In particular
the same proof with a proposed value $D$ gives the
lower pointwise bound even before the dimension of $\mu$
is known. One still uses the flag estimates of
Section~\ref{s:sec:cocycle}.
\end{rem}

\subsection{Adding temporary linear coordinates}

\begin{cor}\label{s:cor:temp}
In Proposition~\ref{s:prop:predict}, for any $C^1$ map,
almost surely on $X\in U$,
\begin{equation}\label{s:eq:lower}
      \underline{\dim}_{\rm loc}(f_*(\mu|_U),f(X))
    \ \ge\ \max_{1\le j\le\lceil D\rceil}
       \left(\rank(df_X|_{L_j})-(j-D)_+\right).
\end{equation}
\end{cor}
\begin{proof}
Fix $j$ and the value $b=\rank(df_X|_{L_j})$.
Append $j-b$ linear coordinates to $f$ to get $g$.
For Lebesgue almost every such choice $dg_X$ is
injective on $L_j$ at almost every sample of this event,
by Fubini and the full-rank property on the kernel.
Fix such a choice. The lower bound for the grid
surprise of $g$ in Proposition~\ref{s:prop:predict} is
$\min(j,D)h-o(h)$. Removing the extra coordinates
can decrease this surprise by at most
$(j-b)h+o(h)$ almost surely. Indeed in a bounded box
of extra coordinates each $f$-cell has at most
$O(e^{(j-b)h})$ extensions. The probability of an
extension with conditional mass less than
$e^{-(j-b+\delta)h}$ there is summable. Exhaust the
boxes and use the neighbouring-cell estimate for $f$.
This proves \eqref{s:eq:lower}.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{s:th:dimension}
and the direct part of Theorem~\ref{s:th:end}]
Take the index $k$ of Theorem~\ref{s:th:dimension}.
By the pivot reduction in Section~\ref{s:sec:main}, or
directly if $k=d$, the rank at $k$ is $\min(k,r)$.
The corresponding term of \eqref{s:eq:lower} equals
$\min(r,D)$, using $k=\lceil D\rceil$ if $D<r$
and $k=\lfloor D\rfloor$ if $D\ge r$. Restriction
decreases cell masses. The upper pointwise dimension
bound $D$ on each positive restriction follows from
local Lipschitz continuity, exact dimensionality and
differentiation of measures. The upper bound $r$
holds almost everywhere for every finite measure on
$\R^r$, by counting cells in bounded boxes and applying
Borel--Cantelli. This proves both assertions.
\end{proof}

\section{Tangent spaces of sets carrying mass}\label{s:sec:carriers}

For smooth submanifolds a shorter list of gaps suffices.
We first give the $C^1$ assertion separately.

\begin{prop}\label{s:prop:tangent}
In the finite setting of Section~\ref{s:sec:main} put
$p=\lceil D\rceil$. For any $C^1$ embedded submanifold
$M$ we have
\[
                L_p\subset T_X M
                        \qquad\text{almost surely on }X\in M.
\]
\end{prop}
\begin{proof}
Use a countable family of charts with defining
submersions $f$. At almost every sample on a chart
in $M$, the value zero of $f$ has positive mass, so
the left side of \eqref{s:eq:lower} is zero. Taking
$j=p$ forces $\rank(df_X|_{L_p})=0$ since $p-D<1$.
\end{proof}

\begin{cor}\label{s:cor:carrier}
Let $p\le m<d$, $I=\{p,\ldots,m\}$. Every
$m$-dimensional embedded submanifold of class
$\mathcal C(1+\alpha(I),\psi)$ has $\mu$-measure
zero if $\mathcal I_{s(I)}(\psi)=\infty$.
If $m<p$, dimension alone gives the conclusion.
\end{cor}
\begin{proof}
In a submanifold chart take the derivative of a defining
submersion. The first $p$ indices are nonpivots by
Proposition~\ref{s:prop:tangent}. The first pivot occurs
by index $m+1$ because the kernel has dimension $m$.
Apply Theorem~\ref{s:th:pivot} at the index immediately
preceding that pivot. Countably many charts suffice.
\end{proof}

For a hypersurface and $p=d-1$ only the last gap
is relevant, even when an earlier one is much larger.

\division{examples}{Sharpness and conditioning}{Sharpness and additional conditioning}
A graph carrying most of the mass gives examples at
the endpoint of the integral test. We then explain what can be
gained with conditional dimension information at a finer scale.
The hypotheses for that improvement are stated separately.

\section{Sharp examples in every dimension}\label{s:sec:graphs}

We exhibit one system per dimension. It has a compact
attractor $K$ whose first coordinate separates all
addresses. Nevertheless the matrices generate a
Zariski dense semigroup. Parts of $K$ of arbitrarily
large measure can lie on a smooth graph that is tangent
to a specified random plane.

\begin{thm}\label{s:th:graph}
For the single system below, for each $1\le i<d$
and each profile $\psi$, the following are equivalent.
\begin{enumerate}[label=(\roman*)]
\item $\mathcal I_{s_i}(\psi)<\infty$.
\item For every $\eps>0$ there is a global graph over
the first $i$ coordinates of class
$\mathcal C(1+\alpha_i,\psi)$ carrying mass
greater than $1-\eps$, whose tangent plane agrees
with $L_i$ on that part up to null sets.
\item Some $\mathcal C(\alpha_i,\psi)$ field of
$i$-planes agrees with $L_i$ at $X$ with positive
probability.
\end{enumerate}
Here $\alpha_i=a_i/c_1$ and $s_i$ is given by \eqref{s:eq:s}.
\end{thm}

\subsection{A separated family}

Let $N=1+d(d-1)$, $\rho=1/(64N)$ and $\lambda=1/128$.
Use the $N$ matrices
\begin{equation}\label{s:eq:models}
 A_0=\diag(\rho,\rho/4,\ldots,\rho/4^{d-1}),
    \qquad (I+\lambda E_{ab})A_0\quad(a\ne b).
\end{equation}
Enumerate them in any fixed order starting at zero,
use the translations $(j/N)e_1$ for $0\le j<N$ in
this order, and give each map weight $1/N$.
Their Zariski closure on the linear side contains
the elementary shears by inversion and multiplication by
the inverse diagonal factor, and then all real parameters on
each shear by taking powers. Thus it contains $\SL_d$.
Infinitely many determinant values give all of $\GL_d$,
by multiplying each matrix by a suitable determinant-one
matrix and using the polynomial identity in one variable.
There is no common fixed point.

We give uniform estimates for every word $w$,
writing $G_w$ for its linear product, $h_w=\sigma_1(G_w)$,
and $R_i(w)=\sigma_{i+1}(G_w)/\sigma_i(G_w)$.
Set $h_\varnothing=1$. Each child scale is between
two fixed positive multiples of its parent scale,
the larger multiple less than $1/2$, by the largest
and smallest singular values of the finite generators.

Split after coordinate $i$. The cone
$|(v_{i+1},\ldots,v_d)|\le |(v_1,\ldots,v_i)|/4$
is preserved by every generator and its transpose.
The diagonal part reduces the ratio by at least a
factor four, and the perturbation of the identity
by at most $1/128$ may act before or after this
reduction. In either case the new ratio is below $1/8$.
For a word write
\[
    G_w=\begin{pmatrix}P&B\\ C&D'\end{pmatrix}
      =\begin{pmatrix}I&0\\ CP^{-1}&I\end{pmatrix}
        \begin{pmatrix}P&0\\0&S\end{pmatrix}
        \begin{pmatrix}I&P^{-1}B\\0&I\end{pmatrix},
             \qquad S=D'-CP^{-1}B .
\]
Thus $P$ is invertible and the two shear coefficients
have norm at most $1/4$ by the cone and its transpose.
The action on graph matrices $\|J\|\le1/4$ is
\begin{equation}\label{s:eq:graph}
  \Phi_w(J)=(C+D'J)(P+BJ)^{-1}
       = CP^{-1}+S J(I+P^{-1}BJ)^{-1}P^{-1}.
\end{equation}
For a generator its derivative sends $H$ to
$(D'-\Phi_w(J)B)H(P+BJ)^{-1}$ and has norm below
$1/2$. Indeed put $r_i=\rho/4^{i-1}$ just in this
calculation. Then
$\|D'\|\le(1+\lambda)r_i/4$, $\|B\|\le\lambda r_i/4$,
and $\|(P+BJ)^{-1}\|\le
((1-\lambda-\lambda/16)r_i)^{-1}$.
Composition and differentiation at zero now give
$\|S\|\|P^{-1}\|\le 2^{-|w|}$.
The factorization with bounded shears proves
\begin{equation}\label{s:eq:blocks}
   \|P\|\asymp h_w,\qquad
   \|P^{-1}\|^{-1}\asymp\sigma_i(G_w),\qquad
   \|S\|\asymp\sigma_{i+1}(G_w).
\end{equation}
Indeed in the middle block diagonal matrix all singular
values of $P$ precede those of $S$. The limit of the
graphs starting horizontally gives $L_i$, also defined
continuously on the whole coding space here. To verify
this identification, the image of the horizontal plane
is the graph of $CP^{-1}$. The distance of a vector
$G_w v$ to it is at most $\|S\|\,|v|$. Apply this to
the inverse images of unit vectors in the first $i$
left axes and use \eqref{s:eq:blocks}. In particular
by \eqref{s:eq:graph}, graph matrices $J_i(x)$ of the
limiting planes in any cylinder $K_w$ differ from
$CP^{-1}$ by $O(R_i(w))$.

The attractor is in the ball of radius two.
Two tails in different first cylinders have first
coordinates differing by at least
$1/N-4(1+\lambda)\rho$ and remaining difference
of norm at most $4(1+\lambda)\rho$. Their difference
is in the first cone. By \eqref{s:eq:blocks} for $i=1$,
if $w$ is the longest common prefix of $x,x'\in K$,
\begin{equation}\label{s:eq:sep}
                    |x_1-x'_1|\asymp |x-x'|\asymp h_w .
\end{equation}
Indeed the first component after the word is
$P(v_1+P^{-1}Bv_{\rm rest})$.
This proves separation and uniqueness of coding.
Balls around $x$ of radius a small constant times
$h_w$ meet only $K_w$ when $w$ is a prefix of $x$,
and balls of radius a large constant times $h_w$
contain $K_w$. Since the mass is $N^{-|w|}$, the
law is exact dimensional with
$D=\log N/c_1\in(0,1)$ by the singular value limit
and $\|A\|<1/N$ on every letter.

\subsection{Tangent graphs on a large part}

Take $i$ and suppose $\mathcal I_{s_i}(\psi)<\infty$.
Write $\alpha_i=m+\theta$ as in Section~\ref{s:sec:main}.
By Theorem~\ref{s:th:marked}(i) and the estimate after
\eqref{s:eq:slack}, almost surely along the prefixes
$w$ of $x$ we eventually have
\begin{equation}\label{s:eq:tiny}
     R_i(w)\le e^{-|w|^{0.49}/2}\,
              h_w^{m}\omega_{\theta,\psi}(h_w).
\end{equation}
Here $q=0$ and $h_w=\sigma_1(G_w)$. Choose a compact
$K_*\subset K$ of mass greater than $1-\eps$ on which
this holds from a common length onwards.

Write $x=(u,v)$ for the first $i$ and last $d-i$
coordinates. For each cylinder meeting $K_*$ choose
one point $x_w=(u_w,v_w)$ of that intersection and put
\[
                  P_w(y)=v_w+J_i(x_w)(y-u_w).
\]
For any two points $(u,v),(u',v')$ of $K_w$, we have
\begin{align}
 \|J_i(x)-J_i(x')\|&\le C_* R_i(w),\notag\\
 |v'-v-J_i(x)(u'-u)|&\le C_* h_w R_i(w).
                                                   \label{s:eq:jets}
\end{align}
The first follows from \eqref{s:eq:graph}. With $CP^{-1}$
instead of $J_i(x)$ the second difference is $S$
applied to a bounded tail difference, so \eqref{s:eq:blocks}
and the first estimate give the claim.

We include the extension argument, especially for
$\theta=1$. Write $\pi$ for projection to the first
$i$ coordinates. Choose a fixed small $b>0$ so that
the $b h_w$-neighbourhoods of $\pi K_w$ are disjoint
for distinct words of the same length, by \eqref{s:eq:sep}.
Let $\chi_w$ be smooth, supported in that neighbourhood
and equal to one on its half-sized neighbourhood, with
derivatives of order $j$ bounded by $C_j h_w^{-j}$.
One can convolve the indicator of the three-quarter
neighbourhood with a smooth probability kernel of
radius $bh_w/8$. With $\bar w$ denoting the parent,
define the map
\begin{equation}\label{s:eq:paste}
      H_*(y)=P_\varnothing(y)+
        \sum_{n\ge1}\ \sum_{\substack{|w|=n\\K_w\cap K_*\ne\varnothing}}
                     \chi_w(y)(P_w(y)-P_{\bar w}(y)).
\end{equation}
By \eqref{s:eq:jets} on the parent and bounded ratios of
scales, the term for $w$ has derivatives of order
$j$ up to $m+2$ bounded by
\[
        C_j h_w^{1-j} R_i(\bar w)
            \le C'_j e^{-c n^{0.49}}\,
                  h_w^{m+1-j}\omega_{\theta,\psi}(h_w).
\]
Enlarge constants for the finitely many early levels,
extending the modulus positively away from zero.
Thus the series converges with $m+1$ derivatives on
compact sets. For the difference of the last derivative
at distance $h$, use the smaller of the bound at order
$m+1$ twice and that at order $m+2$ times $h$. Each
summand costs at most
$C e^{-c n^{0.49}}\omega_{\theta,\psi}(h)$ by the
two monotonicities of the modulus. At any level at
most two summands can contribute at the two endpoints.
Summing gives the full modulus. On $\pi K_*$ the values
and derivatives telescope, giving
\[
        H_*(u)=v,\qquad dH_*(u)=J_i(x).
\]
This gives a graph with the desired agreement on $K_*$.

\subsection{The precise scope of the converse}

For clarity, if a graph through further points of $K$
is wanted with the agreement on the entire intersection,
one can eliminate the extra mass. Add to $H_*$ a
constant vector times a smooth scalar function vanishing
to infinite order on $\pi K_*$ and positive on its
complement. Such a function is obtained by summing
nonnegative bumps on a countable cover of the complement
by relatively compact balls, making the $n$th coefficient
so small that the norms up to order $n$ are at most $2^{-n}$.
Outside $K_*$ the equality $H_*(u)=v$ after perturbation
specifies at most one value of the vector, since
$\pi$ is injective on $K$. Fubini gives zero extra mass
for almost every perturbing vector.

Thus (i) gives (ii) in Theorem~\ref{s:th:graph}.
The field of graph tangent planes, evaluated at the
first $i$ coordinates, gives (iii) by smooth dependence
on the graph matrix. Applying Theorem~\ref{s:th:pivot}
to the field of orthogonal projections onto the
complements proves (iii) implies (i).

\begin{proof}[Converse in Theorem~\ref{s:th:end}]
For $I=I_{r,1}=\{1,\ldots,d-r\}$ take a maximizing
gap attaining $s(I)$ and use its graph. Since
$d-i\ge r$, any $r$ components of $v-H_*(u)$ give a
global submersion vanishing on that graph.
\end{proof}

The maximal rank conclusion for rank $r$ on $L_k$ is
sharp for every $1\le k,r<d$, irrespective of the
dimension of this example. Take the minimizing critical
index for $I_{r,k}$ in the convergent case. Use
$\min(d-i,r)$ normal components and add $(r-d+i)_+$
distinct horizontal coordinates. The map has rank $r$.
On the graph part with the required tangency,
the kernel of its restriction to $L_k$ has dimension
at least
\[
            \min(i,k)-(r-d+i)_+ > (k-r)_+ ,
\]
by the two inequalities defining $I_{r,k}$.
Thus its rank there is less than $\min(k,r)$.
This concerns rank. The failure of the dimension
formula in Theorem~\ref{s:th:end} uses $k=1$.

\section{Conditioning on part of the position}\label{s:sec:last}

The assumption \eqref{s:eq:zq} gives a refinement,
since in one tail fibre we can use the smaller scale
in \eqref{s:eq:fast}. We separate this implication from
the preceding theorems.

\begin{cor}\label{s:cor:q}
Suppose that the dimension hypotheses of
Proposition~\ref{s:prop:predict} and \eqref{s:eq:zq} hold
in the setting of Section~\ref{s:sec:cocycle}. For
$k<d$ in Theorem~\ref{s:th:dimension} we may replace
$\alpha_{r,k}$ and $s(I_{r,k})$ in the direct image
results by
\[
    \max_{i\in I_{r,k}}\frac{a_i}{c_{q+1}},\qquad
    \min\{s_{i,q}:i\in I_{r,k},\
                        a_i=\max_{j\in I_{r,k}}a_j\},
\]
respectively. The same replacements, with $I=\{\lceil
D\rceil,\ldots,m\}$, apply to Corollary~\ref{s:cor:carrier}.
\end{cor}
\begin{proof}
Use Theorem~\ref{s:th:fibre} instead of
Theorem~\ref{s:th:pivot} at each missing pivot immediately
followed by a pivot. All prediction and temporary
coordinate arguments stay unchanged.
\end{proof}

For instance, in the plane with $1<D<2$ and
\eqref{s:eq:zq} at $q=1$, order $2-c_1/c_2$ suffices
for every scalar submersion. More generally, taking
$q=\lceil D\rceil-1$ makes the order strictly below
two for every target dimension when $d-1<D<d$.
If the flag itself has Zariski dense conditional support
given the whole point, every $C^1$ submersion satisfies
the dimension conclusion. Indeed at a fixed point the
needed rank condition is open and its failure is algebraic.
This last inference requires zero mass on the exceptional
set. The support assumption yields this stronger property
as follows.

\begin{lem}\label{s:lem:cond}
Suppose the conditional flag support given $X$ is
Zariski dense almost surely. Then any specified proper
algebraic relation on flags of bounded degree depending
measurably on $X$ has zero conditional mass almost surely.
\end{lem}
\begin{proof}
Use multihomogeneous polynomials in Pl\"ucker coordinates.
It suffices to treat a single prescribed polynomial
nonzero on flags, possibly passing to a measurable
subset of the point domain. In the finite dimensional
space modulo the flag identities, use unit coefficients
and unit exterior representatives, with absolute value
to remove signs. For a positive-probability set of tail
points every unit polynomial misses conditional mass at
least $\delta>0$ at its zero set. This follows by compactness
and a countable choice of certificates as in
Lemma~\ref{s:lem:escape}.

Suppose a prescribed relation holds with positive
probability. Given the initial point and the prefix its
conditional probability tends to one on the event
by martingale convergence. But the tail point is
obtained by inverting the prefix. Given the prefix
and this tail point the tail flag has its ordinary
conditional law at that point. The original polynomial
pulls back to a nonzero polynomial of the same
multidegree on flags, since the action is invertible.
On visits to the preceding positive-probability set
this costs at least $\delta$ in failure probability.
There are infinitely many such visits by ergodicity,
a contradiction.
\end{proof}

In particular the vanishing of the relevant minors on
$L_k$ is excluded by the lemma at each rank-$r$ point,
after choosing a nonzero minor measurably.
The dimension claims just made thus follow from
Corollary~\ref{s:cor:temp}. The companion manuscript
\cite[\S\S1.1,9.1]{A} studies the
conditional supports. Specifically it gives
\eqref{s:eq:zq} for $q<D$, and conditional density in the
Zariski sense given the whole point when the flag
carries positive additional one-step information.
The results of Sections~\ref{s:sec:main}--\ref{s:sec:graphs}
use neither of those assertions.

\subsection*{A direct check on the sharp examples}
For the systems of \eqref{s:eq:models} even the dimension
argument in the divergent case can be made without an
external projection formula. By \eqref{s:eq:sep} every
secant from $x\in K$ to a point tending to $x$ approaches
$L_1(x)$ in direction. Indeed its error from the graph
of $CP^{-1}$ in the first splitting is $O(\sigma_2(G_w))$
before division by a length comparable to $h_w$, and
$R_1(w)$ tends to zero. If $df_x$ is injective on
$L_1(x)$, then $|f(y)-f(x)|\ge c(x)|y-x|$
for $y\in K$ sufficiently near $x$. On countably many
parts exhausting this event one may fix the lower
constant and radius and restrict to small balls.
The resulting images are bi-Lipschitz images of
restrictions of $\mu$. Exact dimensionality of the
combined image follows by differentiation, since
each piece contributes an absolutely continuous
submeasure. This proves the dimension assertion
on the same family on which the converse is realized.

\section{A criterion on a single additional coordinate}\label{s:sec:criterion}

We give a direct way of verifying \eqref{s:eq:zq} for
the examples to follow. In this section the system
is finite. Use $F$ for the whole forward flag.
Write $B_j=p_jR(\xi_0)X$ as before.

\begin{lem}\label{s:lem:one}
Let $0\le q<d$. Suppose that
\begin{enumerate}[label=(\roman*)]
\item the conditional law of $F$ given $(\xi_0,B_q)$
has Zariski dense support almost surely, and
\item $B_{q+1}$ is not almost surely determined by
$(\xi_0,B_q)$.
\end{enumerate}
Then \eqref{s:eq:zq} holds.
\end{lem}

In particular we need no hypothesis on the nonlinear
relations between the remaining point coordinates and
the flag. We include the argument, a special case of
the conditional closure method in \cite{A}.

\begin{proof}
Use indices $0,\ldots,d$ and the lower unitriangular
group $\mathcal N$. Encode the sample by
\[
 x=\begin{pmatrix}1&0\\ R(\xi_0)X&T_*\end{pmatrix},
\]
where $T_*$ represents the forward flag in the row frame.
This chart exists almost surely by \eqref{s:eq:power}.
Let $S$ be the support in $\mathcal N$ of the conditional
law of $x$ given $(\xi_0,B_q)$. Write
$Z_x=\overline{x^{-1}S}^{\,\mathrm{Zar}}$. This set lies
in the subgroup with entries $(1,0),\ldots,(q,0)$ zero.

With primes for the next sample, the change of chart
is $x=Lx'\Delta^{-1}$, where
\[
 L=\begin{pmatrix}1&0\\R(\xi_0)b_1&R(\xi_0)A_1 R(\xi_1)^{\mathsf T}
                             \end{pmatrix},
          \qquad \Delta=\diag L .
\]
The lower right block of $L$ is lower triangular.
Once we know the first letter and $\xi_0$, knowing
$B_q$ is equivalent to knowing the first $q$ point
coordinates at the next sample. The fresh tail then
has its usual law given those coordinates and $\xi_1$.
The conditional law with this extra letter specified
is almost surely a component of positive weight in
the original conditional law. It follows that
\[
                  \Delta Z_{x'}\Delta^{-1}\subseteq Z_x .
\]
In each bounded degree consider the space of polynomials
on the strict lower entries vanishing on $Z_x$. It is a
measurable random subspace. For instance use the kernel of
the conditional second moment matrix of the monomials on
$x^{-1}S$, weighted by a positive rapidly decreasing function
of the entries, integrating the translated conditional law.
Diagonal conjugation preserves degree. The two relation
spaces in the inclusion have the same dimension almost
surely, by stationarity and the inclusion. Thus the
display is an equality in every degree.

For clarity, the equality forces $Z_x$ to be almost surely
constant and invariant by all diagonal conjugations.
In the monomial basis the relation space transforms by a
diagonal matrix of characters. The dimension and the
pattern of its nonzero Pl\"ucker coordinates are constant
by ergodicity. The ratio of any two nonzero coordinates
transforms by a character. Its logarithmic modulus has
tight increments over arbitrary lengths, since the two
endpoint logarithms have identical distributions.
Thus for integers $m_1,\ldots,m_d$ associated to this
character the sums
\[
            \sum_{j=1}^d m_j\log|l_j(n)|
\]
are tight, with $l_j(n)$ the diagonal entries of
$R(\xi_0)G_nR(\xi_n)^{\mathsf T}$. These sums differ
in bounded $L^1$ from the same contrasts of log singular
values, by the exterior stretch estimate of
Lemma~\ref{s:lem:mart}. A nonzero drift is impossible.
A nonconstant coefficient vector is also impossible
by Lemma~\ref{s:lem:positive} and \eqref{s:eq:asip} after
division by $\sqrt n$. A constant vector with zero drift
vanishes because $\sum c_j>0$. The exponent at index zero
then vanishes as well, since conjugation characters have
total exponent zero. Thus the nonzero Pl\"ucker coordinates
have the same character, the relation space is invariant
under all diagonals, and it is shift invariant. Apply
ergodicity in every degree to get the asserted constant
set $Z$.

For two typical samples $x,\widetilde x$ in a conditional
law we now have $u^{-1}Z=Z$ for
$u=x^{-1}\widetilde x$. For almost every fixed $x$ these
$u$ are Zariski dense in $Z$. The stabilizer under left
translation is Zariski closed, by testing both inclusions
pointwise and using polynomial inversion. Since $I\in Z$,
this proves that $Z$ is a subgroup.

Such a diagonally invariant subgroup has coordinate
support. Indeed $U\in Z$ implies $\exp(t\log U)\in Z$
for real $t$ by polynomiality and the integer powers.
The logarithms are a closed vector space, using
$(\exp(H/n)\exp(K/n))^n\to\exp(H+K)$ for addition.
The distinct diagonal characters on matrix units show
that this space is spanned by a subset of those units.
The subset is transitive by elementary commutators.
Exponentiation and logarithm therefore give precisely
all matrices with strict lower entries on that subset.

Assumption (i) gives every strict lower position in
the linear block, since translation by the sampled
linear block is invertible. The $(q+1,0)$ entry of
$x^{-1}\widetilde x$ is the difference in the next
point coordinate as the first $q$ agree. Thus (ii)
gives this position. Transitivity supplies the rest
of column zero. Translating back completes the proof.
\end{proof}

\division{laws}{The law of both local dimensions}{The law of both local dimensions}
Exact dimensionality can fail below the threshold.
We determine the possible distributions of the two local dimensions
for a family of examples. The same source works for all output
dimensions in the theorem.

\section{Prescribing the law of both local dimensions}\label{s:sec:laws}

We now let the source dimension vary. For a measure
$\nu$ write $\underline d_\nu,\overline d_\nu$ for the
lower and upper pointwise dimensions and put
\[
           \mathcal D(\nu)=(\underline d_\nu,\overline d_\nu)_*\nu .
\]
For a probability this records the joint law obtained
by sampling a point of the measure itself.

\begin{thm}\label{s:th:laws}
Fix $1\le p<d$, $p-1<D<p$ and $\gamma>1$.
There is a single finite, equally weighted system
as in Section~\ref{s:sec:main}, with strongly separated
pieces, dimension $D$ and $c_{p+1}/c_p=\gamma$,
with the following properties. Put $s=s_{p,p-1}$
as in \eqref{s:eq:Ziq}. For every $1\le r<d$ let
\[
    t=\min(r,D),\quad b_0=(r+p-d)_+,\quad
    b_1=\min(p,r)-1,\quad
    U_b=\min\{r,b+(D-b)/\gamma\}.
\]
Consider all submersions to $\R^r$ of class
$\mathcal C(\gamma,\psi)$ on a neighbourhood of the
attractor.
\begin{enumerate}[label=(\roman*)]
\item If $\mathcal I_s(\psi)=\infty$ then
$\mathcal D(f_*\mu)$ is always the point mass at $(t,t)$.
\item If $\mathcal I_s(\psi)<\infty$ then the possible
laws $\mathcal D(f_*\mu)$ are precisely the Borel
probabilities concentrated on
\begin{equation}\label{s:eq:triangles}
       \{(t,t)\}\ \cup\
       \bigcup_{b=b_0}^{b_1}
       \{(l,u):b\le l\le u\le U_b\}
\end{equation}
that give \emph{positive} mass to $(t,t)$.
All of them are attained by global submersions.
\end{enumerate}
Moreover, given any $1<\gamma_0<\gamma$, the same
system can be chosen to realize the following classification
for all orders $\beta\ge\gamma_0$ and all profiles.
For $\beta>\gamma$ only the full pair occurs. For
$\gamma_0\le\beta<\gamma$ part (ii) holds with
$\beta$ in place of $\gamma$ in $U_b$.
\end{thm}

Here $b$ is an integer. No countability condition
is imposed on the rest of the law. For example let
$d=4$, $D=3/2$, $r=2$ and $\gamma=3$. Besides the
obligatory point $(3/2,3/2)$, the two triangles have
diagonals $[0,1/2]$ and $[1,7/6]$. A positive part
of the image can have different lower and upper
dimensions anywhere in either triangle. The same
system has no such part on the divergent side,
including the ordinary order-three class.

\medskip\noindent
\begin{minipage}{\linewidth}
\centering
\newcommand{\pairplot}[5]{%
\begin{tikzpicture}[x=32mm,y=32mm,inner sep=1pt,baseline=0]
  \draw[->,ink] (0,0)--(1.68,0) node[right] {$l$};
  \draw[->,ink] (0,0)--(0,1.68) node[above] {$u$};
  \draw[thin,black!42,dashed] (0,0)--(1.5,1.5);
  \filldraw[draw=link,fill=link!22,thick] (0,0)--(0,#1)--(#1,#1)--cycle;
  \filldraw[draw=ink,fill=ink!47,thick] (1,1)--(1,#2)--(#2,#2)--cycle;
  \draw[thin,black!42,dotted] (1,0)--(1,1)--(0,1);
  \draw[thin,black!42,dotted] (1.5,0)--(1.5,1.5)--(0,1.5);
  \fill[ink] (1.5,1.5) circle (2.3pt);
  \node[below left=2.5pt] at (0,0) {$\scriptstyle 0$};
  \foreach \x/\y in {1/1,1.5/{3/2}}{
     \node[below=2pt] at (\x,0) {$\scriptstyle\y$};
     \node[left=2pt] at (0,\x) {$\scriptstyle\y$};}
  \node[left=2pt] at (0,#2) {$\scriptstyle #4$};
  \node[above left=2pt] at (#1,#1) {$\scriptstyle (#3,#3)$};
  \node[below=15pt] at (.78,0) {\small #5};
\end{tikzpicture}}
\pairplot{1}{4/3}{1}{4/3}{Order $3/2$}\hspace{6mm}%
\pairplot{.5}{7/6}{1/2}{7/6}{Order $3$ with convergent test}

\smallskip
\small\raggedright
Joint lower and upper pointwise dimensions for $d=4$,
$D=3/2$, $r=2$ and $\gamma=3$. Choose $\gamma_0=3/2$.
On the same system the triangles meet at
$(1,1)$ on the left and separate on the right.
Every law must give positive mass to the dot.
\end{minipage}
\medskip

We construct the system in this section, obtain the
restrictions on its laws in Section~\ref{s:sec:necessary},
then realize the laws in Sections~\ref{s:sec:code}
and~\ref{s:sec:realize}. The only input from
Section~\ref{s:sec:last} needed here is the implication
of Corollary~\ref{s:cor:q}, whose extra hypothesis
we check directly.

\subsection{Choosing the exponents}

Put $q=p-1$, $\lambda=1/128$. For $v\ge0$ write
\[
 D_v=\diag\big(4^{1-j}\exp(-v\ind_{\{j>p\}})\big)_{j=1}^d .
\]
Use $L=2+d(d-1)$ linear labels, with matrices
\[
     D_0,\quad D_v,\quad (I+\lambda E_{ab})D_v
                           \quad (a\ne b).
\]
The first label is called the star. Multiply every
matrix by $\rho=e^{-c}$. Each label has $M$ possible
translation indices, giving $N=LM$ equally likely
letters. Use a separate translation parameter on each
of these letters.

Write $c_j=c+\beta_j(v)$ for the negative of the
$j$th exponent. The functions $\beta_j$ are continuous
and, uniformly for $v\ge0$,
\begin{equation}\label{s:eq:beta}
     \beta_j(v)=(j-1)\log4+
        (1-1/L)v\ind_{\{j>p\}}+O_d(1).
\end{equation}
Indeed all the cone and graph estimates through
\eqref{s:eq:blocks} still hold, since each successive
diagonal ratio is at most $1/4$. For a split after $j$,
the leading determinant on a word is comparable to
the product of its top $j$ singular values, by the
bounded shears. It factors over letters as a product
of $\det(P+BJ)$, where $J$ is the graph of the
horizontal plane transported by the suffix. Here $P,B$
are the single-letter blocks. After removing the top
$j$ diagonal factors on the right, $P+BJ$ differs from
the identity in norm by at most $\lambda(1+1/16)$.
This proves \eqref{s:eq:beta} by taking consecutive
differences of the sums of exponents. For continuity,
use the limiting graph of the infinite suffix in
these logarithms. By the uniform graph contraction
the finite and infinite averages differ by $O(1/n)$
on compact parameter intervals. The infinite graph
is continuous in $v$, and the ergodic average is
the expectation of the corresponding single term.
For the last determinant no graph is needed.

Choose $c=c(v)$ by
\begin{equation}\label{s:eq:tune}
        \log N=\sum_{j=1}^{q}c_j+(D-q)c_p .
\end{equation}
Thus $c=(\log N)/D+O_d(1/D)$ uniformly in $v$.
Take $M$ sufficiently large depending on the prescribed
data, including $\gamma_0$. Then $c_1>0$, $\rho\ll N^{-1/p}$ with arbitrarily
small ratio, and for $\alpha_0=\gamma_0-1$,
\[
   \frac{\log4}{c}<\min(1,\alpha_0),\qquad
           a_j/c_1<\alpha_0\quad(j\ne p).
\]
The ratio $a_p/c_p$ is less than $\alpha=\gamma-1$ at $v=0$
and tends to infinity with $v$. Fix $v>0$ giving
equality. The linear semigroup is Zariski dense by
the shear argument of Section~\ref{s:sec:graphs}.

\subsection{Separation and conditional densities}

Place the translations in small open boxes around
$N$ points in the unit ball of the first $p$ coordinates
separated by at least $\kappa_d N^{-1/p}$, for instance
using a grid. Take the box diameters sufficiently small
compared with that spacing. The matrices have norm
at most $(1+\lambda)\rho$. Thus the first cylinders
are disjoint, and differences between distinct first
cylinders are in the first $p$ cone and have norm
bounded below. There is no common fixed point.
Writing $K$ for the attractor, $\pi$ for projection
onto the first $p$ coordinates and
$\tau_w=\sigma_p(G_w)$, we obtain
\begin{equation}\label{s:eq:psep}
   |x-x'|\asymp|\pi x-\pi x'|\ \ge c_* \tau_w
\end{equation}
for longest common prefix $w$. This follows from the
cone and the bound on $P^{-1}B$ in \eqref{s:eq:blocks}.
The same injectivity holds for the first $p$ rows
of the stationary row frame because the transpose
cone puts their span in the corresponding graph chart.
All these statements hold throughout the chosen boxes.

For almost all translation parameters in the boxes,
given $\xi_0$ and the \emph{entire future sequence
of linear labels}, $B_q$ has an absolutely continuous
law almost surely. When $q=0$ this is automatic.
We give the short parameter argument for $q\ge1$.
It is a conditional version of the familiar translation
estimate for self-affine sets \cite{Falconer,Solomyak},
compare also \cite{FX} on projections.

Fix a row frame in the stationary cones and the future
linear labels. Sample two independent sequences of
translation indices. Their first difference is at
$n+1$ with probability at most $M^{-n}$. For this
pair the difference of projected points depends
affinely on the translation parameter of the first
sequence at that differing position, with derivative
\[
             p_q R(\xi_0)G_n(I+H),\qquad
           \|H\|\le 2\sum_{j\ge1}((1+\lambda)\rho)^j<1/2 .
\]
Repeated occurrences of that parameter are included
in $H$. On the first $q$ input axes the map before the
factor $I+H$ has minimum stretch at least
$\kappa'_d(\eta_d\rho)^n$ with $\eta_d>0$ independent of
$v,M$. Indeed each step on the cone multiplies the norm
of the first $q$ components by a factor at least
$\eta_d\rho$, since $q<p$, and the row projection
keeps a fixed fraction. Therefore its $q$th singular
value, also after the right factor up to a constant,
has this lower bound. Integrating in the parameter
box bounds the mean probability of projected distance
at most $h$ by
\[
        C h^q\sum_{n\ge0}\big(M(\eta_d\rho)^q\big)^{-n}
                                 \le C' h^q ,
\]
since $q<D$. The constants may depend on the boxes.
This gives the assertion by Fubini. In detail, the
expected squared $L^2$ norm after convolution with
normalized ball measure of radius $h$ is bounded,
by the collision estimate at $2h$. By Fatou almost
every conditional measure has a bounded subsequence
as $h\downarrow0$, and weak compactness in $L^2$
identifies a density. Fix such translation parameters.

\subsection{Checking the two inputs for the pivot argument}

The joint law of $\xi_0$, the future linear labels and
$B_q$ is absolutely continuous with respect to the product
of the stationary row law, the independent label law and
Lebesgue measure. Thus given $(\xi_0,B_q)$ the future
linear labels have a law absolutely continuous with
respect to their original law. This law is nonatomic.
Since $B_p$ and $\xi_0$ recover the whole address by
\eqref{s:eq:psep}, condition (ii) of Lemma~\ref{s:lem:one}
follows.

Also $F$ is a function of the linear labels. Its
unconditional law gives zero mass to each proper
algebraic subset of flags. Indeed the support is
Zariski dense by Lemma~\ref{s:lem:joint}. As in the
proof of Lemma~\ref{s:lem:cond}, compactness of normalized
polynomials of fixed multidegree modulo the flag
identities gives a common positive lower bound on the
mass missed by their zero sets. Given any prefix, the
preimage of a fixed proper relation is still proper of
that multidegree. Martingale convergence excludes positive
mass on the relation. Hence every measure absolutely
continuous with respect to this flag law has Zariski
dense support. This gives (i) of Lemma~\ref{s:lem:one}
and proves \eqref{s:eq:zq}.

We check the dimension without using an external
dimension formula. For $j\le q$ the row projections
have absolutely continuous laws for almost every row
flag, and so \eqref{s:eq:info} holds in these degrees.
At $j=p$ the information equals $\log N$ by separation.
By \eqref{s:eq:tune} this gives exactly the required
$b_p$. With the identity observation, Remark~\ref{s:rem:input}
now gives lower pointwise dimension at least $D$.
For the upper bound take grid side $e^{-nc_p}$.
Almost surely for all large $n$ the sampled word is
among those with log singular values within $o(n)$
of $-nc_j$, using for instance tolerance $n^{0.6}$
by Lemma~\ref{s:lem:mart}. The corresponding cylinders
meet at most
\[
     N^n\exp\left(n\sum_{j=1}^q(c_p-c_j)+o(n)\right)
                                 =\exp(n c_pD+o(n))
\]
cells in total, by the ellipsoid cover. The probability
of sampling one of these cells of mass below
$e^{-nc_p(D+\eps)}$ is summable. This proves the upper
bound at all scales by interpolation. Thus $\mu$ has
the prescribed exact dimension $D$.

For the same reason $B_p$ has dimension $D$, since
the projection is bi-Lipschitz on $K$ by the cone.
The projections of higher orders have the same property.
We can therefore use Corollary~\ref{s:cor:q}.
For $r<p$ the relevant $k$ is $q$, and for $r\ge p$
it is $p$. In either case $p\in I_{r,k}$. Its gap
is the unique largest one. This proves part (i) of
Theorem~\ref{s:th:laws}.

\subsection{Tangent graphs at the faster scale}\label{s:sec:faster}

Suppose from now on that $\mathcal I_s(\psi)<\infty$.
For each $\eps>0$ there is a compact $K_*\subseteq K$ of
mass greater than $1-\eps$ and a graph $v=H_*(u)$ of
class $\mathcal C(\gamma,\psi)$ over the first $p$
coordinates containing $K_*$, with tangent plane
$L_p$ there. We detail the change needed from
Section~\ref{s:sec:graphs}.

Use the continuous flag on $K$ given by the contracting
graph maps. For $i=p$ take $\tau_w$ in place of $h_w$
in \eqref{s:eq:tiny}. This estimate on $K_*$ follows
from Theorem~\ref{s:th:marked}(i) for the contrast
$Z_{p,q}$, since
$\log(1/\tau_w)=|w|c_p+O(|w|^{0.6})$ almost surely.
The scales $\tau_w$ have bounded child to parent ratios
bounded away from zero and below $1/2$ by the extremal
singular values of the generators. Separation
\eqref{s:eq:psep} permits disjoint cutoffs at this scale.

A cylinder can be much longer than $\tau_w$.
Nevertheless the second estimate of \eqref{s:eq:jets}
holds with $\tau_w$ for $h_w$. In the notation of
\eqref{s:eq:graph}, the difference from the linear
prediction $CP^{-1}$ is at most $O(\|S\|)$.
Also $P^{-1}(u'-u)$ is uniformly bounded, being
a bounded tail difference acted on by $(I,P^{-1}B)$.
Keeping the rightmost $P^{-1}$ in \eqref{s:eq:graph}
therefore bounds the error for the tangent prediction
by $O(\|S\|)=O(\tau_w R_p(w))$. For the cutoff in
\eqref{s:eq:paste} first compare the two affine predictions
at a point of $\pi K_w$ using this error estimate on
the child and parent. Extend the comparison to its
cutoff neighbourhood using the bound on the slope
difference. This supplies all the derivative estimates
there with $\tau_w$ in place of $h_w$. The extension
and the tangent agreement follow. Letting $\eps$ tend
to zero, we have a countable collection of such graphs
covering almost all the mass.

\section{The restrictions on the law}\label{s:sec:necessary}

Let $f$ be as in Theorem~\ref{s:th:laws} and $\nu=f_*\mu$.
Recall that a positive submeasure has the same lower
and upper local dimensions as the whole measure at
almost every point of that submeasure, by differentiation.
We may work on countably many restrictions. Bi-Lipschitz
changes of coordinates also preserve both dimensions.

\subsection{The rank on the tangent graph}

Write $b=\rank(df_X|_{L_p})$. All the indices strictly
before $p$ have $a_i/c_1<\gamma-1$. By
Theorem~\ref{s:th:pivot} the pivots among the first $p$
positions are almost surely exactly $1,\ldots,b$.
Linear algebra gives $b_0\le b\le\min(p,r)$. Thus
\eqref{s:eq:lower} gives lower local dimension at least
$\min(b,D)$. In particular for $b=\min(p,r)$ we have
both dimensions equal to $t$.

If $b\le b_1$, restrict to one of the preceding tangent
graphs. On its horizontal coordinates the source measure
has dimension $D>p-1$, and the restriction of $f$ to the
graph has derivative of rank $b$ on the set in question.
We claim that almost surely there
\begin{equation}\label{s:eq:sard}
                         \overline d_\nu(f(X))
                              \le b+(D-b)/\gamma.
\end{equation}
The exponent also occurs in the Bates--Moreira estimate
for Hausdorff measures of critical values, as presented
in \cite[Theorem~1.1]{FKR}. Here we need an upper
\emph{pointwise} dimension bound. The inequality $D>p-1$
makes a direct proof possible.

Take a noninteger $\beta\in(1,\gamma)$ and $j=\lfloor\beta\rfloor$.
Work in countably many bounded local charts of class
$C^{j,\beta-j}$. After permuting coordinates, use the
first $b$ outputs as source coordinates $z$ and complete
them by $p-b$ coordinates $w$. The map becomes
\[
                         (z,w)\mapsto (z,h(z,w)).
\]
For $b=0$ no change is needed. All first derivatives
of $h$ in $w$ vanish on the rank-$b$ set. Almost surely
on that set all their derivatives through order $j-1$
vanish too. Indeed a $C^1$ scalar function is zero
with nonzero gradient only on a countable union of
local hypersurface patches. These have zero source mass
by exact dimensionality. Iterate on the derivatives.

On compact subcharts, Taylor expansion at such a point
therefore maps a ball of radius $a$ into the $O(a^\beta)$
neighbourhood of a Lipschitz graph over a $b$-ball
of radius $O(a)$. The polynomial in $z$ alone has
uniformly bounded first derivatives there. Take $a=2^{-n}$.
Restrict to parts on which at all sufficiently large
$n$ the original chart measure of the ball of radius
$a/3$ at each selected point is at least $a^{D+\eps}$.
These parts exhaust the event up to null sets. A maximal
$a$-separated subset has at most $C a^{-D-\eps}$ points.
The images of the covering balls meet at most
\[
                       C' a^{-D-\eps-b(\beta-1)}
\]
grid cells of side $a^\beta$ in total. Cells in this
list of mass below $a^{D+2\eps+b(\beta-1)}$ have
summable total mass over $n$. Taking $\eps\downarrow0$
and $\beta\uparrow\gamma$ proves \eqref{s:eq:sard}.
The target bound $r$ gives the other part of $U_b$.

\subsection{A part of full dimension must survive}

We show that every nonempty relatively open subset of
$K$ contains a relatively open part where $df$ has
rank $\min(p,r)$ on $L_p$. This will force positive
mass at $(t,t)$, even when \eqref{s:eq:triangles}
permits very small local dimensions.

The flags are continuous on $K$. If the claim fails,
by successively taking maximal ranks on smaller open
sets one obtains a cylinder on which the whole pivot
pattern is fixed and there is a missed pivot followed
by a pivot. Indeed a deficit at $p$ leaves a nonpivot
among the first $p$ and a later pivot. Fix an index $i$
with a nonpivot at $i$ and a pivot at $i+1$. Fix the
rows witnessing the exchanged minor as in
\eqref{s:eq:nonzero}, shrinking the cylinder to keep its
modulus bounded below in frames of the limiting flag.

Follow the cylinder word by $n$ copies of the star.
For the new product the ratio $R_i$ is comparable
to $4^{-n}$ and the diameter is $O(e^{-cn})$,
with constants allowed to depend on the initial word.
The left singular spaces approach the limiting flag
uniformly on the new cylinder by \eqref{s:eq:blocks}
and the graph estimate. Thus the exchanged minor is
still bounded below in the left singular frames.
Choose $\theta$ strictly between $(\log4)/c$ and
$\min(1,\gamma-1)$. Replacing $df$ by its value at
one point in this cylinder makes an error
$O(e^{-\theta cn})=o(4^{-n})$.

Now apply the polynomial argument of Section~\ref{s:sec:zoom}
with $q=0$ and the constant replacement. The polynomial
in the bounded tail flag chart has coefficient norm
at least a constant times $4^{-n}$ by the exchanged
column, while its value is $o(4^{-n})$ on every
continuation in that chart by the fixed pivot pattern.
Lemma~\ref{s:lem:escape} supplies a contradiction.
The resulting open part has positive measure, and
the rank argument above gives the required atom of
$\mathcal D(\nu)$. This proves necessity in (ii).

\section{Coding pointwise dimensions by a flat map}\label{s:sec:code}

This construction is independent of the matrix walk.
Use base-two logarithms in this section. We write
$Q_n(x)$ for the cube containing $x$ in a fixed translated
dyadic grid of side $2^{-n}$ in $\R^p$, with a common
translation at all levels. Suppose a compact set $A$
satisfies
\begin{equation}\label{s:eq:trim}
   \dist(x,\partial Q_n(x))\ge \delta n^{-2}2^{-n}
              \qquad(x\in A,\ n\ge1)
\end{equation}
for some $\delta>0$. Given any compactly supported
probability, one can arrange this on a compact part of
arbitrarily large mass. Average the discarded mass over
translations in the unit cube. It is at most
$2p\delta\sum n^{-2}$, and the set kept is closed.

\begin{lem}\label{s:lem:code}
Let $\eta$ be an exact dimensional probability of
dimension $D$ supported on $A$ as in \eqref{s:eq:trim}.
Take $0\le b<D\le p$, $b$ an integer, $r>b$,
and $\gamma>1$. Prescribe measurable functions
\[
         b\le l(x)\le u(x)\le
         \min\{r,b+(D-b)/\gamma\}\qquad(x\in A).
\]
There exist an orthogonal coordinate projection $P$
to $b$ coordinates in some orthonormal frame and a
map $W\colon\R^p\to\R^{r-b}$ of ordinary order $\gamma$,
with all derivatives of positive order through the
specified differentiability order zero on $A$,
such that for $f_0(x)=(Px,W(x))$ and $\nu_0=(f_0)_*\eta$
we have
\[
  (\underline d_{\nu_0},\overline d_{\nu_0})(f_0(x))
                           =(l(x),u(x))
                         \quad\text{for }\eta\text{-a.e. }x.
\]
The $C^1$ norm of $W$ can be made arbitrarily small.
\end{lem}

\begin{proof}
Put $a=r-b$. At every occupied cube $Q$ of level $n\ge1$
we choose a number $w(Q)$, writing $w_n(x)=w(Q_n(x))$
and $w_0=0$. We require
\begin{equation}\label{s:eq:depth}
 \begin{aligned}
 w_n-w_{n-1}&\ge\gamma,\\
 \liminf_n(w_n-w_{n-1})&\ge (D-b)/a,\\
 \liminf_n w_n/n&=(D-b)/(u-b),\qquad
 \limsup_n w_n/n=(D-b)/(l-b).
 \end{aligned}
\end{equation}
All limits are almost sure and a zero denominator gives
$+\infty$. For the construction, average
$(l-b)/(D-b)$ and $(u-b)/(D-b)$ on the level-$n$
cubes, using the level-$n$ partition at filtration
index $n-1$. These conditional averages tend to the functions
almost surely by martingale convergence. On null cubes
use zero. Set
\[
             n_0=0,\qquad n_{j+1}=(n_j+2)^3 .
\]
For $n_j<n\le n_{j+1}$ choose the first average
on the current cube if $j$ is even and the second if
$j$ is odd. Raise it to $1/(\gamma+n-1)$ if it is
smaller and take its reciprocal as the increment.
The choice uses only the path to the current cube.

Here is a check including infinite limits. The reciprocal
increments approach alternately the two prescribed fractions.
Their weighted mean, with the increments as weights, is
$n/w_n$. The contribution of a fixed initial segment tends
to zero. At the end of a block even the \emph{total weight}
of the earlier blocks divided by $w_{n_{j+1}}$ is at most
$n_j(\gamma+n_j)/n_{j+1}=o(1)$. Hence the lower and
upper limits of $n/w_n$ are exactly those fractions.
Also $(u-b)/(D-b)\le a/(D-b)$. This proves \eqref{s:eq:depth}.

For each occupied $Q$ take a smooth cutoff $\chi_Q$
inside $Q$, equal to one on a neighbourhood of $A\cap Q$,
with derivatives of order $j$ bounded by
$C_j(n^2 2^n)^j$ by \eqref{s:eq:trim}. Use independent
vectors $U_Q$ uniform on the unit ball in $\R^a$ and put
\begin{equation}\label{s:eq:code}
           W=\sum_{n\ge1}\sum_{Q\text{ at level }n}
                   n^{-J}2^{-w(Q)} U_Q\chi_Q ,
                  \qquad J>2\gamma+3 .
\end{equation}
Only occupied cubes enter. This map has the asserted
regularity for all choices of vectors. Indeed write
$\gamma=j+\theta$, $0<\theta\le1$. Bound differences
of the $j$th derivatives by the smaller of twice the
supremum bound and the bound from the next derivative.
The $\theta$-H\"older seminorm at level $n$ is at most
$C n^{-J+2\gamma}$, since the supports are disjoint
and at most two terms affect the endpoints. All
positive derivatives through $j$ vanish on $A$ term by
term. Multiplying $W$ by a small positive constant at
the end is an invertible linear change of output scale.

Choose $P$ independently by a uniform random orthonormal
frame, omitting it if $b=0$. For $z\ne0$ the probability
of $|Pz|\le h$ is at most $C(h/|z|)^b$, by spherical
measure and $b<p$. Write
\[
                  n=n(m,x)=\min\{k:w_k(x)\ge m\}
\]
for positive integer $m$. We claim that almost surely,
for $\eta$-almost every $x$,
\begin{equation}\label{s:eq:surprise}
       -\log_2\nu_0(B(f_0(x),2^{-m}))
                     = b m+(D-b)n(m,x)+o(m).
\end{equation}

\subsection*{An upper bound on the information}
For each $m$ the first cubes with weight at least $m$
form a partition of $A$. On such a cube at level $n$
the oscillation of $W$ on $A$ is $O(2^{-m})$, since
all earlier values agree and the weights increase
by at least $\gamma$. Consequently its image meets
at most $C2^{b(m-n)}$ cubes of side $2^{-m}/(2\sqrt r)$, using
$n\le\lceil m/\gamma\rceil\le m$. Given the input
cube, the probability of an output cube with conditional
mass below $2^{-b(m-n)-\eps m}$ is at most $C2^{-\eps m}$.
Also $-\log_2\eta(Q_n(x))\le D n+o(n)$ almost surely
by the interior ball in \eqref{s:eq:trim}. Borel--Cantelli
and multiplication of the two masses give the upper
bound in \eqref{s:eq:surprise}, since each output cube
has diameter strictly less than $2^{-m}$.

\subsection*{A lower bound on the information}
Fix $0<\eps<D-b$ and a typical $x$ so that
$\eta(B(x,h))\le C_x h^{D-\eps}$ and \eqref{s:eq:depth}
holds. For points $y\in A$ first differing from $x$
at level $1\le k\le m$, the distance is at least
$\delta k^{-2}2^{-k}$ by \eqref{s:eq:trim}, and their
mass is at most $C'_x2^{-k(D-\eps)}$ by the preceding
common cube, using a constant bound at $k=1$.
Condition on all vectors except $U_{Q_k(x)}$.
The value $W(y)$ does not use this vector, and
$W(x)$ uses it with the full coefficient in
\eqref{s:eq:code}. Including the independent projection,
the probability of distance at most $2^{-m}$ in the
output is bounded by
\[
          C k^{2b+Ja}\, 2^{-b(m-k)}
                       2^{-a(m-w_k(x))_+}.
\]
By the increment bound in \eqref{s:eq:depth}, for all
$1\le k\le m$,
\[
       a(m-w_k(x))_+
               \ge (D-b-\eps)(n-k)-C''_x .
\]
Indeed use $w_{n-1}<m$ and sum the eventual lower
bound on the increments through $n-1$ when $k<n$.
For $k\ge n$ the right side is nonpositive.
Summing the products of mass and probability therefore
costs at most
\[
             C_x^* m^{2b+Ja+1}
                         2^{-bm-(D-b-\eps)n}.
\]
The only remaining points are in $Q_m(x)$, of mass
at most $C'_x2^{-m(D-\eps)}$. This fits the same bound
since $n\le m$ and $D-\eps>b$. We have therefore
bounded the expectation of the sampled ball mass. Markov's inequality with factor
$2^{\eps m}$ and Borel--Cantelli give the lower bound
on information after $\eps\downarrow0$. Fubini gives
one choice of the map working almost everywhere.

Finally the lower and upper limits of $n(m,x)/m$
are the reciprocals of the upper and lower limits
of $w_n(x)/n$, respectively. This follows from
$w_{n-1}<m\le w_n$ and the choices $m=\lfloor w_n\rfloor$,
which have first crossing exactly at $n$ even for large
jumps. Thus \eqref{s:eq:surprise} proves the lemma.
\end{proof}

\section{Realizing the distributions by submersions}\label{s:sec:realize}

\begin{proof}[Completion of Theorem~\ref{s:th:laws}]
Let $\Lambda$ be one of the laws in (ii). Put
$\lambda=1-\Lambda(\{(t,t)\})<1$. Assign each point
other than $(t,t)$ to the first triangle containing it,
obtaining submeasures $\Lambda_b$ of masses $\lambda_b$
summing to $\lambda$. Omit zero masses. If $\lambda=0$
a generic linear projection suffices, by Fubini on
the rank condition and \eqref{s:eq:lower}.

Choose a compact graph part from Section~\ref{s:sec:faster}
of mass strictly greater than $\lambda$. Flatten the
graph globally by the diffeomorphism
\[
                      (u,v)\longmapsto (u,v-H_*(u)).
\]
In these coordinates the part lies in $\R^p\times\{0\}$.
Trim the horizontal coordinates as in \eqref{s:eq:trim},
retaining mass strictly greater than $\lambda$. We will
use finitely many disjoint balls with centres on this
horizontal plane. Inside each ball take a smaller
concentric open ball, called its core. We may assign
the balls to indices $b$ so that for each $b$ its cores
together meet the retained part in mass strictly greater
than $\lambda_b$.

Indeed the retained measure has no atoms. Use the Vitali
covering theorem for this measure with arbitrarily small
balls of zero boundary mass, each of mass smaller than
the total spare mass divided by twice the number of
indices. Take a finite disjoint collection capturing
all but less than half the spare mass. Allocate balls
successively until each prescribed amount is strictly
exceeded. The radii can then be shrunk to give the cores.
For each $b$ take compact subsets of its cores in the
retained part of total mass exactly $\lambda_b$.
For example first take a compact subset of larger mass
and then cut it by a generic linear functional, whose
distribution has no atoms by Fubini applied to pairs
of points.

On this last compact subset assign a measurable pair
$(l,u')$ of distribution $\Lambda_b/\lambda_b$ under
normalized restriction. This is possible on every
nonatomic standard probability space. For instance
a continuous distribution function as above produces
a uniform variable, which can be sent to the prescribed
law by nested partitions. Apply Lemma~\ref{s:lem:code}
on the horizontal coordinates in each occupied core
with its normalized restriction. The measures have
exact dimension $D$ by bi-Lipschitz equivalence on the
graph and differentiation. We explain how to realize
all these maps at once.

Start with projection to the first $r$ coordinates.
Precompose it with a smooth diffeomorphism equal to the
identity outside the balls and a rotation around the
centre on each core. Choose the rotation so that its
first $b$ rows act as $P$ on the horizontal coordinates
and the next $r-b$ rows select normal coordinates. This
is possible since $r-b\le d-p$ and $r<d$, so the unused
rows allow determinant one. To interpolate in the annulus
use a smooth path of rotations depending on the radius,
constant near both ends. This preserves the radius and
the inverse uses the inverse rotations. On the selected
compact subsets the outputs now have the form $(Pu,0)$
up to additive constants.

Add the maps $W(u)$ to the last $r-b$ outputs in the
respective cores, multiplying by smooth cutoffs supported
in the cores and equal to one near the selected compact
subsets. The additions can be arbitrarily small in $C^1$,
so the map remains a submersion by compactness of the
modified region. On the selected mass the required pairs
now hold for the individual image measures. Differentiation
preserves them in the total image, even for overlapping
outputs.

Finally let $A_*$ be the union of the selected compact
subsets in flattened coordinates. Add a smooth perturbation
\[
                             \phi(y)(My+b')
\]
with small parameters. Use a compactly supported
nonnegative smooth $\phi$ vanishing to infinite order on
$A_*$ and positive on the rest of the flattened attractor,
constructed by the bump procedure in Section~\ref{s:sec:graphs}.
At any fixed point with $\phi>0$ the variation of the
derivative surjects onto all matrices. Indeed one may
vary $M$ freely and set the value of the varying affine
function to zero there. After composition with the
flattening diffeomorphism this surjectivity persists.
By Fubini almost every small parameter gives maximal
rank on $L_p$ and $L_q$ almost surely off the selected
part. The map stays a global submersion. Here as throughout,
composition with a smooth map or a local map of the same
regularity preserves the indicated class by the chain rule
and the modulus bounds of Section~\ref{s:sec:main}.
By \eqref{s:eq:lower} the rest of the mass gives $(t,t)$.
This realizes exactly $\Lambda$.

For $\beta>\gamma$ the ordinary order $\gamma$ suffices
by (i). For $\gamma_0\le\beta<\gamma$ choose any auxiliary
profile with convergent test at $\gamma$, for instance
$\psi(t)=\log t$. Its tangent graphs have ordinary order
$\beta$. The restrictions of Section~\ref{s:sec:necessary}
apply at $\beta$ since all the other gaps and the star
were chosen using $\gamma_0$. Apply Lemma~\ref{s:lem:code}
with $\beta$ and repeat the realization. The maps so
obtained already have ordinary order $\beta$. This proves
the simultaneous assertion for the whole range of orders.
\end{proof}

The mass at the full pair can be arbitrarily small.
In the case $r\le d-p$ one can also obtain an actual
atom of any prescribed mass less than one in the image.
Simply use $r$ normal coordinates after flattening on
a compact part of that mass and apply the final
perturbation elsewhere. The remaining component is
exact dimensional of positive dimension, so it adds
nothing to the atom.

\clearpage
\renewcommand{\runningtitle}{References}
\phantomsection
\end{document}